\documentclass[11pt,letterpaper,oneside]{article}
\newcommand{\referencegap}{3pt}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.46in,textheight=9.01in,centering,headheight=23pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{graphicx,booktabs,tabularx,enumitem,needspace,titlesec,fancyhdr,xcolor}
\definecolor{ink}{HTML}{172D43}
\definecolor{accent}{HTML}{00655F}
\definecolor{quiet}{HTML}{465F71}
\definecolor{line}{HTML}{B1C6C8}
\colorlet{slate}{accent}\colorlet{linkink}{accent}
\usepackage[unicode,pdfencoding=auto,colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent,
pdftitle={On the log minimal model program in large characteristic},
pdfsubject={Good models, Mori fibre spaces, finite generation and termination with ample scaling}]{hyperref}
\usepackage[open,openlevel=1,numbered]{bookmark}
\setlist{leftmargin=1.75em,topsep=.3em,itemsep=.24em,parsep=.18em}
\allowdisplaybreaks[2]
\titleformat{\section}{\raggedright\color{ink}\Large\bfseries}{\textcolor{accent}{\sffamily\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{14pt}{6pt}
\titleformat{\subsection}{\raggedright\large\bfseries\color{ink}}{\sffamily\color{accent}\thesubsection}{.55em}{}
\titlespacing*{\subsection}{0pt}{11pt}{4pt}
\titleformat{\subsubsection}{\raggedright\bfseries\color{ink}}{\thesubsubsection}{.4em}{}
\titlespacing*{\subsubsection}{0pt}{8pt}{2pt}
\titleformat{\paragraph}[runin]{\color{ink}\bfseries}{}{0pt}{}[\,]
\titlespacing*{\paragraph}{0pt}{7pt}{.3em}
\newcommand{\partnamehere}{Good log terminal models}
\newcommand{\shortname}{Large characteristic}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height .55pt\hfill}}
\newcommand{\lead}[1]{\par\addvspace{5pt}\Needspace{3\baselineskip}\noindent\textcolor{ink}{\textbf{#1}}\enspace}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\NE}{\overline{\mathrm{NE}}}
\newcommand{\cc}[1]{\NE(#1/U)}
\newcommand{\normc}[1]{\langle #1\rangle}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\ord}{\operatorname{ord}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{maintheorem}{Main theorem}
\numberwithin{equation}{section}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\groupheading}[1]{\clearpage\phantomsection%
\addcontentsline{toc}{part}{#1}\renewcommand{\partnamehere}{#1}%
{\noindent\sffamily\color{accent}\large\bfseries #1\par}
\vspace{3pt}{\color{line}\hrule height .7pt}\vspace{6pt}}
\begin{document}

\hypertarget{first}{}\thispagestyle{empty}
{\noindent\sffamily\bfseries\color{accent}BIRATIONAL GEOMETRY\enspace / \enspace POSITIVE CHARACTERISTIC\par}
\vspace{16pt}
{\noindent\raggedright\fontsize{29}{34}\selectfont\color{ink}\bfseries
On the log minimal model program in large characteristic\par}
\vspace{8pt}
\vspace{14pt}{\color{accent}\hrule height 1pt}\vspace{13pt}

\subsection*{Abstract}
We present a proposed proof of the main results of the log minimal model program for klt pairs of dimension at most \(n\) over algebraically closed fields of characteristic \(p>\max\{5,n\}\), assuming strict log resolution through dimension \(n\) over fields of finite \(p\)-rank. We establish the existence of flips for \(\mathbb Q\)-factorial klt pairs. For a klt pair \((X,\Delta)\) projective over a quasi-projective base, we establish the existence of a good log terminal model whenever \(K_X+\Delta\) is big, or \(\Delta\) is big and \(K_X+\Delta\) is pseudo-effective. In both cases we obtain finite generation of the relative log canonical ring for rational boundaries. When \(K_X+\Delta\) is not pseudo-effective, we obtain a Mori fibre space. We also establish termination of the minimal model program with ample scaling in all these cases.

\subsection*{Note from the submitter}

The posting of this document announces the launch of a community project to properly understand and write up the results contained herein, and certain natural extensions.  For more information, please contact the submitter.

\subsection*{AI Statement}
This document was generated by ChatGPT-6.3 Astra and prompted by Joe Waldron.  It has not been understood or edited by humans beyond the frontmatter, and the poster makes no assertion of correctness.   The submitter acknowedges a grant of access through OpenAI's ChatGPT for Academic Researchers program.

\subsection*{Acknowledgements}

Waldron was supported by NSF CAREER Grant DMS \#2440240 and NSF Grant DMS \#2401279.

\section*{Main results}

\begin{maintheorem}
Fix \(N\ge1\) and a prime \(p>\max\{5,N\}\). Assume strict log
resolution as in \S\ref{res:1} through dimension \(N\).
Let \(\pi:X\to U\) be projective over
an algebraically closed field of characteristic \(p\), with
\(X\) normal of dimension at most \(N\) and \(U\) quasi-projective.
Take a klt pair \((X,\Delta)\), where \(\Delta\ge0\) is real and
\(D=K_X+\Delta\) is real Cartier. Positivity is relative to \(U\).
Then the following conclusions hold.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}p{.425\linewidth} X@{}}
\toprule
\textcolor{ink}{\sffamily\bfseries Hypothesis}&
\textcolor{ink}{\sffamily\bfseries Conclusion}\\
\midrule
\(D\) is big & A good log terminal model and a log canonical model\\
\(\Delta\) is big and \(D\) is pseudo-effective & A good log terminal model\\
\(D\) is not pseudo-effective & A Mori fibre space \(g:Y\to Z\) over \(U\)\\
\bottomrule
\end{tabularx}
\end{center}
In the last case the \(D\)-MMP with ample scaling terminates at \(g\),
starting on a small crepant \(\Q\)-factorialization if necessary.
Here \(\dim Z<\dim Y\), \(\rho(Y/Z)=1\) and \(-(K_Y+\Delta_Y)\)
is ample over \(Z\). This case requires no bigness of \(\Delta\).

In the first two cases, if \(D\) is \(\Q\)-Cartier, the full relative algebra
\[
          \mathcal R(X/U,D)=\bigoplus_{m\ge0}\pi_*
                      \mathcal O_X(\lfloor mD\rfloor)
\]
is finitely generated over \(\mathcal O_U\).
\end{maintheorem}
The characteristic-zero precedents are
\cite[Theorem~1.2]{BCHM} for the first two rows and
\cite[Corollary~1.3.2]{BCHM} for the existence of a run to a
Mori fibre space from a \(\Q\)-factorial source.
The good models are \(\Q\)-factorial, with semiample adjoint and strict
discrepancy improvement at every contracted source prime.

\lead{Proof.}
Theorem~\ref{thm:bridge} reduces the two big cases to four statements.
Sections~\ref{sec:res}--\ref{nv:main} supply them by simultaneous
induction. Section~\ref{new:scaling} proves termination with ample
scaling and gives the Mori fibre space when \(D\) is not pseudo-effective.
The resolution input includes imperfect fields of finite \(p\)-rank.
The degree bound in Theorem~\ref{bir:main} is obtained after fixing
the prime. No assumption of termination of arbitrary flips is made.
\vfill
\noindent{\sffamily\small\hyperlink{contents}{Contents}\hfill
\hyperref[roadmap]{Dependencies}\hfill
\hyperref[lem:round]{Rounded section algebras}\hfill
\hyperref[new:scaling]{Mori fibre spaces}\hfill
\hyperlink{bibliography}{Bibliography}\par}
\clearpage
\hypertarget{contents}{}\tableofcontents
\par\bigskip
\phantomsection\label{roadmap}
\noindent{\sffamily\bfseries\large\color{ink}How the induction works}\par
\smallskip
Fix the ground characteristic throughout. At dimension \(n\) the
induction hypotheses in \S\ref{sec:directed} are available in
dimensions less than \(n\) over every algebraically closed field
of that characteristic. The proof uses the following order.

\begin{enumerate}
\item \textbf{Control the strata and the coefficients.}
The lower good models give directed special termination in
\S\ref{sec:directed}. Sections~\ref{bir:chapter}--\ref{sys:chapter}
give the degree bound, finiteness and marked threshold results
through dimension \(n-1\). Inserting a parameter after adjunction
keeps the total dimension within this bound.
\item \textbf{Construct the first flips.}
The comparison in \S\ref{cmp:section} uses lower models.
Sections~\ref{sec:fans}--\ref{sec:spreads} first treat two
components, then rule out failure for a single negative unit
prime. At this point only the contractions of \S\ref{pre:descent}
are used in dimension \(n\).
\item \textbf{Get models for effective classes.}
Sections~\ref{sec:steps}--\ref{eff:main} give extraction, the cone
theorem and a strict nef model when the big-boundary adjoint
has an effective numerical representative. This suffices over a
birational base for the general flip.
\item \textbf{Remove numerical effectivity.}
Section~\ref{bpf:section} uses connectedness only in lower
dimensions. Sections~\ref{sec:connected}--\ref{nv:main} then give
connectedness and nonvanishing in dimension \(n\). Only the
big-boundary case with adjoint on the boundary of the
pseudo-effective cone needs this last step.
\end{enumerate}

\noindent\textbf{Relation to prior work.}
The separation of effective models, nonvanishing and finiteness
follows the characteristic-zero strategy of \cite[Theorems C--E]{BCHM}.
In characteristic \(p>5\), Hacon and Xu proved threefold flips with
standard coefficients \cite[Theorem~1.1]{HX}, and Birkar treated
arbitrary boundaries on \(\Q\)-factorial dlt threefolds
\cite[Theorem~1.1]{Bir16}. The induction here starts with curves.
Section~\ref{sec:res} specifies the external resolution hypothesis.
Citations to the literature distinguish inputs from arguments
adapted to higher dimension.
\clearpage
\section{Good models from numerical effectivity}\label{sec:bridge}
A birational contraction \(X\dashrightarrow Y\) over \(U\)
extracts no divisors. Use the same rational canonical form on all
birational models. For \(a:W\to X\) and \(b:W\to Y\) resolving the
map, the strictness required here is
\begin{equation}\label{eq:strict}
 a^*D=b^*D_Y+E,\quad E\ge0,\quad b_*E=0,\quad
 \ord_P E>0\ \text{for each prime of \(X\) lost on \(Y\)}.
\end{equation}
We identify such a prime with its transform on \(W\).
A log terminal model in this paper requires a \(\Q\)-factorial
target, a klt transformed pair and a nef transformed adjoint in
addition to \eqref{eq:strict}. A good model has semiample adjoint.
For real Cartier divisors this means a positive real linear
combination of semiample rational Cartier divisors up to real linear
equivalence over the base. Write \(\sim_{\R,U}\) for equality modulo
real principal divisors and pullbacks of real Cartier divisors on \(U\).
All the arguments allow the Stein factor of the base. Across a
finite base map relative ampleness and generation in sufficiently
divisible degrees are unchanged.

\begin{theorem}[The two big cases]\label{thm:bridge}
For the varieties and bases under consideration suppose that the
following assertions hold in their indicated ranges.
\begin{enumerate}
\item Every klt pair admits a projective small \(\Q\)-factorialization.
\item On a \(\Q\)-factorial variety a klt pair with big boundary
and pseudo-effective adjoint has adjoint numerically equivalent over
the base to an effective real Cartier divisor.
\item A \(\Q\)-factorial klt pair with big boundary and adjoint
numerically equivalent over the base to an effective real Cartier
divisor has a log terminal model satisfying \eqref{eq:strict}.
\item On \(\Q\)-factorial klt pairs the relative cone theorem gives
integral curve generators of length at most \(2\dim X\) for
negative extremal rays. A nef rational Cartier \(L\) is semiample
if \(L-(K_X+B)\) is ample for a rational klt pair \((X,B)\).
\end{enumerate}
Then the conclusions for the two big cases on the first page hold.
For \(D\) big,
item~2 is unnecessary, and base point freeness in item~4 is
needed only for big \(L\).
\end{theorem}

\begin{proof}
Take a small \(\Q\)-factorialization \(h:X'\to X\).
Then \(D'=h^*D=K_{X'}+\Delta'\) and the pair is klt by smallness.
Relative bigness of a boundary on a possibly non-\(\Q\)-factorial
source can be expressed by an ample plus effective decomposition
of the real Weil divisor modulo real linear equivalence over \(U\).
Strict transform preserves it here since the ample part pulls back
to a big divisor. If \(D\) is big, choose \(M\ge0\) big with
\(M\sim_{\R,U}D'\), and put \(B'=\Delta'+tM\) for \(t>0\)
sufficiently small. This pair is klt by a log resolution and its
adjoint is equivalent to \((1+t)D'\). In the second case put \(t=0\)
and \(B'=\Delta'\), and apply item~2 on \(X'\).

Apply item~3 to \(K_{X'}+B'\). Write \(Y\) for the target.
The map from \(X\) still extracts no prime. On the common graph
the adjoint difference for \(B'\) equals
\[
                     (1+t)(a^*D-b^*D_Y).
\]
Indeed the expression for \(M-D'\) by principal and base divisors
pushes to the same expression on \(Y\), and its two pullbacks cancel.
The primes lost from \(X'\) are exactly those lost from \(X\).
This gives \eqref{eq:strict}. Lowering \(B_Y\) to \(\Delta_Y\)
preserves klt and the proportionality gives nefness of \(D_Y\).
Big divisors remain big by birational pushforward here. For example,
on a common resolution subtract a small pullback of an ample class
on the target before pushing an effective representative forward.

Set \(P=K_Y+B_Y\). Write \(B_Y\sim_{\R,U}A+G\) with \(A\)
rational ample and \(G\ge0\) klt. To do so, replace a small
fraction of \(B_Y\) by an ample part plus a fixed effective part.
Retain a smaller rational ample class and write the remaining ample
class as a positive sum of rational ample classes. Diluted general
members preserve klt. On the finite support of \(G\) take a small
rational polytope of effective klt boundaries containing \(G\),
with vertices \(G_i\). In the big adjoint case make all
\(K_Y+A+G_i\) big.

For a negative extremal ray for any \(K_Y+A+G'\) in this polytope,
choose \(i\) giving a negative vertex on that ray. The integral
curve generator \(C\) supplied for \(K_Y+G_i\) satisfies
\(A\cdot C<2\dim Y\). The ample slice of the closed cone is
compact. There are only finitely many integral vectors in this
bounded range, by intersection with a Cartier basis. Thus the nef
part of the polytope is rational polyhedral, since negativity
somewhere on the cone implies negativity on an extremal ray.
It contains \(G\). At each of its vertices \(G_j^*\), item~4
makes \(K_Y+A+G_j^*\) semiample. Take the joint Stein contraction
\(g:Y\to Z\) of the vertices with positive weights expressing \(G\).
The sum of the corresponding weighted ample divisors on the product
is ample relative to \(U\), and \(Z\) is finite over the image there.
Consequently \(P\) and \(D_Y\) are pullbacks of ample real classes
up to relative real linear equivalence. For rational \(D_Y\), expand
the equivalence using only the finitely many participating principal,
base and semiample divisors. The coefficient equations are rational,
so the positive weights can be taken rational. Clearing denominators
and absorbing the base twist gives \(rD_Y\sim g^*L\) with \(L\)
Cartier and ample over \(U\).

If \(D_Y\) is big, \(g\) is generically finite and hence birational
by its Stein property. Put \(\Delta_Z=g_*\Delta_Y\).
Pushing the expression for \(D_Y\) down and pulling it back gives
\(D_Y=g^*(K_Z+\Delta_Z)\) with the adjoint on \(Z\) ample over \(U\).
This is the log canonical model by \eqref{eq:strict}.
The following lemma proves finite generation.
\end{proof}

\begin{lemma}[All residue classes of the degree]\label{lem:round}
Suppose \eqref{eq:strict} holds for rational Cartier \(D,D_Y\)
and \(rD_Y\sim g^*L\) as above. Then the two rounded relative
algebras coincide inside the polynomial algebra over the common
function field and are finitely generated.
\end{lemma}
\begin{proof}
A section in degree \(m\) is tested by
\(\operatorname{div}(s)+mD\ge0\), since orders of functions are
integral. From \(X\) pull back this effective rational Cartier divisor
and push to \(Y\), using \(b_*E=0\). In reverse pull from \(Y\),
add \(mE\), then push to \(X\). These operations work on every
base open and preserve the same rational function.
For \(0\le j<r\) the terms of degree \(ar+j\) are now the degree
\(a\) sections on \(Z/U\) of
\[
                 g_*\mathcal O_Y(\lfloor jD_Y\rfloor)\otimes L^a ,
\]
where \(L\) denotes also its line bundle. Fix a single linear
equivalence for \(rD_Y\) to make these identifications compatible
with multiplication by the Veronese. The relative Serre theorem
makes each module finite over the section algebra of \(L\), itself
finitely generated. The direct sum has just \(r\) summands.
\end{proof}

\section{Resolution and simultaneous markings}\label{sec:res}
\subsection{One external statement}\label{res:1}

We take strict resolution as an external input. Its application to
fields that need not be perfect is important in the numerical argument.

\textbf{Input.} Let \(T\) be an integral quasi-projective scheme of
dimension at most the given bound over a field \(k\) of characteristic \(p>0\)
with \([k:k^p]<\infty\). Let \(B\) be a proper closed set containing
the nonregular locus. There is a blowup of an ideal supported on
\(B\) with regular source, reduced inverse image of \(B\) a strict
normal crossings divisor, and isomorphism over the locus where
\((T,B_{\rm red})\) already has strict normal crossings. Here
support of an ideal means the zero set of that ideal.

This is a specialization of the declaration
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea/Desingularization/Main.lean\#L41-L42}{\(\texttt{strictLogResolutionTheorem}\)}
in the anonymous Lean development~\cite{Res}.
The precise hypotheses are in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea/Desingularization/Statements.lean\#L62-L98}{Statements.lean, lines 62--98}.
Indeed \(T\) is reduced, Noetherian and quasi-excellent by
\cite[\href{https://stacks.math.columbia.edu/tag/07QS}{Tag 07QS}]{Stacks}.
The residue field of every point is finitely generated over \(k\).
For such an extension \(L/k\) of transcendence degree \(s\),
\[
                       [L:L^p]=p^s[k:k^p].
\]
Adjoining an indeterminate multiplies the degree by \(p\). A
finite extension \(E/F\) preserves it by the tower formula and
\([E^p:F^p]=[E:F]\). Thus the residue-field condition in the
declaration holds at every point, and \(B\) has empty interior.

\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea/Desingularization/Statements.lean\#L10-L57}{The definitions, lines 10--16 and 41--57}
use the universal property for making the ideal effective Cartier,
regularity of each local ring, and a product of distinct members of
a regular system of parameters on a Zariski neighbourhood. By
the universal property of the blowup~\cite[\href{https://stacks.math.columbia.edu/tag/0806}{Tag 0806}]{Stacks}
the morphism is the ordinary Rees blowup. It is projective since
the ideal is coherent and the base is quasi-projective. It is
birational with integral source since the ideal is nonzero and the
base integral. Over a perfect field the regular model and the
regular intersections of boundary components are smooth. Over an
imperfect field only regularity is asserted.

This uses the statement of the main library directly. The
distribution notice~\cite{Dist}
qualifies the accompanying expositions.
Xu's report~\cite{Xu}
describes an independent kernel replay and axiom check of this
library. The deduction here takes the displayed theorem as external.
It does not require translating the separate exposition on
resolution in large characteristic.

\subsection{Simultaneous resolution with a specified open}\label{res:2}

\begin{proposition}\label{res:support} Under \S\ref{res:1} let \(X\) be normal integral and
quasi-projective over \(k\), of dimension at most the given bound. Prescribe
finitely many proper closed markings, nonzero coherent ideals,
projective birational models and exceptional divisorial valuations
over \(X\) with centres on \(X\). Take an open \(U\subset X_{\rm reg}\)
where the models are isomorphisms, the valuation centres are absent,
the ideals are invertible, and the reduced union of markings and
ideal zero sets has strict normal crossings. There is a projective
birational \(w:W\to X\), an isomorphism over \(U\), such that

\par\noindent\textcolor{accent}{\textbullet}\enspace \(W\) is regular, dominates the models and displays the valuations,
\par\noindent\textcolor{accent}{\textbullet}\enspace the ideals become invertible and locally monomial in a single
  strict normal crossings divisor containing the reduced inverse
  images of the markings and the exceptional locus,
\par\noindent\textcolor{accent}{\textbullet}\enspace there is an effective exceptional Cartier divisor \(G\) on \(W\),
  positive on every exceptional prime, with \(-G\) ample over \(X\).

\end{proposition}
\begin{proof}
\lead{Displaying a valuation.} Let \(v\) be one of the normalized
divisorial valuations and \(z\) the generic point of its centre.
Choose units of its valuation ring whose residues include a
transcendence basis of \(\kappa(v)/\kappa(z)\). Write them as
\(a_j/b\) with a common denominator in \(\mathcal O_{X,z}\),
so \(v(a_j)=v(b)=n\). One may arrange \(n>0\) by multiplication
by an element of the maximal ideal. Blow up the valuation ideal
of order at least \(n\). It is coherent, since locally it is the
contraction from \(\mathcal O_{X,z}\) of the indicated ideal,
contains the \(n\)-th power of the centre ideal, and is the unit
ideal away from the centre. The chart of \(b\) contains the new
centre and all \(a_j/b\) are regular there. Consequently its
residue field has transcendence degree at least
\[
           \operatorname{trdeg}_k\kappa(z)
             +\operatorname{trdeg}_{\kappa(z)}\kappa(v)=\dim X-1 .
\]
On normalizing, the centre is a prime divisor. Its DVR, dominated
by the given valuation ring with the same fraction field, is that
ring. Add this normalized blowup to the prescribed models. It is
projective since normalization is finite. Any normal projective
birational model dominating it retains this prime.

\textbf{First blowup.} Apply \S\ref{res:1} to \(X\) with \(B=\operatorname{Sing}X\),
using the identity for regular \(X\). Write \(u:X_0\to X\) for the
result. The blowup ideal becomes \(\mathcal O_{X_0}(-G_0)\);
\(-G_0\) is \(u\)-ample. Its zero divisor \(G_0\) is exceptional
since \(X\) is normal and the centre is supported in codimension
at least two. It contains every exceptional prime, since the blowup
is an isomorphism off the zero set. The variety \(X_0\) is regular.
This first step keeps the divisorial markings out of the centre
used to construct \(G_0\).

\textbf{Remaining data.} Take the reduced closure of the common graph
in the fibre product of the prescribed models and \(X_0\) over
\(X\). Blow up the product of the extended ideals on this integral
graph, obtaining \(T\to X\). This morphism is an isomorphism over
\(U\). Each factor of the product is now invertible. Indeed in a
local domain if \(IJ=(a)\ne0\), then \(I(a^{-1}J)\) is the unit
ideal, so \(I\) is invertible, and likewise for \(J\).

On \(T\) mark the reduced union of the inverse images of the
original markings, ideal zero sets and nonisomorphism locus in
\(X\) of \(T\to X\), together with \(\operatorname{Sing}T\).
Apply \S\ref{res:1} to this closed set. It is proper and already has strict
normal crossings over \(U\). The resulting regular \(W\) has all
the asserted properties except possibly the ampleness assertion.
Indeed each ideal divisor is supported on the reduced inverse
image, so in the regular local UFD its generator is a unit times
a product of powers of the marked parameters. The same argument
works on an integral nonnormal input if only simultaneous
principalization and resolution, without the exceptional
ampleness assertion, are wanted.

\textbf{Exceptional polarization.} Write \(v:W\to X_0\) for the
composite. Choose a very ample effective Cartier divisor \(H\)
on \(W\) containing no \(v\)-exceptional prime. For a finite
ground field one can prescribe a nonzero value at one closed
point of each such prime in a high very ample power. Since
\(X_0\) is regular, \(v_*H\) is effective Cartier. Thus
\[
             G_1=v^*v_*H-H
\]
is effective exceptional and \(-G_1\) is \(v\)-ample. For large
integers \(m\), \(-G_1-mv^*G_0\) is ample over \(X\) by relative
ampleness for the composition. The negative is effective and
exceptional over \(X\). Add the reduced sum of all exceptional
primes with a sufficiently small positive rational coefficient
and clear denominators. Ampleness is open here, and all these
primes are Cartier on \(W\). This gives \(G\). In particular the
argument needs no factoriality assumption on \(X\).
\end{proof}

\subsection{Fields and uniformity}\label{res:3}

The fields for the induction are algebraically closed,
or function fields of finite type over such fields, or the
fixed-characteristic ultraproduct fields in
\S\ref{bir:chapter}. The first two have finite
\(p\)-rank. In the last case pass to a constant \(p\)-rank \(b\)
and name a \(p\)-basis on each member. The existence and uniqueness
of an expansion in the \(p^b\) basis monomials with coefficients
that are \(p\)-th powers is a single first-order sentence at
fixed \(p,b\). Hence the ultraproduct has the same finite rank.
The external theorem applies to the honest finite-type scheme over that
field. The construction above supplies the resolution for the finitely many
markings.

\section{Adjunction, perturbation and birational comparison}
\label{sec:basics}

All varieties in the geometric induction are over an algebraically
closed field \(k\) of characteristic \(p>5\), and all bases are
quasi-projective. Divisors on normal schemes are Weil divisors
unless a Cartier condition is imposed. A boundary has coefficients
in \([0,1]\), and a subboundary may have negative coefficients.
On a higher birational model use the crepant transform, given by
\(K_{X'}+B_{X'}=h^*(K_X+B)\), to define log discrepancy
\(A_{X,B}(P)=1-\operatorname{coeff}_P B_{X'}\).
Here \(K_X+B\) must be real Cartier. Positive or nonnegative
discrepancies for all primes give sub-klt or sub-lc, respectively.
For effective boundaries we omit the prefix. A dlt pair is lc
with a simple normal crossings open meeting the generic points
of all lc centres, where the latter are centres of places with
log discrepancy zero. For plt the exceptional log discrepancies
are strictly positive. A stratum below means an irreducible
component of a nonempty intersection of the unit primes of a
dlt pair. Use \(\Q\)-factorial and rationally factorial
interchangeably.

\subsection{The normalized divisor and its different}
Let \(S\) be a unit prime of a dlt pair \((X,S+B)\). If \(S\)
is rational Cartier, its normalization \(\nu:S^\nu\to S\) is a
universal homeomorphism by
Hacon--Witaszek~\cite[Lemma~2.1]{HW4}. For \(X\) \(\Q\)-factorial
we use the adjunction and strata assertions of
\cite[Lemma~2.2, first assertion]{HW4}.
Adjunction gives
\[
 K_{S^\nu}+\operatorname{Diff}_{S^\nu}(B)
                 =\nu^*((K_X+S+B)|_S).
\]
Here canonical divisors are chosen by residue. The new pair is
dlt and its strata correspond to the smaller strata contained
in \(S\). In the plt case it is klt. The other unit components
restrict in sum to precisely the reduced floor. Indeed intersections
are pure of codimension two by Cartier multiples, and the
coefficient is one at the generic simple crossing. In particular
the reduced floor is rational Cartier. The same effectivity and
lc adjunction for lc data follow on restricting a log resolution
to the strict transform and then using the different at the
codimension-one points. More explicitly, the restricted crepant
subboundary has all coefficients at most one on the resolved
transform. The downstairs different is effective by the duality
argument of \S\ref{budget:2}, and equality of the log canonical
classes with the same generic residue identifies these pullbacks.

The local coefficient formula we use is
\[
              1\quad\text{or}\quad
              1-\frac{1-\sum l_j b_j}{m},
   \qquad m\in\mathbb Z_{>0},\quad l_j\in\mathbb Z_{\ge0},
\]
for boundary coefficients \(b_j\), by
Waldron~\cite[Proposition~2.7]{Wal3}. This preserves the descending chain condition
under any bounded number of iterations. Indeed a positive minimum
bounds the number of nonzero terms counted with multiplicity.
Pass to nondecreasing subsequences of the participating coefficients
and of \(m\). A finite union of such coefficient sets also has this
condition. Affine variation in real coefficients used below follows by
restricting real Cartier differences.

At a codimension-one point of \(S\) on the \(\Q\)-factorial
dlt source, discard \(B\) and localize. The surface pair
\((X,S)\) is plt, so its different \(\Theta\) satisfies
\(0\le\Theta<1\). With \(D=0\) the two outer terms of
\eqref{cmp:sandwich} in Lemma~\ref{cmp:surface} both equal
\(\nu_*\mathcal O_{S^\nu}\). The middle term is \(\mathcal O_S\),
so \(S\) is normal there. Compare \cite[Lemma~2.5]{GNT}.
For the trace calculation see
Lemma~\ref{cmp:surface-trace}.

For a finite universal homeomorphism of reduced varieties a fixed
power of absolute Frobenius factors through the map. We use this
in the form that sections of a pulled-back line bundle descend
after a common \(p\)-power. Indeed pull back the sections along
the map factoring Frobenius, and use \(F^{e*}L=L^{p^e}\).
For a nilpotent thickening the corresponding assertion follows
by raising local lifts to powers killing the nilpotent ideal.
If the original sections generate, these powers still generate.
This is also the descent used for reducible reduced images of
proper maps with connected geometric fibres after finite Stein
factorization.

\subsection{Adding divisors from a free system}\label{pre:dilution}
We give the version needed for simultaneous choices of averages.
Let \(M\) be smooth of dimension \(d\), \(R\) a reduced simple
normal crossings divisor and \(\mathcal V\) a finite-dimensional
linear system without a base point. General members \(P_1,\ldots,P_N\)
can be taken to miss the generic points of all strata of \(R\),
and to have at most \(d\) members through any point. Here and
below a stratum for this test includes \(M\) itself. Choose
successively by avoiding components of all intersections so far.
There is a bound \(b>0\) independent of \(N\) with
\begin{equation}\label{eq:trace-est}
       v\left(\sum P_i\right)\le b A_{M,R}(v)
\end{equation}
for every divisorial valuation centred on \(M\).
On each smooth stratum closure, nonzero restrictions in the
image system have bounded order at every closed point. Indeed on
its product with the projective parameter space of the image
system, vanishing of jets gives descending closed order loci.
Their intersection is empty by the Krull intersection theorem.
Noetherianity gives a bound. Take \(b\) at least one and at least
\(d\) times the largest such bound. At a closed point take
regular parameters \(u_1,\ldots,u_d\), with \(u_1,\ldots,u_s\)
the local equations of \(R\), and let \(h\) be the product of
the local equations of the \(P_i\). Modulo \(u_1,\ldots,u_s\),
its order is at most \(b\). For \(q=p^e\),
\(a=\lfloor(q-1)/b\rfloor\), this gives
\[
          (u_1\cdots u_s)^{q-1}h^a\notin\mathfrak m^{[q]}.
\]
In the completed parameter ring some term survives modulo the
\(q\)-th powers of all the parameters. Multiplication by a
complementary monomial followed by the smooth Frobenius trace
therefore gives a unit. This works on a neighbourhood with the
trace trivialized by the parameter differential. At the DVR of
a prime on a smooth birational model the same rational trace
calculation has the canonical change of frame
\((1-q)K_{M'/M}\). In particular if the pulled-back input has
order at least \(q\) after this correction, the traced output
vanishes at this prime. A unit output thus gives
\[
 (q-1)v(R)+a\,v(h)\le(q-1)\big(1+\ord_v K_{M'/M}\big).
\]
Use a closed point in the centre of the valuation and let \(q\)
tend to infinity. This proves \eqref{eq:trace-est}. The same
argument works for finitely many systems with a uniform bound
after taking general members successively.

On a log resolution with crepant subboundary \(\Gamma\) and
reduced total support \(R\), dilution by dividing each fixed
weight among sufficiently many members now preserves dlt and
the old floor. Indeed a sufficiently small fraction of
\(R+b^{-1}\sum P_i\), together with a complementary log smooth
subboundary supported on \(R\), gives the required upper bound.
All fractional coefficients of the latter can be kept below one,
and all old unit strata remain generically simple crossings.
With a klt subboundary this gives klt. In applying this argument
to an ideal, principalize first, count the fixed part with its
full coefficient and apply the estimate to the moving parts.
All choices may be made over an affine base by generation. For
a relatively semiample class twist by a base divisor to obtain
a finite free generating system on the quasi-projective total
space, and clear denominators. Pulling the system back to a
resolution does not change its principal expressions. For a real
ample class decompose into finitely many positive multiples of
rational ample classes. This proves the perturbation assertions
also in the presence of inseparable restricted systems.

\subsection{Signs on the common graph}\label{pre:signs}
A contraction has Stein direct image and normal target. For
a negative divisorial contraction or flip of a rationally
factorial pair the old minus new pullback on a common graph
is effective. Indeed it is exceptional and anti-nef over the
new side. We use the negativity lemma also for a divisor
anti-nef over the target with effective pushforward. To see
this, take an effective relatively anti-ample Cartier divisor
\(J\) containing every exceptional prime. One can subtract a
general very ample divisor from a sufficiently large pullback
containing its image and the exceptional centres. If a relatively
nef divisor \(F\) with nonpositive pushforward had a positive
coefficient, maximize \(F_i/J_i=c>0\) among exceptional primes.
A contracted curve in a maximizing component through its general
point is not contained in \(cJ-F\), contradicting its strictly
negative degree against this effective divisor.

At any place centred on a changing locus the discrepancy
improvement for a strict negative step is strict. For a flip,
use a generated multiple of the new ample divisor locally over
the step. Its sections, viewed on the old model, vanish on
every contracted curve there by the strict negative degree.
Choose one avoiding the centre on the new model. The comparison
is strict on pulling back to the place, because every point of
a nontrivial fibre lies on a contracted curve, and over this
base locus both sides have nontrivial fibres. A trivial fibre
would give a local isomorphism by normality, making a multiple
of the relatively ample or anti-ample class pulled back there.
For a divisorial contraction the difference is a strictly
positive multiple of the exceptional prime by intersection,
with its full inverse image on the graph. For real adjoints
take positive combinations of nearby rational data with the
same strict sign, using the rank-one relation and descent.
Thus new lc centres cannot appear in a changing locus. Surviving
strata are carried isomorphically at their generic points and
dlt persists. At a numerical wall at which the adjoint descends,
the pullback difference for that class is zero.

\subsection{Small ample models}\label{pre:proj}
For a normal affine \(W\) and integral Weil divisor \(D\),
if a positive Veronese of the divisorial algebra is finitely
generated, its relative Proj is the small ample model.
Pass to a multiple generated in degree one. The Proj is
birational and is an isomorphism over the Cartier locus. Its
normality follows by intersecting the valuation inequalities
for the graded algebra inside \(k(W)[t]\).
Write \(h:Y\to W\) for it and \(L\) for the tautological
Cartier divisor, in the frame agreeing with the chosen multiple
of \(D\) off codimension two. For all large \(j\),
\(h_*\mathcal O_Y(jL)\) is the corresponding divisorial sheaf.
If \(E\) were exceptional, \(h_*\mathcal O_Y(jL+E)\) would be
the same sheaf by the codimension-one test downstairs. But the
nonzero coherent quotient of the two sheaves upstairs, tensored
by \(jL\), is relatively generated and has surjective direct
image from the larger sheaf for \(j\) large by Serre vanishing.
This is impossible. Conversely on any small ample model the
sections in all divisible degrees agree and give a finitely
generated algebra. This proves uniqueness and the local gluing
assertions used below.

\section{Local finiteness and directed special termination}\label{sec:directed}

We record the induction hypotheses used for a step in dimension
\(n\). For smaller dimensions use the relative cone theorem for
lc pairs with length \(2d\) in dimension \(d\), base point
freeness for klt pairs, contractions and numerical descent on
negative rays, klt flips, small klt factorializations, prescribed
klt extractions and crepant dlt modifications. Also use good
strict log terminal models in the two big cases, termination with
ample scaling for a big klt boundary or a non-pseudo-effective
adjoint, directed special termination and connectedness as
specified below. These assertions are used over all algebraically
closed extensions. No termination hypothesis is made for
arbitrary flips. In dimension zero all assertions used here
are immediate. The dimension-one start is given in the final
section.

\subsection{Finiteness near one adjoint}\label{dir:finite}

For the characteristic-zero finiteness theorem see \cite[Theorem E]{BCHM}.
We prove the local statement needed for the normalized strata.

A small modification is a birational map which is an isomorphism in
codimension one in both directions. We count models with their
birational markings. Use the closed movable cone generated by rational
Cartier divisors whose relative linear systems, after taking multiples,
have no fixed prime. On a \(\Q\)-factorial variety we work with their
classes in \(N^1\). To see that strict transform between two small
\(\Q\)-factorial models preserves numerical equivalence, compare the
pullbacks of a numerically trivial divisor and its transform on a graph.
The difference is exceptional and numerically trivial over the second
model, hence zero by negativity. Apply the same argument in reverse.
Relative linear systems correspond in codimension one, so the closed
movable cones also correspond.

\begin{lemma}\label{lem:smallgeography}
Let \(X/U\) be a \(\Q\)-factorial variety of dimension \(d<n\) and let \(\mathcal P\)
be a compact polytope of effective boundaries on a fixed finite support.
Suppose all its members are klt and big over \(U\). There are finitely
many small modifications over \(U\) to \(\Q\)-factorial models such that
each \(K_X+B\), \(B\in\mathcal P\), with class in the closed movable
cone is nef on one of these models.
\end{lemma}

\begin{proof}
A strict good model for a movable adjoint is small. Indeed the
pullback difference on a fixed graph depends linearly on the class,
by negativity over the target, since the map extracts no primes.
If a prime were contracted, its coefficient would be strictly positive
also for nearby movable rational classes from the generating cone.
For any such class choose a representative avoiding that prime over
an open set of the base meeting its image. The transformed
representative is effective, so the coefficient is nonpositive.
Here rational sums of the generators still move after clearing
denominators. This proves the assertion by approximation.

Induct on the dimension of the polytope. The preceding observation
proves the assertion for a point. The subset with movable adjoint is
compact. Fix a member \(B_0\) of this subset, take a small strict good
model \(Y\), and denote its semiample contraction by \(h:Y\to V\).
The transform \(D_0=K_Y+B_{0,Y}\) is real linearly equivalent over
\(U\) to \(h^*A\) for \(A\) ample over \(U\). Use the joint
contraction of the semiample rational summands for a real adjoint.
Cut \(\mathcal P\) by a sufficiently small closed cube about \(B_0\)
in its affine span. Every transformed boundary in this intersection
is klt on \(Y\), by openness on a fixed resolution. They are big
over \(U\), hence over \(V\), since bigness is preserved by a small
modification.

Write any nearby \(B\ne B_0\) in \(\mathcal P\) as
\[
                 B=(1-t)B_0+t B_1
\]
by extending the ray to the cube boundary. This is possible after
shrinking the cube to avoid all faces of \(\mathcal P\) not containing
\(B_0\). The endpoints lie on finitely many polytopes of smaller
dimension and \(t\to0\) as \(B\to B_0\). If the adjoint of \(B\)
is movable, the adjoint of \(B_{1,Y}\) is in the closed movable
cone over \(V\). Indeed over \(V\) its class is \(1/t\) times
that of the transformed adjoint of \(B\), and relative movability
over \(U\) implies movability over \(V\). Apply induction over \(V\)
on the endpoint polytopes. We get finitely many small models \(Z/V\).
For each relevant endpoint take a model on which its adjoint \(D_1\)
is nef over \(V\). Its pair is klt there. On a graph the old pullback
minus the new one is exceptional over \(Y\) and anti-nef over \(Y\),
so is effective by negativity.

On every such \(Z\) the transform of \(D_0\) is still pulled back
from \(A\). On a curve over \(U\) not contracted over \(V\) its
degree is at least a fixed \(c>0\), by writing \(A\) as a positive
sum of relatively ample Cartier classes. On a \(D_1\)-negative ray
over \(U\), take a curve with \(D_1\)-degree at least \(-2d\) by
the lower cone theorem. This curve is not contracted over \(V\).
Consequently \((1-t)D_0+tD_1\) is nef over \(U\) whenever
\((1-t)c\ge 2dt\). If there are no such rays the conclusion is
immediate. This gives a finite list for a neighbourhood of \(B_0\)
in the movable subset. Compactness completes the induction.
\end{proof}

\begin{corollary}\label{cor:smallgeography}
Let \(X/U\) be a \(\Q\)-factorial variety of dimension \(d<n\). Suppose \(\xi\in N^1(X/U)\)
is the class of a klt adjoint with big boundary. There is a neighbourhood
of \(\xi\) meeting the transforms of the nef cones of only finitely
many marked projective small \(\Q\)-factorial modifications of \(X/U\).
\end{corollary}

\begin{proof}
Write the boundary as \(B\sim_{\R,U}A+G\) with \(A\) ample and
\(G\ge0\). For small \(\epsilon>0\) the boundary
\((1-\epsilon)B+\epsilon G\) is klt. Choose finitely many ample
rational classes surrounding \(\epsilon A\) in the interior of
their convex hull. Add diluted general representatives of these
classes in turn to this boundary, giving klt vertices. Their convex hull
gives a polytope as in Lemma~\ref{lem:smallgeography} whose adjoint
classes contain an open neighbourhood of \(\xi\).

If the nef cone of a marked small model meets this open set, so does
its ample cone. Such an ample class is movable on \(X\), hence nef
on a model in the finite list. On a common graph the pullbacks of
corresponding nef classes agree by negativity in both directions.
Thus the map from the listed model to the ample one is a morphism.
Indeed the map from the graph to the latter is constant on the
connected fibres over the former, by ampleness. The image graph
is therefore finite birational over the normal source. A small
projective birational morphism to a \(\Q\)-factorial variety is an
isomorphism, as seen by pushing down a relatively ample divisor.
\end{proof}

\subsection{The scaling assertion}
The argument follows the method of special termination
\cite{Sho,Fuj}. For its use on normalized strata in positive
characteristic see \cite[\S2]{HW4}. We keep track of the limiting
adjoint on each stratum.
\begin{theorem}\label{dir:main}

Let \((X,\Delta)\) be a \(\mathbb Q\)-factorial dlt \(n\)-fold with effective real boundary. Let \(D=K_X+\Delta\). Consider a sequence of negative steps with scaling of \(C\ge0\), with parameters \(u_i>0\) nonincreasing. Assume \(\delta C\le\{\Delta\}\) for some \(\delta>0\), and that \(D_i+u_iC_i\) is nef over \(U\) and descends over the step. Suppose the sequence is infinite, with limit \(u\), and that the initial \(\Lambda=\Delta+uC\) is dlt with a positive ample real summand in its fractional boundary. Then after finitely many steps both changing loci miss the floor of the corresponding target pair \((X_i,\Delta_i)\). Thus the program is finite if each step is negative on a floor component, or if each flipped locus lies in the floor.

One may instead use a dlt representative of the limiting adjoint with the same retained floor and the indicated ample summand, provided its equivalence on every graph is by a common real principal divisor and pullbacks from \(U\). This applies to replacing an additional multiple of an ample scaling divisor on the initial model by a diluted general member.

\end{theorem}
\begin{proof}

Divisorial contractions are finite in number. The discrepancy comparison for the target adjoints shows that a surviving lc centre is followed through the isomorphism open at its generic point. No new lc centre appears on the new changing locus by strict discrepancy increase. Thus a finite initial segment accounts for all losses of strata. Keep track back to the initial model of the generic point of each surviving stratum. The limiting adjoint has nonnegative old minus new pullback through every step, since \(u\le u_i\) and the pullbacks agree at \(u_i\).

We use induction on the dimension of the target strata. A zero-dimensional stratum is avoided as soon as it survives. The argument below applies in every positive dimension.

For a stratum \(V_i\), write \(\bar V_i\) for its normalization. Iterate normalized adjunction as follows. After the first adjunction the other unit divisors restrict as the reduced floor by simple normal crossings at the generic points and the principal ideal theorem for Cartier multiples. Hence the floor is rational Cartier. Lower it slightly, take a small factorialization and restore it crepantly. This map is an isomorphism over the generic points of the strata and in codimension two by klt surface rational factoriality~\cite[Corollary~4.11]{TanS}. The normalization of the next stratum on that small model maps birationally to the desired normalization and is an isomorphism over its codimension-one points. The induced adjoint descends by restriction of the original adjoint. All lc centres can be read on the generic simple normal crossings open. This proves dlt adjunction and identifies the remaining floor and all extra real Cartier restrictions through the chosen chain. The coefficient sets satisfy the descending chain condition by applying the usual different formula a bounded number of times to the original finite coefficient set.

More explicitly, on a deeper normalized stratum the remaining
floor is the sum of the restrictions of the original unit primes
not containing that stratum. Cartier multiples give pure supports,
and at their generic points the simple crossings calculation
gives distinct components of coefficient one. This proves the
rational Cartier assertion at every depth.

Suppose all smaller strata are already avoided. On each normalized stratum use the induced birational diagram over the normalization of its image in the step target. The pullback difference for the restricted target adjoints is effective and strictly positive at every divisorial valuation centred over a changing locus, by restriction to the strict transform on the normalized ambient graph. The generic point of the stratum is outside the support. For the strictness one can use a local section of a newly ample divisible multiple, which must vanish on the old contracted curves by negativity of their degree. For real data use positive combinations of nearby rational data with the strict sign. Choose canonical representatives by the same iterated residue on the common generic snc open.

After finitely many steps the diagrams are small on both sides. Indeed a new prime in a changed locus must have had log discrepancy strictly below one for the target adjoint on a fixed initial normalized stratum of this tail, away from the smaller strata. There are only finitely many such places by the following log smooth count.
On the klt open resolve the boundary. Include all components of
the crepant subboundary on the resolution. A place of log
discrepancy below one must have centre a generic stratum of
these components. Indeed at a proper subcentre of a stratum an
additional transversal parameter contributes at least one to
the smooth discrepancy bound. This bound follows by adding the
coordinate hyperplanes with coefficient one. The same reasoning
after blowing up a stratum forces a stratum again, unless the place
has appeared as a divisor. In the coordinate chart dominated
by the valuation this blowup subtracts the least positive weight
from the other positive weights. Their sum drops until the prime
appears. Thus the possible places are monomial in the original
components and are determined by their stratum and integral
weights. In that count the positive log discrepancies of the finitely many components have a positive minimum, and the sum of the weights times those discrepancies is bounded by one. Each place occurs only finitely many times because its log discrepancy strictly increases on those occasions, with values in one minus a set satisfying the descending chain condition. Once new divisorial incidences have stopped, lost primes decrease
\[
 \rho(R/U)-\#\{\text{prime divisors exceptional for }R\to\bar V_i\},
\]
computed on any smooth projective birational model \(R\) of the stratum. This nonnegative integer is independent of the model by negativity and pullback on smooth models. No other prime can lie in an old changing locus since its transform would belong to the new one.

Fix \(j\) on this small tail. On small factorializations \(W_i\to\bar V_i\), write \(P_i(t)\) for the pullback of \((D_i+tC_i)|_{\bar V_i}\). They correspond by strict transform for every \(t\), since all ambient maps are isomorphisms at the generic points of stratum divisors on the tail. In particular the transforms of the nef classes \(P_i(u_i)\) on \(W_j\) converge to \(P_j(u)\).

\subsubsection{A big klt boundary at the marked stratum}

Write \(V\) for the surviving stratum on \(X\) and \(I\) for the set of unit primes through its generic point. These are also exactly the unit primes of \(\Lambda\) through that point. Indeed an additional positive contribution containing that generic point is impossible by log canonicity at the snc generic stratum. Choose an ample effective summand \(A\le\{\Lambda\}\) and put \(F=\lfloor\Lambda\rfloor-\sum_{a\in I}S_a\). The pair with boundary
\[
                   \Lambda_0=\Lambda-A-\epsilon F
\]
is dlt for small \(\epsilon>0\). Its adjunction to \(\bar V\) is klt, since every other floor prime has been lowered. In particular \(V\) is a minimal lc centre for this pair. Distinct components of the intersection of all the \(S_a\) cause no difficulty.

Choose a general very ample effective divisor \(H_j\) on \(X_j\), and let \(H_X\) be its transform back on \(X\). The map to \(X_j\) was an isomorphism generically at \(V\), so \(H_X\) does not contain \(V\). It may contain other lost lc centres. This is why we only impose the klt condition on the chosen normalized stratum. By openness on a resolution,
\[
       (\bar V,\operatorname{Diff}_{\bar V}(\Lambda_0)
                        +\eta H_X|_{\bar V})
\]
is klt for sufficiently small \(\eta>0\). Choose such \(\eta\) also making \(A+\epsilon F-\eta H_X\) ample, taking \(\epsilon\) small first. One may add a diluted representative \(J\) of this ample class so the indicated adjunction remains klt. For example ensure klt first with \(2\eta H_X|_{\bar V}\). Choose \(2J\) preserving dlt for the ambient \(\Lambda_0\) by semiample perturbation. Its adjunction to \(\bar V\) still has no floor. Average these two klt adjunctions. None of the added divisors contains \(V\).

Thus \(\Lambda'=\Lambda_0+\eta H_X+J\) is effective, retains all the primes in \(I\), and gives a klt adjunction to \(\bar V\). Only this adjunction is needed. In particular we do not infer global dlt of \(\Lambda'\) at other centres from avoidance of \(V\).

On \(X_j\) use the boundary \(\sum_{a\in I}S_{a,j}\), dlt by lowering the target boundary, and add by restriction to the normalization of \(V_j\) the other effective summands of the transform \(\Lambda'_j\). None contains the generic point of \(V_j\). The resulting boundary is effective and includes \(\eta H_j|_{\bar V_j}\). The latter is ample by finiteness. To see that this adjunction is klt, compare on a common resolution of the ambient graph. The pullback difference for \(\Lambda'\) and its transform is exactly that for the limiting adjoint, by the common principal correction. Restrict it to the strict transform of the stratum and use the same iterated generic residue. This restricts an effective real Cartier divisor whose support misses the generic point. The old klt adjunction therefore gives a klt new adjunction by discrepancy comparison. Its pullback to \(W_j\) is small and crepant. Thus \(P_j(u)\) is the class of a klt adjoint with big boundary, as required.

\subsubsection{End of the induction}

Corollary~\ref{cor:smallgeography} on marked small models gives only finitely many possibilities for the \(W_i\) on the tail. Each change meeting either side of the stratum gives a strict discrepancy increase somewhere for \(P_i(0)\), preserved in later comparisons. A repeated marked model has identical pullbacks of those corresponding adjoints, so no such change can occur between repeats. This proves eventual disjointness at this stratum dimension. Induction deals with all strata.

\end{proof}

\subsection{Restarts}\label{dir:restart}

Suppose the sequence starts on \(X\) with \(v>0\) an upper parameter and there is a birational contraction \(W\dashrightarrow X\) from a rationally factorial model with dlt boundary \(\Gamma_v\) transforming to \(\Delta+vC\). Suppose its graph difference for that adjoint is effective and an ample effective rational summand \(A\) of its fractional boundary transforms into the fractional part of \(\Delta\).

Under these hypotheses the conclusion of Theorem~\ref{dir:main}
still holds. The inverse map to \(W\) is an isomorphism around the generic points of all lc centres of \((X,\Delta)\). Indeed the canonical section of a sufficiently divisible
multiple of \(A\) after transformation has a divisor avoiding those generic points. A base
twist needed for absolute very ampleness can be chosen to miss
their images as well. Sections on \(W\) give sections of the
transformed multiple since there is no extraction. Using the
corresponding projective embedding of \(W\), or its relative
embedding over an affine open of the base, gives regularity
of the inverse. On the normalized graph any exceptional locus over \(W\) is purely divisorial by rational factoriality, and all its divisorial components are exceptional over \(X\) since the birational contraction extracts no primes. Hence they miss the regularity open.

For \(u>0\), make the preceding stratum replacement on \(W\) for \(\Gamma_v\) with the chosen \(I\) and the transform of \(H_j\). Compare the adjunction on \(V_W\) with that on \(V_X\) by the given effective graph difference, then mix the resulting adjunction with the target one on \(V_X\) in proportions \(u/v\) and \(1-u/v\). The result is klt, with a positive coefficient of the transform of \(H_j\). The same graph argument then applies from \(X\) to \(X_j\).

For \(u=0\) first restore an ample summand in the target boundary on \(X\). For general very ample \(H\) on \(X\) its transform on \(W\) misses the corresponding generic lc centres. Represent \(A-\eta H_W\) by a diluted general ample divisor missing these points. After transforming to \(X\), this representative plus \(\eta H\) can replace a small proportion of the old transform of \(A\) up to relative equivalence while preserving dlt and the same floor. Now use the proved assertion.

\groupheading{Numerical bounds at a fixed prime}

\section{The first birational degree at a fixed prime}\label{bir:chapter}

\begin{theorem}\label{bir:main}
Fix a prime \(p\), a dimension \(d\ge 1\) and \(\epsilon>0\).
Use the resolution input below through dimension \(d\).
There is an integer \(R(d,p,\epsilon)\) with the following property.
Let \(X\) be a normal projective variety of dimension \(d\) over an
algebraically closed field \(k\) of characteristic \(p\). Suppose that
\(-K_X\) is ample and rational Cartier and that
\(A_X(v)\ge\epsilon\) for every divisorial valuation over \(X\).
Then \(|-rK_X|\) is birational for some \(1\le r\le R(d,p,\epsilon)\).
Here the systems are complete Weil systems. The bound applies in
particular to the rank one Fanos with a prescribed klt completion.
\end{theorem}

\paragraph{Resolution input and sources.}
For an integral projective variety over an infinite field \(K\) with
\([K:K^p]=p^b\), \(b\le d\), and a proper closed set containing the
nonregular locus, use a projective birational regular model, isomorphic
off the set, on which its reduced inverse image is a strict normal
crossings divisor. The fields include ultraproducts. This is the
projective case of the external resolution input of \S\ref{res:1}.
One can also use its specialization
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea/Desingularization/Main.lean}{\texttt{logResolutionFFiniteField}}
directly~\cite{Res}. The \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/f9d0f3ea/Desingularization/Statements.lean}{statement over a field}
gives a blowup, hence a projective map.
Only regularity over imperfect fields is required.

The other specialized external results used here are Fujita
approximation for graded series~\cite[Theorem~3.5 and Remark~3.7]{LM}
and the uniform polynomial ideal bounds of van den Dries and
Schmidt~\cite{vdDS}.
We use standard results on finite duality, Cartier trace, projective
intersection theory, the Hilbert scheme, Castelnuovo--Mumford
regularity, and the surface index theorem. The jet calculation is
adapted from the threefold arguments of Jiang~\cite[Lemmas~4.1 and~5.9]{Jiang}.
Jiang credits Liu~\cite{Liu} for the shared boundedness results and
methods. For the adjoint section argument compare Sato's proof of
\cite[Proposition~5.2]{Sat}. Both calculations are given below.

\paragraph{Plan.}
Assume there is a sequence on which the first birational degree
\(r\) tends to infinity. Put
\[
       L=-rK_X,\qquad V=L^d,\qquad
       R_j=H^0(X,\mathcal O_X(-jK_X)),\qquad F=k(X).
\]
A nonzero rational top form \(\omega\) gives all canonical divisors
and identifies the sections with rational functions.
Each \(R_j\) for \(j\gg0\) is nonzero by Serre generation in the
finitely many residues modulo a Cartier index. In dimension one the
curve has genus zero, so take \(d\ge2\). We may decrease \(\epsilon\)
to a rational number in \((0,1)\).
If \(V\) is bounded, we work directly on a bounded model of the
degree-\(r\) image. If \(V\to\infty\), diagonal jets produce an
integral generic fibre of bounded \(L\)-degree. On this fibre we
use the restrictions of the original sections. The same degree
descent will work in either case. All subsequences below retain
\(r\to\infty\).

\subsection{Trace and the diagonal jets}

Write \(q=p^e\). In rational frames the trace on top forms is
\(w\omega\mapsto\mathcal T_\omega^q(w)\omega\). It is additive and
\(\mathcal T_\omega^q(a^qw)=a\mathcal T_\omega^q(w)\). In a
separating coordinate frame it selects the monomial with exponents
\(q-1\) in the basis over \(q\)-th powers and takes the \(q\)-th
root of its coefficient. In particular it sends
\[
                       R_{q(j+1)-1}\longrightarrow R_j .
\]
Indeed \(-[q(j+1)-1]K_X=K_X+q(-(j+1)K_X)\).
Apply the projection formula on the smooth locus and extend in
codimension two. We use the analogous logarithmic calculation
with one simple pole. At a smooth point with parameters
\(x_1,\ldots,x_d\), the input
\(x_1^{-1}\prod_{i=2}^d x_i^{q-1}\) in the differential frame
has output \(x_1^{-1}\). The trace of forms with at worst a simple
pole has at worst a simple pole along that prime.

Suppose first that \(V\to\infty\). At a geometric generic
point the Seshadri constant of \(L\) is at most \(2d\).
Otherwise on blowing up the point there is a rational slope
strictly greater than \(2d\) at which the pullback minus that
multiple of the exceptional divisor is ample. This spreads to a
nonempty open of the smooth locus by relative ampleness on the
family of blowups. For any two distinct closed points in this open
the corresponding two-point Seshadri constant exceeds \(d\),
by averaging the two one-point nef inequalities. At one point
the constant exceeds \(d+1\).

Consequently \(K_X+qL\) separates jets through order \(d(q-1)\)
at both points at once, and through order \(d(q-1)+q\) at
one point, for large \(q\). In detail choose an intermediate
rational slope below the available constant and strictly above
the required asymptotic order. On the blowup, twist the pullback
of the prescribed divisorial sheaf by the negative exceptional
part at that slope. Splitting \(q\) into residues modulo a common
Cartier and slope denominator gives growing powers of an ample
line bundle times finitely many fixed sheaves. Serre vanishing
gives the jet assertion, since at the smooth points the sheaves
are invertible and the pushforward of the negative exceptional
twist is the corresponding ideal power. The trace monomial
formula now separates the two points by \(K_X+L\) and gives
first jets at one point. The required monomials are
\(\prod x_i^{q-1}\) and its products by \(x_j^q\).
Thus the map is generically injective and separable, contradicting
minimality of \(r\), since \(K_X+L=-(r-1)K_X\).

For the diagonal point \(x\in X_F\) and an integer
\(2d+1<\lambda<V^{1/d}\), let \(J_{\lambda,m}(x)\) be the subspace
of \(H^0(X_F,mL)\) vanishing to order at least \(m\lambda\) there.
Use positive \(m\) divisible by a Cartier index of \(L\).
Let \(B_\lambda(x)\) be the stable base locus. By multiplication
and Noetherianity this is the base locus in every sufficiently
divisible degree. It is proper by asymptotic Riemann--Roch and
the jet count, and has positive local dimension at \(x\). Indeed
a geometric curve through \(x\) with ratio of degree to
multiplicity below \(\lambda\) lies in every such base locus.
The loci in each fixed degree commute with extension of fields.

Pass to a diagonal subsequence on the integer thresholds. The
eventual local dimensions are nondecreasing and lie between
\(1\) and \(d-1\), hence stabilize. We obtain a fixed integer
\(B>2d+1\), integers \(\lambda_i\to\infty\) below \(V_i^{1/d}\)
and a fixed dimension \(f\) such that the dimensions at
\(B,2B,\lambda_i\) all equal \(f\), with \(\lambda_i>2B\).
Take an integral dimension-\(f\) component \(C\) through \(x\)
at the first threshold over \(F\). It remains a component at
the other two. Its closure in \(X\times_k X\) dominates both
factors since it contains the diagonal.

\begin{lemma}\label{bir:orders}
For \(\lambda=2B,\lambda_i\), every nonzero jet section as above
has order at the generic point of \(C\) greater than
\[
                m\frac{\lambda-B}{1+2(2d+1)B}.
\]
Moreover \(L^f\cdot C\) is bounded independently of \(i\).
\end{lemma}

\begin{proof}
Take separating coordinates \(y_1,\ldots,y_d\) among ratios of
members of \(R_r\) with a common denominator \(f_0\ne0\), possible
by birationality. Use the frame \(\omega=\bigwedge dy_i\)
and the corresponding rational representatives of the members.
Write \(G=\operatorname{div}f_0-rK_X\) and
\[
        J=K_X+(d+1)G,\qquad D=J+dG .
\]
The alternating differential determinant gives \(J\ge0\).
In fact if a local equation of \(G\) at a prime is \(s\),
then \(s y_i\) are regular there, and in the wedge of differentials
of their quotients by \(s\) at most one factor uses \(ds\).

A Hasse derivative of total order \(b\) in the \(y_i\) takes
a rational function in \(|mG|\) (in the frame with divisor \(mG\))
to one allowed by \(mG+2bD\). Here is the pole calculation at
a prime. Put \(h=\operatorname{ord}G\), \(j=\operatorname{ord}J\),
\(w=j+dh\). In local \'etale coordinates the Taylor coefficients
of \(y_i\) of order \(c\) have poles at most \((c+1)h\).
The inverse Jacobian has poles at most \(j+(d-3)h\) by cofactors.
Recursively inverting the Taylor series bounds the poles of its
inverse terms of degree \(b>0\) by \((2b-1)w\). For a term
involving \(c\ge2\) previously determined factors use
\[
       (c-1)w\ge j+(d-3)h+(c+1)h .
\]
A Taylor coefficient of order \(c\) of a function with poles
bounded by \(mG\) has pole at most \(mh+c\), by expanding a
local uniformizer to the negative power and a regular factor.
Substitution gives the claimed bound when \(w\ge1\).
For \(w=0\) all expansions are regular. This calculation works
also after the constant extension, or term by term on a basis
over \(k\).

Let the section, represented in the frame of \(mG\), have order
\(a\) at the generic point of \(C\). A mixed Hasse derivative of
total order \(a\) in the two factors is nonzero there. Indeed
localizing at the generic parameter identifies the local ring
with that at the generic point of the closure of \(C\). The latter
closure is generically smooth over \(k\), so its conormal directions
are detected by Taylor expansion in the ambient \'etale coordinates.
Both coordinate opens apply by dominance. At the diagonal the new
order is at least \(m\lambda-a\), by applying the product rule to
the diagonal ideal. Derivatives in the second factor act only on
coefficients. For first-factor order \(b\le a\), the resulting
divisor class is rationally equivalent to
\((m+2b(2d+1-1/r))L\). The identification after clearing
denominators uses powers of \(f_0\), units in the relevant
generic frames. If \(m\lambda-a\ge B(m+2a(2d+1))\), a
sufficiently divisible power would contradict membership of
\(C\) in the low stable base locus. This gives the order estimate.

For the degree bound put \(c=B/(1+2(2d+1)B)\). At threshold
\(2B\) blow up the jet base ideal with exceptional Cartier divisor
\(E\), and write \(P=m\pi^*L\), \(N=P-E\). The latter is
generated. For arbitrarily divisible \(m\),
\[
                 N^d\ge m^d\big(V-(2B)^d-1\big).
\]
Indeed the jets form the complete graded series on the point
blowup at slope \(2B\), after passing to a Cartier progression.
Counting jets bounds its volume below by \(V-(2B)^d\)
in the original units. Apply the cited approximation theorem
over an algebraic closure, rescaling back from the progression.
The divisor is big, so large multiples are birational, and the
top moving degree is the degree of the image computed by the
products of the chosen space. The same intersection number
holds over \(F\) by flat base change.

Nefness and the factorization of the difference of powers give
\[
 m^d\big((2B)^d+1\big)\ge P^d-N^d
   \ge E P^f N^{d-f-1}
   \ge m^f (L^f\cdot C)(cm)^{d-f}.
\]
For the last inequality use the effective cycle of the exceptional
divisor cut by \(d-f-1\) general members of the free system and
push it down. At the generic point of \(C\) its coefficient is
the Hilbert--Samuel multiplicity of the primary base ideal.
Indeed the exceptional scheme there is the Proj of the associated
graded ring with its tautological polarization. Its degree is the
leading coefficient, with the factorial normalization, of the
first difference of the length polynomial. The order estimate
and regularity of the ambient local ring give multiplicity at
least \((cm)^{d-f}\). This proves the uniform degree bound.
\end{proof}

\subsection{The parameter field and its graph}

Continue with \(V_i\to\infty\), and put
\(c_i=(\lambda_i-B)/(1+2(2d+1)B)\).
We construct a subfield \(K\subset F\) of transcendence degree
\(b=d-f\) over \(k\), and an integral \(S\subset X_K\)
with function field \(F\) via projection to \(X\), such that
\begin{equation}\label{bir:deg}
 L^f\cdot S\le C_0,\qquad (S_F)_{\mathrm{red}}=C,\qquad
 \operatorname{length}\mathcal O_{S_F,\eta_C}\le D_0
\end{equation}
for fixed constants \(C_0,D_0\). The base field of \(S\) matters
because its absolute trace will be taken in the field \(F\).

\paragraph{Uniqueness of the geometric support.}
Each geometric component of \(C\) contains \(x\), by conjugacy and
rationality of the point. Choose one reduced geometric component
\(C_x\) and a generic point \(y\) on it, viewed over a common
algebraically closed extension. The point \(y\) is generic over
\(k\) by dominance. The high jet system at \(x\) lies in the low
one at \(y\), in every sufficiently divisible degree. Indeed
the inclusion in the \(\lceil mc_i\rceil\)-th power of the
ideal at \(\eta_C\) persists in the maximal ideal powers at
\(y\) after extension, and \(c_i>B\) eventually.
Thus \(B_B(y)\subset B_{\lambda_i}(x)\). At \(y\) the latter
has just the component \(C_x\), while the former has local
dimension \(f\) by genericity. Therefore the former has a unique
maximal component there, equal to \(C_x\). Uniqueness at a
geometric generic point holds at \(x\) as well. Since every
geometric component of \(C\) is maximal through \(x\) in the
low locus, there is only one, and the two assignments of
reduced supports satisfy \(C_y=C_x\).

The length of \(C_{\overline F}\) at its generic point is
bounded. Each geometric support has \(L\)-degree at least one,
since it meets the birational open and the restricted moving
hyperplane is bounded above by the pullback of \(L\) on the
graph. This comparison follows by taking Cartier powers of the
sections. Use additivity of degrees and Lemma~\ref{bir:orders}.
Choose one \(Q\), a power of \(p\), at least the length bound.
Then \(C_x\) is defined over \(F^{1/Q}\). To see this, extend
first to the perfect closure. An affine coordinate ring embeds
after this extension in the constant extension of its fraction
field by flatness. The latter ring is zero-dimensional local
by pure inseparability, of length bounded by the geometric
length. Thus the nilradical is killed by raising to \(Q\).
For a polynomial of bounded degree, membership in the radical
is equivalent to membership of its \(Q\)-th power in the old
ideal after extension. This is a linear system over \(F\) in
the \(Q\)-th powers of the coefficients. A basis of its solution
space can therefore be taken over \(F^{1/Q}\) after taking roots.
The argument in every degree descends the reduced ideal, which
remains reduced over the algebraic closure by perfection of the
intermediate perfect closure.

\paragraph{Descent to a subfield of \(F\).}
Let \(P\subset F^{1/Q}\) be the residue field of the Hilbert
point of \(C_x\) over \(k\). Its member over \(P\) is geometrically
integral. The point \((x,[C_x])\) is generic in this member.
Indeed \((y,[C_x])\) is generic there by choice of \(y\), and
\([C_y]=[C_x]\). Both pairs have the same scheme point over
\(k\), since the embedding of \(F\) defined by the generic
point \(y\) extends uniquely to \(F^{1/Q}\), carrying the
unique reduced assignment at \(x\) to the one at \(y\).
It follows that \(FP/P\) is regular of transcendence degree
\(f\). Set \(K=P\cap F\). Then \(P^Q\subset K\),
\(\operatorname{trdeg}_k K=d-f=b\), and \([P:K]\le Q^b\)
by the \(p\)-degree formula. In particular \(K\) is finitely
generated over \(k\), and is algebraically closed in \(F\)
by regularity over \(P\).

Take a smooth model \(U\) of \(K/k\), allowing shrinking, and
let \(S\) be the closure in \(X_K\) of the generic fibre of
the rational map \(X\dashrightarrow U\). Its reduction after
base change to \(P\) is the member just described, since the
generic multiplication map \(F\otimes_K P\to FP\) has nilpotent
kernel. The generic length is at most \([P:K]\) by dimension
over \(F\). It stays the same after extending further to
\(\overline F\), by a composition series and geometric integrality
of the reduced member. Consequently \((S_F)_{\mathrm{red}}=C\)
by faithful flatness and the equality of geometric supports.
The generic length before algebraic closure is at most
\(D_0=Q^b\), proving \eqref{bir:deg} by the degree bound on \(C\).

\paragraph{A primary system at the graph.}
Put
\[
        A=\mathcal O_{X_K,\eta_S},\qquad
        A'=\mathcal O_{X_F,\eta_C}
\]
with maximal ideals \(I,\mathfrak m\), respectively. The map
is flat local, and \(\mathfrak m^{D_0}\subset IA'\).
Choose \(m\) realizing the high stable base locus and set
\(v=\lfloor mc_i/D_0\rfloor\). In the generic trivialization take
\[
        J=\ker\big(R_{mr}\otimes_k K\longrightarrow A/I^v\big).
\]
The trivialization is valid since the first projection of
\(\eta_S\) is generic. We claim that \(J\otimes_K F\) contains
the high jet space. It suffices that
\((A/I^v)\otimes_K F\to A'/I^v A'\) be injective.
Filter by powers of \(I\). Each graded piece is a sum of
copies of \(F\otimes_K F\) and this ring injects into its
localization at its unique minimal prime. Indeed extend the
second field to \(\overline F\). A composition series of
\(F\otimes_K P\) gives a filtration with factors
\(FP\otimes_P\overline F\), domains by regularity.
Multiplication by any element outside the minimal prime is
injective on every factor, and this property descends faithfully
flatly. The claim follows from the order estimate.
The high base ideal is primary at \(\eta_C\), so faithful
flatness gives
\[
           I^D\subset JA\subset I^v,\qquad
           v\ge m c'_i,\qquad c'_i=c_i/(2D_0)\to\infty
\]
for some \(D\) allowed to depend on the example.

\subsection{An absolute trace formula on the generic fibre}

Write \(V_j\subset F\) for the image of
\(R_j\otimes_k K\to F\) by multiplication. These spaces form a
graded system over \(K\). Use \'etale coordinates \(t_1,\ldots,t_b\)
on the smooth parameter open \(U\), and write \(h_\nu\in F\)
for their pullbacks by the rational map. Then
\(w_\nu=t_\nu-h_\nu\) form regular parameters of \(A\).
In fact the graph on the common open is a section of the smooth
projection to the first factor. All normal parameters come
from the second factor, even when \(F/K\) is inseparable.

\begin{lemma}\label{bir:trace}
For each sufficiently large \(q=p^e\) there are
\(P_q\in R_{m_q r}\otimes_k K\) and
\(0\ne\alpha_q\in V_{m_qr}\) such that
\[
    0\le m_q\le b(q-1)/c'_i+O_i(1),\qquad
    P_q\equiv \alpha_q\prod_{\nu=1}^b w_\nu^{q-1}
                        \pmod{I^{[q]}} .
\]
Here a coefficient in \(F\) on the right may be lifted arbitrarily
to \(A\). For \(u\in V_{q(j+1)-1-m_qr}\) of nonnegative index,
\begin{equation}\label{bir:restriction}
              \mathcal T_\omega^q(\alpha_q u)\in V_j .
\end{equation}
\end{lemma}

\begin{proof}
Take a longest product of members of \(J\) surviving modulo
\(I^{[q]}=(w_1^q,\ldots,w_b^q)\), allowing the empty product.
The length times \(mc'_i\) is at most \(b(q-1)\).
The product is killed in the quotient by \(JA\), hence by
\(I^D\). Multiply by a monomial in the parameters of largest
degree keeping the result nonzero. Its degree is less than \(D\),
and the result is in the socle, generated by
\(\prod w_\nu^{q-1}\) over the residue field. Clear the poles
of all these finitely many possible monomials by a single
nonzero member of \(R_{lr}\) for fixed \(l\), using ampleness
on \(X\) to clear all products of the \(h_\nu\) of degree
less than \(D\). This member is a unit at the graph generic
point. This gives \(P_q\) with the asserted degree bound.
Its socle coefficient belongs to \(V_{m_qr}\), by taking the
Hasse coefficient of multiorder \((q-1,\ldots,q-1)\) in the
\(t_\nu\) alone and restricting to the graph. The operation
acts on the scalar coefficients in \(K\), and all terms in
\(I^{[q]}\) vanish after this operation and restriction.

Lift \(u\) to the indicated space of sections tensored with
\(K\). Multiply the lift by \(P_q\) and trace on the product
in the frame \(\omega\wedge dt_1\wedge\cdots\wedge dt_b\).
The resulting rational coefficient belongs to \(R_j\otimes_k K\)
by the product trace formula over the perfect field \(k\),
localized in the parameter factor. Replacing \(t_\nu\) by
\(w_\nu\) leaves this frame unchanged. Terms in \(I^{[q]}\)
trace into \(I\). The socle monomial gives exactly the absolute
trace in \(F\) after restriction, by the coordinate calculation.
This proves \eqref{bir:restriction}.
\end{proof}

If the original volumes stay bounded we use the same notation
with \(K=k\), \(b=0\), \(f=d\), \(S=X\), \(V_j=R_j\),
\(P_q=\alpha_q=1\) and \(m_q=0\). Then \eqref{bir:restriction}
is ordinary trace. From now on both cases are treated together.

\subsection{Uniform regular models and markings}

We record the uniformity needed over the actual parameter fields.

\begin{lemma}\label{bir:regular}
Fix the characteristic and a bound for the \(p\)-ranks of infinite
fields \(K\). For integral projective varieties over these fields
of bounded degree in bounded projective space, the resolution input
gives regular projective models with bounded presentations. This
also holds with a bounded list of reduced closed markings with
bounded sum of the degrees of all irreducible components, requiring strict normal crossings for their reduced inverse
images together with the exceptional locus. For a free birational
hyperplane class \(M\) pulled back from the image, we can take a
very ample \(H\) on the model with \(cM-H\) linearly equivalent
to an effective divisor for bounded \(c\).
\end{lemma}

\begin{proof}
By a bounded presentation we mean bounds on the ambient dimensions,
numbers and degrees of equations and the formulas on finite affine
covers for the given maps and line bundles. An integral variety of
degree at most \(D\) has bounded defining equations. Choose a
finite linear projection to projective space of its own dimension.
On affine cones each additional coordinate satisfies a homogeneous
monic equation of degree at most \(D\) over the projection ring,
by integral closedness and the degree of the extension. The
original prime is a minimal prime of the ideal of these equations
by finiteness and dimension. Apply the uniform bounds for associated
primes of van den Dries and Schmidt. Apply this argument to each
component of the reduced markings as well.

For the uniform resolution assertion, suppose the minimal
presentation sizes go to infinity, and take an ultraproduct
over a nonprincipal ultrafilter on the sequence. Pass to constant
\(p\)-rank \(b\), naming a \(p\)-basis. The basis condition is
first-order by unique expansion in the \(p^b\) monomials over
\(p\)-th powers. Hence the ultraproduct field also has this rank.
Bounded equations and maps define genuine data over that field.
For integrality use the uniform ideal membership and primality
bounds of van den Dries and Schmidt. Dimensions and Hilbert
polynomials in bounded presentations are computed on finitely
many constructible strata, by flattening or Gr\"obner bases.
In particular the input over the ultraproduct is integral.

Here is the additional check for regularity. In a polynomial
chart \(K[z_1,\ldots,z_N]\), use absolute differentials over
the prime field, including the named basis in the differential
matrix. At a prime the map from the cotangent space of this
polynomial local ring to the fibre of the absolute differentials
is injective. Indeed the latter has dimension \(b+N\), the
cokernel has dimension \(b+\operatorname{trdeg}_K\kappa\)
by the \(p\)-degree formula for the residue field \(\kappa\),
and the source has dimension the difference by regularity.
Thus for a pure \(s\)-dimensional variety regularity is rank
\(N-s\) for the matrix of the equations at every point.
Derivatives of coefficients are computed using the named basis.
The rank test by minors and emptiness transfers through the
ultraproduct. Apply it also to the intersections of the marked
prime divisors in the required codimensions. This is exactly
the regular parameter criterion for strict normal crossings.

Over the ultraproduct resolve the union of the nonregular locus
and the prescribed markings. Include a projective embedding of
the result and witnesses for the isomorphism off that union,
the supports of the reduced inverse images and their components.
These are finite data. Equations of maps and of inverse maps on
finite covers are checked by ideal membership, coverings by
emptiness, and equality of reduced supports by power containments.
The open in question can use the rank criterion just given.
The pullback of the hyperplane is big, so a nonzero section of
\(cM-H\) exists for some \(c\). Include it in the presentation.
All these data, including regularity and the intersection tests,
now give the required models on almost all members with a single
bound on presentation sizes. This contradicts their choice.
\end{proof}

The same argument applies to a second resolution on a bounded
regular model after specifying bounded marks on it. Intersections
of any fixed list of the indicated line bundles take only finitely
many values, by flattening and the Hilbert polynomial in bounded
families. This includes the canonical line bundle. Indeed the
regular models are local complete intersections in the ambient
regular projective spaces, and the determinant of the conormal
sequence in the adjunction formula can be included using local
regular sequences of equations. Equivalently one uses the
relative dualizing line on the flat local complete intersection
strata. After increasing an integer \(a\) uniformly, \(aH\)
plus or minus any one of those fixed classes is ample. This
follows from relative Serre generation in the finite type
families with the chosen line bundles.

\paragraph{The model of the restricted image.}
The map defined by \(V_r\) is birational onto its image over
\(K\), since the ratios in \(R_r\) generate \(F\) over \(k\).
On a common normal graph over \(S\), write \(P\) for the
pullback of the effective divisor \(G\sim L\) and \(M_0\)
for the corresponding hyperplane pulled back from this image.
Then \(P\ge M_0\), by taking a Cartier power of each of the
sections. In particular the image has degree at most
\(P^f=L^f\cdot S\), bounded by \(C_0\).
Even if the original ambient space varies, first project finitely
to dimension \(f\) and adjoin successively linear coordinates
increasing the function field until the map is birational.
There are at most \(\lfloor\log_2 C_0\rfloor\) such increases.
This gives a finite birational projection to a bounded space.
A regular model over this smaller image maps to the original
image through the common normalization. The hyperplane class
\(M\) pulls back unchanged.

Use Lemma~\ref{bir:regular} to choose such a regular projective
model \(W/K\) with very ample \(H\). Continue to write \(P\)
for the pullback on a common graph dominating \(W,S\),
and put \(P_W\) equal to its pushforward on \(W\).
All intersection calculations with \(H\) on the graph use its
pullback. Since \(cP-H\) is linearly equivalent over the rationals
to an effective divisor, replacing one nef factor at a time gives
\begin{equation}\label{bir:boundP}
         H^{f-1}P_W\le c^{f-1} P^f\le c^{f-1} C_0.
\end{equation}

Spread \(W\) to a projective family over an open of \(U\).
Its total space is smooth over \(k\) after shrinking, since
points of the generic fibre have unchanged regular local rings,
\(k\) is perfect and the bad locus has closed image. The family
has function field \(F\), hence is birational to \(X\).
The morphism to the absolute degree-\(r\) image extends on
shrinking, using the original ratios. The canonical divisor
\(K_W\) in our frame is the localization of
\(\operatorname{div}\omega\) on the total space. It represents
the dualizing line of \(W/K\) by transitivity, trivializing the
base canonical line by the parameter form. Indeed one can use
a projective embedding over a smooth parameter open and the
complete intersection formula for dualizing lines. This convention
works also when the generic fibre fails to be geometrically
reduced. With \(b=0\) the total space means \(W\) itself.

For primes \(T\) on \(W\), with orders taken on \(F\), put
\[
       \Gamma=\sum_T(1-A_X(T))T .
\]
Each such valuation is divisorial over \(X\) by the total
space description. The divisor \(K_W+\Gamma\) is the trace
of the rational Cartier divisor \(K_X\). In fact its coefficients
are the pullback coefficients computed on a common graph over
the total space, or equivalently by the valuation at \(T\).
Consequently
\begin{equation}\label{bir:crepant}
 r(K_W+\Gamma)+P_W=\operatorname{div}_W f_0,\qquad
 R(z,j):=\operatorname{div}_W z-j(K_W+\Gamma)\ge0
               \quad(0\ne z\in V_j).
\end{equation}
For the inequality first pull back a Cartier multiple of an
effective section divisor on \(X\), then use that scalars in
\(K^*\) have order zero. In particular
\(\deg_H R(z,j):=H^{f-1}R(z,j)\le C_1 j/r\)
by \eqref{bir:boundP}.

\paragraph{Bounding the support of the exceptional coefficients.}
A prime occurring in \(\Gamma\) must be exceptional over \(X\).
First consider such a prime whose closure on the total space maps
to a divisor of the absolute degree-\(r\) image. On the normal
graph of this absolute rational map let \(u\) denote the
morphism to \(X\), \(M_0\) the pulled-back hyperplane of \(f_0\),
and \(E\) the prime realizing the valuation. It occurs there
since the graph maps birationally to the normalization of the
image and is an isomorphism over the generic points of its
divisors. We have
\begin{equation}\label{bir:fixed}
       (2d+1)\operatorname{ord}_E(u^*G-M_0)\ge A_X(E).
\end{equation}
To prove this, set \(a=2d+1\). There is a section of
\(K_{\rm graph}+E+aM_0\) whose divisor misses the generic
point of \(E\). Indeed choose a smooth closed point of this
prime in the smooth isomorphism locus over the normalized image.
The free ample hyperplane class there has Seshadri constant at
least one, by finiteness over the embedded image and hyperplanes
through the given point. On the normalization of the image twist
the pushforward of \(\mathcal O(K_{\rm graph}+E)\) by \(qa\)
hyperplanes. This gives all jets through order \(d(q-1)\) at
the point by the blowup and Serre argument above. The logarithmic
trace calculation gives the asserted section, using normality to
extend across codimension two. Push its effective divisor to
\(X\) and add the effective pushforward of \(a(u^*G-M_0)\).
The result is a rational Cartier effective divisor in the
class of \(K_X+aG\), with the same rational function. Pulling
back, its order at \(E\) is
\(-A_X(E)+a\operatorname{ord}_E(u^*G-M_0)\), proving
\eqref{bir:fixed}. The orders of the two hyperplanes in this
formula agree with those on the restricted graph in the same
frames, by localization. Thus every such prime contributes at
least \(\epsilon/a\) to \(P_W\).

For all primes whose closures map to smaller dimension on the
absolute image use the determinant
\[
                         K_W+(d+1)M_0 .
\]
It is effective and contains them all. Indeed on the smooth
total space it is the alternating differential determinant of
the chosen separating ratios with the denominator cleared.
At a contracted prime, in a local frame of the free system,
the rank in the prime directions is at most \(d-2\), and the
normal direction adds at most one. This also follows by writing
the determinant as the wedge of the column of the section values
with their differential columns. Its \(H\)-degree on \(W\) is
bounded by the bounded presentations. Together with
\eqref{bir:boundP} this bounds the degree of the entire reduced
exceptional marking.

Resolve this marking by Lemma~\ref{bir:regular} once more,
including every new exceptional prime in the reduced divisor
\(\Sigma\). Retain the letters \(W,H\) on the new model.
Use the pullback of the same free class \(M\) in choosing
\(cM-H\) effective up to linear equivalence as in the lemma.
Equations \eqref{bir:boundP} and \eqref{bir:crepant} persist,
with a possibly larger fixed \(C_1\). We have
\[
        \operatorname{Supp}\Gamma\subset\Sigma,\qquad
        \Gamma\le(1-\epsilon)\Sigma,\qquad
        \deg_H R(z,j)\le C_1 j/r.
\]
All coefficients of \(\Gamma\) are bounded in absolute value.
Indeed the positive part has bounded degree, and the degree of
\(\Gamma\) is bounded by \eqref{bir:crepant} and the bounded
canonical degree.

\subsection{Numerical approximation on the regular models}

Choose a subsequence with a fixed number of labelled components
of \(\Sigma\), constant intersection numbers for the labels,
\(K_W\) and \(H\), and convergent coefficients of \(\Gamma_i\).
Write \(\Gamma_\infty\) for the limiting vector, read on each
model using the labels. Then
\begin{equation}\label{bir:limit}
                         K_W+\Gamma_\infty\equiv0
\end{equation}
on each model. Indeed \(K_W+\Gamma_i\sim_{\mathbb Q}-P_W/r_i\).
Its intersections with \(H^{f-1}\) and, for \(f\ge2\), with
\(T H^{f-2}\) for \(T=K_W\) or a label tend to zero, since
\(cH\pm T\) are nef for fixed large \(c\) and \(P_W\)
is effective of bounded degree.

For clarity, in dimension at least two the resulting vanishing
of the degree and the square against \(H\) implies numerical
triviality. After extension to an algebraic closure the reduction
is integral, and the fundamental multiplicity multiplies both
intersection numbers by the same positive integer. To test an
integral curve on the reduction, cut to an integral surface
through it by sufficiently high degree hypersurfaces containing
the curve. At each cut in dimension at least three the system
embeds the complement of the curve and has no fixed divisor,
so Bertini irreducibility gives an integral moving cycle, with
multiplicity one by generic smoothness of the hyperplane section
on the embedded smooth open. The cycle class is a multiple of
the required hyperplane power. On a resolution of the surface
the pullback of \(H\) has positive square. The surface index
theorem gives numerical triviality there. A curve dominating the
chosen one is obtained by taking a closed point in the fibre
over its generic point and closing up. The projection formula
gives the required vanishing on the chosen curve. For \(f=1\)
degree suffices. This proves \eqref{bir:limit}.

All the linear equations in the preceding intersection test are
rational. There are an integer \(l>0\) and a single rational
vector \(\gamma\) on the marks such that for all large \(i\)
\begin{equation}\label{bir:approx}
       l\gamma\text{ is integral},\qquad K_W+\gamma\equiv0,
       \qquad l\|\Gamma_i-\gamma\|_\infty<\epsilon/8 .
\end{equation}
Indeed write the solution as a rational particular solution
plus a linear combination of a rational basis of the homogeneous
solutions. Clear the common denominators and use simultaneous
Dirichlet approximation on the scalar coefficients to make
\(l\|\Gamma_\infty-\gamma\|_\infty<\epsilon/16\).
Then fix \(l\) and use convergence. The same square and degree
argument gives numerical triviality for this rational solution.

\subsection{Decreasing the degree of a restricted embedding}

Fix a uniform integer \(a\) so large that both
\[
              (a-f-4)H-K_W,\qquad (a-f-4)H-K_W-\Sigma
\]
are ample. Choose rational numbers \(0<\delta<1\) and
\(0<\theta<1/(4\max(1,C_1))\) with
\(\delta H^f<\epsilon/4\), uniformly in the sequence.
On a given example say that an integer \(h\) and an integral
divisor \(D_h\) have the required property if some subspace of
\(V_h\), as rational functions, defines a closed embedding by a
base point free subsystem of
\[
                  |J_h|,\qquad J_h=-hK_W-D_h\equiv aH .
\]
The divisor \(D_h\) may have either sign. Freeness at the generic
point of each prime and \eqref{bir:crepant} imply
\begin{equation}\label{bir:sign}
                              D_h-h\Gamma_i\ge0 .
\end{equation}

Such data exist in degree \(h=Br\) with \(B\ge1\) depending
on the example. In a rational frame each member of a basis of
\(H^0(W,aH)\) is a ratio of homogeneous polynomials of equal
degree in \(V_r\), since the ratios generate the field over
\(K\). Multiply by the product \(w\) of their denominators.
The resulting system belongs to \(V_{Br}\), for \(B\) the
sum of these degrees, and is free for the divisor
\(aH-\operatorname{div}w\). One can increase \(B\) by
multiplying \(w\) by further nonzero members of \(V_r\).

\begin{lemma}\label{bir:step}
For every sufficiently late example the property passes from
\(h,D_h\) to
\[
             h'=h-l,\qquad D_{h'}=D_h-l\gamma
\]
whenever \(h'\ge\theta r\).
\end{lemma}

\begin{proof}
We have \(J_{h'}=J_h+l(K_W+\gamma)\equiv aH\).
For each large Frobenius power \(q\), use Lemma~\ref{bir:trace}
or its absolute version and write
\[
                q(h'+1)-1=m_qr+t+uh .
\]
Choose \(t\) in fixed large representatives of the residues
modulo \(h\) with \(0\ne z\in V_t\). Such representatives
exist since all large \(R_t\) are nonzero and a nonzero
original rational section remains nonzero in \(F\).
For all sufficiently late examples \(u\to\infty\) as
\(q\to\infty\) for the given step. Indeed
\(m_q/q\le b/c'_i+O_i(1)/q\) in the moving case, and
\(m_q=0\) otherwise. Use \(b/c'_i<\theta/2\) in the former.
Also \(u\le q\) since \(l\ge1\).
By Serre vanishing for the ideal of the closed embedding in
degree \(h\), products of \(u\) members of the subsystem span
\(H^0(W,uJ_h)\) for large \(u\). Thus this space is contained
in \(V_{uh}\).

The divisor needed to divide a trace input by \(\alpha_q z\)
is
\begin{align*}
 T_q
   &=uD_h+\operatorname{div}(\alpha_q z)
                   -(m_qr+t)K_W-qD_{h'}\\
   &=(q-1)\Gamma_i+ql(\gamma-\Gamma_i)
       +(u-q)(D_h-h\Gamma_i)\\
   &\hspace{2em}{}+R(\alpha_q,m_qr)+R(z,t).
\end{align*}
The term with \(u-q\) is nonpositive by \eqref{bir:sign}.
The sum of the first two terms is at most
\(n_q\Sigma\) for large \(q\), where
\(n_q=\lfloor(1-\epsilon/2)(q-1)\rfloor\), by
\eqref{bir:approx}. Hence the effective integral divisor
\((T_q-n_q\Sigma)^+\) has degree at most \(C_1(m_q+t/r)\).
Choose the sequence index sufficiently large that
\(C_1 b/c'_i<\delta/2\) in the moving case, then \(q\)
large on this example and step. This degree is at most
\(\lfloor\delta q\rfloor\).

Enlarge that effective divisor to
\(Z_q\in|\lfloor\delta q\rfloor H|\). Indeed under a finite
linear projection given by \(H\), pull back the equation of the
pushforward cycle on projective space. Its degree is the original
\(H\)-degree, and the resulting divisor contains the original
one coefficientwise, since ramification indices and residue
degrees are positive. Add hyperplanes for the remaining degree.
In particular \(\deg_H Z_q<\epsilon q/4\).

Consider the absolute trace
\begin{equation}\label{bir:sheaf}
 F^e_*\mathcal L_q\longrightarrow\mathcal O_W(J_{h'}),\qquad
 \mathcal L_q=\mathcal O_W\big((1-q)K_W+qJ_{h'}
                                      -n_q\Sigma-Z_q\big).
\end{equation}
The trace is in the same rational frame \(\omega\) as before.
Indeed it is obtained by localizing the absolute trace of the
smooth total space. Its local pairing is perfect by finite
duality, and Frobenius is finite flat, also at the local rings
of this generic fibre. These assertions follow as well from
the free monomial basis on smooth \'etale charts before localization.
In rational frames every global section of \(\mathcal L_q\),
divided by \(\alpha_q z\), belongs to \(H^0(W,uJ_h)\).
To check this substitute the first expression for \(T_q\) in
\(n_q\Sigma+Z_q\ge T_q\) and use the degree identity.
Multiplying the quotient by \(z\) and applying
\eqref{bir:restriction} shows that the trace images of global
sections in \eqref{bir:sheaf} belong to \(V_{h'}\).

We verify local surjectivity. At each closed point the order
of a local equation of \(Z_q\) is bounded by \(\deg_H Z_q\).
Indeed after extending to an algebraic closure the order at
a point above it cannot decrease. The base change is Cohen--Macaulay
by the local complete intersection description. Cut by \(f-1\)
general hyperplanes through that point, meeting the divisor
properly. In the resulting one-dimensional local ring the length
cut by the equation is at least its original order, by the
successive powers of the maximal ideal. The total intersection
degree bounds this length. Now in the actual regular local ring
the initial form of the equation has degree less than
\(\epsilon q/4\). Multiplying by the \(n_q\)-th powers of
the marked parameters leaves all exponents of its initial
monomials below \(q\). The associated graded ring is polynomial
and the initial ideal of the Frobenius power of the maximal
ideal is generated by the \(q\)-th powers of the parameters,
by the monomial basis in the completion. Thus the full local
equation is outside that Frobenius power. It gives a nonzero
class modulo the maximal ideal in the free Frobenius module.
The perfect pairing supplies a multiplier with unit trace,
proving surjectivity.

Finally \((F^e_*\mathcal L_q)(-H)\) is \(0\)-regular with
respect to \(H\) for large \(q\). For the cohomology in
degree \(j=1,\ldots,f\), the projection formula requires
vanishing for \(\mathcal L_q(-q(1+j)H)\). Its rational
slope in \(q\) is
\[
 J_{h'}-K_W-(1+j+\delta)H-(1-\epsilon/2)\Sigma .
\]
This is ample by the choice of \(a\) and convexity.
There are only finitely many residue twists for the fixed
example and step, since both rounding slopes are rational.
Serre vanishing gives the assertion. Hence traces of global
sections after twisting down by \(H\) generate
\(\mathcal O_W(J_{h'}-H)\). Multiply these sections by all
sections of \(H\), using \(q\)-th powers on the source
of \eqref{bir:sheaf}. The resulting products belong to
\(V_{h'}\) and define a closed embedding, by the graph
of the generated system together with the very ample map
and the Segre embedding. This proves the lemma.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{bir:main}]
All requirements on the sequence index were fixed before the
degree descent. For a given late example start at \(Br\) and
apply Lemma~\ref{bir:step} until
\(\theta r\le h<\theta r+l\). The number of steps is finite
on that example, and the Frobenius power may be chosen anew
at each step. For a nonzero member \(z\) of the final embedding
system, \eqref{bir:sign} gives
\[
  1\le H^{f-1}J_h\le \deg_H R(z,h)\le C_1 h/r<1
\]
for all sufficiently large \(r\). This excludes both possible
volume subsequences and proves the theorem.
\end{proof}

\section{Horizontal coefficients and marked divisibility}\label{coeff:chapter}

Fix a prime \(p>5\). All varieties are over algebraically closed
fields of this characteristic, which may vary. All bases are
quasi-projective. A contraction is projective with normal base
and direct image of the structure sheaf equal to the structure
sheaf. A horizontal prime dominates that base. A rational DCC
set is a subset of \([0,1]\cap\mathbb Q\) with no infinite
strictly decreasing sequence. Every sequence in such a set has
a nondecreasing subsequence.

For the characteristic-zero threshold and global coefficient
theorems see Hacon--McKernan--Xu~\cite[Theorems~1.1 and~1.5]{HMX}.
For threefold thresholds in positive characteristic see
Waldron~\cite[Theorem~1.5]{Wal3}. Here we need horizontal coefficients
over a base, with the characteristic fixed in advance.

\paragraph{Place in the induction.}
Through total dimension \(d\) use resolution, normalized
adjunction, crepant rationally factorial dlt modifications of lc
pairs extracting only lc places, and extraction of one prescribed
exceptional prime of discrepancy in \((0,1)\) over a rationally
factorial klt pair, with its negative relatively ample. Use
the klt extremal steps, base point freeness and termination with
ample scaling for a big boundary or a non-pseudo-effective
adjoint in these dimensions. The numerical input will be
Theorem~\ref{bir:main}, applied at this same prime.
All bounds may depend on the fixed prime. In particular it is
chosen before the DCC sets and the positive discrepancy margins.

\begin{theorem}\label{coeff:main}
For every rational DCC set \(I\) there is a finite subset of
\(I\) containing all horizontal coefficients of \(B\) for
projective contractions \(f:X\to Z\) and lc pairs \((X,B)\) with
\[
       K_X+B\sim_{\mathbb Q,Z}0,\qquad
       \operatorname{coeff}(B)\subset I,\qquad \dim X\le d .
\]
There is also a number \(g(I)\in(0,1)\) such that, on rationally
factorial klt varieties through dimension \(d\), log canonicity
of \((X,(1-g(I))B)\) implies log canonicity of \((X,B)\)
for boundaries with coefficients in \(I\).
\end{theorem}

The horizontal assertion also applies to a projective dominant
map by Stein factorization. A prime dominates the base exactly
when it dominates the finite Stein base, and the adjoint remains
relatively rationally trivial over that base.

\subsection{Reduction to the absolute rank one case}

We use two consequences of the available program. On a rationally
factorial variety of Fano type over a base one can run a terminating
program for any rational Cartier class \(D\). For a log Fano
witness \(B_0\), add a diluted ample representative of
\(tD-(K+B_0)\) for small rational \(t>0\). This realizes \(tD\)
by a klt adjoint with big boundary. The variety also admits
a big klt boundary with relatively rationally trivial adjoint,
by adding a general fractional ample representative to \(B_0\).
Such a completion stays crepant under the steps by its rational
principal expression, and bigness persists by pushforward of
sections. On each model a small Kodaira perturbation gives a
log Fano witness. In fact writing the big boundary as ample plus
effective up to relative rational equivalence, replace a small
part of it by the effective part alone. A klt witness with nef
and big negative adjoint works as well, by the same perturbation
of the negative adjoint. Thus nef rational Cartier classes are
semiample by base point freeness. A class numerically trivial over
a contraction descends up to rational linear equivalence since
its semiample map is constant on the fibres.

For a rational dlt boundary with non-pseudo-effective adjoint
we may run to a Mori contraction using a klt perturbation.
Add \(\beta H\) for an ample scaling class \(H\) and sufficiently
small rational \(\beta>0\), preserving non-pseudo-effectivity.
Lower the unit coefficients slightly and add a diluted general
representative of \(\beta H\) plus the amounts removed, still
ample. The resulting klt program with scaling of \(H\) is
negative for the old adjoint since \(H\) is positive on each
chosen ray including the last. The dlt condition for this old
adjoint is preserved by the discrepancy inequalities and strict
improvement above the changing loci.

We prove Theorem~\ref{coeff:main} in total dimension \(j\),
assuming it for all rational DCC sets in smaller dimensions.
A violation of finiteness gives a sequence of horizontal primes
\(E_i\) with strictly increasing positive coefficients \(c_i\).
In relative dimension one the generic fibre is a normal projective
curve with constants \(k(Z)\) since \(f_*\mathcal O_X=\mathcal O_Z\).
Its dualizing
degree is \(2g-2\) by Riemann--Roch and duality, and the adjoint
restricts using this dualizing line by localization. Hence the
positive horizontal degrees weighted by coefficients sum to two.
The least positive coefficient bounds the number of terms and
their positive integral degrees. Fixing the degrees and making
all coefficients nondecreasing gives a contradiction. Relative
dimension zero contributes no horizontal prime.

\paragraph{Adjunction at a meeting.}
On a rationally factorial lc model, if a unit prime meets the
distinguished prime over the generic point of the base, adjunction
to its normalization gives a contradiction on any infinite such
subsequence. Use the Stein base over its image. The different
has coefficients one or
\begin{equation}\label{coeff:diff}
                 1-\frac{1-\sum l_a b_a}{m},
       \qquad m\ge1,\quad l_a\in\mathbb Z_{\ge0},
\end{equation}
by Waldron~\cite[Proposition~2.7]{Wal3},
whose local surface statement applies in arbitrary dimension.
There is a horizontal branch with positive weight for the
distinguished coefficient. Indeed restrict a Cartier multiple
of its prime and decrease just that coefficient in a real
interval bounded away from zero. At a branch of the restriction
the coefficient of the different varies affinely with positive
slope. Among the countably many formulas \eqref{coeff:diff}
and the constant one, one must agree with this affine function
at two distinct parameters and hence on the entire interval.
This proves the assertion at the original parameter. In the
formula the number of positive summands and their integral
weights are bounded by the positive minimum of the input set,
since \(\sum l_a b_a\le1\). Thus all different coefficients
lie in a rational DCC set, and at the chosen branches they
increase strictly on a subsequence, by fixing the weights and
taking \(m\) and the participating coefficients nondecreasing.
This contradicts the induction in smaller total dimension.

\paragraph{The local gap in dimension \(j\).}
Failure would give rational log canonical thresholds
\(s_i\uparrow1\) strictly below one for boundaries \(C_i\)
with coefficients in \(I\). The coefficients of \(s_iC_i\)
form a DCC set. Choose a maximal lc centre and a crepant dlt
modification. Over its generic point the floor meets a strict
positive boundary component. Here all strict coefficients are
below one, and the fibre is nontrivial since otherwise the
modified dlt pair would be klt there. The exceptional locus
over the rationally factorial variety is divisorial. Indeed
subtract a general relatively ample effective divisor from the
pullback of its pushforward to obtain an effective exceptional
divisor negative on every contracted curve, so every such curve
lies in its support. Every exceptional prime on the modification
is a unit. Since the original variety is klt, the centre lies in
the boundary support, and the strict transform of a component
containing the centre meets that fibre by properness.
Adjunction over the centre now contradicts the preceding meeting
argument, since any selected positive coefficient of \(s_i C_i\)
increases strictly on a subsequence. This proves the gap using
only smaller dimensional finiteness, also for \(j=1\) where
no such exceptional centre can occur.

\paragraph{The marked prime on a Mori contraction.}
Take a crepant dlt modification of the proposed sequence for
horizontal coefficients, adjoining one to the DCC set. Suppress
the sequence index. Run the program for
\[
           K_X+B-\eta E\sim_{\mathbb Q,Z}-\eta E,
                      \qquad 0<\eta<c ,
\]
to a Mori contraction \(W\to T\) over \(Z\). The class is
non-pseudo-effective by intersection on the generic fibre.
The marked prime survives since it is positive on the rays,
and is relatively ample at the end. The full completion
\(K+B\) remains crepant by the relative principal expression.

Over the generic point of \(Z\) these steps avoid the full
floor, after discarding finitely many examples. Indeed any
meeting of a unit with the marked prime at any stage on an
infinite subsequence is excluded by adjunction. A contracted
curve in a unit would meet \(E\) by positivity. If a contracted
curve meets the unit properly, then at a divisorial step the two
surviving primes meet on the target, and at a flip both transforms
contain the flipped curves by the signs. A contracted unit itself
is excluded by curves covering that unit. These tests can all be
made on the generic fibre, or by spreading over a dense base open.
Thus the full completion stays dlt there. Relative dimension one
over \(T\) is already settled. In relative dimension at least two
a surviving unit dominating \(T\) must meet the ample \(E\)
on the generic fibre. Consequently the completion is klt over
a dense open of \(T\). Since it has nonzero horizontal effective
boundary and the relative rank is one, the bare anticanonical
class is relatively ample there.

\begin{lemma}[Specialization to a single vertical prime]\label{coeff:special}
Let \(f:X\to T\) be a projective contraction with
\(0<\dim T<\dim X\le d\). Suppose \(X\) is \(\Q\)-factorial
and of Fano type over \(T\). Let \(C\) be a rational lc completion, so
\(K_X+C\sim_{\mathbb Q,T}0\). After shrinking the base, one
can choose a smooth prime divisor \(D\subset T\) and a projective
contraction \(g:Y\to T\) from a \(\Q\)-factorial birational model
of Fano type over \(T\), unchanged off \(D\), such that a single
prime \(S\) supports the fibre over the generic point of \(D\).
On further shrinking about that point,
\[
           S\sim_{\mathbb Q,T}0,\qquad
           (Y,S+C_Y)\text{ is lc},
\]
where \(C_Y\) denotes the horizontal strict transform.
\end{lemma}

\begin{proof}
Shrink to a smooth base so that the components and lc centres of
\(C\) dominate it. At a smooth prime divisor \(D\) in this open,
take the threshold of its pullback against \(C\) over its generic
point. This threshold is positive since the pullback contains
no lc centre. It is rational and attained by a divisorial place
by resolution. Shrink to keep the threshold pair lc. If the
computing prime \(S\) is exceptional, mix the threshold pair
slightly toward a klt log Fano witness. The mixture is klt
with discrepancy in \((0,1)\) at \(S\) and relatively ample
negative adjoint. Extract just \(S\). The crepant mixture on
the extraction is effective and klt with nef and big negative
adjoint, so the source is of Fano type.

Run a program for \(-S\) over the base. A multiple of the
pullback of \(D\) dominates \(S\), so \(-S\) is relatively
pseudo-effective and ends nef. Every chosen ray is positive on
\(S\), so the prime survives and the steps are isomorphisms
away from the inverse image of \(D\). The resulting model
\(g:Y\to T\) remains \(\Q\)-factorial and of Fano type over \(T\).
On a common normal graph the two projections to \(X\) and \(Y\)
are proper birational with normal targets. Pushing its structure
sheaf to \(T\) along either projection gives
\(g_*\mathcal O_Y=f_*\mathcal O_X=\mathcal O_T\).
Thus the fibre over the generic point of \(D\) is connected.
If it had another component, some such component would meet \(S\)
and contain a complete curve meeting \(S\) properly, contrary
to nefness of \(-S\). For this assertion intersect with ample
hyperplanes on that component, where the restriction of a
Cartier multiple of \(S\) is effective and nonzero. One may
also use closed fibres over a dense open of \(D\).
After shrinking the pullback is a positive multiple of \(S\).
The threshold completion is crepant by its principal relation
and has precisely the boundary \(S+C_Y\) there.
\end{proof}

If \(\dim T>0\) in the marked program, apply
Lemma~\ref{coeff:special} to the Mori contraction \(W\to T\)
over the klt open with the bare Fano witness.
The distinguished horizontal prime meets the sole
vertical support over the generic point of the base divisor by
properness. Adjunction on that support with its Stein base gives
the forbidden increase in lower total dimension. This settles
all positive dimensional bases. It also settles an absolute
non-klt input, since a unit on its original dlt modification
would persist, excluding an absolute rank one output.
These two cases are now proved for every rational DCC set
before we treat the absolute klt case.

\subsection{A degree on Weil classes and completion of the induction}

For a rationally factorial absolute Fano \(X\) of Picard number
one, divide intersection of integral Weil divisors against
\(H^{j-1}\), for a very ample \(H\), by the positive generator
of its image in \(\mathbb Z\). Write \(w_X\) for this primitive
integral degree and \(q_X=w_X(-K_X)\).

\begin{proposition}\label{coeff:index}
For fixed \(\epsilon>0\), \(q_X\) is bounded on these \(j\)-folds
with bare log discrepancies at least \(\epsilon\) and a klt
completion \(\Delta\) with coefficients in \(I\).
\end{proposition}

\begin{proof}
The curve case has \(q_X=2\). Assume \(j\ge2\).
We first show that \((X,\alpha Q)\) is lc for all rational
effective \(Q\sim_{\mathbb Q}-K_X\), with uniform
\(\alpha>0\). Otherwise on a sequence the first non-klt
completions
\[
                      \Psi=(1-t)\Delta+tQ
\]
have rational \(t\to0^+\), by the threshold inequalities for
\(Q\) alone and a resolution. Take a crepant dlt modification
of \(\Psi\). It is of Fano type. Indeed mix the crepant
completion with a small proportion of the crepant subboundary
for \((X,0)\). Negative coefficients of the latter can occur
only on extracted units, so the result is effective and klt
with nef and big negative adjoint. Choose a unit \(S\) and
run a program for \(-S\) to a Mori contraction. The prime
\(S\) survives and is relatively ample. The two completions
for \(\Psi\) and \(\Delta\) are transported by their principal
expressions, allowing a subboundary for the second.

At the Mori output let \(F\) be the sum of the surviving units
of \(\Psi\) and \(A\) the surviving original terms of \(\Delta\)
outside \(F\). On the ray, \(K+A+F\) is positive by comparison
with the crepant trace of \(\Delta\). Indeed the difference
is effective and positive along \(S\), since all extracted
primes were units and the trace coefficient at \(S\) is below
one. Each effective prime is nonnegative on this fibre ray.
On the other hand \(K+(1-t)A+F\) is nonpositive by comparison
with \(\Psi\). The local gap for \(I\cup\{1\}\) gives lc
of \(A+F\), since \((1-t)(A+F)\) is bounded above by the
transformed \(\Psi\). Interpolate to get
\(K+sA+F\sim_{\mathbb Q,T}0\) for rational \(1-t\le s<1\)
over the Mori base \(T\), by Fano type descent. A horizontal
term of \(sA\) is necessary for the change of sign. Pass to a
subsequence with \(s\uparrow1\) and the original coefficient
nondecreasing. All the new coefficients lie in a rational DCC
set and the chosen one strictly increases. This contradicts
the positive base or absolute non-klt case proved above.
The claimed \(\alpha\) follows. Counting jets at a smooth point
and using its blowup now gives \((-K_X)^j\le(j/\alpha)^j\).

Choose \(r\) bounded by Theorem~\ref{bir:main} with \(-rK_X\)
birational. Thus \((-rK_X)^j\) is bounded. Use the construction
of Lemma~\ref{bir:regular} and \eqref{bir:boundP}--\eqref{bir:fixed}
in the absolute case. The smooth models of the images have
bounded presentations, and the primes on them exceptional
over \(X\) have bounded total degree. Mark also the strict
support of \(\Delta\). Indeed its total effective pullback trace
has bounded degree by \eqref{bir:boundP} divided by \(r\),
and the coefficients on the strict support have a positive
minimum. Resolve these bounded marks, including the new
exceptional primes. Write \(W\) for the resulting smooth
model, \(M\) for the free image polarization and \(\Sigma\)
for the reduced simple normal crossings marking. The crepant
subboundary \(\Delta_W\) is supported on \(\Sigma\), with
all coefficients below one. Its adjoint has the same principal
expression as \(K_X+\Delta\), so the two have identical
discrepancies at all valuations.

We explain how to display every prime of \(X\) on a bounded
higher model of \(W\). For any missing prime \(v\),
\[
  1\ge A_{X,\Delta}(v)
     =A_{W,\Sigma}(v)+v(\Sigma-\Delta_W).
\]
Off the marks the discrepancy would be at least two since the
centre has codimension at least two. On them the second term
is strictly positive. Thus \(A_{W,\Sigma}(v)=0\) by
integrality. Such places are monomial over the generic points
of strata. Indeed the regular parameter discrepancy inequality
forces the centre to be a whole stratum. Blow up the centre
stratum, including the exceptional prime in the reduced boundary.
This is crepant and in a chart of least positive weight one
subtracts that weight from the other positive ones. The sum of
the positive orders decreases until just one remains, giving
the prime. This argument also gives uniqueness for fixed
integral weights over a specified stratum.

By boundedness choose \(c\) uniformly with \(cM-\Sigma\)
linearly equivalent to an effective divisor, using the comparison
of \(M\) with a very ample divisor in Lemma~\ref{bir:regular}.
Add \(\Sigma\) and then, on a common graph, add \(c\) times
the effective fixed difference between the old pullback and
the corresponding hyperplane. This gives the pullback of a member
of \(|-crK_X|\) dominating the pullback of \(\Sigma\).
In detail its rational function relative to the chosen
hyperplane to power \(c\) defines the same principal correction
over \(X\), and effectivity pushes down. Since \(A_X(v)=1\)
for an original prime, the \(\alpha\) estimate gives
\(v(\Sigma)\le cr/\alpha\). There are boundedly many strata
and weight vectors in this range. Blowing up the centre of a
chosen candidate weakly decreases the order sum for all others,
as the new reduced boundary is at most the pullback of the old.
It strictly decreases the chosen sum until that prime appears.
This gives a bounded number of stratum blowups displaying all
missing primes. The resulting data are bounded, since intersections
of labelled divisors and blowups of the indicated components
in bounded families admit bounded presentations. Explicitly
one may stratify for the components of the smooth intersections
after finite field extensions, and for the blowups use their
projective graphs of generators of the centre ideals with the
closure taken on each stratum. The ground fields here are
algebraically closed. Equivalently the component degree bound
and the uniform ideal bounds in Lemma~\ref{bir:regular} bound
each of these finitely iterated constructions.

Keep the notation \(W\) for the higher model and choose a
bounded very ample \(H\). Intersect the columns
\(-K_W,E_1,\ldots,E_s\), where the \(E_a\) are the exceptional
primes over \(X\), against \(H^{j-1}\) and against
\(H^{j-2}\) times each column. Only finitely many integral
matrices occur. The kernel is exactly the space of numerical
relations by the index theorem as in \eqref{bir:limit}.
The first column is independent of the others. Indeed a
numerically trivial divisor on \(W\) pushes to a numerically
trivial divisor on \(X\). Pull it to a common graph and subtract
the pullback of its pushforward. This difference is exceptional
and numerically trivial over \(X\), hence zero by negativity
in both directions. Here rational factoriality of \(X\) gives
the pullback and every prime of \(X\) occurs on \(W\). Thus
a dependence would imply \(-K_X\equiv0\).

Choose one integral combination of rows per matrix giving a
functional \(\ell\) killing the exceptional columns and positive
on \(-K_W\). For integral Weil \(D\) with \(w_X(D)=1\),
pull the numerically trivial class \(D-(-K_X)/q_X\) to the
graph and push to \(W\). The same negativity argument over
the smooth \(W\) gives numerical triviality. Modulo the
exceptional columns its expression gives
\[
                     \ell(D^{\rm str})=\ell(-K_W)/q_X .
\]
The left side is a positive integer on the smooth model.
The finitely many matrices therefore bound \(q_X\).
\end{proof}

\begin{proof}[Completion of Theorem~\ref{coeff:main}]
First exclude \(c_i\uparrow1\) on the remaining rank one klt
completions. We claim that all other log discrepancies of the
completions have a common positive lower bound on a tail.
If this fails, choose a second prime with crepant coefficient
\(d_i\uparrow1\), extracting just that prime when necessary.
The extraction is of Fano type by the mixture in the proof of
Proposition~\ref{coeff:index}. Round both indicated coefficients
to one and run a program for the negative of this new adjoint.
It is non-pseudo-effective since the unrounded completion is
rationally trivial and the increase is nonzero effective.

The unrounded completions stay crepant klt. At each stage they
dominate the rounded boundaries scaled by \(\min(c_i,d_i)\).
Thus the gap for \(I\cup\{1\}\) makes the rounded pairs lc,
uniformly for late examples. A divisorial step losing a rounded
prime is impossible. The rounded adjoint is positive on that
ray, so pulling back the next rounded adjoint gives crepant
coefficient strictly greater than one there, by negativity.
Hence both primes survive. One is horizontal on the final
Mori contraction since the negative of their positive weighted
sum is negative on its ray. A positive dimensional base is
excluded by the already proved result for the unrounded
coefficients, enlarging \(I\) by the increasing \(d_i\).

Over a point, label the two primes \(E_i,F_i\) with
\(E_i\sim_{\mathbb Q} v_i F_i\), \(0<v_i\le1\), interchanging
the labels and coefficients on a subsequence if necessary.
Use rank one and Fano type descent. Replace their coefficients
by \(1,d_i-v_i(1-c_i)\). This gives an effective lc completion
for large \(i\) by comparison with the rounded pair, and the
second coefficient approaches one from below. An increasing
subsequence contradicts the absolute non-klt case. This proves
the claimed discrepancy bound.

The bare varieties now have a common positive discrepancy margin,
since the bare discrepancy at the distinguished prime is one.
For \(\Delta=\sum b_aD_a\), Proposition~\ref{coeff:index}
bounds the positive integer
\[
                  q_X=\sum_a b_a w_X(D_a).
\]
The positive minimum in \(I\) bounds the number and the integral
weights of the positive terms. Fix those integers and \(q_X\)
on a subsequence. Taking all coefficients nondecreasing with
one strictly increasing is impossible. This excludes approach to
one for every rational DCC set in dimension \(j\). In a remaining
counterexample, failure of a uniform positive discrepancy margin
for the full klt completions would now give, by extraction if
necessary, an increasing sequence of crepant coefficients tending
to one in an enlarged DCC set. These are again absolute lc pairs
with rationally trivial adjoint, already excluded by the same
reduction to a Mori contraction. The degree calculation applies
again and finishes the induction.
\end{proof}

\subsection{Thresholds with simultaneous shifts}
\begin{proposition}\label{coeff:threshold}
Use also projective resolution, small klt factorializations,
crepant dlt modifications over rationally factorial klt targets
and adjunction through dimension \(d+1\).

In dimension at most \(d+1\) let \((T,\Lambda)\) be rational
klt and \(G_0,\ldots,G_h\) effective rational Cartier. Suppose
\begin{equation}\label{coeff:frac}
 \{P\}\le\Lambda\quad
 \left(P\in\mathbb Z(K_T+\Lambda)+\sum_{a=0}^h\mathbb ZG_a\right).
\end{equation}
Allow the variety and all divisors to vary. For fixed positive
real weights \(t_1,\ldots,t_h\), the finite thresholds in the
\(G_0\) direction with boundary
\(\Lambda+\sum_{a>0}t_aG_a\) klt satisfy ACC. Omit zero-weight
terms. More generally the weights may vary nondecreasingly on
a proposed strictly increasing positive threshold sequence.
\end{proposition}

\begin{proof}

First suppose the weights rational, hence the thresholds \(s_i\)
rational. At any prime the subgroup of fractional coefficients in
\eqref{coeff:frac} has some order \(m\), and the coefficient of \(\Lambda\)
belongs to that subgroup and bounds every representative. It is
therefore \(1-1/m\). Write \(G_a\) locally with coefficient
\(n_a/m\) for nonnegative integers \(n_a\). The full coefficient
at threshold is
\[
           1-(1-s_i n_0-\textstyle\sum_{a>0} t_{ia} n_a)/m .
\]
The integers are bounded since every positive weight and
threshold is bounded below on the sequence. These expressions
form a rational DCC set, and they increase strictly on a subsequence
of any selected primes where \(n_0>0\), by fixing the integers
and taking \(m\) nondecreasing. Thus thresholds computed on primes of the source
cannot give the sequence. For an exceptional threshold first
pass to a small klt factorialization. This is crepant and \eqref{coeff:frac}
persists since no prime is introduced. The boundary at threshold
has no unit on this model, as a unit would require \(n_0>0\).
A floor of a dlt modification above a maximal lc centre meets
a strict component of \(G_0\) over its generic point by the
local gap argument above, since removing that mark makes the pair
klt. Adjunction on the normalized floor over the Stein base of its
map to the centre gives a strictly increasing horizontal coefficient
in total dimension at most \(d\), contradicting Theorem~\ref{coeff:main}.

For real weights replace each by a nondecreasing sequence of
positive rational approximants from below. They can be chosen
at each index sufficiently close to keep failure of lc at any
specified number strictly between the current threshold and the
next one, by a divisorial witness. The new thresholds lie between
the original ones and still increase strictly. For fixed rational weights a finite threshold is rational by
resolution. No uniformity in \(h\) is needed.
\end{proof}

\subsection{Restriction to a unit component}

\begin{lemma}\label{coeff:restriction}
Let \((X,B)\) be rational lc, \(S\) a unit of \(B\), and \(V\) its
normalization with different \(\Theta\). For effective rational
Cartier marks \(R_a\) avoiding \(S\), suppose
\[
    \{P\}\le B\quad
    \left(P\in\mathbb Z(K_X+B)+\sum_a\mathbb ZR_a\right).
\]
Then this condition holds for \((V,\Theta)\) with the restricted
marks, also when \(S\) is nonnormal.
\end{lemma}

\begin{proof}
Use a canonical frame with a simple pole at \(S\) and its residue
on \(V\). Thus \(P\) avoids \(S\) and the adjoint restricts to
\(K_V+\Theta\). Work at the normal surface local ring over each
codimension one point of \(S\). With \(D=\lfloor P\rfloor\)
and normalization denoted by \(\nu\), there are inclusions
\[
 \nu_*\mathcal O_V(\lceil P|_V-\Theta\rceil)
 \subseteq
 Q:=\mathcal O_X(D)/\mathcal O_X(D-S)
 \subseteq\nu_*\mathcal O_V(\lfloor P|_V\rfloor).
\]
For the second, restrict sections raised to a Cartier power
of \(P\). Generic restriction is injective on the quotient
by the valuation definition. For the first, divisorial modules
on the normal local surface are maximal Cohen--Macaulay. The
quotient is a torsion free module on the curve. Dualizing the
defining sequence by the surface canonical module and using
local duality identifies the curve canonical dual of \(Q\) with
\[
               \mathcal O_X(K_X+S-D)/\mathcal O_X(K_X-D).
\]
Since \(\{P\}\le B-S\) away from \(S\), raising to a Cartier
power for \(K_X+B-P\) and restricting embeds this quotient
in \(\nu_*\mathcal O_V(K_V+\lfloor\Theta-P|_V\rfloor)\).
The identification generically is residue by Cartier adjunction
at the generic point. Dualize again using finite duality for
the normalized curve and biduality for maximal Cohen--Macaulay
modules. This gives the first inclusion. Comparing on every
branch yields
\(\lceil P|_V-\Theta\rceil\le\lfloor P|_V\rfloor\), as required.
\end{proof}

\subsection{Marked divisibility}
\begin{theorem}\label{coeff:denominators}
Fix positive rational numbers \(\lambda_0,\lambda_1,\ldots\)
and a nonnegative rational triangular array satisfying
\begin{equation}\label{coeff:tri}
       e_{ii}>0,\qquad \sum_{a\le i}e_{ia}\lambda_a=1 .
\end{equation}
Suppose arbitrarily long prefixes \(0\le i\le k\) are realized,
each on a possibly different projective contraction \(X\to Z\)
of positive relative dimension, \(\dim X\le d\). Require an
effective rational lc boundary \(B\), a nonzero effective rational
representative of \(L=-(K_X+B)\) on the generic fibre and effective
rational Cartier divisors \(R_i\) such that
\begin{equation}\label{coeff:rows}
\begin{gathered}
 R_i\sim_{\mathbb Q,Z}\lambda_i L,\qquad
 \Gamma_i=B+\sum_{a\le i}e_{ia}R_a\quad\text{is lc},\\
 \{P\}\le B\ \left(P\in\mathbb ZL+\sum_{a\le k}\mathbb ZR_a\right).
\end{gathered}
\end{equation}
Then the group generated by \(1\) and all \(\lambda_i\) is discrete.

\end{theorem}
\begin{proof}
Write the group for each prefix as \(N_k^{-1}\mathbb Z\). Suppose
\(N_k\to\infty\) and fix \(h\) with \(\lambda_h\notin\mathbb Z\).
We argue by induction on total dimension, for all arrays \eqref{coeff:tri}
before increasing the dimension. 

At any prime with coefficient below one in \(B\), \eqref{coeff:rows} gives
coefficients \(1-1/m\) in \(B\) and \(n_a/m\) in \(R_a\) as
in Proposition~\ref{coeff:threshold}, with integers \(0\le n_a\le1/e_{aa}\) by the diagonal
row. At a unit all the marks vanish. For each fixed \(i\) the
coefficients of \(\Gamma_i\) lie in a rational DCC set by fixing
the finite numerator list and taking \(m\) nondecreasing.
The horizontal coefficients are therefore in a finite set by
Theorem~\ref{coeff:main}. If some horizontal \(m\to\infty\), the coefficients
of every \(\Gamma_i\) for \(0\le i\le h\) at those primes must
eventually equal one. Thus \(\sum_{a\le i}e_{ia}n_a=1\) for
all those rows, forcing \(n_h=\lambda_h\) by \eqref{coeff:tri}, impossible.
After shrinking bases there is a single integer \(M>0\)
clearing the Weil coefficients of \(L\) and of all the
\(R_i\) in all sufficiently long lists. Express \(1/N_k\)
as an integral combination to obtain
\begin{equation}\label{coeff:weil}
               L\sim_{\mathbb Q,Z}N_kP_k,\qquad MP_k
                         \ \text{integral Weil}.
\end{equation}
For relative dimension one, \(0<\deg L\le2\) on the generic
curve gives \(N_k\le2M\). This starts induction.

\paragraph{Mori reduction.} Take a dlt modification for \(B\), pulling
back the \(R_i\). The new units have zero coefficient in all
these pullbacks by lc of the crepant completions. This preserves
\eqref{coeff:rows}. Now run the negative adjoint program for \(K_X+B\) as above to a Mori contraction over \(T\). Non-pseudo-effectivity
follows by intersecting the nonzero generic representative of
\(L\) with ample classes. The completions stay crepant by their
rational principal relations and the marked relations push
forward. No new prime appears, so the fractional inequalities
persist. Reapply the horizontal denominator calculation over
the new base. Now \(L\) is relatively ample. Shrink \(T\) to discard
vertical components and apply the curve argument again if needed.
In relative dimension at least two a surviving unit permits
restriction by Lemma~\ref{coeff:restriction} and lc adjunction,
over the Stein base of its image, with relatively ample negative adjoint and smaller
total dimension. Otherwise the pair is klt. If \(\dim T>0\)
use the specialization below. The remaining case is absolute, klt of Picard number one,
and \(-K_X=L+B\) is ample.

\paragraph{Absolute case.} For each fixed \(s\ge h\) consider the average
of the first \(s+1\) completions on every longer list. Its
coefficients lie in a fixed finite set by Theorem~\ref{coeff:main}. If it
is klt for unbounded lengths, the discrepancies of these klt
averages are bounded below by a common positive number. Otherwise
extracting a place of discrepancy tending strictly down to zero
if necessary gives effective crepant completions with coefficients
in a DCC set and one coefficient increasing strictly to one.
This contradicts Theorem~\ref{coeff:main}. The bare discrepancies are at
least as large, so Proposition~\ref{coeff:index} gives a bound on \(q_X\). But \eqref{coeff:weil} gives
\[
           N_k\le N_k w_X(MP_k)=M w_X(L)\le M q_X ,
\]
a contradiction.

Consequently for each \(s\) we can choose a list of length at
least \(s+1\) on which this average is non-klt. An lc place
\(S\) computes equality for every row through \(s\) by affinity.
It cannot be on \(X\) by the triangular contradiction at \(h\).
Put \(a=A_{X,B}(S)>0\). Mixing the average with a sufficiently
small positive proportion of \(B\) gives a klt pair with
discrepancy in \((0,1)\) there, allowing the extraction
\(u:Y\to X\) of \(S\) alone. The common equalities and \eqref{coeff:tri}
give \(\operatorname{ord}_S R_i=\lambda_i a\) through \(s\).
Thus with strict transforms,
\[
   L_Y=-(K_Y+S+B_Y)=u^*L-aS,\qquad
   R_{i,Y}=u^*R_i-\lambda_i a S\sim_{\mathbb Q}\lambda_iL_Y .
\]
The completions are crepant and the fractional condition holds
on every prime by strict transform or the new unit. Restrict using Lemma~\ref{coeff:restriction} to
\(S^\nu\) over the Stein base above its centre. The relative
dimension is positive since the centre has codimension at least
two, and \(L_Y\) is ample over \(X\). This gives arbitrarily long
prefixes in smaller dimension and finishes this case.

\paragraph{Specialization over a base divisor.}

For positive dimensional Mori base, set \(C_0=\Gamma_0\) and
recursively choose rational
\[
 C_i=(1-\eta_i)C_{i-1}+\eta_i\Gamma_i,\qquad
 0<\eta_i<2^{-i-1}\min_{l<i}g_l .
\]
Here \(0<g_l<1\) is the local gap above for the coefficient
set of \(C_l\) enlarged by zero and one. This is a rational
DCC set by the row calculation and finite convex combinations. Each fixed choice
is independent of all longer lists. We have
\(C_k\ge(1-g_i)C_i\) for every \(i\le k\). The new triangular
weights retain \eqref{coeff:tri} and have positive diagonal.

Apply Lemma~\ref{coeff:special} to the Mori contraction over
the smooth open in \(T\), with completion \(C_k\) and log Fano
witness \(B\). Denote the
chosen base divisor by \(D\), the resulting model by \(Y\)
and its sole vertical prime there by \(S\). Then \(S+C_{k,Y}\)
is lc. Since \((1-g_i)(S+C_{i,Y})\le S+C_{k,Y}\), the local gaps
give lc of all \(S+C_{i,Y}\) on the rationally factorial klt
variety \(Y\). With \(L_Y=-(K_Y+S+B_Y)\), every horizontal
strict transform \(R_{i,Y}\) satisfies
\(R_{i,Y}\sim_{\mathbb Q,T}\lambda_i L_Y\), since the discrepancy
between the two principal expressions is supported on \(S\).
The fractional comparisons hold horizontally and at the unit.
Apply Lemma~\ref{coeff:restriction} and lc adjunction to \(S^\nu\). The first mark has
a horizontal component by relative ampleness on the original
generic fibre. This component still dominates \(T\) and hence
meets the sole fibre support over the generic point of \(D\)
by properness. Its Cartier multiple restricts to a nonzero
effective divisor there. Thus the new negative adjoint admits a
nonzero effective representative on the generic fibre over the
Stein base. The relative dimension is unchanged and the total
dimension drops by one. This proves the remaining induction
step and completes the proof.
\end{proof}

\section{Marked thresholds and denominators for finite systems}\label{sys:chapter}

Put \(l=n-1\ge1\), fix a prime \(p>\max(5,l)\), and work over
algebraically closed fields of characteristic \(p\). Take the
inputs of \S\ref{coeff:chapter} through
\(d=l\), including the first birational degree input, and small
klt factorializations through that dimension. Both assertions
use only geometry through dimension \(l\), without the extra dimension of Proposition~\ref{coeff:threshold}. The order of operations
is essential. Restrict to the normalization of the computing
prime before inserting the incidence parameter.

Let \((T,\Lambda)\) be rational klt of dimension \(l\).
A mark \(\mathcal V_a\) consists of a nonzero finite dimensional
space \(V_a\subset k(T)\) and a rational Cartier divisor \(G_a\)
such that
\[
 G_{a,f}=G_a+\operatorname{div}f\ge0\quad(0\ne f\in V_a),\qquad
 v(\mathcal V_a)=\min_{0\ne f\in V_a}v(G_{a,f}).
\]
A one-dimensional system is a single divisor. Require
\begin{equation}\label{sys:frac}
   \{P\}\le\Lambda\qquad
   \left(P\in\mathbb Z(K_T+\Lambda)+\sum_a\mathbb ZG_a\right).
\end{equation}
Changing a representative by an integral principal divisor has no
effect. For nonnegative weights the lc condition means
\begin{equation}\label{sys:lc}
             \sum_a b_a v(\mathcal V_a)
                            \le A_{T,\Lambda}(v)
\end{equation}
at every divisorial valuation, and klt means strict inequalities.
A simultaneous log resolution of the divisors and principalization
of the systems tests this by finitely many inequalities.

\begin{theorem}\label{sys:main}
\emph{Thresholds.} For any fixed finite number of marks and fixed
positive real background weights \(b_a\) for \(a>0\), assume
the background is klt. The finite thresholds in the
\(\mathcal V_0\) direction satisfy ACC as all the geometric
data vary. The same conclusion holds for nondecreasing positive
background weights along a proposed strictly increasing threshold
sequence. Zero-weight columns may be omitted. One bound
\begin{equation}\label{sys:bound}
                              R=2l+1
\end{equation}
suffices for the incidence construction throughout, independently
of the number and dimensions of the systems. In fact every finite
threshold is at most \(l\) by Proposition~\ref{budget:graph}.
Rational background weights give rational finite thresholds.

\emph{Denominators.} Fix rational numbers \(\lambda_a>0\) and
nonnegative rational triangular weights with
\begin{equation}\label{sys:tri}
             e_{ii}>0,\qquad \sum_{a\le i}e_{ia}\lambda_a=1.
\end{equation}
Suppose arbitrarily long prefixes \(0\le i\le k\) are realized on possibly
different such pairs by systems satisfying \eqref{sys:frac}, with \eqref{sys:lc} for
each row and a simultaneous prime \(v\) over \(T\) satisfying
\begin{equation}\label{sys:common}
               v(\mathcal V_a)=\lambda_a A_{T,\Lambda}(v)
                       \qquad\text{for each retained }a.
\end{equation}
Then \(1\) and all the \(\lambda_a\) generate a discrete group.
\end{theorem}

The chart criterion in Proposition~\ref{sys:chart} below
supplies \eqref{sys:common} for the systems of leading sections.
The graph estimate applies as soon as a system has a common
zero. Indeed a graph prime of positive order then tests \eqref{sys:lc}
even when there are other marks. A system with no common zero
has identically zero valuation function, so may be omitted.
Consequently every active weight in any lc row is at most \(l\).
In \eqref{sys:common} every system is active.

\subsection{One parameter for all the systems}

Fix once and for all an integer
\[
                           N>l(l+1)R .
\]
For this construction allow an lc base pair
\((T,\Lambda)\) of dimension at most \(l-1\), keeping the
preceding notation for its own systems. We will apply the
construction to the restricted pair of dimension \(l-1\).
On a simultaneous smooth model \(u:U\to T\) write
\[
             u^*G_{a,f}=D_a+M_{a,f}
\]
with \(D_a\) the effective rational fixed divisor and
\(M_{a,f}\) a generated integral Cartier system. For example take
the graph of the maps to the projective spaces of the systems
and then a resolution. The moving line bundles are pulled back
from the projective spaces, and the fixed orders at all primes
are precisely the minima. Arrange simple normal crossings for
the fixed divisors and the crepant subboundary. These data give
the finite test asserted above by the log smooth inequalities.

Write \(\pi,\tau\) for the projections from a product with
\(\mathbb P^1\). For each mark choose \(N\) general tuples of
\(l+1\) moving sections. Write \(H_{ab}\) on
\(U\times\mathbb P^1\) for the incidence of tuple \(b\), given
in a line chart by
\[
                   \sum_{j=0}^l y^j s_{abj}=0.
\]
Use the degree-\(l\) homogenization. Each tuple generates the
moving bundle everywhere, since \(l+1\) general sections of a
generated system in dimension at most \(l\) have no common zero.
Simultaneously at most \(l+1\) incidences in the entire list
pass through any point of the product. Indeed each incidence
is a general member of a generated system there. For any
\(l+2\) specified tuples the incidence conditions at a fixed
point impose \(l+2\) independent linear equations on the
independent parameter blocks. The dimension count excludes
their common zero for general parameters. Both choices involve
only finitely many open conditions for each prefix. This works
over any infinite algebraically closed ground field.

Define an ordinary mark on \(T\times\mathbb P^1\) by
\begin{equation}\label{sys:incidence}
  J_a= N\pi^*G_a+Nl\,\tau^*(\infty)
              +\operatorname{div}\prod_{b=1}^N
                                  \left(\sum_j y^j f_{abj}\right)
\end{equation}
using the rational functions of the tuples. Its pullback to the
product over \(U\) is exactly
\(N\pi^*D_a+\sum_b H_{ab}\). Thus it is effective rational
Cartier. The moving contribution is an integral sum of incidences and its
weight is \(b_a/N\). All simultaneous fractional inequalities
\eqref{sys:frac} hold for the new marks against \(\pi^*\Lambda\), since the
new twists and principal corrections are integral. For a single
divisor one can instead take \(J_a=\pi^*G_{a,f}\) and leave
its weight unchanged. Below let \(N_a=N\) in \eqref{sys:incidence} and \(N_a=1\)
for this optional convention.

For all \(0\le b_a\le R\), condition \eqref{sys:lc} is equivalent to ordinary
lc of
\begin{equation}\label{sys:product}
 \left(T\times\mathbb P^1,\ \pi^*\Lambda+
                        \sum_a (b_a/N_a)J_a\right).
\end{equation}
The equivalence holds also for klt. In particular the same
incidences work for every row.

Here are details of the valuation test. Write
\(K_U+\Lambda_U=u^*(K_T+\Lambda)\). The crepant boundary on the
product upstairs is the pullback of
\(\Lambda_U+\sum_a b_a D_a\) plus the moving incidences with
weights \(b_a/N\). For an unaltered single divisor take \(D_a\)
to be its entire pullback. A divisorial valuation \(w\) on the
product trivial on \(k(T)\) is a prime of the generic line.
Its coefficient is at most \(l(l+1)R/N<1\). Otherwise its
restriction is a positive multiple of a divisorial valuation
of the base. Indeed its value group on the base has rank one,
and the residue transcendence degree can increase by at most one
in this extension of transcendence degree one. The divisorial
criterion follows by equality in the dimension inequality.

Display the base prime on a higher model over \(U\), with
parameter \(x\) near its generic point and crepant coefficient
\(a\) for the base subpair. Let \(A_0(w)\) denote log discrepancy
on this local product with reduced divisor \(x=0\). For a local
regular function \(h\),
\[
                     w(h)\le w(\partial_y h)+A_0(w).
\]
In fact wedge \(dh\) with \(dx/x\) and differentials lifting
a separating transcendence basis on the prime. The resulting
top form has order at least \(w(h)-1\), since after factoring
out \(h\) it is a wedge of logarithmic and regular forms with
at most one simple pole at the valuation. Its coefficient in
the logarithmic frame is \(\pm\partial_y h\), and the frame
has order \(A_0(w)-1\). Use either line coordinate containing
the centre. The ground field is perfect. Since the tuple
generates and \(p>l\), some ordinary derivative of order at most
\(l\) of each local incidence polynomial is a unit at the centre.
Consequently \(w(H_{ab})\le l A_0(w)\). At most \(l+1\) terms
are nonzero even after pullback, by the choice on the first
product. The required discrepancy is at least
\[
          (1-l(l+1)R/N)A_0(w)+(1-a)w(x).
\]
This proves one implication. In the other direction a prime
on any higher base times the line has precisely its original
discrepancy for \eqref{sys:lc}, since each incidence after removing the
fixed part has no whole fibre in its support. In particular
\begin{equation}\label{sys:w}
                  (v\times\mathbb P^1)(J_a)
                              =N_a v(\mathcal V_a).
\end{equation}

\subsection{Averages on a log resolution}

\begin{lemma}\label{sys:average}
On a smooth variety \(U\) of dimension at most \(l\) let \(D\)
be a reduced simple normal crossings divisor. For a generated
finite dimensional system of sections of an invertible sheaf
there is an integer \(b>0\) such that the zero divisors \(M_j\)
of any sufficiently general finite list of sections satisfy
\[
               v\left(\sum_j M_j\right)\le b A_{U,D}(v)
\]
for every divisorial valuation. The constant is independent of
the length of the list.
\end{lemma}

\begin{proof}
On each smooth irreducible stratum closure of \(D\), including
\(U\), orders of nonzero restricted sections at closed points
are uniformly bounded. Indeed use the projective space of the
image of the restriction map and the decreasing closed order
loci in its product with the stratum closure. Their intersection
is empty by Krull intersection and integrality, so Noetherianity
gives a bound. Choose a list whose members are nonzero on all
these strata, with at most \(l\) through any point by the
independent incidence conditions. Then for an integer \(b\)
independent of the list length, the product \(h\) of the local
equations has order at most \(b\) upon restriction to any
stratum at any closed point.

At a closed point let \(x_1,\ldots,x_s\) be the parameters
of \(D\). For \(q=p^e\), \(r=\lfloor(q-1)/b\rfloor\), we have
\[
             (x_1\cdots x_s)^{q-1}h^r\notin\mathfrak m^{[q]}.
\]
Indeed modulo the parameters of \(D\) the order of \(h^r\)
is at most \(q-1\). By the smooth trace pairing there is a
regular multiplier giving trace one from the displayed product
in a local generator of \((1-q)K_U\). For a divisor of order
\(v\) centred through this point, write the same trace on a
model displaying it. A rational section of \((1-q)K\)
with order at least \(q\) at that prime has trace vanishing
there, by the projection formula. The change of frame subtracts
\((q-1)(A_U(v)-1)\) from the order of the input function.
Hence
\[
      (q-1)v(D)+r v(h)\le(q-1)A_U(v).
\]
Letting \(q\) grow gives the claim.
\end{proof}

\subsection{Restriction before insertion of the parameter}

The following procedure applies to one lc row or to any finite
list of lc rows with rational weights and equality at a common
exceptional prime \(v\) over \(T\). Pass to a small klt
factorialization of \(T\). This preserves \eqref{sys:frac} since there are
no new divisors and \eqref{sys:lc} by pullback. Write
\[
             \alpha=A_{T,\Lambda}(v)>0,\qquad
             w_a=v(\mathcal V_a).
\]
Thus \(\sum b_a w_a=\alpha\) for each row.

\paragraph{Extraction and restriction.} On a simultaneous log resolution
displaying \(v\), replace each mark by a sufficiently long
average of general members, preserving lc for all the rows and
the order \(w_a\) on each member. Here is the justification.
For the reduced simple normal crossings divisor \(D\) containing
all the crepant and fixed supports and exceptional divisors,
each row before adding the free moving members has discrepancy
at least \(A_{U,D}\), by \eqref{sys:lc}. For each given system the sum
of the moving orders of any sufficiently general list is bounded
by a constant times \(A_{U,D}\), independently of the length, by
Lemma~\ref{sys:average}.
Make the lists sufficiently long for their weighted averages
together to have orders at most \(A_{U,D}\) in every row.
General members have minimal order along \(v\). The auxiliary
lengths may depend on the chart.

Mix one such ordinary completed pair toward \((T,\Lambda)\)
with rational proportion \(0<\xi<\min(1,1/\alpha)\) of the
latter. This gives a klt pair with discrepancy \(\xi\alpha<1\)
at \(v\). Extract just \(v=\operatorname{ord}_E\) by
\(g:Y\to T\) with \(Y\) rationally factorial and \(-E\)
relatively ample. Put \(S=E^\nu\), with its contraction to the
Stein base \(Z\) over the centre. The relative dimension is
positive by exceptionality. Write \(\Lambda_Y\) for the strict
transform. Every averaged row pulls back crepantly with
coefficient one at \(E\) by the equality of orders. In
particular \((Y,E+\Lambda_Y)\) is lc. Write
\(\Theta=\operatorname{Diff}_S\Lambda_Y\) and
\(L=-(K_S+\Theta)\). Then
\[
       K_Y+E+\Lambda_Y=g^*(K_T+\Lambda)+\alpha E,\qquad
       L\sim_{\mathbb Q,Z}-\alpha E|_S .
\]
In particular \(L\) is relatively ample.

For \(f\in V_a\) attaining \(w_a\), put
\begin{equation}\label{sys:restr}
       R_{a,f}=(g^*G_{a,f}-w_a E)|_S
                  \sim_{\mathbb Q,Z}(w_a/\alpha)L.
\end{equation}
These are effective rational Cartier divisors forming a system
\(\mathcal R_a\) on \(S\). Indeed fix one such \(f_*\). All
\(f/f_*\) have nonnegative order along \(E\), and their residues
form a vector space. The nonzero residues correspond precisely to
members attaining \(w_a\), and their principal divisors give the
differences in \eqref{sys:restr}. The simultaneous fractional condition holds
on \(Y\) for all such strict transforms and the negative adjoint
with \(E+\Lambda_Y\), by \eqref{sys:frac} off \(E\) and the unit coefficient
at \(E\). The restriction rule of
Lemma~\ref{coeff:restriction} therefore gives \eqref{sys:frac}
on \(S\) with \(\Theta\) and the systems \(\mathcal R_a\).
Ordinary adjunction gives lc of the selected averages on \(S\).
Taking minima now gives \eqref{sys:lc} for the systems on \(S\) with every
row of the original weights. This step discards the auxiliary
averaging lengths.

\paragraph{Relative completions.} Use \eqref{sys:incidence} on \(S\) with these restricted
systems and denote its new marks by \(J_a\). The incidence construction
works for an lc base pair, as only lc is required in \eqref{sys:product}.
The product contraction to \(Z\times\mathbb P^1\) has total
dimension \(l\) and positive relative dimension. With
\(L'=-(K_{S\times\mathbb P^1}+\pi^*\Theta)\) the resulting
data have the following properties.
\begin{equation}\label{sys:completion}
 \begin{aligned}
    &L'\sim_{\mathbb Q,Z\times\mathbb P^1}\pi^*L,\qquad
      J_a\sim_{\mathbb Q,Z\times\mathbb P^1}
                              (N_a w_a/\alpha)L',\\
    &\left(S\times\mathbb P^1,\,
            \pi^*\Theta+\sum_a(b_a/N_a)J_a\right)
           \ \text{lc with relatively rationally trivial adjoint}.
 \end{aligned}
\end{equation}
Indeed the twists from the line are relatively trivial and
\(\sum b_a w_a=\alpha\). The simultaneous fractional condition
holds against \(\pi^*\Theta\) by \eqref{sys:incidence}. The fixed bound \eqref{sys:bound} on all
active weights was obtained on \(T\), so is still available here.
This order of restriction and incidence uses adjunction only
through dimension \(l\).

\begin{proof}[Proof of Theorem~\ref{sys:main}]
\emph{Thresholds.} Consider a strictly increasing sequence of positive
finite thresholds \(s_i\) with rational nondecreasing positive
background weights. They are rational by the finite test.
The pair at each threshold has a computing prime \(v\) with
\(w_0>0\), since the background is klt. A prime on \(T\)
itself cannot compute the thresholds on an infinite subsequence.
Indeed \eqref{sys:frac} forces the coefficient of \(\Lambda\) there to be
\(1-1/r\), with \(r\) the order of the subgroup of fractional
coefficients at this prime. All the minimum orders are
\(m_a/r\) for nonnegative integers \(m_a\), so
\(s_i m_0+\sum_{a>0}b_{ia}m_a=1\). The integers are bounded
by the positive lower bounds on the weights, and after passing
to a subsequence with fixed integers the left side strictly
increases.

Omit systems with no common zero, which do not affect the test,
taking a subsequence with the same remaining index set.
For an exceptional computing prime use \eqref{sys:completion} with \(N_a=N\)
for all marks. The mark \(J_0\) has a horizontal component,
since it is effective and relatively ample over a base with
positive-dimensional generic fibre. At a prime of the product,
if \(\pi^*\Theta\) has coefficient one then all marks vanish
there by lc. Otherwise the cyclic subgroup argument just used
gives coefficient \(1-1/r\) for \(\pi^*\Theta\) and coefficients
\(m_a/r\) for \(J_a\). Indeed the fractional part of every
integral combination is bounded by the boundary and the
boundary coefficient belongs to that subgroup modulo integers.
The full coefficients are therefore one or
\[
             1-\frac{1-(s_i m_0+\sum_{a>0}b_{ia}m_a)/N}{r}.
\]
Again the finitely many integers \(m_a\) are bounded. These
coefficients form a rational DCC set, since from any sequence
with unbounded indices one can select increasing indices, fix
the integers and take \(r\) nondecreasing. On the chosen
horizontal components of \(J_0\), \(m_0>0\), so there is a
strict increase on the subsequence. This contradicts the
relative coefficient bound of
Theorem~\ref{coeff:main} through \(d=l\).
For real background weights use nondecreasing rational
approximants from below at each index, close enough to preserve
non-lc at a number strictly between its threshold and the next
one, as witnessed by a valuation. The new rational thresholds
still strictly increase.

\emph{Denominators.}

Choose a prefix as in \eqref{sys:tri}--\eqref{sys:common}. If \(v\) is a prime on \(T\),
\eqref{sys:frac} gives \(A_{T,\Lambda}(v)=1/r\) and all member orders in
\(r^{-1}\mathbb Z\) as above. Thus all the \(\lambda_a\) in
this prefix are integers. If denominators were unbounded we
could take arbitrarily long prefixes containing a nonintegral
entry, so assume \(v\) exceptional.

Use \eqref{sys:completion} for all rows with
\[
             \lambda'_a=N_a\lambda_a,\qquad
             e'_{ia}=e_{ia}/N_a .
\]
These are fixed lists independent of the chart and the prefix,
using \(N_a=N\) for all columns if necessary. When only the first
column is the point ideal of weight \(c_i\) and value \(1/c_0\),
the first weight becomes \(c_i/N\), its value becomes \(N/c_0\),
and all the individual functions can be left unchanged. Since
\(L'\) is relatively ample it has a nonzero effective representative
on the generic fibre. By \eqref{sys:common} and \eqref{sys:completion} these are precisely the
relative marked data of
Theorem~\ref{coeff:denominators} for the primed
list in total dimension \(d=l\). It proves
discreteness for that list. As the \(N_a\) divide the single
integer \(N\), this gives discreteness for the original list.
\end{proof}

\subsection{A simultaneous place for the systems of leading sections}

Let \(T\) now be projective over an affine base with relatively
ample rational Cartier polarization \(H\). Keep the rational
klt pair \((T,\Lambda)\). Let \(C\) be a domain over the
ground field, equipped with an integer order \(a_f\) on its
nonzero elements, additive on products, trivial on scalars and
satisfying the valuation inequality. Give each \(f\) an effective
rational Cartier shift \(G_f\), additive on products, satisfying
\eqref{sys:frac} for all finite collections. Assume the following
conditions.
\begin{enumerate}
\item For positive pole degree \(m=-a_f\) divisible by a fixed
period, \(G_f\) is the zero divisor of the actual leading
section of \(\mathcal O_T(mH)\). The leading map in that degree
is linear on the filtered space \(a_f\ge-m\), with kernel the
next space.
\item In every sufficiently large divisible degree every section
of \(\mathcal J\mathcal O_T(mH)\) occurs as an actual leading
section, for a fixed nonzero coherent ideal \(\mathcal J\).
There is no dimension condition on its cosupport.
\item A real valuation \(u\) of the fraction field, trivial on
the ground field and nonnegative on \(C\), satisfies the following
implication for some \(q>0\) and every finite collection with
nonnegative rational weights.
\begin{equation}\label{sys:support}
 \sum_f t_f a_f>q,\qquad
 (T,\Lambda+\textstyle\sum_f t_fG_f)\ \text{lc}
      \quad\Longrightarrow\quad \sum_f t_f u(f)\le1 .
\end{equation}
\end{enumerate}

\begin{proposition}\label{sys:chart}
Let a prefix of the triangular list \eqref{sys:tri} be given.
We may also allow entries \(\lambda_a=0\) here. Suppose its
systems \(\mathcal V_a\) on \(T\) are obtained from finite
dimensional spaces of elements of \(C\). More precisely take
the minimum order \(a_a\) in each space and require the leading
map there to be linear with image the prescribed system, the
shifts of order-minimal elements being the divisors of their
leading terms. Suppose the minimum of \(u\) on nonzero elements
of the space is \(\lambda_a\). Assume \eqref{sys:lc} for each
row and
\[
                        \sum_{a\le k}e_{ka}a_a>q.
\]
Then a divisorial place over \(T\) satisfies \eqref{sys:common}
simultaneously. If such charts exist for arbitrarily long
prefixes with fixed weights and values, all the values have
a common denominator.
\end{proposition}

\begin{proof}
Replace the last row temporarily by a rational convex combination
of all rows, with every coefficient positive and the last
sufficiently large to preserve strictness. On a simultaneous
resolution replace each system by a sufficiently long average
of general members as above. By Lemma~\ref{sys:average} the
resulting ordinary combination is lc. Choose the lists also to
generate the moving bundles on the resolution and to have both
minimum orders \(a_a,\lambda_a\) on every individual member.
The failures of minimality are proper linear subspaces, and a
sufficiently long general list generates by the same incidence
dimension count as before. In particular minima on the lists
compute the original system orders on all higher models.

Reindex the individual functions as \(f_i\), their positive
weights as \(t_i\), and their prescribed nonnegative values as
\(\lambda_i=u(f_i)\). Thus \(D_*=\sum_i t_iG_{f_i}\) satisfies
\[
     \sum_i t_i a_{f_i}>q,\qquad \sum_i t_i\lambda_i=1,
                    \qquad (T,\Lambda+D_*)\ \text{lc}.
\]
It cannot be klt since otherwise a small increase of all weights
would contradict \eqref{sys:support}. On its divisorial lc
places put
\[
                W_v(f)=v(G_f)/A_{T,\Lambda}(v).
\]
We have \(\sum_i t_i W_v(f_i)=1\) and, for every \(0\ne g\in C\),
\begin{equation}\label{sys:max}
                         u(g)\le\max_v W_v(g).
\end{equation}
Indeed take the maximum \(b\) over coefficient-one components on
a log resolution including \(G_g\). The pair with additional
boundary \((1-sb)D_*+sG_g\) is lc for all small positive rational
\(s\) by the finitely many inequalities on that resolution.
This bounds \(W_v(g)\) by \(b\) on every lc place. Strictness
persists for small \(s\), so \eqref{sys:support} gives \eqref{sys:max}.
In particular the only uses of \eqref{sys:support} are for
a small increase of the positive combination, and for these
perturbations by one additional shift. It suffices to have
the implication for those choices.

Choose a divisible period \(b_0\) with \(b_0H\) Cartier and
generated. Take one nonzero actual leading section in
\(\mathcal J\mathcal O_T(m_0H)\) for large \(m_0\) divisible by \(b_0\),
available by relative Serre generation. Multiply it by powers
of a free section of \(b_0H\) missing the generic points of the
finitely many lc centres. The products stay in the required
ideal and give actual lifts \(p_m\in C\) in every large multiple
of \(b_0\), with
\[
                     W_v(p_m)=W_v(p_{m_0})=:P_v
\]
on every lc place. This construction works even when every
actual leading section vanishes along some lc centres.

Choose a positive integer \(L\) with \(L+a_{f_i}/\lambda_i>0\)
for all positive values. For large divisible \(M\) take
\[
    f_i^{M/\lambda_i}\,p_{(L+a_{f_i}/\lambda_i)M}
                        \qquad (\lambda_i>0).
\]
All exponents are integral and the subscripts are sufficiently
large multiples of \(b_0\). These functions have common pole
degree \(LM\) and \(u\)-value at least \(M\). A general linear
combination \(g_M\) realizes the minimum leading order at every
lc place simultaneously. To see this, principalize the base
ideal of the leading sections on a log resolution of the pair.
After removing the fixed divisor the system is free. Choose
the linear combination nonzero and missing the generic points
of all coefficient-one strata of that resolution. Every lc
place is centred at one of those generic points by the log
smooth discrepancy inequality. Thus its order on the leading
section equals its order on the base ideal, the minimum of
the orders of the original sections. The valuation inequality
and \eqref{sys:max} now give
\[
      M\le u(g_M)\le\max_v(P_v+Mh_v),\qquad
      h_v=\min_{\lambda_i>0} W_v(f_i)/\lambda_i\le1 .
\]
The last bound uses the two weighted sums and nonnegativity.

On a fixed resolution of the pair and of the shifts of all
\(f_i,p_{m_0}\), the normalized lc places lie on finitely many
rational simplices. At a coefficient-one stratum take weights
\(x_j\ge0\) on its coefficient-one components \(E_j\) satisfying
\(\sum_j x_j A_{T,\Lambda}(E_j)=1\). The orders in \(P_v\)
and in each term of the minimum are linear on this simplex.
Indeed every lc place has centre a generic coefficient-one
stratum, and the other displayed components do not contain that
stratum by normal crossings. Rational weights are realized up
to scale by divisorial monomial valuations. For example, clear
denominators and repeatedly blow up the common stratum of the
positive-weight components, subtracting their least weight in
the chart of a least-weight component. The sum decreases until
only one weight remains. Subdivide by the comparisons in the
minimum. If every vertex had \(h<1\), then \(P+Mh<M\) at all
vertices for large \(M\) and hence everywhere, a contradiction.
A rational vertex with \(h=1\) gives a divisorial lc place \(v\)
with \(W_v(f_i)\ge\lambda_i\) at all positive entries. The two
weighted sums and positivity of all \(t_i\) force equality
at every entry, including the zero ones.

Taking minima on each generating list gives \eqref{sys:common}
for the original systems. Return to the original triangular
weights. Delete the zero-valued columns and their own diagonal
rows. Every remaining row stays lc, has the same normalized
weighted sum one, and has positive diagonal. If there are
infinitely many positive entries, apply Theorem~\ref{sys:main}
to this sequence. Finitely many rational values already have
a common denominator.
\end{proof}

\begin{remark}\label{sys:point}
For a point ideal and an increasing list of prescribed functions
the first column can consist of the point system on the current
chart, with value \(1/c_0\) and row weights \(c_i\). With
positive rational weights \(e_a\) on the individual functions
\(f_a\) for \(1\le a\le i\), the normalization of the rows is
\[
                  c_i/c_0+\sum_{1\le a\le i}e_a u(f_a)=1.
\]
Thus Proposition~\ref{sys:chart} gives bounded denominators
if these rows are lc, the last order inequality is strict, and
\eqref{sys:support} holds in each chart. The ideal and the
comparison ideal may both vary. The unbounded lengths of the
auxiliary averages do not enter the triangular array.
\end{remark}

\groupheading{Restriction and two boundary components}

\section{Comparison of restricted systems in arbitrary dimension}
\label{cmp:section}

The use of restricted algebras in the construction of flips goes
back to Shokurov~\cite{Sho} and Hacon--McKernan~\cite{HM}.
For the moving divisors and Frobenius trace on a threefold
see Hacon--Xu~\cite[\S4, especially Lemmas~4.2, 4.4 and~4.7]{HX}.
Here we compare all integral shifts on the normalized floor.

We work over an algebraically closed field of characteristic \(p>0\).
The source has dimension \(n\geq 3\). All section spaces are relative
to the indicated affine base. Write \(\mathcal O(D)\) for the divisorial
sheaf of \(\lfloor D\rfloor\), in a fixed rational frame. Thus its
sections are functions \(b\) satisfying \(\operatorname{div}b+D\geq0\),
together with zero. In a rational principal relation
\(\operatorname{div}_{\mathbb Q}g\) means
\(h^{-1}\operatorname{div}(g^h)\) for a rational function \(g^h\)
and an integer \(h>0\). Restrictions in this notation are made after
clearing denominators. They require no extension of fields.

We specify the induction inputs used in this section. On the normalized
floor we use klt adjunction, a projective \(\mathbb Q\)-factorial
crepant terminalization with effective boundary, and log resolutions
with principalization preserving a specified smooth open where the
ideals are invertible and the boundary has normal crossings. We use the
lower-dimensional klt perturbation by an ample class and strict good
log terminal models for real big adjoints over a birational base.
Here strictness means no extraction and strict improvement at every
contracted prime. We also use small klt \(\mathbb Q\)-factorializations
in the lower dimension. In the application to crossings we use dlt
adjunction with the correspondence of strata and the simple normal
crossings property at their generic points. All rational principal
relations on the source are given locally over the contraction base.
Thus numerical descent, where required, precedes the comparison.

\subsection{The comparison theorem}

Let \(f:X\to W\) be projective, small and birational between normal
varieties with \(W\) affine. Let \(L\) be prime and let \(P\) be an
integral \(\mathbb Q\)-Cartier divisor avoiding \(L\) as a component,
with \(-P\) ample over \(W\). Choose a rational top differential of
order \(-1\) at \(L\). Use its divisor \(K_X\) and the divisor of its
residue on all models of \(L\). Suppose
\begin{equation}\label{cmp:adj}
 K_X+L+B=\lambda P+\operatorname{div}_{\mathbb Q}g,\qquad
 \lambda>0,\qquad B\geq0,\qquad \lfloor B\rfloor=0,
\end{equation}
where \(B\) is rational and avoids \(L\). Assume normalized adjunction
gives a klt pair \((L^\nu,\Delta)\). The map to the normalization
\(W_L\) of \(f(L)\) is projective birational by smallness. The
distinguished case \(P\sim L\) is only one use of this setup.

For an integral divisor \(J\) avoiding \(L\), with
\(J=\theta P+\operatorname{div}_{\mathbb Q}g_J\), write
\[
 B_m(J)=\operatorname{im}\big(H^0(X,mP+J)\longrightarrow k(L)\big).
\]
The map takes the residue of a function regular at the generic point
of \(L\). Write \(B_m=B_m(0)\). For large \(m\) the relevant
positivity variable is \(m+\theta\).

\begin{theorem}[Restricted systems and simultaneous shifts]
\label{cmp:comparison}
There is a normal projective birational model \(T\to W_L\) with an
ample rational Cartier divisor \(H\) over \(W_L\). For
\(r:V\to L^\nu,\ \pi:V\to T\) on a common graph put
\[
 F=r^*(P|_{L^\nu})-\pi^*H,\qquad
 \widehat J=\theta H+\operatorname{div}_{\mathbb Q}(\bar g_J),
 \quad \bar g_J=g_J|_{L^\nu}.
\]
Then \(F\geq0\), and
\begin{equation}\label{cmp:graph}
 \pi^*\widehat J=r^*(J|_{L^\nu})-\theta F.
\end{equation}
If \(J\geq0\), then \(\widehat J\geq0\). Use any rational
\(0\leq B^\circ\leq B\) for which
\[
 K_X+L+B^\circ=\lambda^\circ P+
                    \operatorname{div}_{\mathbb Q}g^\circ,\qquad
 K_T+\Lambda^\circ=\lambda^\circ H+
                    \operatorname{div}_{\mathbb Q}\bar g^\circ.
\]
There is no sign condition on \(\lambda^\circ\). One has
\begin{align}
 \pi^*(K_T+\Lambda^\circ)
  &=r^*((K_X+L+B^\circ)|_{L^\nu})-\lambda^\circ F,
                                                  \label{cmp:bare}\\
 \{mH+\widehat J\}&\leq\Lambda^\circ\qquad(m\in\mathbb Z).
                                                  \label{cmp:round}
\end{align}
In particular \((T,\Lambda^\circ)\) is klt. The inequalities apply
to every integral combination of shifts with the indicated relations.

For any fixed finite list of shifts and all their integral combinations
\(J\) there is one coherent ideal \(\mathcal I\subset\mathcal O_T\)
with cosupport of codimension at least two such that
\begin{equation}\label{cmp:conductor}
 H^0\big(T,\mathcal I\,\mathcal O_T(mH+\widehat J)\big)
 \ \subseteq\ B_m(J)\ \subseteq\
 H^0\big(T,\mathcal O_T(mH+\widehat J)\big).
\end{equation}
The right inclusion holds for every integer \(m\). The left one
holds for \(m+\theta\) sufficiently large, uniformly in these shifts.
Here the product of sheaves is taken inside the rational function
sheaf. At points where a local trace condition below holds the ideal
can also be taken to be the unit ideal.
\end{theorem}

We prove the theorem in stages. An inequality between divisors
determined on different models means the inequality between their
pullbacks on a common model. Such inequalities persist on further
pullback. We use a bar on a divisor to denote this system of pullbacks.
Its trace on a lower normal model is obtained by pushforward.

\subsection{An upper bound on all models}

Take a terminalization \(Z\to L^\nu\) and write
\(K_Z+\Delta_Z\) for the crepant pullback. Every exceptional prime
over \(Z\) has strictly negative crepant boundary coefficient.
For \(i>0\) divisible by a Cartier index of \(P\), denote the base
ideal of \(iP\) on \(X\) by \(\mathfrak b_i\). It is the unit ideal
off the exceptional locus. Indeed on the isomorphism open the
pushforward is generated over the affine base. On a model of \(Z\)
principalizing the image ideal put
\[
 iN_i=iP|_V-\operatorname{div}(\mathfrak b_i\mathcal O_V).
\]
The last divisor is effective. The image of the evaluation map of
the ambient sections generates \(iN_i\), so this is the free part of
the restricted system. In particular
\[
  (i+j)N_{i+j}\geq iN_i+jN_j,\qquad
  \operatorname{div} b+iN_i\geq0 \quad(0\ne b\in B_i).
\]
The first inequality follows by multiplying the generating sections
on a common model. Thus \(N_i\) increases under divisibility. Fix one
such degree \(i_0\) and a nonzero \(b_0\in B_{i_0}\), available by
generation at the generic point. On multiples of \(i_0\) the traces
on \(Z\) lie between \(-\operatorname{div}_Z b_0/i_0\) and \(P|_Z\).
In particular they have fixed finite support even when \(P\) is
not effective. Their limit along factorial multiples is a real
divisor \(D_Z\) dominating every \((N_i)_Z\).

The negative of \(K_Z+\Delta_Z\) is nef and big, being pulled back
from an ample divisor on \(L^\nu\). Write it up to rational linear
equivalence as \(A_1+F_1\) with \(A_1\) ample and \(F_1\geq0\).
For this decomposition it suffices to subtract an ample Cartier
divisor from a Cartier multiple and take a nonzero section. The
pushforward has generic rank one on the affine birational base.
For small rational \(s>0\) the pair with boundary
\(\Delta_Z+sF_1\) is klt with ample negative adjoint, by openness
on a resolution and the identity for the ample class
\((1-s)(-K_Z-\Delta_Z)+sA_1\).
Choose an effective rational representative of this class preserving
klt on addition, by \S\ref{pre:dilution}. This gives
a klt boundary \(B_Z\) with \(K_Z+B_Z\sim_{\mathbb Q}0\).

Set \(D_Z^+=D_Z+\operatorname{div}_Z b_0/i_0\geq0\).
For small \(\epsilon>0\) the pair with boundary
\(B_Z+\epsilon D_Z^+\) is klt. Its adjoint is big over the
birational base. Take a strict good log terminal model \(Z'\).
Write \(D'\) for the transform of \(D_Z\) and \(M=\overline{D'}\).
Cancelling the same principal terms in the log model inequalities
gives
\[
 \overline{D_Z}\geq M
\]
with strict inequality at every contracted prime of \(Z\).
On a graph determining \(N_i\) the difference \(M-N_i\) is
anti-nef over \(Z'\) and its pushforward to \(Z'\) is effective,
since \(Z'\) extracts no prime. Negativity (\S\ref{pre:signs})
gives \(M\geq N_i\).
Taking limits on \(Z\) excludes each contracted prime and gives
\(M_Z=D_Z\).

Semiampleness of the real adjoint gives a normal projective
birational contraction \(a:Z'\to T\) over \(W_L\) with
\(D'=a^*H\) for an ample real Cartier divisor \(H\). In detail,
write the semiample class as a positive real sum of semiample
rational divisors, use the Stein factor of their product map over
\(W_L\), and pull back the weighted sum of the corresponding ample
classes. The map is birational since \(Z'\) is birational to \(W_L\).
Correcting principal divisors descend as the same functions in the
common function field, so equality holds in the given frame.

\subsection{Models for residue calculations}

First realize \(Z\to L\) as a strict transform on a normal model of
\(X\). Embed \(Z\) over \(L\) into projective space. Represent the
rational inverse by a tuple of functions and clear their poles in
one line bundle on \(L\). This is possible by twisting the coherent
denominator ideal by a sufficiently ample bundle. The graph closure,
hence \(Z\), is the blowup of their base ideal. Lift the ideal by
inverse image under \(\mathcal O_X\to\mathcal O_L\), blow up and
normalize. The strict transform before normalization is the same
graph closure. Afterwards it maps finitely and birationally to the
normal \(Z\), hence is \(Z\).

Choose an effective Cartier divisor \(A\) on \(Z\) with \(-A\) ample
over \(W_L\). Include in its support the loci where \(Z\to L\)
and \(Z\dashrightarrow Z'\) fail to be isomorphisms, the singular
locus of \(Z\), the support of \(\Delta_Z\) and one closed point.
Also include the inverse images on \(Z\) of the intersections
with \(L\) of the nonregular loci of \(X,L\), the exceptional locus of \(f\),
the centre of the fixed blowup, and the supports of \(P,K_X+L+B\).
Each locus is proper on \(Z\). A section of its combined ideal
times the inverse of an ample bundle exists by the generic rank
one argument above. Set \(U=Z-\operatorname{Supp}A\). We have
identified \(U\) with an open on the smooth part of \(L\) in the
smooth part of \(X\). All \(N_i\) and \(M\) are zero as divisors on
this open.

For any finite list of \(N_i\), take a projective smooth model
\(\mu:V\to Z\) dominating \(Z'\), determining the list and such
that \(\mu^*A\) has simple normal crossings support. Resolve the
graph and principalize these ideals over the complement of \(U\).
Further smooth models \(h:V'\to V\) may be chosen in the same way.
There is a rational divisor \(0<E\leq\mu^*A\) with exactly this
support and with \(-E\) ample over \(W_L\). In fact choose a
relatively very ample effective Cartier divisor \(D\) on \(V\)
avoiding all exceptional primes. The divisor
\(\mu^*\mu_*D-D\) is effective and exceptional by
\(\mathbb Q\)-factoriality of \(Z\), with negative ample over \(Z\).
Add a large multiple of \(\mu^*A\) and rescale.

Given \(V'\to Z\) determining \(N_l\), the same exceptional divisor
construction realizes \(V'\) as a blowup of an ideal on \(Z\)
equal to the unit ideal over \(U\). Use a divisible multiple of the
negative exceptional divisor whose relative section algebra is
generated in degree one. Its degree one pushforward is the desired
ideal by normality of \(Z\). Lift it in the fixed ambient model,
blow up and normalize as above. Finally blow up the transform of
\(\mathfrak b_l\) by extension of ideals and normalize. Its image
on \(V'\) is already invertible, so the strict transform stays
\(L'=V'\). Denote the resulting normal model by \(g_Y:Y\to X\).
We have a free Cartier divisor
\[
 L_l^Y=g_Y^*(lP)-\operatorname{div}(\mathfrak b_l\mathcal O_Y),
 \qquad L_l^Y|_{L'}=lN_l .
\]
There is an effective \(g_Y\)-exceptional rational Cartier divisor
\(E_Y\) with \(-E_Y\) ample over \(X\). Combine the tautological
ideal divisors of these blowups by adding each new one with a
sufficiently small positive coefficient to the pullback of the
previous sum. Finite normalization preserves ampleness. All the
centres map into codimension at least two on \(X\), and
\(E_Y|_{L'}\) is supported on \(h^*\mu^*A\). The construction
is an isomorphism around \(U\).

\subsection{Two trace lemmas}

For \(q=p^e\), write \(F^e_*\) for Frobenius pushforward. Use the
canonical trace on rational top forms. In the frame of a canonical
divisor \(K\), this gives the trace of functions by dividing the
output by the same form. In smooth local \'etale coordinates
\(x_1,\ldots,x_d\), and the coordinate differential frame, the rule
on a monomial is
\[
 x^\alpha\longmapsto
 \begin{cases}
  \prod_j x_j^{(\alpha_j+1)/q-1}&
                \text{if every }\alpha_j\equiv -1\pmod q,\\
  0&\text{otherwise}.
 \end{cases}
\]
The rule is extended by \(q^{-1}\)-linearity. It is the top degree
Cartier operator iterated \(e\) times. In particular it is intrinsic
on the function field. This formula also follows by using the
monomial basis over \(q\)-th powers and its complementary exponents
in the dual basis. Along \(x_1=0\), the output has a residue only
from the input term of exponent \(-1\) in \(x_1\), for an input
with at most a logarithmic pole. The other \(d-1\) coordinates give
the trace of its residue. We use this equality at the generic point
of a prime, in the compatible rational frames fixed above.

\begin{lemma}[Residue lifting]\label{cmp:lift}
On \(Y\) as above, let \(D\) be a rational Cartier divisor ample
over the affine base and avoiding \(L'\) as a component. Suppose
\[
 (g_Y)_*(K_Y+L'+\lceil D\rceil)=mP+J .
\]
There is an integer \(a_0>0\), depending on this model and \(D\),
such that for every Frobenius power \(q\) sufficiently large the
traces on \(k(L)\) of sections of
\[
 K_{V'}+\lceil q(D|_{L'})\rceil-a_0h^*\mu^*A
\]
belong to \(B_m(J)\).
\end{lemma}

\begin{proof}
Choose \(dD\) integral Cartier. For \(0\leq j<d\) take the image
of \(\mathcal O_Y(K_Y+L'+\lceil jD\rceil)\) by rational residue
at the generic point of \(L'\). This is a coherent fractional
sheaf on \(L'\). Indeed the kernel is a submodule of a coherent
module over a noetherian scheme and the ideal of \(L'\) kills
the image. On \(U\) the image contains
\(\mathcal O_{V'}(K_{V'}+\lceil j(D|_{L'})\rceil)\)
by smooth residue and
\(\lceil jD\rceil|_{L'}\geq\lceil j(D|_{L'})\rceil\) there.
Taking the sum with this latter sheaf and dividing by the image
gives a coherent quotient killed by a power of the ideal of
\(h^*\mu^*A\). One exponent \(a_0\) works for these finitely many
quotients. For \(q=j+nd\), twist the residue map to its image by
\(ndD\). Serre vanishing on the finitely many kernels lifts the
sections in the statement to sections of \(K_Y+L'+\lceil qD\rceil\)
for \(n\) large.

The trace takes these sections to sections of
\(K_Y+L'+\lceil D\rceil\). This is the regular codimension-one
calculation using \(\lceil qD\rceil\leq q\lceil D\rceil\) and
the logarithmic pole at \(L'\), followed by reflexivity.
Pushing to \(X\) gives the required sections. Compatibility of
their residues is the coordinate formula above.
\end{proof}

\begin{lemma}[Uniform twisting]\label{cmp:twist}
Let \(T_0\) be normal projective over a noetherian affine base in
our setting. Let \(\Xi\geq0\) be rational and
\(N=(1-q_0)(K_{T_0}+\Xi)\) Cartier, \(q_0=p^{e_0}>1\). Use
the restricted canonical trace
\(\phi:F^{e_0}_*\mathcal O_{T_0}(N)\to\mathcal O_{T_0}\).
There is an ideal \(I\), the unit ideal at every point where
\(\phi\) is surjective, with the following property. Let \(C_m\)
be integral Cartier divisors such that \(C_m/m\) tends numerically
to an ample class. For all large \(m\), \(I(C_m)\) is generated by
sections and for every \(q=q_0^j\) its sections are traces of sections
of \(q C_m-(q-1)(K_{T_0}+\Xi)\).
\end{lemma}

\begin{proof}
In a trivialization of \(\mathcal O(N)\) the iterates are iterates
of one Cartier module map, with the trivializations in degree \(j\)
raised to \((q_0^j-1)/(q_0-1)\). Their images stabilize by
Blickle--B\"ockle~\cite[Proposition~2.14]{BB}. Thus the global stable image ideal \(I\) satisfies
\(F^{e_0}_*I(N)\twoheadrightarrow I\). The image is the unit ideal
where the first trace is onto. The twists of this surjection needed
to produce the \(j\)-th iterate are
\[
 C_m^{(i)}=C_m+\frac{q_0^i-1}{q_0-1}
                         \big((q_0-1)C_m+N\big),\qquad 0\leq i<j.
\]
Indeed \(q_0 C_m^{(i)}+N=C_m^{(i+1)}\). The parenthesis is nef
for large \(m\), and \(C_m\) minus any fixed ample twist is also
eventually nef. By relative Fujita vanishing and generation
\cite[Theorem~1.5 and Corollary~5.19]{Kee}, the fixed kernel of the surjection
has vanishing first cohomology after all these twists for all large
\(m\), independently of \(i\). The same result gives generation of
\(I(C_m)\). Iterating the surjections on sections proves the claim.
\end{proof}

\subsection{Approximation on all higher models}

Call a divisor \(P_*\) determined on a model of \(Z\) approximable
if for every \(\varepsilon>0\) one has
\[
                    P_*\leq N_l+\varepsilon\bar A
\]
for some divisible \(l\). Divisibility can always be increased.
The condition is closed on the real span of the components of
\(\mu^*A\) on any one \(V\). A small coefficient error on this
finite list is bounded by a small multiple of \(\mu^*A\), and
this bound pulls back.

Suppose \(P_*=\overline{P_V}\) is approximable, with \(P_V\)
ample on \(V\) and supported on \(\mu^*A\). Write
\(K_V+\Gamma_V=\mu^*(K_Z+\Delta_Z)\).
Choose an effective rational divisor \(\Theta\) on this support
with coefficients below one and denominators dividing \(q_0-1\)
for one \(q_0=p^{e_0}\), such that
\[
          \Theta-\Gamma_V>
                       \sum_{E'\ {\rm exceptional}/Z} E'
\]
at every component of \(\mu^*A\). This uses strict negativity of
the exceptional crepant coefficients and the klt inequalities
elsewhere. The trace for \(K_V+\Theta\) is onto by the smooth
monomial calculation, since the support has simple normal crossings.

Let \(J_m\) be integral divisors on this support differing from
\(mP_V\) by a bounded amount in coefficients and satisfying
\begin{equation}\label{cmp:margin}
            mP_V-J_m+\Theta-\Gamma_V\geq c\mu^*A
\end{equation}
for a fixed \(c>0\) along a sequence \(m\to\infty\).
We claim for all large such \(m\) that
\begin{equation}\label{cmp:advance}
  H^0(V,J_m)\subset B_m,\qquad
  N_m\geq \overline{J_m}/m\quad\text{if }mP\text{ is Cartier}.
\end{equation}
By Lemma~\ref{cmp:twist} the first space is generated as a trace
image from \(qJ_m-(q-1)(K_V+\Theta)\), for arbitrarily large
\(q=q_0^j\). Fix \(m\) first. Choose \(l\) by approximability
with \(m\varepsilon<c/4\), and take \(V',Y\) as above. Put
\[
 D=(m/l)L_l^Y-g_Y^*(K_X+L+B)-\delta E_Y .
\]
It is ample for small rational \(\delta>0\), by freeness of \(L_l^Y\),
ampleness of the negative adjoint on \(X\) and relative ampleness of
\(-E_Y\). It avoids \(L'\) and its rounded pushforward as in
Lemma~\ref{cmp:lift} gives \(mP\) by smallness and \(\lfloor B\rfloor=0\).
After decreasing \(\delta\) on this fixed model, adjunction and
\eqref{cmp:margin} give
\[
 D|_{L'}-h^*(J_m-K_V-\Theta)\geq (c/2)h^*\mu^*A .
\]
Since \(K_{V'}-h^*K_V\geq0\) by the Jacobian of a birational
morphism of smooth varieties, the negative part of
\(K_{V'}-h^*(K_V+\Theta)\) is supported on \(h^*\mu^*A\). Thus,
for the fixed \(a_0\) of Lemma~\ref{cmp:lift} and all large \(q\),
\[
 h^*(qJ_m-(q-1)(K_V+\Theta))
 \leq K_{V'}+\lceil q(D|_{L'})\rceil-a_0h^*\mu^*A.
\]
Apply that lemma. The second inequality of \eqref{cmp:advance}
follows by generation of \(J_m\) from Lemma~\ref{cmp:twist}.
Indeed at any valuation a generating section attains the negative
of the pullback coefficient, and the restricted system satisfies
the divisor bound of \(mN_m\).

We now prove
\begin{equation}\label{cmp:approx}
          M-\varepsilon\bar A\leq N_l\leq M
 \quad\text{for any }\varepsilon>0\text{ and all sufficiently
 divisible }l .
\end{equation}
Fix one index \(i\) and \(0<b_0<1\). Choose \(j\) divisible by
\(i\) such that
\[
 (N_j)_Z>M_Z-b_0(M_Z-(N_i)_Z)
\]
at the finitely many primes where \((N_i)_Z<M_Z\). Now take \(V\)
determining \(M,N_i,N_j\), with \(E\) constructed above, and put
\[
 G=M_V-(N_i)_V+E,\qquad P(x)=M_V-xG,\qquad 0\leq x\leq1.
\]
The divisor \(G\) has exactly the support of \(\mu^*A\).
For \(x>0\) the divisor \(P(x)\) is ample since it is a convex
combination of nef divisors plus \(x(-E)\). At \(1\) it is
approximable. Let \(b\) be the smallest \(x\) for which it is
approximable.

If \(b\geq b_0\), then \((N_j)_V-P(b)\) is strictly positive on
each nonexceptional component of \(\mu^*A\), by the choice of \(j\)
and the term \(bE\). Thus for small rational \(\tau>0\),
\[
 R+\tau((N_j)_V-P(b))>0,\qquad
 R=\sum_{E'\ {\rm exceptional}/Z} E',
\]
on every component. Choose arbitrarily large multiples \(m\) of
the Cartier index with integral \(I_m\) on this support such that
\(I_m-mP(b)\to0\) by simultaneous approximation. For example take
differences of far apart terms of a convergent subsequence modulo
the integer lattice. Set \(J_m=I_m+R\). The strict inequalities
for \(\Theta-\Gamma_V\) imply \eqref{cmp:margin} uniformly for
large \(m\), so \eqref{cmp:advance} applies. On \(V\) the expression
\[
 m\left((1-\tau/m)J_m/m+(\tau/m)(N_j)_V-P(b)\right)
 \ \longrightarrow\ R+\tau((N_j)_V-P(b))
\]
is eventually positive on the entire support. Choose positive
integers \(u,v\) with \(vj/(um+vj)=\tau/m\). Superadditivity
and \eqref{cmp:advance} give \(N_{um+vj}\geq\overline{P(b-\eta)}\)
for some \(0<\eta<b\), contradicting minimality.
Hence \(b<b_0\), and
\[
 M\leq\overline{P(b)}+b_0(M-N_i+\bar A).
\]
The fixed difference \(M-N_i\) is bounded by a constant times
\(\bar A\), as seen on a single model determining both. This
constant is independent of \(b_0\) and \(j\). Letting \(b_0\)
decrease proves \eqref{cmp:approx}. Since each \(N_l\) is bounded
above by the pullback of \(P|_{L^\nu}\), it also proves \(F\geq0\).

\subsection{The shifted trace test and rationality}

At this stage \(H\) is real Cartier. The identities
\eqref{cmp:graph} and \eqref{cmp:bare} hold by substitution.
For every positive \(m\), \(B_m\subset H^0(T,mH)\) by taking
a power with Cartier weight, using \(N_i\leq M\) and pushing
to \(T\). The same holds at \(m=0\) by pullback from \(W\).
For \(m+\theta>0\), raising \(b\in B_m(J)\) to a power \(h\)
clearing the relation and multiplying by \(\bar g_J^h\)
places the result in \(B_{h(m+\theta)}\). Thus the upper bound
of \eqref{cmp:conductor} holds in this range. In particular
if \(J\geq0\) and \(\theta>0\), take \(b=1,\ m=0\) to get
\(\widehat J\geq0\). For \(\theta\leq0\) this follows directly
from \eqref{cmp:graph}. The same argument applies after clearing
denominators to \(B-B^\circ\). Consequently the subboundary
\(\Lambda^\circ\) is bounded above by \(\Lambda\), the expression
with \(B^\circ=B\). The latter has positive log discrepancies
by \eqref{cmp:bare}, klt adjunction and \(\lambda F\geq0\).
This proves positivity of all log discrepancies for
\(\Lambda^\circ\), prior to effectivity.

Fix \(J,B^\circ\). Take a sequence \(m\to\infty\) and integral
Cartier divisors \(C_m\) on \(T\) such that
\[
 mH+\widehat J-C_m=V_0+U_m,\qquad U_m\longrightarrow0
\]
in a fixed span of finitely many Cartier divisors with coefficients
tending to zero for \(U_m\). Here \(V_0\) is real Cartier. Take
a fixed \(V\) as above with map \(\pi:V\to T\).
Choose an integral Cartier divisor \(C\) on \(T\), and a rational
\(\Xi\geq0\) with \((q_0-1)(K_T+\Xi)\) Cartier. Put
\[
 H_0=K_T+\Xi,\qquad
 R_0=\pi^*(V_0-C+\Xi-\Lambda^\circ).
\]
The following suffices for the lower comparison. Require
\(R_0\geq0\) with strictly positive coefficients on the supports
of \(\mu^*A,F,\pi^*U_m\) for all \(m\), and on the negative part
of \(K_V-\pi^*H_0\). The union is a finite list of primes.
If \(I\) is the stable trace ideal for \(H_0\), we then have
\begin{equation}\label{cmp:lower}
                  H^0(T,I(C_m+C))\subseteq B_m(J)
                        \qquad(m\gg0).
\end{equation}

Indeed choose a small rational \(\eta>0\) so that
\(R_0-\eta F\) retains the strict margins. For all large \(m\)
the same holds after adding \(\pi^*U_m\), and
\(b_m=m+\theta-\lambda^\circ+\eta>0\). With \(m\) fixed,
choose \(l\) in \eqref{cmp:approx} with \(b_m\varepsilon\)
small enough to preserve the margins after subtraction of
\(b_m\varepsilon\mu^*A\). On the corresponding \(Y\) use
\[
 \begin{split}
 D={}&(b_m/l)L_l^Y-\delta E_Y\\
     &+g_Y^*\big((\lambda^\circ-\theta-\eta)P+
                            J-(K_X+L+B^\circ)\big).
 \end{split}
\]
The parenthesis is rationally equivalent to \(-\eta P\),
so \(D\) is ample for small positive rational \(\delta\).
It has zero coefficient at \(L'\). Its pushforward is
\(mP+J-(K_X+L+B^\circ)\), so the rounded pushforward in
Lemma~\ref{cmp:lift} is \(mP+J\), also when \(J\) is only
integral Weil. Write \(v=\pi h\). Substituting \eqref{cmp:graph}
and \eqref{cmp:bare} gives
\[
 \begin{split}
 D|_{L'}-v^*(C_m+C-H_0)
   ={}&h^*(R_0+\pi^*U_m-\eta F)\\
     &-b_m(M-N_l)_{V'}-\delta E_Y|_{L'} .
 \end{split}
\]
The right side is effective by our choices and by decreasing
\(\delta\) last. It dominates a positive multiple of \(h^*\mu^*A\)
and of the negative part of \(K_{V'}-v^*H_0\). For the latter use
\(K_{V'}-h^*K_V\geq0\). Consequently
\[
 v^*\big(q(C_m+C)-(q-1)H_0\big)
 \leq K_{V'}+\lceil q(D|_{L'})\rceil-a_0h^*\mu^*A
\]
for all large \(q=q_0^j\) with \(a_0\) chosen after fixing \(D,Y\).
Apply Lemma~\ref{cmp:lift}. The traces agree on the common function
field, and Lemma~\ref{cmp:twist} applies to \(C_m+C\), whose
normalized numerical class tends to \(H\). This proves
\eqref{cmp:lower}.

Fix a prime \(D_0\) on \(T\), write subscripts for coefficients,
and put
\[
 c=\left\lceil (V_0)_{D_0}-\Lambda^\circ_{D_0}\right\rceil.
\]
Choose \(q_0=p^{e_0}\) and an integer \(u\) with
\[
 0\leq u<q_0-1,\qquad
 c-(V_0)_{D_0}+\Lambda^\circ_{D_0}<u/(q_0-1).
\]
The last left-hand side is strictly below one. Take an integral
Cartier divisor \(N\leq -(q_0-1)K_T\) with coefficient
\(-(q_0-1)K_{T,D_0}-u\) there. Start with a rational function of
this order and subtract effective Cartier divisors through every
other prime where needed, avoiding the generic point of \(D_0\).
Such divisors exist by twisting the corresponding ideals by high
ample powers. Set \(H_0=-N/(q_0-1)=K_T+\Xi\). The trace is onto
at \(D_0\) by the regular one-parameter calculation, or by the
monomial rule with additional parameters for the residue field.

Start \(C\) with a principal divisor of order \(c\) at \(D_0\).
The coefficient of \(R_0\) on its strict transform is strictly
positive. Subtract effective Cartier divisors from \(C\) covering
the images of the remaining violations and the other required
primes on \(V\). Even an exceptional prime mapping inside \(D_0\)
has image missing its generic point, so this preserves \(C_{D_0}\).
Now \eqref{cmp:lower} applies. By generation of \(I(C_m+C)\)
and \(I_{D_0}=\mathcal O_{T,D_0}\), the upper inclusion gives
\begin{equation}\label{cmp:ceiling}
 (C_m)_{D_0}+\left\lceil(V_0)_{D_0}-\Lambda^\circ_{D_0}\right\rceil
       \leq (mH+\widehat J)_{D_0} \qquad(m\gg0).
\end{equation}

First take \(J=0,\ B^\circ=B\). Write
\(H=\sum_i\alpha_i H_i\) for integral Cartier divisors \(H_i\).
Choose arbitrarily large \(m\) and integers \(n_i\) with
\(m\alpha_i-n_i\to0\), and \(C_m=\sum_i n_i H_i\).
If \(H_{D_0}\) is irrational, the error at this prime is nonzero.
We can arrange it to be negative. If it is eventually positive,
subtract each approximation from a much later one with smaller
positive error, keeping the differences of the indices unbounded.
With \(V_0=0\) this contradicts \eqref{cmp:ceiling}, since
\(\Lambda_{D_0}<1\). Thus \(H\) has rational coefficients.
The finite rational linear system expressing these coefficients in
the \(H_i\) has a real solution and hence a rational solution.
Therefore \(H\) is rational Cartier.

Take \(dH\) integral Cartier. For arbitrary \(J,B^\circ\) and
\(m=r+d\ell\), use \(C_m=d\ell H,\ V_0=rH+\widehat J\).
Then \eqref{cmp:ceiling} says
\[
  \left\lceil(V_0)_{D_0}-\Lambda^\circ_{D_0}\right\rceil
             =\lfloor(V_0)_{D_0}\rfloor,
\]
using \(\Lambda^\circ_{D_0}<1\) for the reverse inequality.
This proves \eqref{cmp:round}, including effectiveness at the zero
shift. In particular every \(B_{d\ell}\) for \(\ell\) sufficiently
large contains an element attaining order \(-d\ell H_{D_0}\)
at the prescribed prime, by the same generation argument.
Multiply any nonzero \(b\in B_m(J)\) by such an element to bring
its degree into the positive range. Applying the upper bound and
cancelling at \(D_0\) proves the upper inclusion in every weight.

\subsection{One ideal and a local criterion}

We give a precise additional set of points where the ideal in
\eqref{cmp:conductor} can be taken to be the unit ideal. Use some
\(B^\circ\) as above. At \(y\in T\) require that for every nonzero
\(b\in\mathcal O_{T,y}\) there be \(q_0=p^{e_0}>1\) and a rational
function \(w\) satisfying locally
\begin{equation}\label{cmp:split}
 \operatorname{div}w\geq(q_0-1)K_T+
             \lceil(q_0-1)\Lambda^\circ\rceil+\operatorname{div}b,
 \qquad \operatorname{Tr}_{q_0}(w)=1 .
\end{equation}
The trace uses the rational top differential defining \(K_T\).
This criterion is proved along the cut below.

Fix \(r,J\) and a local generator \(s\) in a generating set of
\(\mathcal O_T(V_0)_y\), with \(V_0=rH+\widehat J\).
Take \(C=-\operatorname{div}s\), so \(V_0-C\geq0\) near \(y\).
Choose \(b\ne0\) vanishing on the images through \(y\) of all
components of \(\mu^*A,F\), of the exceptional divisors of \(\pi\),
and on the support of \(\Lambda^\circ\) near \(y\). With \(w\)
from \eqref{cmp:split}, put \(H_0=(\operatorname{div}w)/(q_0-1)\)
locally. Then \(\Xi-\Lambda^\circ\) is effective and dominates
\(\operatorname{div}b/(q_0-1)\). Also \(w\) is a section of the
trace source of Lemma~\ref{cmp:twist}, giving surjectivity at \(y\).
The pullback of \(V_0-C+\Xi-\Lambda^\circ\) covers the required
primes above this local spectrum. In fact on a nonexceptional
prime the negative part of \(K_V-\pi^*H_0\) is accounted for by
\(\Xi\), and outside \(\operatorname{Supp}\Lambda^\circ\) the
whole of \(\Xi\) occurs in \(\Xi-\Lambda^\circ\). Extend the
principal representatives globally, subtracting effective Cartier
divisors away from \(y\) first from \(-(q_0-1)H_0\) to make
\(\Xi\geq0\), then from \(C\) to meet all remaining requirements
for \eqref{cmp:lower}. Each image to be covered is closed by
properness and misses \(y\). This realizes \(s\) in \(I(C)_y\)
for a subsheaf furnished by \eqref{cmp:lower}.

For fixed \(r,J\) every such \(I(C)\), including the prime tests,
lies in \(\mathcal O_T(V_0)\) by generation after a high twist and
the upper comparison. Their sum is coherent and equals a finite
subsum by noetherianity. The quotient is zero at all height-one
points and at every point satisfying \eqref{cmp:split}. By Serre
vanishing for the kernel of the finite sum map, every section of
the sum twisted by \(d\ell H\) lies in \(B_{r+d\ell}(J)\) for
large \(\ell\).

Only finitely many sums are needed for a finite list of shifts
\(J_a=\theta_a P+\operatorname{div}_{\mathbb Q} g_a\).
Take a common positive integer \(h\) clearing their relations.
Replacing \(J\) by \(J+hJ_a\) identifies the spaces with those
for \(J\) in degree \(m+h\theta_a\) by multiplication by \(g_a^h\)
on \(X\), and by \(\bar g_a^h\) on \(T\). This leaves the combined
degree unchanged. Reduce each coefficient modulo \(h\) and the
remaining first degree modulo \(d\). Take the product of the
annihilator ideals of the resulting finitely many quotients.
This proves \eqref{cmp:conductor} and completes the proof of
Theorem~\ref{cmp:comparison}.

\begin{remark}\label{cmp:valuation}
For any divisorial valuation on a model of \(T\), the infimum of
\(\operatorname{ord}(b)/m\) for nonzero \(b\in B_m\) in sufficiently
divisible positive degrees is minus the pullback coefficient of
\(H\). Indeed the upper inclusion gives one inequality. Fix a
nonzero section of \(\mathcal I(eH)\) for a fixed high divisible
\(e\), and multiply it by sections of \((m-e)H\) nonvanishing at
the centre. The lower inclusion bounds the extra order independently
of \(m\). In particular the polarized target is unique in the given
rational frame. Equal pullbacks on a common normal graph identify
the graded section rings of a Cartier multiple by normality, hence
the targets by relative \(\operatorname{Proj}\). This also proves
uniqueness after localization on the base.
\end{remark}

\subsection{Restriction and a trace input on a local surface}

For the restriction sequence with a boundary correction compare
\cite[Lemma~5]{BK}. For the fractional part bound on the restriction of an
integral Weil divisor in the plt case see \cite[Lemma~3.36]{KTT}
and \cite[Lemma~3.39]{TWY}. We give the two inclusions in
one residue frame, including for a nonnormal curve.

\begin{lemma}[Restriction at the primes of a normalized divisor]
\label{cmp:surface}
Let \(Y\) be a normal local surface essentially of finite type over
the ground field, \(G\) a prime divisor and \(\nu:\bar G\to G\) its
normalization. Suppose \(K_Y+G+B\) is rational Cartier, \(B\geq0\)
avoids \(G\), and use the adjunction
\[
        (K_Y+G+B)|_{\bar G}=K_{\bar G}+\Theta
\]
in residue frames. For a rational Cartier divisor \(D\) avoiding
\(G\) with \(\{D\}\leq B\), put \(D_G=D|_{\bar G}\) and
\(D_0=\lfloor D\rfloor\). In the common rational function field
of the curve one has
\begin{equation}\label{cmp:sandwich}
 \nu_*\mathcal O_{\bar G}(\lceil D_G-\Theta\rceil)
 \ \subseteq\
 \frac{\mathcal O_Y(D_0)}{\mathcal O_Y(D_0-G)}
 \ \subseteq\
 \nu_*\mathcal O_{\bar G}(\lfloor D_G\rfloor).
\end{equation}
In particular \(\{D_G\}\leq\Theta\). If \(0\leq\Theta<1\), all
three terms agree, and \(G\) is normal.
\end{lemma}

\begin{proof}
The quotient \(Q\) in the middle embeds by evaluation at the
generic point, by the valuation inequalities. Taking a Cartier
multiple of \(D\) and restricting the same power of a section
gives the right inclusion. For the other inclusion use canonical
duality on this local surface. We recall the details to keep track
of the roundings. The two divisorial modules are maximal
Cohen--Macaulay by normality in dimension two. The torsion-free
module \(Q\) on the curve is Cohen--Macaulay of dimension one.
Dualizing gives
\[
 \mathcal E xt^1_Y(Q,\omega_Y)=
 \mathcal O_Y(K_Y+G-D_0)/\mathcal O_Y(K_Y-D_0).
\]
Here \(\omega_Y\) is the canonical module. The quotient on the
right is identified generically by residue of the simple pole.
For a local representative \(b\) of a section of its numerator,
\[
       \operatorname{div}b+K_Y+G+B-D\geq0
\]
since \(B-\{D\}\geq0\). Taking powers and restricting again embeds
this dual module in
\(\nu_*\mathcal O_{\bar G}(K_{\bar G}+\lfloor\Theta-D_G\rfloor)\).
The kernel of generic evaluation is exactly the denominator,
by the order along \(G\).

On modules of dimension one the functor
\(\mathcal E xt^1_Y(-,\omega_Y)\) is a duality for
Cohen--Macaulay modules. On a module pushed from \(\bar G\) it
is the pushforward of the canonical dual on \(\bar G\), by finite
duality. See \cite[Tags \href{https://stacks.math.columbia.edu/tag/0B5A}{0B5A}
and \href{https://stacks.math.columbia.edu/tag/0AX4}{0AX4}]{Stacks}.
The resulting map from the dual of the larger module to \(Q\) is
an isomorphism generically, hence injective by torsion freeness.
In a uniformizer at the generic point the dual pairing is
multiplication followed by the residue of \(dx/x\), as is seen
by resolving the reduced point in the DVR by multiplication by
\(x\). Thus this map gives the left inclusion in the same frame.
Comparing the two ends on the normalization gives the fractional
inequality. For \(\Theta<1\) the two integral roundings coincide.
Taking \(D=0\) then gives \(\mathcal O_G=\nu_*\mathcal O_{\bar G}\).
\end{proof}

\begin{lemma}[Trace along a plt curve]\label{cmp:surface-trace}
Suppose \((Y,G+B)\) as above is plt, \(Y\) is
\(\mathbb Q\)-factorial, and the normalized different has
coefficients in \([0,1)\). Then \eqref{cmp:split} holds for
\((Y,B)\) at the closed point of \(Y\).
\end{lemma}

\begin{proof}
By Lemma~\ref{cmp:surface} the curve is regular. Use a canonical
frame with order \(-1\) at \(G\). A change of rational frame by
\(a\) changes a trace input of output one by \(a^{q-1}\), so the
assertion is independent of this choice. For \(b\ne0\) in the
local ring let \(v=\operatorname{ord}_G b\). Consider
\[
 D_q=(1-q)(K_Y+G)-\lceil(q-1)B\rceil-\operatorname{div}b+vG .
\]
It is integral rational Cartier and avoids \(G\). If \(y\) is
the closed point of \(G\), then
\[
       D_q|_G=(1-q)(K_G+\Theta)-R_q
\]
where \(R_q\geq0\) has bounded coefficient. Indeed the residual
divisor of \(b\) is fixed and the rounding errors lie on fixed
primes with coefficients below one. As \(\Theta_y<1\), the
sections of \(\mathcal O_G(\lfloor D_q|_G\rfloor)\) contain those
of \(\mathcal O_G((1-q)K_G-(q-1)[y])\) for all large \(q\).
The latter contain a trace input with output one. Choose a
uniformizer at \(y\) and lift a separating transcendence basis
of its residue field over the perfect ground field. Their
differentials form a basis at \(y\) on a smooth neighbourhood
in the finite type model, by the cotangent sequence. In that
frame take the product of the corresponding functions each
to exponent \(q-1\), then adjust for the rational frame.
This accounts for imperfect residue fields as well.

By \eqref{cmp:sandwich} this input lifts to a section \(w\) of
\(\mathcal O_Y(D_q)\). Since \(D_q\leq(1-q)(K_Y+G)\), its
trace is regular and restricts to one along \(G\) by logarithmic
residue. It is therefore a unit. Multiplying \(w\) by the inverse
\(q\)-th power of that unit gives trace one. For \(q-1\geq v\)
the divisor inequality for \(D_q\) implies \eqref{cmp:split}.
\end{proof}

\subsection{The bare pair and marked linear systems}

\begin{corollary}\label{cmp:marks}
In Theorem~\ref{cmp:comparison} take \(L=S,\ P\sim S\) and suppose
\[
 K_X+S=qP+\operatorname{div}_{\mathbb Q}h,\qquad
 K_T+\Lambda=qH+\operatorname{div}_{\mathbb Q}\bar h.
\]
Write \(\Delta_0\) for the different of \(K_X+S\) on \(S^\nu\).
For every integral shift \(J\) as in that theorem, all integral
combinations of the divisors in either row have fractional part
bounded by the indicated boundary.
\[
 \begin{array}{c|c}
    \text{divisors} & \text{boundary}\\ \hline
    K_{S^\nu}+\Delta_0,\ P|_{S^\nu},\ J|_{S^\nu} & \Delta_0\\
    K_T+\Lambda,\ H,\ \widehat J & \Lambda .
 \end{array}
\]
Both boundaries have standard coefficients \(1-1/e\) for positive
integers \(e\). These assertions hold simultaneously for any list
of shifts.
\end{corollary}

\begin{proof}
Use \eqref{cmp:round} with \(B^\circ=0\), including the integral
shift \(K_X+S\) in the simple-pole frame. On \(S^\nu\) use
Lemma~\ref{cmp:surface} at every prime with the corresponding
integral divisor on \(X\). In particular for a coefficient
\(a/e\) in lowest terms of one of the boundaries the fractional
parts of all multiples of its adjoint include \(1-1/e\).
Since \(a/e<1\), this forces equality.
\end{proof}

For later use let \(\operatorname{div}t=S-P\) and let \(f_0\)
be a nonzero rational function regular off \(S\) on \(X\). Set
\[
 a_{f_0}=\operatorname{ord}_S f_0,\quad
 M_{f_0}=\operatorname{div}f_0-a_{f_0}S,\quad
 G_{f_0}=\operatorname{div}_T(\overline{f_0t^{-a_{f_0}}})-a_{f_0}H.
\]
Then \(G_{f_0}=\widehat M_{f_0}\geq0\) for either sign of the
order. The identity \(M_{f_0}+a_{f_0}P=\operatorname{div}(f_0t^{-a_{f_0}})\)
shows that no additional shrinking is needed as functions vary.
For a finite dimensional space of functions of minimum order \(a\),
residue after multiplication by \(t^{-a}\) is a linear map.
Its nonzero values are exactly the residues of the members of
order \(a\). Their divisors on each model differ by integral
principal divisors. In particular taking orders of the system
means taking minima of the individual orders, with the same
graph correction for all these members. With nonnegative weights
\(b_i\), \eqref{cmp:graph} and \eqref{cmp:bare} give
\[
 \begin{split}
 \pi^*(K_T+\Lambda+\textstyle\sum_i b_iG_{f_i})
   ={}& r^*(K_{S^\nu}+\Delta_0+
                           \textstyle\sum_i b_i M_{f_i}|_{S^\nu})\\
      &-(q-\textstyle\sum_i b_i a_{f_i})F .
 \end{split}
\]
Thus lc or klt on \(S^\nu\) transfers to \(T\) when the last
scalar is nonnegative. At equality the two discrepancy tests
are equivalent. This applies to systems by taking minima.

\subsection{Two floors and their common normalized cut}\label{cmp:cut}

Let \(X\to W\) be as above with \(X\) rationally factorial and
\((X,S+A+B)\) rational dlt with exactly the two displayed prime
floors. Suppose \(-S\) is ample over \(W\) and
\[
 A\sim_{\mathbb Q}-\rho S,\qquad
 K_X+S+A+B\sim_{\mathbb Q}\kappa S,\qquad \kappa>0 .
\]
We allow any sign of \(\rho\). Write \(C=(S\cap A)_{\rm red}\).
Work on a neighbourhood of a fibre where one component of \(C\)
is present, discarding the others when possible. The proof of
the comparison itself up to the identification of the cuts
works componentwise. Choose integral representatives \(P\sim S\)
and \(Q\sim A\) avoiding both floors and the generic points of
the components of \(C\). These points lie in the Cartier loci.
For example take differences of sections of the respective sheaves
and of the structure sheaf after a common sufficiently ample twist,
choosing each section nonvanishing at the indicated points in its
line bundle. Put
\[
 \operatorname{div}t=S-P,\quad \operatorname{div}u=A-Q,\quad
 hQ+kP=\operatorname{div}z,\qquad h>0,\quad k/h=\rho .
\]
Use \(t,u\) also as the homogeneous canonical sections in
\[
 R=\bigoplus_{i,j\in\mathbb Z}H^0(X,iP+jQ),\qquad
 \deg t=(1,0),\quad\deg u=(0,1).
\]

\begin{proposition}\label{cmp:two}
For \(L=S,A\) there are polarized comparisons \((T_L,H_L)\)
in the weight \(P\) with shifted divisors
\[
 Q_L=(\operatorname{div}_{T_L}\bar z_L-kH_L)/h,\qquad
 D^L_{i,j}=iH_L+jQ_L,\qquad \bar z_L=z|_{L^\nu}.
\]
The two quotient algebras \(R/(t)\), \(R/(u)\), respectively,
obey \eqref{cmp:conductor} in all these shifts, with positivity
variable \(i-\rho j\). In the divisors of the other canonical
sections
\[
 G_S=Q_S+\operatorname{div}_{T_S}\bar u_S,\qquad
 G_A=H_A+\operatorname{div}_{T_A}\bar t_A
\]
the primes are exactly the components of the old cut mapping to
codimension two on \(W\), each with coefficient one. This includes
every component when \(\rho\geq0\).

When the cut is retained, \(G_S,G_A\) are plt floors on their
respective models, the comparison ideals miss their generic and
height-one points, and the normalizations are canonically isomorphic
over \(W\). Denote the common normalization by \(G\).
In the indicated frames the two restrictions of the shifts agree,
with divisors
\[
 D^C_{i,j}=iH_C+jQ_C,\qquad
 H_C=H_L|_G,\qquad Q_C=(\operatorname{div}_G z_C-kH_C)/h,\quad
 z_C=z|_C .
\]
In particular \(H_C\) is ample over \(W\).
\end{proposition}

\begin{proof}
Use the same ambient systems in both comparisons. On \(S\) lower
the coefficient of \(A\) to \(1-\delta\), on \(A\) that of \(S\)
to \(1-\delta\). These pairs are plt for \(0<\delta<1\). The
two adjoint multipliers are \(\kappa+\delta\rho,\kappa-\delta\),
positive for sufficiently small \(\delta\). Thus the positive
or numerically trivial floor \(A\) for \(\rho\geq0\) has the
required klt normalized adjunction with ample negative. The same
argument works when both floors are negative. Apply
Theorem~\ref{cmp:comparison} with \(J=jQ\), omitting the other
floor entirely in \(B^\circ\). Its two test multipliers are
\(\kappa+\rho,\kappa-1\), whose signs are immaterial.
The kernels of generic evaluation are exactly \(tR\) and \(uR\)
by the order conditions along \(S,A\). In particular the first
grading on the \(A\)-side uses the ambient systems, without
replacing them by complete systems on \(A^\nu\).

Write \(\Lambda_L\) for the boundary of the test retaining \(B\),
\(r_L,\pi_L\) for the graph projections, and \(F_L\) for
the effective difference of that comparison. We have
\begin{align*}
 \{D^L_{i,j}\}&\leq\Lambda_L,\\
 \pi_S^*G_S&=r_S^*(A|_{S^\nu})+\rho F_S,\\
 \pi_A^*G_A&=r_A^*(S|_{A^\nu})-F_A,\\
 \pi_L^*(K_{T_L}+\Lambda_L+G_L)
   &=r_L^*((K_X+S+A+B)|_{L^\nu})-\kappa F_L .
\end{align*}
Both \(G_L\) are effective by the upper comparison, and the last
identity makes the pairs lc. At a prime \(D\) of \(G_L\), let
\(e\) be the common denominator of the coefficients of \(H_L,Q_L\)
there. All residues in \((1/e)\mathbb Z/\mathbb Z\) occur in the
first inequality. Thus
\[
       1\geq (\Lambda_L+G_L)_D\geq 1-1/e+1/e .
\]
Equality forces \(D\) to be an lc place of the original normalized
adjunction and \(F_L\) to have order zero there. In the dlt
two-floor case these places are precisely the components of the
old intersection. Indeed the unit strata of the normalized floor
are those components by adjunction, and there is no deeper stratum.
At their generic points the original pair has simple normal
crossings. The comparison formula then gives \(G_{L,D}=1\),
\(\Lambda_{L,D}=0\), \(e=1\). In fact \(H_L,Q_L\) have coefficient
zero in our frames there.

Conversely each component of \(C\) with image of codimension two
is retained on both sides. A small projective birational map to a
normal variety is an isomorphism over these generic points. A
positive-dimensional fibre there would sweep out a divisor,
and finite birational maps to a normal scheme are isomorphisms.
The same statement over the generic point on \(W_L\) follows for
the proper birational comparison by normality in codimension one.
There the free parts have no fixed order, and the formula gives the
original reduced intersection. If \(\rho\geq0\), the components of
\(A|_{S^\nu}\) are disjoint by dlt adjunction and the absence of
deeper strata. Each is rational Cartier and nef over \(W_S\),
since it agrees near itself with this nef restriction and is
effective elsewhere. By negativity none can be exceptional.

For any sign, a component contracted to smaller dimension cannot
be retained. Otherwise the corresponding strict transform on a
common normal graph of \(L^\nu,T_L\) is not contained in \(F_L\).
On its normalization \(r_L^*(P|_{L^\nu})\) equals
\(\pi_L^*H_L+F_L\) by restriction, with effective last term.
Over the generic point of the image choose a complete curve on
this normalization avoiding containment in the last term and
mapping to a curve on the old component. Such a curve exists by
general ample cuts on the positive-dimensional generic fibre,
since the map to the old component is birational. The left side
has negative degree and the right side nonnegative degree, a
contradiction. On the retained locus all the old lc places have
already appeared as divisors on \(T_L\), so the last graph formula
excludes any exceptional lc place. This proves plt there.

At a codimension-two point of \(T_L\) on \(G_L\) the relevant
local surface is rationally factorial. Indeed \((T_L,\Lambda_L)\)
is klt and its lower-dimensional small factorialization is an
isomorphism at such points. The different on the normalized curve
is klt by plt adjunction. Lemma~\ref{cmp:surface-trace} proves
\eqref{cmp:split} there, so the ideal from
Theorem~\ref{cmp:comparison} for all the bidegrees is the unit
ideal at these points. This also proves normality of the cut there
by Lemma~\ref{cmp:surface}.

Identify the two normalized components birationally via the old
crossing. At any divisorial valuation of the common function field
take the infimum of \(\operatorname{ord}(s)/i\) over the nonzero
restrictions to the crossing of ambient sections of \(iP\) for
sufficiently divisible \(i>0\). Evaluation in our frames agrees
from both sides because the maps are isomorphisms at its generic
point. The upper comparison restricted in Cartier weights gives
the lower bound minus the pullback coefficient of \(H_L|_G\).
For equality choose on \(T_L\) a section of
\(\mathcal I_L(eH_L)\) in one fixed high divisible weight \(e\)
nonzero on the component. It exists by generation since
\(\mathcal I_L\) is the unit ideal at its generic point.
Multiply it by sections of \((i-e)H_L\) nonvanishing at the
projected centre. The products are ambient restrictions by
\eqref{cmp:conductor} and their extra order is bounded by that
of the fixed factor. The infima coincide. Thus the two ample
restrictions have the same pullback, giving the identification by
relative \(\operatorname{Proj}\) as in Remark~\ref{cmp:valuation}.
Restricting the relation of \(Q_L\) gives the remaining formulas.
\end{proof}

Suppose both floors are negative. Near a nontrivial fibre there
is only one component of the cut after shrinking the base. Indeed
the fibre is connected, every contracted curve lies on both
floors, and the components are disjoint by dlt adjunction and
the universal homeomorphism of the normalized floor. Properness
allows us to delete the images of the other components. If this
component maps to smaller dimension then \(G_S=0\), which already
gives the flip. In detail, write \(hA\sim lP\) with \(l>0\).
The corresponding actual section of \(lP\) has nowhere vanishing
leading section on \(T_S\), since its divisor there is \(hG_S\).
Take a power to reach Cartier weight.

We recall the finite generation argument for this observation.
Whenever actual leading sections generate a positive Cartier
multiple of \(H_S\) over the affine base, their morphism into
projective space over the base is finite onto its image by
properness and ampleness. The section module theorem for the
finite pushforwards of \(\mathcal O_{T_S}(rH_S)\) in the finitely
many residues shows that the full nonnegative section algebra is
finite over the algebra generated by these sections and the base.
The actual leading algebra is intermediate, hence finite over the
same noetherian ring. Lift a finite set of homogeneous generators
and adjoin \(t\). The kernel in degree \(i>0\) is \(tH^0(X,(i-1)P)\),
so induction on \(i\) gives finite generation of the nonnegative
ambient algebra. Relative \(\operatorname{Proj}\) gives the small
ample model by \S\ref{pre:proj}.

\subsection{All weighted coefficients at the crossing}\label{cmp:weighted}

Assume the crossing is retained and take a single component as above.
At the generic point of \(C\), \(t,u\) are regular parameters.
For positive integers \(a,b\) give them weights \(a,b\). A weighted
initial form of weight \(d\) is taken in the associated graded
ring at this regular local point, a polynomial ring over \(k(C)\)
with these weights. For example this follows by passing to the
completion and using the power series description with coefficient
field. The degree \(d\) form of a section of order greater than
\(d\) means zero.

\begin{lemma}\label{cmp:coeff}
For an old section \(s\in R_{i,j}\) of weighted order at least
\(d\), the coefficient \(c_{\alpha\beta}\) of
\(t^\alpha u^\beta\) in its form of weight
\(a\alpha+b\beta=d\) satisfies, when nonzero,
\[
       \operatorname{div}_G c_{\alpha\beta}
             +(i-\alpha)H_C+(j-\beta)Q_C\geq0.
\]
This holds for arbitrary integer \(i,j\).
\end{lemma}

\begin{proof}
At a prime of \(G\), choose an ambient denominator \(v\) in high
common Cartier weight \((e,0)\) whose leading sections belong to
the comparison ideals on both sides and are nonvanishing at the
corresponding points. Choose one for each side using generation
and the lower comparison. Nonvanishing transfers across the cut
by Proposition~\ref{cmp:two}. Multiply the two ambient lifts,
using the upper comparison on the opposite sides. Write \(U_L\)
for the affine nonvanishing open of its leading section on \(T_L\).
On localizing \(R\) by \(v\), the quotient by \(t\) in bidegree
\((i,j)\) is precisely
\[
                  H^0(U_S,\mathcal O_{T_S}(D^S_{i,j})).
\]
Indeed multiplication by a sufficiently high power of \(v\)
first extends any such section, then forces membership in the
comparison ideal in sufficiently high combined degree. Use the
lower comparison and cancel \(v\). The reverse inclusion follows
from the upper comparison in all degrees. There is the analogous
description modulo \(u\) on \(U_A\).

In this localized ring \(t,u\) form a regular sequence. The
ring is a domain and multiplication by \(u\) is injective modulo
\(t\) by generic evaluation into the graded function field.
The quotient by both in each bidegree injects into \(k(C)\).
Indeed in the description on \(U_S\), vanishing on the generic
cut is the condition of belonging to
\(\mathcal O_{T_S}(\lfloor D^S_{i,j}\rfloor-G_S)\), since the
shift has coefficient zero there. This sheaf is the image of
multiplication by \(\bar u_S\) from the preceding second degree,
by its divisor formula. Restricting powers shows that the image
on the cut has the divisor bound of \(D^C_{i,j}\). At the
chosen prime its sheaf is exactly the normalized divisorial
sheaf by Lemma~\ref{cmp:surface} for \(D^S_{i,j}\), since the
fractional part is bounded by \(\Lambda_S\). All these
identifications agree with multiplication at the generic point.

Write \(s\) initially as a single term of parameter weight zero.
Inductively collect coefficients in the localized ring of the
terms of least current weight \(d'<d\), in an expansion as sums
of monomials times homogeneous coefficients. Modulo both
parameters their generic restrictions are zero. Indeed the
denominator is a unit at the generic crossing, and distinct
monomials of a fixed weight are independent in its associated
graded ring. By the injection just proved, each coefficient
belongs to \((t,u)\) in the localized ring. Rewrite it as
\(t\) and \(u\) times homogeneous coefficients of the appropriate
preceding degrees, thereby raising the least parameter weight.
This finite procedure reaches weight \(d\). The coefficients
there have bidegrees \((i-\alpha,j-\beta)\) and satisfy the
claimed bound at the chosen prime by the quotient description.
The prime was arbitrary.
\end{proof}

\subsection{The normalized pencil for two negative components}
\label{cmp:pencil}

Suppose both components have negative degree, the relative rank is
one, and numerical descent holds for the original map. The case
where the cut is contracted to smaller dimension was settled in
\S\ref{cmp:cut}. Assume a nontrivial fibre and a single retained
component \(C\) near it. In this subsection rename the integers
and invert the function in the earlier relation so that
\[
       mP-kQ=\operatorname{div}z,\qquad m,k>0,\qquad
       g=\gcd(m,k),\quad a=k/g,\quad b=m/g .
\]
Take \(mS,kA\) Cartier. Thus
\(Q_C=(mH_C-\operatorname{div}z_C)/k\) in the new notation.
Use the pencil coordinate \(\mu=z^{-1}u^k/t^m\).
Denote the normalizations of the two graph closures over \(X,W\)
by \(p_X:\widehat X\to X,\ p_W:\widehat W\to W\).
They give a projective birational map \(\widehat X\to\widehat W\).

The first graph is the normalized blowup of the sum of the
invertible ideals of \(mS,kA\). Its fibres have dimension at most
one since normalization is finite and the graph before normalization
lies in \(X\times\mathbb P^1\). Every exceptional divisor therefore
dominates \(C\). Over its generic point the unnormalized graph
contains the entire line, by the two regular parameters, hence
it contains \(C\times\mathbb P^1\) by closure. At any prime above
its generic point the ratio has nonconstant residue over \(k(C)\),
so \(k\,\operatorname{ord}u=m\,\operatorname{ord}t\). There is no
cancellation among terms of minimum weight in the regular local
ring. Indeed after division by one such monomial their ratios
are powers of \(u^a/t^b\) with transcendental residue. This
computes the order of every element by a finite expansion modulo
a high power of the maximal ideal. Normalizing the value group gives
exactly weights \((a,b)\), and the residue field is \(k(C)(\zeta)\)
with \(\zeta=\overline{u^a/t^b}\), by taking ratios of initial
forms. This proves uniqueness of the exceptional prime \(E\).
In particular
\begin{equation}\label{cmp:pencil-class}
 \begin{gathered}
  p_X^*S=\widehat S+aE,\qquad p_X^*A=\widehat A+bE,\\
  \mu^*(0)=k\widehat A,\qquad \mu^*(\infty)=m\widehat S .
 \end{gathered}
\end{equation}
Here a hat on an old prime denotes strict transform. These equalities
show that \(E\) is rational Cartier. Every other divisor is a
combination of strict transforms, so \(\widehat X\) is rationally
factorial. The new map is small, since even \(E\) maps birationally
to its image by the generic isomorphism of the old contraction
along \(C\). The divisor \(-p_X^*P\) is ample over \(\widehat W\)
by finiteness over the graph in \(X\times\mathbb P^1\). Also
the relative rank is at most one by \eqref{cmp:pencil-class}
and numerical descent on \(X\). The map is nontrivial, since above
a contracted curve in \(C\) times a fixed pencil point there is
a curve, and \(\widehat W\) is finite over its graph in
\(W\times\mathbb P^1\).

The full reduced pair with the three primes and strict transform of
\(B\) is crepant. This follows from the monomial discrepancy at
\(E\), computed by successive blowups of adjacent transverse
parameters, inserting their sum of weights until \((a,b)\)
appears. Lowering the two old strict transforms slightly gives a
plt pair with sole floor \(E\). Indeed every lc place of the full
pair lies over a generic old stratum by dlt. Over the generic
crossing, any such place whose centre avoids containment in the
old strict transforms has centre in the open pencil torus. On
the regular subdivision just described all other monomial rays
have pencil value zero or infinity, and the unique ray of
value zero for the \emph{order} of \(\mu\) is \((a,b)\).
On the part over the torus this regular model has just the one
unit component, so has no other lc place there. Places centred
inside a lowered divisor acquire strictly positive discrepancy.
The new adjoint remains anti-ample over \(\widehat W\), since the
lowered terms are rational pullbacks from the pencil line.

\begin{proposition}\label{cmp:pencil-model}
In the frame \(p_X^*P\), integral since \(P\) avoids the generic
crossing, the comparison of \(E\) over the pencil base is
\[
 \widehat T=
     \operatorname{Nor}_{k(G)(\zeta)}(G\times\mathbb P^1),
 \qquad \mu=z_C^{-1}\zeta^g,\qquad
 \widehat H=\operatorname{pr}_G^*H_C .
\]
Here the projection includes the normalization map. If the small
ample modification in this weight exists on an open of the base,
the corresponding restriction of \(\widehat T\) is the normalization
of the transformed prime with the indicated polarization.
\end{proposition}

\begin{proof}
The map to \(W\times\mathbb P^1\) lifts to \(\widehat W\). In
fact at the generic point above \(f(C)\times\mathbb P^1\) the
lift is given by \(E\). On any affine chart the functions from
the corresponding component of the finite inverse image are
integral over the graph coordinate ring and hence regular on
the normal candidate. This gives the lift everywhere and a
birational morphism to the prime image. The proposed polarization
is ample relative to \(W\times\mathbb P^1\), hence also relative
to \(\widehat W\), by finite pullback of the ample class from
the common cut.

On the affine chart where \(\mu\) is finite the candidate is
the relative spectrum over \(G\) of
\begin{equation}\label{cmp:pencil-algebra}
  \bigoplus_{j\geq0}
     \mathcal O_G\big((j/g)\operatorname{div}z_C\big)\zeta^j .
\end{equation}
Indeed the subalgebra in degrees divisible by \(g\) is
\(\mathcal O_G[\mu]\). The other residue modules are finite
over this algebra by their divisorial description. On any
normal affine open the full algebra is the intersection of the
polynomial ring over \(k(G)\) with the Gauss valuation rings
of the primes of this open, assigning to \(\zeta\) the value
\(\operatorname{ord}(z_C)/g\). These are valuations since in
the associated graded polynomial ring the product of nonzero
initial forms is nonzero. The intersection is normal with
the claimed fraction field, proving the formula even when
\(p\mid g\). Its reduced zero axis is \(G\). Indeed each
positive-degree homogeneous element has \(g\)-th power divisible
by \(\mu\), and the degree zero quotient is \(\mathcal O_G\).
The other chart uses \(j\leq0\) and \(\mu^{-1}\).

Take a section of \(l p_X^*P\) on the preimage of the first
affine chart, with \(l\) sufficiently divisible. On the old
model the only possible extra pole is on \(S\). Multiply by
\(t^d\) for \(d\) large to obtain an old section of bidegree
\((l+d,0)\), by testing at every old prime. Its weighted
order is at least \(ad\). At that weight the possible exponents
are \((d-bj,aj)\) with \(j\geq0\). Dividing back gives a sum
\(\sum_j c_j\zeta^j\) with
\[
   \operatorname{div}_G c_j+lH_C+j(bH_C-aQ_C)
     =\operatorname{div}_G c_j+lH_C+(j/g)\operatorname{div}z_C
     \geq0
\]
for each nonzero coefficient, by Lemma~\ref{cmp:coeff}.
These are sections of \(l\widehat H\) by
\eqref{cmp:pencil-algebra}. On the other affine chart multiply
by \(u^d\) to degree \((l,d)\). The exponents at weight \(bd\)
are \((-bj,d+aj)\) with \(j\leq0\), giving precisely the
same bound for the other chart.

Conversely, a fixed section in the old comparison ideal on \(T_S\)
nonzero on the cut, multiplied by arbitrary sections in the remaining
high Cartier weight, gives actual ambient sections and hence leading
terms on \(E\). Their weight-zero coefficients in the fibre variable
are their old restrictions to \(G\). At a prescribed valuation on
the candidate choose the second factor nonvanishing at the projected
centre. The extra order is bounded independently of \(l\).
Therefore on each affine chart the infimum of the normalized orders
is the negative of the pullback coefficient of \(\widehat H\).
Theorem~\ref{cmp:comparison} applies to \(E\) there by the lowered
plt pair, with the adjoint relation trivialized on the pencil
chart. Remark~\ref{cmp:valuation} identifies the comparisons.
The maps agree on the overlap by the common function field.

On any open with a small ample modification, the same infima
on the normalization of the new prime follow by generation of
large Cartier weights on the ambient ample model. Smallness
identifies the sections, and compatible frames identify the
residues. Relative \(\operatorname{Proj}\) gives the last assertion.
\end{proof}

All the comparison statements persist upon localization of a
finite type diagram over the ground field. Section spaces of a
fixed coherent sheaf over an affine base commute with localization,
as do images, finite normalization and the divisorial inequalities
at retained primes. Thus the estimates with one ideal and fixed
weight bounds persist together. On a generic fibre obtained this
way the traces above are those of the total space restricted by
localization. They do not require a perfect function field of
the base.

\section{Regular subdivisions and the order of the flips}\label{sec:fans}
\subsection{Setup and conclusion}\label{fan:1}
Hacon and Witaszek proved the opposite-sign case for fourfolds
with standard coefficients in characteristic \(p>5\)
\cite[Theorem~4.2]{HW4}. Their higher-dimensional criterion
\cite[Theorem~1.5]{HW4} assumes relative pure \(F\)-regularity.
Here the input is the comparison of \S\ref{cmp:section}.

\begin{theorem}[The opposite and zero signs]\label{fan:theorem}
Assume the lower-dimensional program, in particular connectedness,
base point freeness and the inputs of \S\ref{cmp:section}.
Work locally over a normal affine \(W\) with a small projective
birational contraction \(f:X\to W\) of relative rank one from a
rationally factorial source. Suppose \((X,S+A+B)\) is rational dlt,
with exactly the two displayed primes of coefficient one, \(-S\) ample
and
\[
 A\sim_{\mathbb Q}-\rho S,\qquad
 K_X+S+A+B\sim_{\mathbb Q}\kappa S,\qquad
 \rho\ge0,\quad\kappa>0.
\]
If \(\rho=0\) assume also that the flip exists off the
image of \(A\). Then the flip exists near the chosen fibre.
\end{theorem}
\noindent
Use numerical descent for a negative floor contraction,
and lower-dimensional base point freeness and connectedness in
the induction. The ambient base point free theorem is not used.
Use the two old comparisons, in particular their normalized cut
\(G\), polarization \(H_C\), transverse surface comparisons and
lower comparison ideals as in \S\ref{cmp:cut},
including the degree-zero variant. We use power descent for
normalized plt floors. On the successive walls we construct the
needed upper bounds and the comparison of the polarizations directly
from the old two-prime comparisons. The lifting on these charts is
proved in \S\ref{jet:1}. A
section of a rational divisor in an integer
weight always uses the round-down, and Cartier weights may be
restricted to a divisible progression.

Work near a fibre on which the cut is relevant. Only one component
of \(C=S\cap A\) is needed after shrinking. Indeed its components
on the normalized \(S\) are disjoint by dlt adjunction and the
floor normalization input. Their union is the reduced floor there.
Its fibres over the normalization of \(f(S)\) are connected when
nonempty by anti-ample dlt connectedness in the lower dimension.
Over a point of \(f(S)\), the fibre on the normalized \(S\) is
connected. For a nontrivial fibre of \(X\to W\) every contracted
curve lies in \(S\), and one uses connectedness and power descent
for the normalization. Thus the normalization of \(f(S)\) has a
single point over the chosen point. Shrink by properness. As in
\S\ref{cmp:cut}, \(C\) maps birationally to a codimension-two
subvariety, and \(X\to W\) is an isomorphism at its generic point.
In fact if a component of the cut were exceptional on
\(S^\nu\), after the above shrinking it would be the entire
support of \(A|_{S^\nu}\). This is impossible for a nonzero
effective nef exceptional divisor by negativity.
In degree zero the latter assertion uses that \(A|_{S^\nu}\) is nef,
which suffices for the negativity argument there.

Take a regular subdivision of the first quadrant, in order
\[
 v_0=(1,0),\quad v_j=(r_j,s_j),\quad v_m=(0,1),\qquad
 \det(v_j,v_{j+1})=1,\qquad q_j=s_j+\rho r_j .                  \tag{1}
\]
Use subdivisions obtained by inserting sums of adjacent vectors.
We take \(m\ge2\). There is an ordered sequence of at most \(m\)
small steps over \(W\), indexed by \(0\le i<m\). At step \(i\)
the only floors meeting the contracted curves are the transforms
\(D_i,D_{i+1}\) associated to this adjacent pair. The degrees for a
normalization of the ray are \(-q_{i+1},q_i\), respectively. If
there is no contracted curve the step is omitted. If the required
flips exist in succession then the original flip exists.

For an interior index \(i\), near a nontrivial wall the comparison
of \(D_i\) in the weight of \(S\) is the affine part of the
normalized rational line bundle on \(G\) of \S\ref{fan:4}. The comparison
in the weight of \(D_i\) consequently has polarization
\(q_{i+1}H_C\) on its zero section. For \(i=0\) it has polarization
\(q_1H_S\) on the old target. We prove these assertions as part
of the induction, using no flip past the wall being considered.

\subsection{The resolution of the fan and its classes}\label{fan:2}

Insert a sum at each step by blowing up the ideal of two local
Cartier equations for the adjacent primes taken to the same
Cartier multiple, followed by normalization. This is a global
ideal sum of two invertible ideals. The corresponding graph before
normalization has fibres of dimension at most one by its local
embedding in a product with a projective line. Over the generic
crossing the normalized chart is the ordinary two-parameter
blowup, by saturation of the two monomial charts. The two new
crossings map finitely and birationally to the former one. Indeed
in the unnormalized graph the two sections over that crossing
are the two coordinate points in the line over each point, by
closure from the generic point. Their inverse images are finite,
and each intersection of the new rational Cartier divisors is pure
of codimension two by the principal ideal theorem. Thus all its
components dominate the former crossing, and there is just one by
the generic calculation. Likewise the only exceptional prime is
the one from the new ray. This proves the assertions at the next
insertion and preserves disjointness of nonadjacent primes.

Write \(p:X_0\to X\) for the result and \(D_j\) for the primes.
All the inserted primes are rational Cartier by the exceptional
ideal and the monomial multiplicity, so rational factoriality
persists. We have
\[
      p^*S=\sum r_jD_j=-L,\qquad p^*A=\sum s_jD_j\sim_{\mathbb Q}\rho L.
\]
The full boundary with all \(D_j\) reduced and the strict transform
of \(B\) is crepant. It is dlt, since every log canonical place
of the old dlt pair is monomial over a generic stratum, where we
have used only regular subdivisions. In particular each zero
log discrepancy has centre meeting the new simple crossings
open. The same description persists under the flips below.
In fact discrepancies do not decrease and the flips are over the
locus where \(f\) has positive-dimensional fibres, away from those
generic strata. Every Weil class up to rational linear
equivalence is a sum of a pullback of a rational Cartier class
from \(W\), a multiple of \(L\), and a combination of the
inserted primes. Push down to \(X\), subtract the multiple
of the rank-one generator and apply numerical descent for
the original contraction. Pull back to the fan and account
for the exceptional primes. These expressions persist under
small steps by the bijection of primes.

Continue to denote strict transforms by the same symbols. For
\(1\le j<m\) put
\[
 H_j=\sum_{k>j}\det(v_j,v_k)D_k,\qquad
 H'_j=\sum_{k<j}\det(v_k,v_j)D_k,\qquad
 H_j-H'_j\sim_{\mathbb Q}q_j L.                                \tag{2}
\]
Use also \(H_m=0\), \(H'_m=-L\) up to rational linear equivalence.
The two sums in (2) have disjoint supports. Initially the \(H_j\)
are nef, since a curve outside the right support has nonnegative
intersection, and on that support \(H_j\) agrees numerically with
\(q_j L\), which is nef. In fact these initial classes are
semiample. High divisible multiples of \(L\) are generated,
and the left and right effective sums in (2) are disjoint, so
one can use the canonical section on the right and the one on
the left multiplied by sections of the appropriate multiple of
\(L\). Only nefness of the individual classes is needed below.

\subsection{One wall and the induction}\label{fan:3}

At the start of stage \(i\) assume the classes
\[
         H'_j\ (1\le j\le i),\qquad H_j\ (i\le j<m,\ j\ge1)
\]
are nef, and for \(i=0\) include \(L\). Also assume the
nonadjacent disjointness, and that \(-L\) is nef on every
\(D_k\) with \(k<i\). All these statements hold initially.
Use the nef wall class
\[
                M_i=\sum_{1\le j\le i}H'_j+
                         \sum_{i<j<m}H_j .                      \tag{3}
\]
Any class in its null face of the closed cone of curves over
\(W\) has zero degree on \(D_k\) for \(k<i\) and
\(k>i+1\), by the triangular expressions in (2) with consecutive
determinants one. Solving the two remaining equations gives
\[
              D_i\cdot R=-q_{i+1} L\cdot R,\qquad
              D_{i+1}\cdot R=q_i L\cdot R .                     \tag{4}
\]
If \(i=0\), use nefness of \(L\). Otherwise \(q_i>0\) and
\(q_i L\cdot R=H_i\cdot R\ge0\). Equality forces numerical
triviality over \(W\) by the spanning assertion. Thus the class
\(M_i\) is ample or has null face a ray on which \(D_i\) is
strictly negative and \(L\) strictly positive.

We verify semiampleness in the latter case. Work with a compact
slice of the closed cone by an ample degree one condition.
Strict negativity of \(D_i\) near the null face and the positive
minimum of \(M_i\) off that neighbourhood imply that
\(M_i-\epsilon D_i\) is ample for small \(\epsilon>0\).
Likewise \(M_i+\delta L\) is ample for small \(\delta>0\).
By normalized adjunction the restricted dlt adjoint on
\(D_i^\nu\) is \(-\kappa L|_{D_i^\nu}\) up to rational
linear equivalence. Thus for large \(c\) the difference of
\(cM_i|_{D_i^\nu}\) and this adjoint is ample. Lowering the
other floor coefficients slightly preserves ampleness, so the
lower-dimensional base point free theorem applies on the
normalization. The generated sections descend after powers to
the reduced \(D_i\).

Here and at the last step we use the following elementary form
of extension in positive characteristic. If \(M\) is nef and
\(M-\epsilon D\) ample for \(D\) effective rational Cartier, and
\(M\) is semiample on the reduction of \(D\), then \(M\) is
semiample. Choose a Cartier multiple \(eD\) and a large
divisible \(d\) giving generation on the reduction in degree
\(dM\), with \(dM-eD\) ample by convexity. A fixed Frobenius
power \(P\) extends the sections to \(eD\) in degree \(PdM\)
by taking powers of arbitrary local lifts. A further power
\(Q\) extends them to \(QeD\) in degree \(QPdM\). Relative
Serre vanishing for \(Q(PdM-eD)\) extends them to the ambient
variety when \(Q\) is large. Sections of the latter ample class
multiplied by the canonical section of \(QeD\) suffice elsewhere.
This proves the assertion, and applies here to \(M_i,D_i\).

Denote the resulting contraction with connected fibres by
\(X_i\to W_i\), using the identity if \(M_i\) is ample.
A nontrivial contraction has rank one and \(L\) is relatively
ample. The contracted curves
are contained in \(D_i\). They miss \(D_{i-1}\) when present since
they have degree zero on it and \(-L\) is nef there. They miss
all nonadjacent primes by disjointness. The contraction is small.
Indeed no divisor except \(D_i\) is a candidate and \(D_i\) is not
covered. For \(i=0\) this is smallness of the old map, and for
\(i>0\) the generic fibre of \(D_i\) over the old crossing image
is a curve of \(L\)-degree zero, untouched by prior steps. These
arguments apply also when the fibre is considered after previous
flips, since over the old isomorphism locus every relatively
contracted curve has degree zero on \(L\).

All classes in (3) descend. Locally near any nontrivial contraction
fibre only \(D_i,D_{i+1}\) occur, and the two linear relations give
\[
       D_i\sim_{\mathbb Q}q_{i+1}(-L),\qquad
       D_{i+1}\sim_{\mathbb Q}q_i L.                             \tag{5}
\]
In fact every class trivial on the ray descends up to multiples.
In the expression of \S\ref{fan:2} the only terms besides a pullback and
a multiple of \(L\) are among the two indicated primes after
deleting the other supports. By (5) the residual multiple of
\(L\) must vanish. This proves descent locally on the base,
and elsewhere the map is an isomorphism. It also verifies
rational factoriality after a small ample modification
constructed by the leading algebra. There the transformed
\(D_i\) is rational Cartier by the Proj construction, so
(5) and the same expressions make every transformed Weil
divisor rational Cartier. The contracted rank on the new
side is one.
For \(i>0\) the adjacent prime meets every contracted curve by
(4). For \(i=0,\rho=0\), one works on the image of the second
prime. Outside it the subdivision is an isomorphism and the wall
is the old contraction because its wall class is trivial there, so its
contraction with connected fibres recovers the old normal base.
The flip is available there by the puncture hypothesis in \S\ref{fan:7}.
Over the original degree-zero
base equation the fibre lies entirely in the inverse image of
that equation. A contracted curve avoids all later components
and \(D_0\) is not a component of the equation, so it lies in
\(D_1\) there.

Assume this wall flip is available, or take the identity if the
wall has no contracted curves. On the new model \(X_{i+1}\),
\(-L\) is ample over \(W_i\). In particular
\[
                     J=M_i+\eta(-L)                              \tag{6}
\]
is ample over \(W\) for all sufficiently small rational \(\eta>0\),
since \(M_i\) descends to an ample rational class on \(W_i\).
No previously passed prime \(D_k\), \(k<i\), is affected, and no
prime \(D_k\), \(k>i+1\), is affected. Indeed those primes missed
the entire nontrivial fibres on the old side. Thus nonadjacent
disjointness persists. In \S\ref{fan:4}--\S\ref{fan:6} we prove
\[
                      -L|_{D_i}\text{ is nef over } W           \tag{7}
\]
on the new model. Assuming it for the moment, \(H'_{i+1}\) is nef
by (2), since on its support, contained in the already passed
primes, it is numerically \(q_{i+1}(-L)\). The other required
nef classes descend numerically since they vanish on the ray
by (3), and remain nef by pullback. For the summands in (3)
one can also use the preceding extension argument on their sum
with \(M_i\), which has the same null face. This proves the
induction once (7) is verified. At the end \(-L\) is nef.
Its semiampleness is proved in \S\ref{fan:9}.

\subsection{The compactified bundle and its signed weights}\label{fan:4}

Take old integral frames \(P\sim S\), \(Q\sim A\) avoiding the
two components and generic crossing, with \(hQ+kP=\operatorname{div}z\),
\(h>0\) and \(k/h=\rho\). The same letters \(t,u\) denote the
rational coefficients of the two canonical sections in these frames.
Such frames exist by moving off the finite list of points in the
Cartier loci, using a common large ample twist. Their rational
Cartier pullbacks on \(X_0\) are integral Weil divisors since
every exceptional prime lies over the generic crossing, where the
frames have empty support. We continue to use the same notation
for their integral strict transforms on all the small models.
In particular the divisor denoted by \(p^*P\) after a flip is
this transform. It need not be Cartier.
On \(G\) put
\[
         Q_C=(\operatorname{div}z_C-kH_C)/h,\qquad
         N_j=s_jH_C-r_jQ_C\sim_{\mathbb Q} q_j H_C .             \tag{8}
\]
On the chart where the canonical section of \(M_i\) is nonzero,
the rational frames for \(D_i,D_{i+1}\) are respectively
\(s_{i+1}P-r_{i+1}Q\) and \(-s_iP+r_iQ\). The pullback notation
for the frames is understood. Indeed (1) inverts the two pullback
relations and all the other primes are absent. At the generic
crossing the two parameters in these frames are
\[
             x=t^{s_{i+1}}u^{-r_{i+1}},\qquad
             \zeta=t^{-s_i}u^{r_i},\qquad
             t=x^{r_i}\zeta^{r_{i+1}},\quad
             u=x^{s_i}\zeta^{s_{i+1}} .                         \tag{9}
\]
This chart covers the nontrivial wall fibres by \S\ref{fan:3}. Precisely, a
Cartier multiple of \(M_i\) descends and its canonical section
descends by connected fibres. In (3) all the summands are effective,
with support the union of the other primes.

For \(0<i<m\), let \(\pi:P_i\to G\) be the normal compactification
of the two charts
\[
 \operatorname{Spec}_G\bigoplus_{j\ge0}
   \mathcal O_G(\lfloor jN_i\rfloor)\zeta^j,
 \qquad
 \operatorname{Spec}_G\bigoplus_{j\le0}
   \mathcal O_G(\lfloor jN_i\rfloor)\zeta^j,                    \tag{10}
\]
glued by allowing all integers. Write \(Z_0,Z_\infty\) for the two
sections, labelled by the missing values of the fibre coordinate
on the common torus. Both are copies of \(G\). These charts are
normal by the coefficient inequalities at the height-one points
and the polynomial condition at the generic point. More explicitly
on an affine of \(G\) these rings are intersections in
\(K(G)(\zeta)\) of the corresponding polynomial ring over
\(K(G)\) with the Gauss valuation rings for the divisorial
valuations of the base, using the coefficient of \(N_i\) as the
value of \(\zeta\). They are finite over the charts obtained by
using only powers divisible by a Cartier period \(d\) of \(N_i\),
by the finitely many residue modules. Hence \(P_i\) is finite over
the ordinary projective bundle of the two summands
\(\mathcal O_G,\mathcal O_G(dN_i)\). The divisor \(dZ_\infty\)
is the pullback of the tautological divisor, normalized with
canonical section nonzero on the first chart. In particular
\(Z_\infty\) is semiample over \(W\) and
\(Z_\infty+\eta\pi^*H_C\) is ample over \(W\) for every rational
\(\eta>0\). The map defined by \(Z_\infty\) has finite fibres on
the first chart away from \(Z_0\), since sufficiently high powers
of the positive summand give a very ample system on \(G\). Also
\[
        \operatorname{div}_{P_i}\zeta=Z_0-Z_\infty+\pi^*N_i.
                                                                    \tag{11}
\]
At vertical primes this follows by taking the \(d\)-th power on
the ordinary bundle, and at the two sections by taking orders in
the generic rational function field.

On the first chart the two signed comparison divisors in the
frames (9) are \(\pi^*N_{i+1},-\pi^*N_i\). In particular the
canonical coefficient \(\zeta\) gives exactly \(Z_0\) for the
second one. For the first divisor it is enough to verify the
formula for the weight \(P\), which gives \(\pi^*H_C\) by \S\ref{fan:5}--\S\ref{fan:6}
below, then use (8) and the principal relation. The signed
sheaves in bidegree \((a,b)\), pushed to \(G\) along the affine
chart, are
\[
      \bigoplus_{j\ge0}\mathcal O_G
       \big(\lfloor aN_{i+1}+(j-b)N_i\rfloor\big)\zeta^j .       \tag{12}
\]
Indeed on each affine the conditions at the generic fibre and
the vertical primes give exactly the displayed coefficient test,
by the same Gauss valuation calculation as for (10). One can
also clear an arbitrary Cartier multiple before taking orders.
There is no assertion here that exactness of restriction alone
makes the connecting images zero along \(Z_0\).

\subsection{The sections of a wall}\label{fan:5}

For \(0<i<m\) write a sufficiently divisible multiple of (6)
as \(n M_i+l p^*P\), \(n>0,l>0\), allowing also \(l=0\) to
compute the wall. On the first model use the effective
representatives (3) and the chosen rational frame \(P\).
The sections are the same rational functions on any model up
to the current one, and after the flip if it exists, by the
prime bijections. At the generic point of \(D_i\) both frame
divisors have coefficient zero. The leading terms on \(D_i\)
therefore give rational functions in \(K(G)(\zeta)\).
They have the form
\[
             \sum_{j=0}^{n} c_j\zeta^j,\qquad
       \operatorname{div}_G c_j+lH_C+jN_i\ge0
                         \quad\text{if } c_j\ne0.                \tag{13}
\]
In particular these are sections of \(n Z_\infty+l\pi^*H_C\).

Here is the verification. A pole on the original model, apart
from the term \(lP\), is possible only on \(S,A\). Clear the
poles there with sufficiently high powers \(t^a u^b\), giving
an old section in bidegree \((l+a,b)\). Its order for \(v_i\)
is at least \(ar_i+bs_i\). At precisely this weight the exponents
after division back are \((-s_i j,r_i j)\). Their coefficients
satisfy the inequalities for the shift
\((l+s_i j)H_C-r_i j Q_C\). This is the old weighted coefficient
argument of \S\ref{cmp:weighted} with the signs as
in (8). It uses only the old surface charts for the shifted
terms, hence is independent of which walls have flipped.
For clarity, at a prime of \(G\) invert an old denominator with
full simultaneous comparison. The two parameters are a regular
sequence there, and their joint quotient injects into its
generic restriction with the normalized coefficient bounds.
Vanishing of the terms of each smaller weighted order permits
rewriting those terms with one more parameter. This computes
the coefficients at the required order. The neighbouring
inequalities for \(v_{i-1},v_{i+1}\) then read \(-j\ge-n\),
\(j\ge0\), since the corresponding coefficients of \(M_i\)
are \(1,0\). Indeed at the old generic crossing each monomial
of the cleared expansion satisfies both inequalities by the
monomial valuation formula. This proves (13).

Conversely for \(j\) divisible by \(h\) in (8) and \(0\le j\le n\)
the restrictions of all old sections of weight \(l+q_i j\)
produce the monomial in (13) with the corresponding principal
correction. Explicitly, for \(g\) such an old section take
\[
                     g\,z^{r_i j/h} (u^{r_i}/t^{s_i})^j .        \tag{14}
\]
In fact \(N_i=q_iH_C-(r_i/h)\operatorname{div}z_C\).
In the ambient divisor inequality after the principal
correction the extra terms are \(j\det(v_i,v_k)\) on each
\(D_k\). On the left they are covered by \(nH'_i\), and on
the right they are nonnegative. This proves the assertion.
In particular a fixed nonzero old conductor section on \(G\)
can occur in each endpoint coefficient \(j=0,n\), multiplied
by arbitrary unrestricted old comparison sections on \(T_S\)
in the remaining high degree. To obtain such a section choose
one in the old comparison ideal in a fixed high divisible
weight not vanishing generically on the cut, possible since
its cosupport meets the cut in codimension at least two there.
Generation of the remaining multiples of \(H_S\) also gives
sections nonvanishing at any prescribed centre on \(G\).

For \(i=0\) use \(T_S\) in place of \(P_i\), and the divisor
\(lH_S\) in place of \(nZ_\infty+l\pi^*H_C\). An old pole in
addition to \(lP\) is possible only along \(A\). After clearing
by \(u^b\) the restriction to \(S\) can be divided back on
\(T_S\). Indeed away from the transformed old cut this is
the upper comparison. On its generic point \(v_1=(r_1,1)\)
forces divisibility by \(u^b\) in the terms with first exponent
zero, since \(M_0\) has no \(D_1\) coefficient. The cut is reduced
and has no extra components. Conversely every actual old section
of \(lP\) occurs, by pullback and effectivity of \(M_0\). This
proves the same two comparisons at that endpoint.

\subsection{Identifying the target before and after a step}\label{fan:6}

We prove (7) and the comparison description together, by induction
on \(i\). One part is especially simple. If the flip at stage \(i\)
is available, the normalization of the transformed \(D_i\) is
\(P_i\) for \(i>0\), and \(T_S\) for \(i=0\). Indeed the pullbacks
of the ample divisor (6) to a common normal graph coincide with
those of \(Z_\infty+\eta\pi^*H_C\), respectively \(\eta H_S\).
To verify equality take the infimum of the orders of restrictions
of actual sections divided by their multiples, at any divisorial
valuation of the common function field. On the transformed
normalization the infimum is minus the pullback coefficient by
ampleness and generation on the ambient model. On the proposed
model the lower bound for the infimum is (13). For the reverse
bound use (14) with \(j=0\) at centres outside infinity and \(j=n\)
at infinity. In the first case the section \(1\) of
\(n Z_\infty\) has no zero there. In the second, the coefficient
with exponent \(n\) has no zero in the opposite fibre frame
once the base twist by \(nN_i\) is included. The conductor
factor has fixed order at the valuation and the other section of
the old comparison can avoid its centre. Divide by the multiple
and let it grow. At \(i=0\) just use the endpoint calculation of
\S\ref{fan:5}. Equal pullbacks of the two ample divisors give the stated
identification over \(W\) by relative Proj. Apply this for two
different sufficiently small positive rational \(\eta\). Subtracting
shows that the restriction of \(-L\), in the frame \(P\), pulls
back to \(\pi^*H_C\), or to \(H_S\) for \(i=0\). This proves (7)
by finite surjectivity of normalization. This argument includes an
identity step.

We next verify the comparison description \textbf{before} assuming the
flip at stage \(i\). For \(i=0\) the map from \(T_S\) to \(W_0\)
is given by the restrictions of multiples of \(M_0\), which are
regular functions by \S\ref{fan:5} and include the canonical section \(1\).
The image of \(D_0\) on \(W_0\) is finite over \(f(S)\) since the
restriction of \(M_0\) to \(D_0\) is trivial, and every
positive-dimensional fibre of the induced projective map on
its image would contradict this triviality by lifting a curve.

Suppose \(i>0\). By the inductive assertion for the preceding
step its passed prime has known normalization and restriction of
\(-L\). Apply the axis calculation in \S\ref{fan:9} to this
preceding prime. It uses just its post-step identification
and the monomial relation (2), so is available before the
current flip. The restrictions of sections of multiples of \(M_i\)
define a morphism \(P_i\to W_i\) with pullback polarization
\(Z_\infty\). Indeed these sections satisfy (13) with \(l=0\).
The canonical section \(1\) generates off infinity. Along infinity
the top coefficients \(c_n\) are the restrictions of the same
sections to the right axis of the preceding normalization, in a
compatible frame. This axis is the zero section \(G\) when
\(i-1>0\), and the normalized cut \(G\) on \(T_S\) at the
initial step. To see the equality, at the common generic crossing
use the two monomial parameters for \(v_{i-1},v_i\). For the
restriction to \(D_i\) the top coefficient is the one whose
order at \(D_{i-1}\) is \(-n\) before including \(nM_i\). It
therefore restricts on the other prime to the constant term at
its right axis in the corrected frame. In divisor notation,
\(H_i\) and the summands of \(M_i-H'_i\) miss the preceding
prime except possibly the terms \(H'_{i-1}\) and earlier ones.
Those earlier summands all miss its right axis. Thus on that
axis (2) identifies \(M_i\) with \(q_i(-L)\), with the principal
correction of (8). More explicitly
\[
  H'_i=q_i P-(r_i/h)\operatorname{div}z
              -\operatorname{div}(u^{r_i}/t^{s_i})
\]
near the preceding prime, using the frames for the pullbacks
and the coefficient change by the monomial \(u^{r_i}/t^{s_i}\).
The rational function for the top coefficient in (13) is
exactly the one obtained by dividing by that monomial to power
\(n\) before restriction. It follows that the equality at the
generic point is an equality of sections of \(nN_i\) on \(G\).
The actual sections generate there by semiampleness of \(M_i\)
on \(X_i\) for high divisible \(n\). This proves the morphism
assertion. It lands in \(W_i\) by equality at the generic point,
using the full section ring of \(M_i\). The nonvanishing open of
the canonical section pulls back precisely to the first chart
of (10). Over this open the fibres off the zero section are
finite by the positivity statement after (10).

On the affine nonvanishing chart of \(M_i\) this gives a proper
birational map from the first chart of (10) to the image of
\(D_i\). Indeed the function fields agree by the generic
crossing chart (9) and smallness of the wall. The divisor
\(\pi^*H_C\) is relatively ample by (10) and the pullback of
\(M_i\). At \(i=0\) use instead the map from \(T_S\) just
constructed, which is proper and birational by the old prime
comparison and the generic isomorphism along \(S\). Write \(T\)
for the resulting normal chart and \(H\) for the polarization
\(\pi^*H_C\) or \(H_S\).

Here are the precise comparison statements on this chart.
The leading term of a section of \(lP\), for \(l\ge0\), is
a section of \(\mathcal O_T(\lfloor lH\rfloor)\). Clear powers
of the canonical section of \(M_i\), extending a section on the
chart to one of \(lP+nM_i\). This is ordinary localization of the
coherent divisorial sheaf using a Cartier multiple of \(M_i\).
Then use (13) on the first chart or the endpoint of \S\ref{fan:5}. These
upper bounds also hold after localization on the affine base.
For the reverse asymptotic bound at every valuation with centre
on \(T\), use (14) with \(j=0\), or the endpoint assertion, and
the fixed old conductor. These give the exact infimum of
orders divided by weight at that valuation, equal to minus
the pullback coefficient of \(H\). In particular wherever the
base image of the prime is regular in codimension one and the
wall is an isomorphism, restriction of a Cartier weight \(lP\)
agrees with \(\mathcal O_T(lH)\) in the common frame at those
height-one points, taking \(lH\) Cartier as well. Indeed a local
frame on the base attains the infimum there in its divisible
weights. This is the identification used for inversion of old
denominators in \S\ref{jet:3}.

For the ordinary grading by \(D_i\) take the integral frame
\(P'=s_{i+1}P-r_{i+1}Q\) from (9). In this frame the corresponding
polarization is
\[
        H'=q_{i+1}H-(r_{i+1}/h)\operatorname{div} z_T,
\]
where \(z_T=z_C\) pulled back for the interior charts, and
\(z_T=z|_{S^\nu}\) on \(T_S\) at the initial step. Indeed
\(P'=q_{i+1}P-(r_{i+1}/h)\operatorname{div}z\), and \(z\)
is a unit at the prime's generic point. A section of \(jP'\)
can be raised to a power clearing the two denominators and
multiplied by the corresponding negative power of \(z\) to
apply the upper bound in the first grading. Dividing the divisor
inequality by the power proves the upper bound for every
integer \(j\ge0\), with no extra rounding assumption. The
leading ring in this grading therefore embeds multiplicatively
in the full section ring of \(H'\). This proves all the
comparison assertions used for lifting and finite generation
without a new trace comparison at a wall. In particular every
interior wall has positive second degree even when \(\rho=0\).

\subsection{The initial wall}\label{fan:7}

Use \(v_1=(N,1)\), whose integer \(N\) we may take arbitrarily
large. For the initial wall this parameter remains unchanged by
subdivisions strictly to its right. We explain why one can solve
this step with a bound on \(N\) independent of the remaining
subdivision.

Let \(mP\) be a sufficiently divisible old weight whose full
comparison is generated by finitely many sections over \(W\).
For each such generator \(g\) use its rational coefficient in
the old frame, so it is a section of \(mH_S\). The relevant
weight on the first wall is \(mP\) and its numerical size in
units of \(D_0\) is \(m/q_1\). We only need the actual leading
sections to generate one ample Cartier multiple on the
comparison. Indeed a common multiple clearing the principal
relation gives the usual first grading, and the full comparison
is finite over this generated subsystem by ampleness. The
intermediate leading ring is then finite and lifting its
generators and adjoining the canonical element gives the flip.

When \(\rho=0\), suppose the old flip exists off a base equation
\(a\) for \(hA\), and use power descent for its reduced flipped
negative prime. These hypotheses suffice near the image of the
second prime by the puncture induction. Over \(W_a\) the old
comparison is the normalization of that flipped prime by the
comparison ideal argument. After a common power, each \(g\) is
an actual leading term there. Indeed first take a power descending
to the reduced prime in a Cartier weight on the flip, then lift
by relative Serre vanishing. Enlarge \(m\) accordingly. Clearing
base denominators gives a common \(c\) and actual old sections
\(F\) in weight \(mP\) restricting to \(a^c g\).

On the open of \(X_0\) over the wall chart of \S\ref{fan:4} all primes except
\(D_0,D_1\) from the fan are absent. The section \(F/a^c\) is
regular there in weight \(mP\) for \(N\ge hc\). The only possible
new pole is at \(D_1\). At the generic crossing the restriction
of \(g\) on the old negative prime is regular in its local frame,
since the comparison retained the generic cut. Thus in a
trivialization one can write \(F=a^c G+tF_1\) with \(G,F_1\)
regular at the crossing, by lifting the restriction of \(g\) from
\(S\). The \((N,1)\) order is at least \(hc\). This proves
regularity by divisoriality. The leading term on \(D_0\) is \(g\)
as required. This argument uses no weight-zero lifting test on the
old target.

When \(\rho>0\), take \(1+\rho N>m\). Use the last lifting
argument for finite jets in the signed weight \(lP\) on a
small contraction, with length \(j\) and \(j/l\) approaching
\(1/q_1\) from below along the principal relation, as detailed
in the wall lifting argument. Here is the transfer to which it
applies. Over an open of the wall base missing codimension at
least three, a generator \(g\) gives a section on the reduction
modulo \(D_0\) in weight \(mP\). In fact the old generic
comparison on \(f(S)\), away from a subset of ambient
codimension at least three, is the ordinary restriction in
this Cartier weight. The old removed subset still has ambient
codimension at least three on the new image of \(D_0\) by the
finiteness in \S\ref{fan:6}. Away from the old cut the subdivision is the
identity along this prime. At the generic cut we have the smooth
chart \(t=x u^N\) in (9), and the section on the reduction is
just the old one. The small contraction is an isomorphism away
from a subset of ambient codimension at least three. These
observations give the stated section by shrinking away from
such a subset, using one open for the finite list of generators.
The line of \(mP\) is Cartier on the source as an old pullback.
Raising arbitrary local lifts to a common power \(Q\) of the
characteristic now gives a section modulo order \(Q\) of the
first prime, since a difference vanishing on that prime gains
order \(Q\). The leading term is \(g^Q\), and the available
length \(Q\) exceeds \(mQ/q_1\). The finite first-cohomology
argument in \S\ref{jet:1} gives the required
actual leading terms. This argument
does not require \(q_1\) to be integral.

\subsection{Choosing the interior rays}\label{fan:8}

For any fixed bound \(B_0>0\) choose \(v_1=(N,1)\) as in \S\ref{fan:7}
with \(N+1>B_0\). Start with the regular subdivision having
rays \((j,1)\) for \(j=N,N-1,\ldots,1\) between the endpoints.
For each consecutive pair strictly after the first wall, insert
the sum if
\[
                        (r_i+s_i)q_{i+1}\le B_0 .                \tag{15}
\]
The process is finite and no insertion changes the first wall.
In fact \(q_j\ge1\) on all the rays under consideration. The
sum operation increases the product in (15) on either child by
at least one, so the binary subdivision trees have bounded depth.
Thus every interior wall can simultaneously be arranged to have
\((r_i+s_i)q_{i+1}>B_0\). This accounts also for the last wall
with \(q_m=1\). More precisely take \(B_0=2m_0\) where \(m_0\)
is the fixed old generating weight of
\S\ref{jet:2}. Then
\(\max(r_i,s_i)q_{i+1}>m_0\). Sections from the old prime
with larger order give jets of length \(\max(r_i,s_i)Q\) in
weight \(Qm_0P\) on the requisite open by \S\ref{jet:3}--\S\ref{jet:4}.
\S\ref{jet:1} therefore applies, and the comparison of \S\ref{fan:6} above gives
the needed finite generation. This is why the intervening
indices of the new prime divisors impose no divisibility
requirement on the Frobenius powers.

\subsection{Generation on the final union}\label{fan:9}

At the end put \(M=-L=\sum_{k<m}r_kD_k\). This is nef over
\(W\). The ample class (6) at the last step is represented by
an effective rational combination of exactly these primes.
Indeed \(M_{m-1}\) is a sum of left terms and \(\eta M\)
has positive coefficient on every indicated prime. Subtracting
a small rational multiple of that ample class from \(M\) leaves
an effective divisor \(D\) supported on the whole union
\(Y=\bigcup_{k<m}D_k\). Thus \(M-D\) is ample.

We check the gluing of sections on \(Y\). A passed prime and
its intersections with earlier primes remain unchanged in all
later steps, by \S\ref{fan:3}. On the normalization of \(D_i\), \(0<i<m\),
the restriction of the canonical divisor \(H'_i\) is
\(Z_\infty\). In fact at stage \(i\) the other terms of \(M_i\)
miss \(D_i\), and its canonical section restricts to the constant
polynomial \(1\) in (13). The calculation of (2) in the chosen
frames gives
\[
  H_i-H'_i=-q_i p^*P+(r_i/h)\operatorname{div}z+
                                  \operatorname{div}(u^{r_i}/t^{s_i}).
\]
The last coefficient restricts to \(\zeta\) at this prime. By
(11) and \S\ref{fan:6} the restriction of \(H_i\) is therefore \(Z_0\).
Only \(D_{i+1}\) in the right sum meets \(D_i\), with coefficient
one. Likewise only \(D_{i-1}\) in the left sum meets it. On
\(D_0^\nu=T_S\) the right intersection is the old reduced cut:
use the pullback of \(A\), with \(s_1=1\), the other terms
missing this prime, and the same canonical-section comparison.
Thus the inverse images of all successive intersections in the
passed normalizations are precisely the stated axes, or the old
reduced cut at the start. In particular every such intersection
is irreducible with the retained generic crossing, by surjectivity
of normalization and the common irreducible \(G\).

Use a single sufficiently divisible multiple of \(M\) and the
frame \(P\). Choose finitely many sections generating the
corresponding multiple of \(H_S\) on \(T_S\). On every other
normalized prime use their restrictions to \(G\) pulled back by
\(\pi\). They generate by (7) with the line identifications of
\S\ref{fan:6}. The sections agree on the generic points of the overlaps in
the common frame, by the original monomial charts, and hence on
the reduced intersections after descending powers to each prime.
Here we use normalized floor power descent also on the passed
primes. A further fixed power makes the restrictions agree on
the scheme-theoretic intersections, by killing their nilradicals.
There are no triple intersections of these primes. The ordinary
exact sequence for a union of two closed subschemes thus glues
the sections on the reduction of \(Y\). They generate there.
Apply the extension argument of \S\ref{fan:3} to \(M,D\). This proves
semiampleness over \(W\) without ambient base point freeness.
In every sufficiently divisible positive degree the sections
are those of the original multiple of \(S\), by pullback to
\(X_0\) and invariance under small steps. Finite generation in
this Veronese gives the original flip.

\section{Lifting a fixed generating system}\label{sec:jets}
\subsection{A change of weight in the last lifting argument}\label{jet:1}

Use the relative setting of \S\ref{fan:1}, over an
algebraically closed field of characteristic \(p>0\) or on a
localization of a finite type spread there. Work on an affine
chart of a wall. Denote its normal base by \(V\), the image
of the negative prime by \(D\), and an integral Weil divisor by
\(P\). We use the same notation for strict transforms under small
maps. Suppose
\[
                   P\sim_{\mathbb Q} D/c,\qquad c>0 .
\]
Choose \(d,e>0\) with \(dP\sim eD\), so \(e/d=1/c\).
Write \(V^o\) for an open with complement of codimension at
least three. The following observation is useful even if a desired
initial weight is indivisible on the new model.

\begin{lemma}\label{jet:lift} Suppose for some integers \(m,L>0\), \(L\ge m/c\),
there is a section on \(V^o\) of
\[
     \mathcal O(mP)/\mathcal O(mP-LD).                         \tag{1}
\]
For every sufficiently large power \(Q\) of \(p\) its leading
term to power \(Q\) is the leading term of a section of
\(\mathcal O_V(QmP)\). Leading terms are taken at the generic
point of \(D\) in compatible rational frames.

\end{lemma}
\begin{proof}
Local representatives give a section in weight \(QmP\)
modulo order \(QL\) by taking powers. This is the Frobenius
identity and the valuation inequalities for divisorial sheaves.
Write \(Qm=dn+r\) with \(0\le r<d\) and truncate to order
\(j=en\le QL\). The obstruction belongs, after using the
principal relation, to
\[
  H^1(V^o,\mathcal O(rP)),
\]
and maps to zero under inclusion into the corresponding group
for \(rP+jD\). Each of the finitely many starting groups is
finite over the affine base ring. Indeed it is degree-two local
cohomology of a reflexive module supported on the deleted set.
One may enlarge that set by saturating under a finite Noether
normalization. Restriction on \(H^1\) to the smaller open is injective,
since the additional support has depth at least two for the reflexive
sheaf. On the saturated open take the finite direct image. The finite direct image of the reflexive module
is reflexive and has a presentation as the kernel of a map
between finite free modules, by dualizing a presentation.
Depth at least three of the free modules along the deleted set
identifies this local cohomology with the sections of the
cokernel supported there. For localizations use the same proof
on a spread, taking closures of the deleted loci with their
codimensions unchanged.

The ascending kernels of the maps to the groups for \(rP+hD\)
therefore stabilize. For \(j\) large the obstruction maps to zero
already at \(j-1\). By naturality for
\(\mathcal O(QmP-jD)\subset\mathcal O(QmP-D)\), the section
modulo order one lifts on \(V^o\), and then on \(V\) by
reflexivity. This proves the lemma. The initial sheaf is allowed to vary in a finite list. In particular no divisibility
of a power of \(p\) by the index of a new divisor is needed.

\end{proof}

\subsection{A uniform source of sections}\label{jet:2}

Use the original two-prime comparisons before any subdivision.
They have the same normalized cut \(G\), with the same rational
polarization \(H_C\) in the frame \(P\sim S\).
Use the comparison ideals meeting the respective cuts in
codimension at least two there, as in
\S\ref{cmp:cut}. In the two-negative
case we are in the retained case of \S\ref{cmp:pencil}.

Choose once and for all a sufficiently divisible integer \(m>0\)
such that each of \(mH_S,mH_A,mH_C\) is Cartier and the two
first line bundles are relatively generated. Take finite
generating sets over the original affine base. Restriction to
\(G\) gives two finite generating sets for \(mH_C\). We can
use a different set on each wall. We do not need the two sets
to agree or restriction on global sections to be surjective.
The integer \(m\) is fixed before choosing the fan.

Here is the only local property of the original sections that
is needed. For \(B=S\) or \(A\), write \(g\) for such a section
on \(T_B\). On opens covering the generic and all height-one
points of \(G\) there are old sections \(b\) in high divisible
positive weights \(d_b P\), nonzero in the corresponding fibres
on \(G\), so that
\[
                       g=(F/b^h)|_{T_B}                         \tag{2}
\]
as a rational section, for an actual old section \(F\) of
\((m+hd_b)P\). In fact choose the restrictions of the
denominators in the lower comparison ideal on \(T_B\) by ample
generation, and lift by the lower comparison. Multiply \(g\)
by a high power of the resulting section to apply the same
comparison. Any prescribed extra divisibility of \(d_b\) can
be achieved by replacing \(b\) by a power. All these statements
use only weights in the first grading, also for \(B=A\).

\subsection{The open for the divisorial quotient}\label{jet:3}

Let \(0<i<m_{\rm fan}\) be an interior wall, with adjacent
vectors \((r,s),(r',s')\) and determinant one. Here
\(m_{\rm fan}\) denotes the last ray index, distinct from the
weight \(m\). The assumptions on this chart used below are as
follows.

\par\noindent\textcolor{accent}{\textbullet}\enspace The chart contains all nontrivial wall fibres. Its negative
  prime is \(D_i\), denoted by \(D\) on \(V\). The ordinary
  comparison is the first chart of formula (10) in \S\ref{fan:4},
  denoted by \(T\), with map \(\pi:T\to G\). In the weight of
  \(P\) its polarization is \(\pi^*H_C\). For \(D\) it is
  \(\pi^*N_{i+1}\) in the indicated frame. We have
  \(D\sim_{\mathbb Q}cP\), where \(c=q_{i+1}>0\).
\par\noindent\textcolor{accent}{\textbullet}\enspace The chart comes from the original subdivision by the already
  completed small steps. An effective old rational Cartier
  divisor pulls back effectively and its transform is effective
  on the chart. In particular actual old sections in positive
  first weights are regular in the corresponding divisorial
  sheaves there. Their rational leading terms along \(D\) in
  these frames are the original restrictions to the generic
  crossing, pulled to \(K(G)(\zeta)\). This follows at the
  generic point by the monomial valuation with strictly positive
  weights \((r,s)\). A section vanishing at the generic crossing
  gives leading term zero.

Here is a verification that the denominators in (2) are units
in the required sense. The map \(T\to D\) is proper birational.
On the wall base we can delete a set of codimension at least
three so that the contraction is an isomorphism there and
\(T\to D\) is an isomorphism there too. Indeed a small proper
birational contraction to a normal base is an isomorphism over
points of codimension at most two, by the fibre dimension bound.
The reduced prime is regular in codimension one by the plt
surface input on the source. A proper birational map is an
isomorphism over these regular codimension-one points of the
prime by the same dimension bound and normality there. We may
also remove the images of the inverse images under \(\pi\) of
the old bad sets in \(G\) of codimension at least two. They
have codimension at least two on \(T\), by finiteness over the
ordinary line bundle, and their images are closed in \(D\).
Use the resulting open as \(V^o\) in \S\ref{jet:1}.

Make the denominator weights sufficiently divisible for the
wall. In these weights the line of \(d_bP\) is Cartier on the
small source and on \(V^o\). On the indicated open of \(D\)
its restriction is the line of \(d_b\pi^*H_C\), compatibly
with the rational frames. For precision, this follows also
directly from the ordinary comparison. At any height-one point
of \(D\) retained above, sections of the ambient Cartier line
on a neighbourhood generate its restriction. They are actual
sections after localization of the affine base. The upper
comparison gives one inequality of orders with the comparison
line. For the other use the reverse infimum in
\S\ref{fan:6}. The fixed old comparison ideal
section times generated sections of arbitrarily high weight
gives actual sections on the wall, and the fixed order divided
by weight tends to zero. This uses only the old comparison
ideal. The two lines agree by divisoriality. Therefore \(b\)
has nonvanishing restriction exactly over the nonvanishing
open of its cut coefficient. Its inverse is available on an
ambient neighbourhood there. The opens obtained from (2)
cover \(D\cap V^o\).

\subsection{Transfer and the numerical inequality}\label{jet:4}

If \(r\ge s\), use the generators on \(T_S\) and put \(L=r\).
Otherwise use those on \(T_A\) and put \(L=s\). For each
generator \(g\) take the local expressions \(F/b^h\) from (2).
They are sections of \(\mathcal O(mP)\) on the respective
ambient opens of \S\ref{jet:3}. On overlaps the difference vanishes on
the chosen old prime at its generic point. After multiplying
by the old denominators the numerator is regular at the
old generic crossing, in a common trivialization, and divisible
there by \(t\) for \(S\) or \(u\) for \(A\). Both denominators
have order zero for \((r,s)\). Thus the difference has order
at least \(L\) along \(D\). It already satisfies all other
divisor inequalities on the overlap. This is exactly membership
in \(\mathcal O(mP-LD)\). The quotient vanishes away from
\(D\), so we have a global section of (1) on \(V^o\) with
leading term \(\pi^*(g|_G)\).

Suppose
\[
                         (r+s)c>2m .                            \tag{3}
\]
Then \(L>m/c\). By \S\ref{jet:1}, for a common sufficiently large power
\(Q\), the powers of the generating set on the cut give actual
leading terms in weight \(QmP\). Take a further ordinary power
to pass to the grading by \(D\). In detail if
\(hQ_{\rm old}+kP=\operatorname{div} z\) in the old frames,
then \(N_{i+1}=cH_C-(r'/h)\operatorname{div}z_C\).
Choose a common integer \(a\) such that \(j=aQm/c\) is integral,
\(h\mid jr'\), and all the relevant weights are Cartier.
For an actual coefficient \(F_Q\) in weight \(QmP\), the new
coefficient in frame \(j(s'P-r'Q_{\rm old})\) is
\[
                        F_Q^a z^{jr'/h}.
\]
Its divisor plus the frame divisor is unchanged by the
correction. On the comparison the same identity holds with
\(z_C\). The resulting leading terms generate the ample
Cartier weight \(j\) everywhere on \(T\).

The full nonnegative comparison ring is finite over the
subalgebra generated by this subsystem over the affine wall base.
Indeed the morphism defined by the subsystem is proper and has
finite fibres by ampleness of its pullback of \(\mathcal O(1)\).
Use its finite pushforward in each of the finitely many weight
residues and the ample section module theorem. The actual
leading algebra is intermediate, hence finite as well. Lifting
homogeneous generators and adjoining the canonical element of
\(D\) generates the nonnegative wall algebra by induction on
weight, using the kernel given by the preceding weight.
Relative Proj gives the flip. This use of finite generation
is local on the wall base, whose remaining part already carries
the isomorphism. The same generation argument applies to the
first wall.

\subsection{Opposite and zero signs}\label{jet:5}

Choose \(B_0=2m\) in \S\ref{fan:8}. In the
opposite-sign case choose \(N\) with both \(N+1>2m\) and
\(q_1=1+\rho N>m\), so the length-one construction there applies by \S\ref{jet:1}.
In the zero case work along the base equation of the second
prime, assuming a flip on its complement as in \S\ref{fan:7}.
The choice of first ray in that proof is independent of the
remaining subdivision. For each interior ray (3) now holds.
Apply \S\ref{jet:2}--\S\ref{jet:4} in the order of the walls. By the geometric
induction of \S\ref{fan:3} this gives the original flip. In particular
there is no residue-field hypothesis, no choice of lifts on a
positive-dimensional defect, and no new signed cohomology test
in this construction.

\section{Two negative components and the pencil}\label{sec:pen}
\begin{proposition}\label{pen:thm}
Under the lower-dimensional hypotheses of Theorem~\ref{fan:theorem}
suppose that both floor components have negative degree. If the
flip fails, the crossing is retained and the small contraction of the
normalized pencil fails over its open torus.
\end{proposition}
\subsection{The reduction and the chart}\label{pen:1}

Keep the hypotheses on the original pair, small rank-one map,
monomial graph and comparisons of
\S\ref{cmp:pencil}. We use the lower program,
adjunction, numerical descent and power descent as in
\S\ref{fan:1}--\S\ref{fan:3}. In particular all the old shifted
surface comparisons used for the coefficient inequalities are
retained. Suppose both primes have negative degree. If the
selected stratum is contracted to smaller dimension the last
argument in \S\ref{cmp:cut} already gives the
flip. Otherwise the normalized pencil is small over its base,
and the old map is an isomorphism over the generic image of
the stratum. Write
\[
     mS\sim kA,\quad g=\gcd(m,k),\quad (a,b)=(k/g,m/g),
     \quad \sigma=b/a.
\]
Use the old frames \(P,Q\) with
\(mP-kQ=\operatorname{div}z\), and the coefficients \(t,u\)
of the old canonical sections. Suppose the small pencil flip
exists on the torus. We prove it also over both endpoints.
This implication suffices for the replacement argument. No
existence on the torus will be presumed when applying the
implication to a failure.

Take the affine pencil chart with
\[
                   \mu=z^{-1}u^k/t^m
\]
finite. Its normalized base \(V\) is affine, being finite over
the corresponding closed graph in \(W\times\mathbb A^1\) for
the original affine \(W\). Denote by \(Y\to V\) the small
pencil map on this chart. It has prime \(E\) for \((a,b)\) and
the strict transform of \(A\). The strict transform of \(S\)
is absent. The comparison for \(E\) in the first weight \(P\)
is, by \S\ref{cmp:pencil},
\[
 T_0=\operatorname{Nor}_{K(G)(\zeta)}
               (G\times\mathbb A^1),\quad
 \zeta=u^a/t^b,\quad \mu=z_C^{-1}\zeta^g,
 \qquad H_0=\pi^*H_C.                                        \tag{1}
\]
Here \(G\) is the old normalized cut, \(\pi\) is projection,
and normalization is in the displayed extension of function
fields. The weight is relatively ample over \(V\).
The reduced axis over zero is \(G\), since the cover is finite
and the unique prime over zero has residue field \(K(G)\).
Explicitly (1) is the nonnegative chart of (10) in \S\ref{fan:4} with
\(N_0=bH_C-aQ_C=(1/g)\operatorname{div}z_C\),
where \(Q_C=\sigma H_C-(1/k)\operatorname{div}z_C\).
Indeed its normal coefficient algebra is finite over the
subalgebra with generator \(z_C^{-1}\zeta^g\). This description
includes inseparable indices.

\subsection{Regular walls on this side}\label{pen:2}

Subdivide the sector from \(v_0=(a,b)\) to \(v_h=(0,1)\)
regularly in the \textbf{original lattice}. To realize the
subdivision, first insert the pencil ray in a regular fan of
the entire first quadrant by consecutive sums of neighbours.
Such a fan is obtained by the Euclidean algorithm. In a
regular cone a primitive positive combination with coefficients
\(c,d\) belongs after the insertion to the cone with new
coefficients \((c-d,d)\) or \((c,d-c)\) in the appropriate
order, or is the inserted ray. Subsequent refinements on
either side are allowed. The normalized two-generator
blowups of \S\ref{fan:2} realize the construction. The resulting
variety maps to the normalized pencil graph. In fact the
positive and negative divisors of \(\mu\) are disjoint, by
nonadjacent disjointness and the zero coefficient on \(v_0\).
So one of \(\mu,\mu^{-1}\) is regular at each point by
normality, and the graph map factors through normalization.
Restrict to the chart of \S\ref{pen:1}. Only the rays of the indicated
sector remain. The map to \(Y\) is projective birational.

Put \(v_j=(r_j,s_j)\), \(q_j=s_j-\sigma r_j\),
\(L=-p^*S\), using \(p\) for the map to the original source.
Then \(q_0=0\), \(q_j\ge1/a\) for \(j>0\), and \(q_h=1\).
Writing \(D_j\) for the corresponding primes, we have
\[
      -L=\sum_{j=0}^h r_j D_j,\qquad
      p^*A=\sum_{j=0}^h s_jD_j\sim_{\mathbb Q}-\sigma L,
      \qquad \operatorname{div}\mu=k\sum_j q_jD_j .             \tag{2}
\]
The full crepant boundary on this regular model is dlt by
the original simple crossings calculation. This assertion
is only made after the regular subdivision. The numerical
span over \(V\) is given by \(L\) and the \(D_j\).
Indeed any prime on this open extends to the full fan model.
The divisors there are generated up to rational multiples by
old pullbacks and the inserted primes. For old pullbacks use
rank one and numerical descent, since curves over \(V\) are
also contracted over \(W\). More precisely this gives generation
up to rational linear equivalence modulo rational Cartier
pullbacks, as in \S\ref{fan:2}. Restrict the resulting expression
from the full fan, observing that pullbacks from \(W\) factor
through \(V\). Thus the local descent and rational factoriality
argument following (5) in \S\ref{fan:3} applies here too.

Use exactly the left and right sums \(H'_j,H_j\) and wall
classes \(M_i\) of (2)--(3) in \S\ref{fan:2}--\S\ref{fan:3}, with endpoints \(0,h\).
The relation \(H_j-H'_j\sim_{\mathbb Q}q_j L\) follows from
(2). The triangular equations in \S\ref{fan:3} use only consecutive
determinants one. Solving with (2) gives precisely
\[
          D_i\cdot R=-q_{i+1}L\cdot R,\qquad
          D_{i+1}\cdot R=q_i L\cdot R .
\]
The full adjoint is still \(-\kappa L\) up to rational linear
equivalence. Thus the nefness, ample perturbation, lower
base point free theorem on the normalized negative prime,
extension and descent proof there applies over \(V\).
The first contracted ray is small since \(D_0\) maps
birationally to the prime image of \(E\) on \(V\). On the
other inserted primes the generic curves over the old
crossing image have \(L\)-degree zero, as in \S\ref{fan:3}.
All flips are disjoint from the original generic crossing
charts in the sense that they are isomorphisms over the old
isomorphism locus. There \(L\) is pulled back from \(W\).
This also preserves the generic monomial frames.

For every interior index \(i>0\), the charts and post-step
normalizations of \S\ref{fan:4}--\S\ref{fan:6} are unchanged, with
\(N_i=s_i H_C-r_iQ_C\sim_{\mathbb Q}q_iH_C\). Here are
details of the two changes of base in that computation.
The compactification of (10) in \S\ref{fan:4} maps to \(V\) over
\(\mu=0\), via the constant generic pencil value and the
image of the old stratum. The lift to the finite normalized
base follows by integral closure on the normal compactification,
using its generic map from \(D_i\). Ampleness of
\(Z_\infty+\eta\pi^*H_C\) over \(W\) there implies ampleness
over \(V\). Conversely a section on the restricted fan model
of \(nM_i+lP\) can have additional poles on the original
source only on \(S\) or \(A\), besides the prescribed frame.
Indeed the only original prime excluded by the affine chart is
\(S\), and all other non-axis primes have zero coefficient in
\(M_i\). Clear these poles with the old two parameters. The
order bound along \(D_i\) and its two neighbours gives
\(0\le j\le n\) for the exponents of \(\zeta_i=u^{r_i}/t^{s_i}\),
with coefficient inequalities for \(lH_C+jN_i\), by the old
surface comparison as in (13) in \S\ref{fan:5}. The converse monomials
of (14) in \S\ref{fan:5} use the principal correction
\(z^{-r_i j/k}\) when \(k\mid j\). All required inequalities
are on retained rays, so the construction applies unchanged.
At the left neighbour of the first such wall one uses the
axis of (1) instead of the old cut on \(T_S\). The equality
of the top coefficient with the restriction to this axis is
again checked at the regular generic crossing with determinant
one. The line identification there is checked next.

\subsection{The first comparison on the regular chart}\label{pen:3}

The sum \(M_0\) misses \(D_0\) entirely. Its restriction
to this prime has the nonvanishing canonical section. The
image of \(D_0\) under the wall map is finite over its
image on \(V\), by the curve argument of \S\ref{fan:6}.
We claim that the normalized comparison in the frame \(P\)
is still (1), and after the first flip or an identity step
the normalization of the passed prime is (1) with that
restriction of \(-L\).

For the upper bound let a section of \(nM_0+lP\) be given
in sufficiently divisible degrees. Clear the possible old
poles as in \S\ref{pen:2} and take its leading term at \((a,b)\). The
adjacent inequality for \(v_1\) gives exponents \(j\ge0\).
There is no left inequality. The coefficient of \(\zeta^j\)
satisfies the divisor inequality for \(lH_C+jN_0\) by the
same calculation at the old primes of \(G\). These are exactly
sections of \(lH_0\) on (1). For \(l=0\) this gives the map
of (1) to the affine wall chart by the nonvanishing canonical
section of \(M_0\), as in \S\ref{fan:6}. It is proper by properness
over \(V\) and agrees at the generic point. Conversely a
fixed old comparison ideal section nonzero generically on
\(G\), multiplied by arbitrary high Cartier sections on
\(T_S\), supplies the constant coefficients in these systems.
They have the required asymptotic orders at every divisorial
valuation over (1), since the second factor can avoid the
projected centre in \(G\). For the affine chart, clear any
denominator by the canonical section of \(M_0\). This proves
the upper and reverse order comparisons there. After the
flip use the same calculation for
\(M_0+\eta(-L)\), ample over \(V\) for small positive
rational \(\eta\). The equality of pullbacks and relative
Proj argument of \S\ref{fan:6} gives the claim.

The right intersection on this normalization is the reduced
axis of (1). Indeed \(D_1\) is the only neighbour meeting
\(D_0\), and its coefficient in \(\operatorname{div}\mu\)
is \(k/a=g\). On (1) the order of \(\mu\) at its axis is
also \(g\), with no other prime there over zero. The restriction
of the line in the frame \(P\) to that axis is \(H_C\).
This proves the initial assertion needed in \S\ref{pen:2}.

\subsection{Clearing a torus denominator}\label{pen:4}

Choose finite sections generating one high Cartier multiple
\(lH_C\) on \(G\) and pull them back to (1). By hypothesis
the flip over \(\mu\ne0\) exists. There (1) is the normalization
of its reduced prime, by \S\ref{cmp:pencil} and the leading ring
argument of \S\ref{fan:6}. By power descent for the plt
floor and Serre vanishing, after common powers these sections
are actual leading terms over that open. In detail choose
\(l\) divisible first for the old pullback on \(Y\), the
comparison and the flipped line on the torus. Descend powers
from the normalization and then raise to a high power to lift
from the reduced prime by Serre. Multiplying by \(\mu^B\)
for one fixed \(B\) clears denominators on the affine chart
of \S\ref{pen:1}. Thus there are actual sections \(F\) of \(lP\) on
\(Y\) with leading terms \(\mu^B f\), where \(f\) runs over
the resulting pulled-back generators. These choices precede
the regular fan refinements.

Choose a regular first neighbour \(v_1^*\), and then
\(v_1=v_1^*+Nv_0\) by \(N\) additional insertions. At the
generic crossing on the initial regular chart for
\(v_0,v_1^*\), lift the coefficient of \(f\) on \(D_0\) to
a regular local coefficient \(F_0\). This is possible in the
old Cartier frame, since \(f\) comes from \(G\) and is regular
at the generic axis. The difference
\(F-\mu^B F_0\) is regular there and vanishes along \(D_0\).
Its order at \(v_1\) is therefore at least \(N\) by the
regular crossing parameters with new weights \((N,1)\).
The order of \(\mu\) is \(g\). Thus for \(N\ge\max(1,g B)\) the
section \(F/\mu^B\) is regular in weight \(lP\) on the
first wall chart. In fact it has no new pole along \(D_1\),
all later divisors are absent there, and \(\mu\) has no other
zero divisor there. Its leading term is \(f\). These sections
generate the required comparison line everywhere on (1).
The principal change of grading and finite generation argument
of \S\ref{jet:4} gives the first flip.

\subsection{Remaining walls and return}\label{pen:5}

Keep the first wall fixed and subdivide all later ones as
in \S\ref{fan:8} with bound \(2m_0\), where \(m_0\) is the fixed
source weight of \S\ref{jet:2} on the two original targets.
The product increases by at least \(1/a\) on either child,
since \(q_i,q_{i+1}\ge1/a\) there. Thus this takes finitely
many insertions. The interior argument of \S\ref{jet:1}--\S\ref{jet:4}
now applies over \(V\), using the two original comparisons
and the verification in \S\ref{pen:2}--\S\ref{pen:3}. In particular \(c=q_{i+1}\)
is positive at every application. At the last wall
\(-L=\sum_{i<h}r_iD_i\) and the last ample perturbation have
the same support in the effective frames. Apply \S\ref{fan:9}
using generating sections of \(H_C\) in a common divisible
degree pulled back to (1) and to every other passed
normalization. They agree at the generic axes in the common
frame. This proves semiampleness of \(-L\) over \(V\).
By pullback from \(Y\) and invariance under small steps we get
finite generation of the corresponding Veronese on \(Y\),
hence the pencil flip on this chart.

Interchange \(S,A\) for the other chart. Both flips agree on
the torus by uniqueness of the small ample model. The return
of \S\ref{pen:6} gives the original flip.
Consequently if the original two-negative step fails, its
normalized pencil must have a failure on the torus. This is
precisely the implication used in
the graph programs below.

\subsection{Returning from the pencil}\label{pen:6}

If the pencil flip exists everywhere and the normalization of
its flipped plt floor is a universal homeomorphism, then the
original flip exists. Write \(X^+_{\rm pen}\) for the flipped
pencil model and \(L\) for the transform of \(p^*(mS)\).
After passing to sufficiently divisible multiples all divisors
used for line bundles are Cartier. The normalization of the
flipped floor is the compactified pencil comparison of \S\ref{cmp:pencil} by the order calculation in \S\ref{pen:3} on the two charts. In particular
\(L\) restricts there to the pullback of \(mH_C\), hence
is semiample there over \(W\). Powers of sections descend
to the reduced floor \(E^+\) by the finite universal
homeomorphism. On the other hand
\[
        L\sim \phi^*\mathcal O_{\mathbb P^1}(1)+maE^+ ,
\]
where \(\phi\) is the pencil morphism. This provides sections
away from \(E^+\). In particular \(L\) is nef over
\(W\), by testing curves inside and outside the floor.
It is ample over \(\widehat W\), and the pullback of
\(\mathcal O(1)\) from the pencil to \(\widehat W\) is ample over
\(W\) by finiteness over the image in \(W\times\mathbb P^1\).
Thus \(L-\epsilon E^+\) is ample over \(W\) first for rational
\(\epsilon\) just below \(ma\), by the displayed identity and
relative ampleness, then for all \(0<\epsilon<ma\) by convexity.

For completeness choose a Cartier multiple \(eE^+\) first
and then take \(d\) arbitrarily large and sufficiently divisible,
so that \(dL-eE^+\) is ample and \(dL\) is generated on the reduced
floor. For a fixed power \(Q\) annihilating the nilpotent
ideal on \(eE^+\), increase \(d\) further so
\(QdL-eE^+\) is ample by the preceding ampleness assertion.
The powered sections on \(eE^+\) now give sections on
\(qeE^+\) of \(qQdL\) for every further Frobenius power \(q\).
They extend to the whole model for \(q\gg0\) by Serre
vanishing for \(q(QdL-eE^+)\). Together with the sections
away from the floor this proves semiampleness. By smallness
of the pencil flip and the projection formula for \(p\),
the section algebra of a Cartier Veronese of \(L\) over \(W\)
is the corresponding original section algebra. Its finite
generation gives the desired flip.

\groupheading{From a small contraction to a sequence of valuations}

\section{Contractions before the ambient cone theorem}
\label{sec:preparation}
In this section work on a \(\Q\)-factorial dlt \(n\)-fold
\(X/U\), with \(D=K_X+B\). The following facts about cones
hold for arbitrary projective morphisms, without singularity
conditions. Write \(\mathcal C=\cc X\).

\subsection{Images of closed cones}\label{sec:convex}
For an integral \(U\)-projective variety \(V\), we take the closed cone
of vertical curves in \(N_1(V/U)_{\R}\). If \(H\) is relatively ample
Cartier, \(H=1\) cuts out a compact base of this cone when it is nonzero.
Indeed a finite Cartier basis has intersections bounded in absolute value
by multiples of \(H\), by openness of ampleness. We use finite-dimensional
convexity on these bases throughout.

Fix an extremal ray \(R\) of \(\cc X\). For a closed integral subvariety
\(Z\subset X\), write
\[
   Z\in\mathcal Z_R
   \quad\Longleftrightarrow\quad
   (\iota_Z)_*\cc Z\ \cap\ (R\setminus\{0\})\ne\varnothing .
\]
Here \(\iota_Z\) denotes inclusion. This condition passes from \(Z\) to
every larger integral subvariety. It makes sense before a single curve
spanning \(R\) has been found.

\begin{lemma}[Negative support]\label{conv:neg}
If an effective rational Cartier divisor \(P\) is negative on \(R\),
at least one component of \(\Supp P\) belongs to \(\mathcal Z_R\).
The same holds for an effective real Cartier divisor.

\end{lemma}
\begin{proof}
In the compact base, take the union of the closed set where \(P\ge0\)
and the images of the compact bases of the components of \(\Supp P\),
cut out by the pullback of \(H\). This union is compact. Its convex hull
contains the normalized class of every vertical curve, since a curve
outside the support has nonnegative degree. Hence the hull is the whole
base. The extreme point of \(R\) lies in the union and the sign excludes
the first set. For real coefficients, write \(P\) as a positive combination
of effective rational Cartier divisors on the same support. To do so,
express \(P\) in a finite span of integral Cartier divisors, impose
vanishing off its support and use rational approximation in the resulting
rational vector space, retaining strict positivity on the support.
\end{proof}

\begin{lemma}[Lifting a ray]\label{conv:lift}
Suppose \(g:V\to X\) is projective and its integral image belongs to
\(\mathcal Z_R\). There is an extremal ray \(R_V\) of \(\cc V\) with
\(g_*R_V=R\).

\end{lemma}
\begin{proof}
For a projective surjection \(V\to Z\), the pushforward maps \(\cc V\)
onto \(\cc Z\) as in Waldron~\cite[Lemma~2.5]{Wal4}. One can see closedness of the image
as follows. Fix absolutely very ample classes \(H_V,H_Z\).
Over each integral closed subset \(T\subset Z\), choose a projective
multisection \(W\) generically finite over \(T\). For some \(m\) the
class \(mg^*H_Z-H_V\) on \(W\) has an effective representative, by
twisting the nonzero direct image of \(\mathcal O_W(-H_V)\).
Off a proper closed subset of \(T\), curves meeting this open lift to
curves with \(H_V\)-degree bounded by \(m\) times the degree of the
pushforward. Noetherian induction gives a uniform bound. Thus effective
real cycles with bounded degree have lifts of bounded degree, and limits
lift by compactness. Now \(g_*^{-1}(R)\cap\cc V\) is a face.
Maximize \(g^*H\) on its compact base. The maximum is positive and is
attained at an extreme point of this face, hence at an extreme point
of the whole slice, as in the birational case of Waldron~\cite[Lemma~3.1]{Wal4}.
\end{proof}

\subsection{Steps with a negative component}\label{pre:descent}
Suppose a \(D\)-negative extremal ray \(R\) has \(S\cdot R<0\)
for some prime floor \(S\). By the two preceding facts, \(R\)
lifts to an extremal ray on \(S^\nu\). Normalized adjunction and
the lower cone theorem give a rational curve on that normalization
whose image generates \(R\), with length at most \(2(n-1)\).
Indeed one divides the length by the positive degree of the map
of curves. There are only finitely many such rays in
\(D+H<0\) for any fixed relatively ample \(H\), by the
ample degree bound and the integral lattice of curve classes.
This argument gives isolation among all extremal rays. In an open
neighbourhood of the normalized generator the two strict signs
persist. Shrink it so \(D+\epsilon H<0\) there, then apply the
same finite bound with the fixed negative component.
The same argument applies to \(D\)-trivial rays negative on \(S\)
if the boundary has a positive ample fractional summand. Remove
a small ample part to make the first sign strict.

The compact convex hull of the closure of all other extreme
points misses this isolated point. Separate strictly and adjust
by the slicing class to obtain a supporting functional zero on
the ray and uniformly positive on the other extreme points.
Approximate by a rational class within \(R^\perp\), and scale up
to obtain a nef rational Cartier support \(L\) with \(L-D\) ample.
This works also in the one-ray case with \(L=0\).
For small \(\epsilon>0\), \(L-\epsilon S\) is ample by the
same slice test. On \(S^\nu\) use adjunction, lowering the
remaining floor slightly. Lower base point freeness gives
semiampleness of \(L|_{S^\nu}\) since the adjoint difference
remains ample. For this use on a possibly nonfactorial source
one may pull a nef divisor back to a small klt factorialization,
replace the nef and big margin by an ample margin using a small
effective Kodaira perturbation, then descend generation by the
Stein property. Power descent and the thickening argument of
\S\ref{fan:3} give semiampleness of \(L\). Its Stein contraction
is birational since all contracted curves lie in \(S\).

If a rational Cartier divisor \(P\) has degree zero on the
ray, the same argument applies to \(L+\epsilon P\) for small
rational \(\epsilon\) of either sign. These contractions coincide
by their common contracted curves and the Stein property.
Indeed each map is constant on the other's fibres, and the
image graph is finite birational over both normal targets.
Subtract to obtain rational linear descent of \(P\).
This proves rank one. The proof applies as well to an already
given contraction of relative rank one with this sign by working
over its own target and taking \(L=0\). In the divisorial case
\(S\) is the sole exceptional divisor, and the target is rationally
factorial by adding a multiple of \(S\) to any strict transform to
achieve degree zero. In the small case an ample modification for
the floor, if available, is the flip. Indeed all rational Cartier
divisors are proportional to \(S\) modulo pullbacks, so the
new model is rationally factorial of rank one once the transform
of \(S\) is rational Cartier. These statements for real adjoints
follow by linearity and the rational kernel of the degree map.
The sign comparison of \S\ref{pre:signs} preserves dlt.

\subsection{Exceptional divisors spanning the relative space}
\label{pre:exceptional}
We use exceptional scaling in the spirit of Koll\'ar~\cite[Theorem~2]{Kol21}. We spell out the ray argument because we need the source models to stay rationally factorial.

Let \(w:W\to X\) be projective birational, with \(W\) smooth, and let \((W,\Omega)\) be a rational dlt pair with all the exceptional primes \(E_j\) in the floor. Suppose that their classes span \(N^1(W/X)\). This holds for rationally factorial \(X\) by pushing forward and subtracting the pullback. Negativity applied in both directions gives independence. Write
\[
 D=K_W+\Omega\equiv_X\sum a_jE_j,\qquad a_j\in\mathbb Q.
\]
We will run until no positive exceptional coefficient survives, or to a nef endpoint if the fractional part has an ample summand. The spanning hypothesis also works with a rationally factorial dlt initial model whenever the ample perturbations below are available. All later uses here start on a smooth log resolution. If there are no exceptional primes, the spanning hypothesis and projectivity imply that the map is an isomorphism.

Choose an ample scaling class \(C\equiv_X-\sum h_jE_j\) with the \(h_j\) positive and linearly independent over \(\mathbb Q\). In fact each relatively ample class has strictly negative exceptional coefficients by negativity and openness. Perturb in the open ample cone. Represent \(C\) by a positive real combination of diluted general ample divisors, using rational ample classes and twists from the base. Fix a numerical upper parameter with \(D+sC\) ample, then dilute through this parameter so all the initial pairs are dlt. For the second alternative the ample divisor already in the boundary can be chosen before making this additional choice of scaling.

The two numerical formulas and spanning persist on every model reached. For a divisorial step the contracted prime is among the exceptional primes over \(X\). For any step, a numerically trivial rational Cartier combination over \(X\) descends up to a multiple over the step and remains trivial over \(X\), by lifting curves. Extend by linearity in the kernel of the rational numerical equations. Every divisor on the next model is the transform or pushforward of one on the old, so pushing the formulas gives the assertions. Independence continues by negativity. In particular every nonzero relative curve class is negative on some exceptional component, by expressing the negative of an ample divisor with positive coordinates.

At each stage local finiteness and a length bound of \(2(n-1)\) for the negative rays follow from normalized adjunction on the exceptional primes as in \S\ref{pre:descent}. Indeed every contracted curve over \(X\) lies in an exceptional component and the images of their ample slices generate the compact slice by convex hull. The reduced floor of the different is rational Cartier by the strata correspondence. The contraction of a negative ray and descent over it, before constructing a flip, use \S\ref{pre:descent}. The lower base point free theorem on the normalization and the relative form of Keel's criterion~\cite[Lemma~2.3]{GNT} suffice. At a divisorial step the target is rationally factorial by descent after adding a multiple of the contracted prime.

Suppose \(D+sC\) is nef on the current model for some \(s>0\), and \(D\) is not nef. The least nef parameter \(r\in(0,s]\) is computed on a negative ray even with the irrational scaling class. To see this, for negative extremal generators of bounded length the ratio \(-D\cdot\ell/(C\cdot\ell)\) is positive. A positive lower bound on this ratio bounds \(C\cdot\ell\), hence bounds \(H_*\cdot\ell\) \textbf{if} \(D+sC\) is ample, where \(H_*\) is a fixed ample class. We verify below that one can always start with such an ample upper class. Thus the possible numerical curve classes in this range form a finite set. Interpolation deals with the nonnegative part.

At a wall the vectors \(v=(E_j\cdot\ell)_j\) for the negative rays in the zero face are proportional. Indeed
\((a-rh)\cdot v=0\), and eliminating \(r\) for \(v,v'\) gives
\[
           (a\cdot v')v=(a\cdot v)v'
\]
by independence of the \(h_j\). Both vectors are rational and have nonzero pairing with \(a\). Since the exceptional classes span, this gives just one ray. An ample upper class rules out any \(D\)-nonnegative class in the face apart from zero. In particular \(r<s\).

For clarity, after a step the wall class is the pullback of an \textbf{ample real class} on its contraction target over \(X\). On the old model it lies in the relative interior of the nef supporting face in the hyperplane annihilating that ray. Indeed on an ample slice a neighbourhood of the zero ray is in the negative part, where only finitely many extremal points occur, and on the remaining extremal points the wall class has a uniform positive margin by compactness. Thus its small perturbations from the target stay nef, and nefness descends by curve lifting. On the new model the transform of \(D\) is relatively ample over the contraction target for a flip, and for a divisorial contraction the new model is that target. Consequently a small positive combination of the new \(D\) with the pulled-back wall class, keeping total coefficient one, is ample over \(X\). This supplies the next ample upper class at a parameter strictly below \(r\).

The ray has a negative exceptional coordinate. If it has a positive one as well, Theorem~\ref{fan:theorem} treats any required flip after lowering all unused unit coefficients slightly. Otherwise negativity gives \(a_j-rh_j\le0\) for all \(j\), and every negative coordinate requires equality. At most one equality holds, by independence and \(r>0\). Write \(i\) for this index. The wall class is
\[
                      -\sum_{j\ne i}c_j E_j,\qquad c_j>0 .
\]
Through a general closed point of \(E_i\) take a contracted curve over \(X\) inside \(E_i\), using positive-dimensionality of the general fibres of this exceptional divisor. The curve is not contained in any other \(E_j\). Their degrees on it are nonnegative, so nefness gives zero wall degree. Such curves cover a dense open of \(E_i\). The contraction of the unique ray is divisorial. This proves that the induction of steps just used is possible.

Finally, termination uses \S\ref{sec:directed}. If an infinite sequence had a positive limiting parameter, reserve a fixed smaller positive multiple of \(C\) in the initial fractional boundary, subtracting that multiple from all parameters. In the applications where \(D\) has a positive exceptional coefficient on every non-nef model, the limit is positive by \(r\ge\min_{a_j>0} a_j/h_j\). If the boundary initially contains an ample summand, the same termination statement also works at limit zero by reserving a small multiple of the chosen scaling class in the initial ample summand. For this last application include in the initial fractional
ample summand a small positive combination of a rational ample
simplex containing the direction of \(C\) in its interior. Fix
the upper numerical parameter first. Use sufficiently diluted
representatives throughout this interval as in \S\ref{pre:dilution}.
Alternatively replace a small part of the summand by a small
positive multiple of \(C\) and an ample remainder, both with
diluted representatives, without changing any relative linear
classes. A change by a fixed principal and base correction
leaves all signs and graph comparisons unchanged. Every flip has a negative floor component, so special termination excludes an infinite tail.

\subsection{Inversion near a plt divisor}\label{pre:inversion}
Here is the version of inversion used below. Suppose \(X\) is
rationally factorial and \((X,S)\) is plt with \(S\) prime. Take an
effective rational divisor \(B\) avoiding \(S\), with no a priori
coefficient bound. If normalized adjunction to
\(S\) for \(S+B\) is klt, then \((X,S+B)\) is plt near \(S\).

We first prove ambient log canonicity for klt adjunction.
Every component meeting \(S\) has coefficient strictly below one
in this situation. Indeed its restriction contributes with a
positive integral numerator in the surface different, whose
remaining bare coefficient is \(1-1/m\). This follows by applying
the plt formula with that component first added with a tiny
positive coefficient and using linearity. Discard the other
components by restriction.
Use a log resolution with strict boundary and reduced exceptional
divisor, and add a small ample summand \(U\) of exceptional class
\(-\sum t_jE_j\) over \(X\), with the spanning support below. Use
\S\ref{pre:exceptional} with rational data and an
independent ample scaling class to run to a nef endpoint, with the preceding two-sign construction.
The exceptional classes span because one can subtract the pullback
of the pushforward of any rational Cartier divisor, by rational
factoriality of the target. The summand gives termination even
at zero limit by reserving
a small multiple of the scaling class inside it. We give the
perturbation detail for \textbf{klt} adjunction, which is all we use.

Work locally on the affine target. Choose a finite list of
general relatively very ample divisors whose classes span the
relative divisor space, with simple normal crossings with the
given support. Assign small positive rational coefficients to
all of them in \(U\). An open set of positive real combinations
then contains an ample class with rationally independent
exceptional coordinates. Use this for scaling, diluting through
the chosen upper parameter as in \S\ref{pre:dilution}.
Reserve a small positive multiple of this same scaling divisor
in \(U\). The pushforwards avoid \(S\) as a component and
the perturbed adjunction stays klt by resolution, choosing the
rational coefficients after fixing the list. For the perturbed boundary \(B'\) the
nef model \(f:Y\to X\) satisfies
\[
 f^*(K_X+S+B')=K_Y+\Omega_Y+E,\qquad E\ge0
\]
by negativity, with \(E\) exceptional, \(-E\) relatively nef and
\(\operatorname{Supp} E\subseteq\lfloor\Omega_Y\rfloor\).
The non-lc locus is exactly the image of this support. Every
fibre meeting the support is contained in it, since otherwise
connectedness and a curve meeting the support properly contradict
nefness of \(-E\). Thus if its image meets \(S\), the strict
transform of \(S\) meets \(E\). At a generic intersection the dlt
pair has simple normal crossings. Crepant adjunction there gives a
coefficient greater than one, contrary to klt adjunction. This
gives lc near \(S\). To get plt, first increase \(B\) to
\((1+\delta)B\) for small rational \(\delta>0\). No component of
coefficient one meets \(S\), by klt adjunction and the effective
restriction of a Cartier multiple. The increased adjunction is
still klt. Interpolate the resulting lc pair with \((X,S)\).
For rational \(B\) with merely lc adjunction, apply the klt
conclusion to \(tB\), \(0<t<1\), and take the limit on a resolution.
The same limiting argument works for finitely many real multipliers
by rational approximation from below.

\section{Orders of systems on a negative divisor}\label{sec:budget}
\subsection{The estimate}\label{budget:1}

Work over an algebraically closed field of any positive characteristic.
Let \(T\) be a normal variety of dimension \(d>0\),
\(B\ge0\) a rational boundary with \(K_T+B\) rational Cartier,
and \(G\) a rational Cartier divisor. Consider a nonzero finite
dimensional space \(V\subset k(T)\) whose members give
\[
               G_f=G+\operatorname{div} f\ge0
                  \qquad(0\ne f\in V).
\]
Suppose \(\{jG\}\le B\) for all integers \(j\). Let \(C\)
be any irreducible component of the common zero set. For a prime
divisor \(E\) over \(T\) put
\[
          w_E=\min_{0\ne f\in V}\operatorname{ord}_E(G_f).
\]

\begin{proposition}\label{budget:graph} On the normalization of the graph of the system
there is a prime \(E\) with centre \(C\) and \(w_E>0\).
Every such graph prime satisfies
\[
               A_{T,B}(E)\le(\operatorname{codim}_T C)w_E.       \tag{1}
\]
Consequently if \((T,B+\sum b_iG_{f_i})\) is lc around the
generic point of \(C\), with \(b_i\ge0\), then
\(\sum b_i\le\operatorname{codim}_T C\). The inequality is
strict for a klt pair. The members need not be general.

\end{proposition}
The pair in (1) need not be klt. The
fractional inequality is only used for a codimension-one common
zero. The same proof works on a quasi-projective open and in
particular for a system of generators of a coherent ideal.
For the maximal ideal at a smooth point of dimension at least
two with zero boundary, equality in (1) holds
on the exceptional divisor of the ordinary blowup.

\subsection{Effective adjunction in codimension two}\label{budget:2}

We record the effectivity needed below without imposing log
canonicity or rational factoriality. Let \(Y\) be normal,
\(S\subset Y\) a prime divisor and \(P\ge0\) any effective
rational Weil divisor avoiding \(S\). Assume \(K_Y+S+P\)
is rational Cartier. Let \(\nu:S^\nu\to S\) be the
normalization. Take the canonical divisor of a rational top form
with a simple pole along \(S\), and on \(S^\nu\) use its residue.
Such a form is obtained by adjusting the order at the single
generic DVR. The ambient divisor to be restricted then has
coefficient zero at \(S\). The generic residue identification gives
\[
             (K_Y+S+P)|_{S^\nu}=K_{S^\nu}+\Theta
                      \qquad\text{with }\Theta\ge0.             \tag{2}
\]
No upper bound on \(\Theta\) is asserted.

Check this at a codimension-one point of \(S\), on the
corresponding normal local surface of \(Y\). It is
Cohen--Macaulay and the reduced integral curve \(S\) is also
Cohen--Macaulay. Dualizing its ideal sequence yields
\[
          0\to\omega_Y\to\omega_Y(S)\to\omega_S\to0.
\]
Indeed the sheaf dual of the height-one ideal into the canonical
module is the indicated divisorial sheaf, by testing at height
one, and the first Ext of the curve is its canonical module.
At the generic point of \(S\) the map is residue, by the
Cartier adjunction sequence on the smooth locus there. Here the
canonical modules are localizations of the canonical sheaves over
the ground field, with their compatible duality identifications.
Finite duality embeds
\(\nu_*\omega_{S^\nu}\) into \(\omega_S\), by evaluation at one
on the Hom description. This is injective since it is an
isomorphism generically and the source is torsion free. More
explicitly, for the finite normalization of the curve the direct
image of its dualizing complex is the derived Hom from the finite
normalization algebra into the dualizing complex of the curve.
In lowest degree this is ordinary Hom into the canonical module.
At the generic point the normalization is the identity, so this
embedding preserves the generic rational differential.

Choose a section of \(\nu_*\omega_{S^\nu}\) generating at
the branch under consideration. Such a section exists on this
semilocal normalization by local generation at the branch.
Lift it to \(\omega_Y(S)\) by the exact sequence. For a positive
multiple \(m\) making \(m(K_Y+S+P)\) Cartier, the \(m\)-th
power of the lift is a regular section of that line bundle.
This follows at height one from effectivity of \(P\), and then
by normality. Restrict to \(S^\nu\). At the generic point the
section identifies by residue with the \(m\)-th power of our
chosen differential. Thus this power of a local canonical
generator is regular in the restricted line bundle at the branch.
This proves (2). In particular the possible failure of normality
of \(S\) and coefficients of \(P\) exceeding one do not cause
negative terms. The argument is local at the original surface
over the ground field.

\subsection{A generated ample polarization over the actual function field}\label{budget:3}

Let \(Z\) be a normal integral projective \(s\)-fold over a
field \(K\) of positive characteristic, with
\(s>0\). For a generated ample line bundle \(M\),
\[
            H^0(Z,\mathcal O_Z(K_Z+(s+1)M))\ne0.                \tag{3}
\]
The canonical divisor is given by the dualizing sheaf over \(K\).
No geometric normality, perfectness, finite \(p\)-rank or
separability assumption is needed.

One may suppose \(K\) infinite by adjoining an indeterminate.
Indeed this extension preserves integrality and normality, the
dualizing sheaf base changes and sections commute with field
extension. Choose a finite morphism \(h:Z\to\mathbb P^s_K\) by
\(s+1\) sections of \(M\). Successive general members have empty
common zero set by generation. The morphism is finite by ampleness
and properness, and surjects by dimension.

Put \(A=K[x_0,\ldots,x_s]\). The section ring
\(R=\bigoplus_{i\ge0}H^0(Z,iM)\) is a finite graded extension
of \(A\). In fact by projection formula it is the section module
of the coherent sheaf \(h_*\mathcal O_Z\), so Serre's theorem
gives finiteness and the associated sheaf on projective space is
\(h_*\mathcal O_Z\). We prove directly that \(A\to R\) splits.

Choose an \(A\)-linear map \(\phi:R\to A\) with
\(\phi(1)=c\ne0\). One can take a linear functional sending
\(1\) to \(1\) over \(\operatorname{Frac} A\) and clear the
denominators of its values on finitely many module generators.
For \(q=p^e>\deg c\) there is an \(A\)-linear map
\(\psi:F_*^e A\to A\) carrying \(F_*^e c\) to one. Indeed
an \(A\)-basis consists of the monomials with all exponents
between zero and \(q-1\), multiplied by members of a basis
of \(K\) over \(K^q\) and viewed in the Frobenius pushforward.
Some coordinate of \(F_*^e c\) is a nonzero constant. Project
to that coordinate and rescale. Thus
\[
            b\longmapsto\psi\big(F_*^e\phi(b^q)\big)
\]
is an \(A\)-linear retraction. For homogeneous \(b\) keep only
the output component of the degree of \(b\), and extend by
additivity. Multiplication by a homogeneous element of \(A\)
shifts both degrees equally, so the result is a graded retraction.

Sheafification gives a nonzero map
\(h_*\mathcal O_Z\to\mathcal O_{\mathbb P^s}\).
By finite duality and the projection formula,
\[
       h_*\omega_Z((s+1)M)
          \simeq \mathcal Hom_{\mathbb P^s}
                     (h_*\mathcal O_Z,\mathcal O_{\mathbb P^s}).
\]
Here take the lowest cohomology sheaf in finite duality with
\(\omega_{\mathbb P^s}[s]\) and then twist by
\(\mathcal O(s+1)\), as \(\omega_{\mathbb P^s}=\mathcal O(-s-1)\).
This uses the description of the dualizing module in lowest degree~\cite[\href{https://stacks.math.columbia.edu/tag/0AWH}{Tag 0AWH}]{Stacks}
and does not require Cohen--Macaulayness of \(Z\).
This proves (3).

In particular, if \(K_Z+\Theta\sim_{\mathbb Q}-tM\) with
\(\Theta\ge0\), then \(t\le s+1\). Intersect the effective
divisor from (3) plus \(\Theta\) against \(M^{s-1}\). This uses
only Weil divisor degrees, even when \(K_Z\) itself is not
rational Cartier.

\subsection{The maximal discrepancy ratio on the graph}\label{budget:4}

\begin{proof}[Proof of Proposition~\ref{budget:graph}]
Take a basis of \(V\) and let \(g:Y\to T\) be the normalized
closure of its projective graph, with moving polarization \(M\).
This is projective birational. The hyperplane divisors \(M_f\)
form a free Cartier system with \(M\) ample over \(T\), by
finiteness of normalization and the closed graph embedding.
The differences of the \(M_f\) are the same principal differences
as downstairs, hence
\[
                    g^*G_f=D+M_f
\]
with \(D\) independent of \(f\), rational Cartier and effective.
Indeed at any prime some hyperplane avoids its generic point.
Thus its coefficient in \(D\) is exactly \(w_E\).

The inverse image of the common zero set has support
\(\operatorname{Supp}D\). At any point a member of the free
system misses it, and the pullback of an effective rational
Cartier divisor has support equal to the inverse image of the
support. Also the graph is an isomorphism away from the common
zero set. On an open missing \(G_f\), the ratios of the basis
members to \(f\) are regular by normality and give the morphism
there. Shrink at the generic point of \(C\). All components of
\(D\) may be taken to dominate \(C\), and at least one does
by properness.

If \(C\) is a prime, the graph is an isomorphism at its generic
point. Let \(e\) be the denominator of the coefficient of \(G\)
there. Then \(w_C\ge1/e\) and \(B_C\ge1-1/e\) by the
fractional inequalities. This gives (1). Otherwise write
\(D=\sum_i w_iE_i\). These are precisely the exceptional primes
on the retained graph. Put
\[
     t=\max_i\frac{A_{T,B}(E_i)}{w_i},\qquad
     P_0=\sum_i(tw_i-A_{T,B}(E_i))E_i .
\]
In particular \(P_0\ge0\), and a maximizing component \(S\)
has coefficient zero in \(P_0\). With \(B_Y\) the strict
transform,
\[
      K_Y+B_Y+\sum_i E_i+P_0=g^*(K_T+B)+tD.                      \tag{4}
\]
It is essential here to take the \textbf{maximum}. This makes the
extra divisor effective on all other components while allowing
their coefficients on the left to exceed one.

Apply (2) to (4) with this \(S\), changing the compatible
canonical representatives by the same principal divisor if
needed. On the normalization take the
generic fibre \(Z\) over \(C\), which is normal by localization,
projective of dimension \(s=\operatorname{codim}_T C-1>0\)
over \(K=k(C)\). The canonical class restricts to its canonical
class. Indeed over a smooth open of \(C\) embed \(S^\nu\) in
relative projective space. Its canonical sheaf is the Ext in
its codimension into the ambient canonical sheaf. Trivialize the
base canonical line and localize this Ext at the generic point
of \(C\). The ambient canonical sheaf becomes the one on
projective space over \(K\), so the resulting Ext is precisely
the dualizing sheaf of \(Z\). This computation is valid without
generic smoothness of \(S^\nu\to C\). The horizontal part of
the effective different in (2) localizes to an effective Weil
divisor, and Cartier multiples of the sum restrict compatibly.
Both rational Cartier pullbacks from \(T\)
are trivial on this fibre. In fact \(D=g^*G_f-M_f\), so
\[
                     K_Z+\Theta_Z\sim_{\mathbb Q}-tM|_Z
                       \qquad (\Theta_Z\ge0).
\]
The restricted polarization is generated and ample Cartier.
\S\ref{budget:3} gives \(t\le s+1\), proving (1) on every component.
Finally, lc for the weighted list gives
\(\sum b_i w_E\le\sum b_i\operatorname{ord}_E(G_{f_i})
\le A_{T,B}(E)\), strictly at the second inequality in the klt
case. \end{proof}

\subsection{Application on a negative floor}\label{budget:5}

Suppose \((X,S+B)\) is rational plt of dimension \(n\), with
\(X\) rationally factorial, \(S\) prime, and a nontrivial small
rank-one contraction on which \(-S\) is ample and
\(K_X+S+B\sim_{\mathbb Q}\lambda S\), \(\lambda>0\), locally
on the target. Use the normalized adjunction and shift bounds of \S\ref{cmp:section}. Let \(f_i\) be regular functions on the target
with \textbf{one common positive order} \(e\) along \(S\). Set
\(M_i=\operatorname{div}_X f_i-eS\). Suppose
\[
     (X,S+B+\textstyle\sum b_i M_i)\text{ is plt},\qquad
     e\sum b_i\le\lambda,\qquad b_i>0 .
\]
Then
\[
                        \sum b_i\le C_n=2(n-1).                  \tag{5}
\]
Indeed on \(S^\nu\) the \(M_i\) restrict to members of a common
system, by taking the leading
coefficients of the \(f_i\) in a common frame. Indeed for two such
functions the ratio is a unit at the generic point of \(S\), and
restriction of a common Cartier power identifies the difference
of their restricted divisors with the divisor of the residue ratio.
A linear combination of the functions of higher order gives the zero
residue. A nonzero residue gives an effective restriction by the
same Cartier power test. Every integral multiple
has fractional part bounded by the different. This uses the
integral shifts on \(X\) avoiding \(S\). If the system has a
common zero apply (1). Otherwise each restriction is Cartier, since
around each point one member vanishes as a divisor and all differences
are integral principal divisors.
There is a contracted curve on \(S^\nu\) since all contracted
curves lie in \(S\). A length curve of the adjunction pair has
positive integral degree against \(M_i|_{S^\nu}\), and its
negative adjoint degree is \(\lambda/e\) times that integer.
This proves (5). The same argument applies if the plt assumption
is given directly on the normalized floor as klt adjunction.
No point-supported obstruction or depth statement is used.

\section{Graph programs at a point of failure}\label{sec:graphs}
Fix \(n\ge3\) and \(p>\max(5,n)\). The lower program will be
used through dimension \(n-1\). For now assume that the flip
with one negative floor and a second floor of degree zero exists
locally along the image of the second floor. In \S\ref{sec:spreads}
we remove this assumption by a second induction. The proof here
allows changes of algebraically closed constants. The corresponding
constructions at the generic point of a smooth base, including
termination with shrinking and the changes in the residue fields,
are justified in that section.

Suppose that a rational plt contraction
\(f:(Y,S+B)\to W=\operatorname{Spec}A\) fails to have its
flip. Here \(Y\) is \(\Q\)-factorial, \(W\) normal, \(f\)
small birational of rank one, \(S\) is the sole unit prime,
and both \(-S\) and \(-(K_Y+S+B)\) are ample over \(W\).
Failure means failure on an open neighbourhood of some point.
Indeed small ample models glue uniquely by the divisorial algebra.
After affine shrinking, descent for a negative floor and
trivialization give
\[
 K_Y+S+B\sim_{\Q} aS,\quad a>0,\qquad
 D=f_*S,\quad C=\Gamma(W-D,\mathcal O),\quad
 A(mD)=\Gamma(W,\mathcal O_W(mD)).
\]
Thus \(C=\bigcup_{m\ge0} A(mD)\). Fix the principal expression
for \(K_Y+(1-a)S+B\) and write \(Q\) for the log discrepancy
of this sub-klt pair. Call a chart bare when \(B=0\).

\subsection{Replacing several negative components}\label{graph:1}

Consider a missing small step of any program below, with one or
more negative floor components. We may approximate real data on
a finite prefix by rational ones preserving strict signs. Lowering
all but two chosen unit coefficients slightly preserves dlt and
the sign. Any flip for the perturbed data is the required model,
since multiples of the rational classes are proportional modulo
pullbacks and the relative class space has rank one.
A positive second degree is excluded by Theorem~\ref{fan:theorem}.
The assumption on the zero sign permits choosing a closed failed
point outside the images of all zero components. Remove those
images. All remaining floors \(S_1,\ldots,S_d\) contain the full
nontrivial fibre by negativity and connectedness.
If \(d\ge2\), use Proposition~\ref{pen:thm} on the first two.
A failure survives on a chart over the open torus.

Denote the pencil map on sources by \(p\), and its primitive
orders by \((a,b)\). On the torus the strict transforms of
\(S_1,S_2\) are absent, and
\[
          p^* S_1=aE,\quad p^*S_2=bE,\quad
          p^*S_i=S'_i\quad (i>2).                                \tag{1}
\]
Indeed no \(S_i\) for \(i>2\) contains the generic crossing,
by the dlt condition. The same last equality holds for
each prime in the fractional boundary. Restriction can remove
some transforms. The surviving \(S'_i\) have strictly negative
degree. In fact a curve contracted over the normalized base
graph has nonconstant image under \(p\), by finiteness over
the graph in the product with the pencil line. Its image
is contracted on the original source. Thus the full boundary
with \(E\) and the surviving transforms in the floor still
has negative adjoint on this ray by crepancy.

For clarity the floor coefficients of the other \(S_i\)
can be restored on this torus chart. With the full boundary
the pencil modification is crepant, since the formula for
the exceptional coefficient is computed at the generic
crossing. Every lc place of the new pair has centre over a
generic stratum on the original dlt model. Over the simple
crossings open at such a stratum the normalized pencil is
a toroidal modification of the two crossing coordinates,
unchanged in the remaining coordinates. Over the open torus
of the pencil the only retained ray of that two-coordinate
subdivision in the boundary is the primitive exceptional ray.
The corresponding open is smooth with normal crossings, by
completion of a primitive vector to a lattice basis. Units
in the pencil equation do not change the blowup ideal.
Thus the full new pair is dlt. Equivalently every lc centre
meets this simple normal crossings open, since on a crepant
log resolution all lc places downstairs have centre at
generic strata of the unit boundary. This argument also
applies with the auxiliary boundary giving the plt wall
representative before restriction. That boundary was dlt
with exactly the same floor.

The number of negative components has dropped by at least
one. Repeating at most \(d-1\) times gives a failed chart
with a unique negative floor. Its prime \(F\) has the
following properties.

\par\noindent\textcolor{accent}{\textbullet}\enspace The only primes over the initial failed chart that remain
  are strict transforms of primes other than the original
  floors, and \(F\). The image of \(F\) is contained in
  the intersection of the original floors. This follows
  inductively from (1). No negative floor can disappear
  prematurely by open restriction since it contains the
  retained failed fibre. The last valuation is monomial
  in the original floor parameters at a generic stratum
  with strictly positive integer weights \(r_i\). At a
  torus crossing the exceptional prime is unique, and
  taking the next monomial blowup preserves this description.
\par\noindent\textcolor{accent}{\textbullet}\enspace Each additional divisor not containing any generic stratum
  in that dlt pair has zero exceptional coefficient under
  pullback. For a function whose divisor is
  \(\sum d_i S_i+M\) with \(M\) effective and missing those
  generic strata, its order at \(F\) is \(\sum r_i d_i\).
  In particular this applies to the marking averages, the
  point averages and the ample corrections appearing with
  positive coefficients in the wall boundary. This conclusion
  uses their actual dlt incidence on the failed model,
  and requires no further generic choices on the pencils.
\par\noindent\textcolor{accent}{\textbullet}\enspace For a crepant discrepancy \(Q\) with trace
  \(\sum_i(1-q_i) S_i\), the discrepancy at \(F\) is
  \(\sum_i r_i q_i\), by the same crepant calculation.
  If a surviving strict fractional boundary was included
  in this fixed expression it has no extra exceptional
  order, provided it is among the displayed dlt terms.

\subsection{A graph containing a finite list}\label{graph:2}

Choose \(m>0\) sufficiently divisible so that any prescribed finite
list in \(C\) belongs to \(A(mD)\). Take a finite generating
list \(1,u_1,\ldots,u_N\) over \(A\) including those functions.
Let \(Z\) be the normalization of the closure of their projective
graph over \(W\). It is an isomorphism on \(W-D\) since the
coordinates there are regular and the first is one. Its relatively
ample graph polarization is the pullback of \(\mathcal O(1)\).

Take a projective log resolution \(p:M\to Y\) dominating \(Z\),
including the full exceptional support over \(W\). Denote these
exceptional primes by \(E_j\), and the transform of \(S\) by \(S'\).
By smallness the \(E_j\) are exactly the \(p\)-exceptional primes.
Take the divisor \(H\) of the first coordinate of the graph system,
pulled back to \(M\). Then
\[
  H=mS'+\sum_j h_jE_j,\qquad
  h_j=\max(0,-\operatorname{ord}_{E_j}u_1,\dots,
                          -\operatorname{ord}_{E_j}u_N).          \tag{2}
\]
This is the local calculation in a DVR for a generated homogeneous
coordinate system. At the generic point of \(D\) the maximum pole
is exactly \(m\), since the list generates the divisorial module.
There are no other poles on \(W\).

The \(E_j\) span the relative numerical divisor space over \(Z\).
In fact they and \(S'\) span over \(W\), by pushing a divisor to
\(Y\), subtracting a multiple of \(S\) there and descending the
numerically trivial remainder by \S\ref{pre:descent}.
Now use (2) over \(Z\). These formulas persist by pushforward and
rational numerical descent, since any divisor on the next model is
the transform or pushforward of one on the old model. In this use of
spanning the formulas over \(W\) hold even up to rational linear
equivalence modulo pullbacks.

Choose \(J\ge0\) exceptional with \(-J\) ample over \(Y\), by
Proposition~\ref{res:support}. Every exceptional
coefficient of \(J\) is positive, by applying negativity after a
small ample perturbation in each exceptional direction. For small
rational \(\delta>0\) the divisor
\[
                       H-p^*(mS)-\delta J
\]
is ample over \(W\), as \(-S\) is relatively ample and \(H\) is
relatively nef. It is exceptional over \(W\) and has strictly
negative coefficient on every \(E_j\). Indeed
\(h_j\le m\operatorname{ord}_{E_j}(p^*S)\) by pulling back the
effective divisors \(mS+\operatorname{div}u_l\). Perturb to a
relatively ample real class
\(L=-\sum l_j E_j\) with all \(l_j>0\) linearly independent over
\(\mathbb Q\).

\subsection{The unmarked transition}\label{graph:3}

Put \(G_M\) equal to a diluted general member of
\(-p^*(K_Y+S+B)-\eta J\) with \(\eta>0\) sufficiently small.
This is ample over \(W\). Take it transverse to the whole support,
and write \(G=p_*G_M\). Then \(p^*G=G_M+\eta J\), using the
very same principal correction on both models. The exceptional
log discrepancies of \((Y,S+B+G)\) are positive on the chosen
resolution by smallness of \(\eta\), and the boundary is plt
by the log smooth test. Its adjoint is rational principal, so
the pushforward to \(W\) is crepant.
Put
\[
 \Theta=f_*(S+B+G),\qquad
 K=K_M+S'+B_M+G_M+\sum E_j
          \sim_{\mathbb Q,W}\sum a_j E_j,\qquad
 a_j=A_{W,\Theta}(E_j)>0,                                        \tag{3}
\]
where \(B_M\) is the strict transform. In fact the principal
correction can be chosen once over the affine base. The pair on
\(M\) is dlt. Follow its transforms throughout, omitting contracted
exceptional primes. All steps are negative for this adjoint. Every
negative ray has a negative exceptional coordinate. By normalized
adjunction and \S\ref{pre:descent} the length bound
is \(2(n-1)\), and contractions and numerical descent are available. The
morphisms are birational over the base, and a divisorial step can
contract only one of the \(E_j\). Its target is rationally factorial
by descent. In particular \(S'\) always survives.

First run (3) over \(Z\) with scaling by \(L\), stopping if a required
small flip does not exist locally somewhere. By (2) and spanning, the
wall argument of \S\ref{pre:exceptional} applies through the determination
of the unique ray. More explicitly, from an ample upper parameter,
the length bound gives finitely many numerical generators for ratios
\(-K\cdot\gamma/(L\cdot\gamma)\) bounded below by a positive number
on negative rays. At the first wall
\[
                   N_r=K+rL\equiv_Z\sum (a_j-r l_j)E_j
\]
therefore \(r>0\) is attained. Two rational negative generators with
exceptional vectors \(b,b'\) in its zero face have
\((a\cdot b')b=(a\cdot b)b'\) by independence of the \(l_j\).
They are proportional by spanning. The ample upper parameter excludes
any nonzero \(K\)-nonnegative class in that face. Local finiteness
makes the descended wall ample over \(Z\) on the step target, so
perturbing toward the new adjoint supplies another ample upper
parameter after a successful step. None of these arguments requires
that every \(E_j\) be exceptional over \(Z\).

Suppose this program reaches a nef endpoint over \(Z\).
At the first endpoint, \(H\) is still the actual pullback of the graph
polarization with (2) as its divisor. A \(K\)-negative ray over \(W\)
has positive \(H\)-degree since \(K\) is nef over \(Z\), and the
graph polarization is relatively ample. On an integral generator
of length at most \(2(n-1)\) its \(H\)-degree is at least one. Consequently
\(K+2(n-1)H\) is nef over \(W\). Run (3) over \(W\) with scaling by
\(H\). If \(K+sH\) is nef for \(s>0\), then on every negative ray
\(H\) has strictly positive degree. The supremum of the ratios
\(-K\cdot\gamma/(H\cdot\gamma)\) on these rays is attained when any
exist, by the length bound and fixed Cartier denominators on this
model. Indeed ratios bounded below away from zero have both degrees
bounded in their respective lattices. Interpolation with the upper
parameter deals with \(K\)-nonnegative rays. At the positive rational
threshold the nef wall descends over the chosen contraction, so stays
nef after the step. This does not require nefness of \(H\) after each
flip.

For both programs, take effective diluted representatives of the
scaling classes through their upper parameters, with a fixed small
positive multiple reserved in the fractional boundary as in
\S\ref{dir:restart}. For the first use an ample
rational simplex representing \(L\) and the ample summand \(G_M\)
in (3). At the second start restore an ample summand over \(W\) by
\S\ref{dir:restart}. A general
very ample divisor on the new model avoids the generic points of
its floor strata, and its transform on the initial resolution avoids
the corresponding generic points by discrepancy comparison. Subtract
a small multiple of the latter divisor from \(G_M\), replace the
ample remainder by a diluted general representative, then push
forward and add back the chosen multiple. Mixing a sufficiently
small proportion of this replacement into the original boundary
preserves dlt and the floor. For this second scaling use semiample
perturbation of \(H\), generated at this start. In each case the
adjustment is by relative linear equivalence with a common principal
correction, leaving all ray signs and the original transforms
unchanged for the purposes of (2)--(3). Keep a separate ample summand
at every possible limiting parameter, including zero. Directed
special termination in \S\ref{sec:directed} rules out an infinite sequence since
every step is negative on a floor component.

If the second program reaches nefness, all exceptional primes have
disappeared by negativity over \(W\). The resulting model is small
and \(K\equiv_W0\). A positive upper parameter still gives
\(H=mS'\) nef over \(W\). The class of \(S'\) spans by \S\ref{graph:2}, hence
is ample if the relative rank is one. Rank zero would give the
identity on \(W\), making \(D\) rational Cartier by rational
factoriality. Its transform on the original small model would be a
pullback, impossible. Thus this is the positive model and supplies
the original flip, a contradiction.

A missing small step of the second program is impossible.
Every floor degree would be nonpositive by \S\ref{graph:1}, whereas (2)
requires a positive degree for \(H\). Thus some small step of the
first program is missing. Here \(H\) has degree zero. By (2)
all negative floors are exceptional and have \(h_j=0\).
Choose failure off the zero components as in \S\ref{graph:1}. The canonical
section of \(H\) is nonzero there. Thus every prescribed function
is regular on this chart and remains so under the replacements
of \S\ref{graph:1}. We reach a failed chart with a sole floor \(F\), the only
new prime over \(W\), and the original \(S\) is absent. With
\(v=\ord_F\) the fixed principal expression now gives
\[
           K_{Y_1}+F+B^{(1)}\sim_{\Q} Q(v)F,\qquad Q(v)>0 ,
\]
where \(B^{(1)}\) denotes the surviving strict transforms of \(B\).
The pair is plt by lowering the additional fractional terms.

Finally for each component \(P\) of \(B\), by rank one and numerical
descent, after preliminary shrinking around an initial point of failure \(w\) there are integers
\(n_P>0\), \(k_P\) and a rational function \(u_P\) such that
\[
              n_P P-k_P S=\operatorname{div}_Y u_P .
\]
It lies in \(C\). Prescribe these finitely many functions as well.
On \(Y_1\) one has
\[
          n_P P^{(1)}+v(u_P)F=\operatorname{div}_{Y_1}u_P,
                     \qquad v(u_P)\ge0.                           \tag{4}
\]
Thus every surviving \(P^{(1)}\) has nonnegative degree on the ray.
Subtracting \(B^{(1)}\) from the last relation gives the bare assertion with
\(q'=Q(v)+\sum_P (\operatorname{coeff}_P B)v(u_P)/n_P\). Again a flip
for this pair would be the same local flip. The preliminary shrinking is unnecessary for a bare chart.

\subsection{The open complement and its characters}\label{graph:4}

Write \(W=\operatorname{Spec}A\), \(D=f_*S\),
\(C=\Gamma(W-D,\mathcal O)\) and use subscript 1 for the next
chart. Keep a nontrivial failed ray over the marked point on each
chart. For now take \(w\) to be the image of the
new failed point. We only require that the old prime \(D\)
have no strict transform on the chart. Every other prime on \(W_1\)
is the transform of a prime on \(W\) distinct from \(D\).
The following identities hold inside the common function field for
a single nonzero \(s\in C\) which is a unit on \(W_1\), after shrinking as below.
\[
        C_1=C[1/s],\qquad A_1=C[1/s]\cap\mathcal O_{v_1},
        \qquad v_1=\operatorname{ord}_{D_1}.                     \tag{5}
\]
In particular the finite list forced to be regular by the graph
can be prescribed before computing \(s\).

Indeed there are only finitely many primes \(P\ne D\) on \(W\)
whose generic points have no transform on \(W_1\), by birationality
and the existence of a common dense open. For each such prime,
write \(P_Y\) for its transform on the original small source.
By rational factoriality, rank one and numerical descent there
are integers \(n>0,k\) such that \(nP_Y-kS\) is principal after
restricting to the inverse image of a principal open \(W_b\) with
\(b(w)\ne0\). Here we clear denominators and trivialize the
descended line bundle at the point. Multiplying the rational
function by a high power of \(b\) yields \(u_P\in C\) with a zero
at \(P\) if \(P\) meets \(W_b\), and with no other zeros or poles
outside \(D\cup P\cup V(b)\). If \(P\) misses this open, take
\(u_P=b\) instead.

The function \(b\) is a unit near the new marked point. On that
neighbourhood the divisor of \(u_P\) on the new small source
is just \(v_1(u_P)S_1\). Its degree on a contracted curve over the
marked point is zero, whereas \(S_1\) has strictly negative degree.
Thus \(v_1(u_P)=0\). To ensure a unit on the \textbf{whole} new chart,
restrict it by inverting the finitely many \(b\)'s. This is a
principal shrinking preserving the marked point. The additional
old primes discarded by this operation lie in the union of the
\(V(b)\). Include the product of the \(b\)'s, as well as all the
\(u_P\)'s, in the product \(s\). Normality gives invertibility
there. Any earlier shrinking of \(W\) by a unit at \(w\) is
handled by including that unit in the product.

All of \(C\) is regular on \(W_1-D_1\) by the description in
codimension one. Conversely any function regular there can only
have poles on \(W-D\) at discarded primes. A power of \(s\)
clears them all. This gives the first equality in (5), and the
second follows by reinstating the remaining DVR. Equivalently,
one can arrange the localizations without shrinking twice by first
working over the local ring at \(w\) and spreading the finitely many
principal expressions.

In particular \(C\) on a bare failed chart cannot be of finite
type. Otherwise prescribe finitely many generators in \S\ref{graph:3}.
Then \(C[1/s]\subset A_1\), which contradicts the existence of
a section with a pole on \(D_1\) in the divisorial module
\(A_1(D_1)\). Such a section exists by localization at its
generic point and affineness.

For the moment suppose the ground field is countable, algebraically
closed and of infinite transcendence degree. A character
\(\chi:C\to k\) with no finite type principal neighbourhood
exists by the field argument in \S\ref{spread:4}, with base a point.
Write \(w\) for its image on \(W\). Then \(w\in D\), since
over a principal open missing \(D\) the two rings agree. The
fibre lies in \(S\), by connectedness and the sign of \(S\).
This choice can be made independently on each new bare failed
chart.

\subsection{The transition with marks}\label{graph:5}

Starting with a bare failed chart, let \(I\) be a nonzero ideal
contained in the maximal ideal of \(w\). For regular nonzero
functions \(f_l\) let
\(B(v)=\sum e_l v(f_l)\) with \(e_l\ge0\) rational. Here \(B\)
denotes the marking, and the original fractional boundary is empty.
Use \(t>0\) rational with
\[
             Q(v)-B(v)-t v(I)>0
\]
for all divisorial valuations with centre on the source.
We construct a new bare failed chart with its entire floor over
\(w\) which realizes any prescribed finite list of values
of \(\chi\). We shall need the marking inequalities proved
in \S\ref{graph:8}.

In the graph of \S\ref{graph:2} take the first-coordinate affine chart on the
normalization, \(V=\operatorname{Spec} A'\). Thus \(A'\) is the
integral closure of \(A[u_1,\ldots,u_N]\) in the common function
field. It is contained in \(C\) by normality of \(W-D\).
Write \(z\) for the point cut out on \(V\) by \(\chi\).
Start with a simultaneous projective log resolution as in
\S\ref{graph:2}, resolving also the ideal of \(z\) on the graph.
Restrict the resolution to \(V\), and denote it by \(M\). Write
\(E_j\) for the primes exceptional over \(W\) remaining on \(M\).
The strict transform of \(S\) is absent by the first-coordinate
calculation of that section. Every other nonexceptional prime over
\(W\) is the transform of a prime distinct from \(D\). The
exceptional coordinates span over \(V\), and also over its normalized
blowup \(P\) at \(z\), by the same numerical descent and extension
by closure as there. This holds on every subsequent model over
these bases and after restriction to any smaller base open. The
morphism to \(P\) exists by principalization and normality. Write
\[
  \mathfrak m_z\mathcal O_M=\mathcal O_M(-Z),\qquad
  Z=\sum_j z_j E_j,\qquad
  z_j=\operatorname{ord}_{E_j}(\mathfrak m_z).
\]
Indeed a prime over \(z\) maps to \(w\), hence is exceptional over
\(W\). The divisor \(Z\) pulls back the Cartier divisor of the
ideal on \(P\), whose negative is ample over \(V\).

On this same resolution principalize \(I\) and resolve the
individual markings. Use general generators \(g_j\) of \(I\) in
a fixed finite generating space, taking \(N'\) members with
minimal orders \(d_i=\ord_{E_i} I\) on every exceptional prime.
Let \(\Omega\) consist of the reduced exceptional divisor, the
strict nonexceptional parts of the individual marks with weights
\(e_l\), and the nonexceptional parts of \(\operatorname{div}g_j\)
with weights \(t/N'\). The principal identity is
\[
  K_M+\Omega\sim_\Q\sum_i q_i' E_i,\qquad
    q_i'=Q(E_i)-B(E_i)-td_i>0.
\]
The old floor is absent. On the resolution the moving parts of
the \(g_j\) are free. The fixed nonexceptional components have
coefficients below one by the strict inequalities. The estimate
of \S\ref{pre:dilution} gives dlt for sufficiently many general
members. Choose them after fixing the ample simplex below.
Use the exceptional ample class of \S\ref{graph:2} on the full
resolution over \(W\), restricted to \(M\). There is an open set
of arbitrarily small coefficient vectors \(\tau\) with \(0<\tau_j<q_j'\)
such that \(-J=-\sum \tau_j E_j\) is ample over \(V\). We may take
the vectors from a small full-dimensional rational simplex in the
ample region, using extensions to the full resolution. Choose
\(\tau\) in the interior so that the real numbers
\(a_j=q_j'-\tau_j\) are linearly independent over \(\mathbb Q\).
Represent the negative of each vertex divisor \(J_l\) by a
diluted general very ample member \(U_l\), say with denominator
\(b_l\), transverse to the initial support and to one another.
The equivalences are actual rational linear equivalences by the
affine base construction. Thus \(U_l+J_l\) is rational principal
and effective. For the corresponding positive barycentric
combination \(U\) the adjoint is
\[
     K=K_M+\Omega+U\sim_{\mathbb R}\sum_j a_j E_j.                 \tag{6}
\]
Take the members sufficiently diluted for dlt with the same floor.
Follow (6) throughout by pushforward and transform. All \(K\)-negative
rays have a negative floor coordinate, so the contraction, descent,
length and factoriality assertions in \S\ref{pre:descent} apply.
For a real boundary one may choose nearby rational weights for the
strict sign on the selected ray. The identification of the resulting
flip and descent for real classes follow by rank one and linearity
in the kernel of the rational numerical equations. A divisorial
step loses one of the \(E_j\).

\subsection{Excluding a nef endpoint near the graph point}\label{graph:6}

The following two observations will be used also over \(P\).
On any one model reached by a finite negative sequence we can
restore an ample fractional summand of the boundary of (6) up
to real linear equivalence over the current base, keeping the same
floor and dlt. Indeed take a general very ample divisor on the
current model and its transform back to the start. A surviving
stratum is followed through the generic isomorphism opens by
strict discrepancy increase, so this transform misses its original
generic point. Subtract a sufficiently small multiple of the
transform from one of the original ample summands, represent the
ample remainder by a diluted general member, push forward and add
back the chosen multiple on the current model. Mixing a sufficiently
small positive proportion of the replacement into the boundary
preserves dlt by resolution and avoidance of the generic points
of the strata. This is the restart argument of
\S\ref{dir:restart}. Any finite prefix
with shrinkings can be restricted to one common base open.

It follows that every extremal ray with \(K\)-degree at most zero
is generated by a rational curve. Indeed write \(K-\delta H\)
as a dlt adjoint up to relative equivalence, where \(H\) is an
ample Cartier divisor and \(\delta>0\), by removing a portion of
the restored summand. Here such a ray has a negative exceptional coordinate because
all \(a_j>0\) and the \(E_j\) span. Thus the ray belongs to
the closed cone coming from a normalized floor component as in
the proof of the floor step. The cone bound of \S\ref{pre:descent} gives a
generator with \(H\)-degree at most \(2(n-1)/\delta\). The \(E_j\)
span and the \(a_j\) are independent, so zero \(K\)-degree on
such a generator is impossible. Thus whenever \(K\) is nef it is
ample, by the compact ample slice and the relative ample criterion.
The same degree bound works on every further base shrinking of this
model. The possible numerical generators, viewed in the original
cone of this model, form a finite set by the compact slice and
fixed Cartier denominators. Here the cones over smaller opens
inject by extension of divisors on the rationally factorial source.

Suppose now that \(K\) becomes nef over a neighbourhood of \(z\)
in \(V\). Restrict the finite prefix to an affine principal open
\(V_g\) containing \(z\). Approximate the barycentric weights by
positive rationals, preserving the finitely many strict step signs,
positivity of the \(a_j\) and final ampleness. For the resulting
rational adjoint the algebra of sufficiently divisible multiples
on the initial model over \(V_g\) is of finite type over \(k\).
Indeed sections are unchanged through each negative step by
negativity and normality, and the final adjoint is ample over this
affine base. By (6) we can use a positive integral multiple
\(L=\sum n_jE_j\) of the rational expression on the right,
with \(n_j>0\) for every remaining initial exceptional prime.
In the common function field the image of the section algebra
under evaluation of its grading variable at one is
\[
       \bigcup_{d\ge0}\Gamma(M|_{V_g},\mathcal O(dL))= C_g.        \tag{7}
\]
In fact these are exactly the rational functions regular along
all the nonexceptional primes on that open. A sufficiently large
\(d\) permits any prescribed poles on the finitely many exceptional
primes. The graph is an isomorphism over \(W-D\), which lies in
the first-coordinate chart. The surviving nonexceptional primes
are precisely those of \((W-D)_g\), by the codimension-one
isomorphism there. Its ring of functions is \(C_g\), since
localization at a global function commutes with sections on this
quasi-compact separated open. This proves (7), contradicting
\(\chi(g)\ne0\). Thus a nef endpoint over \(V\) cannot occur.

\subsection{Two programs at the specified point}\label{graph:7}

First run (6) over \(P\) with scaling by a rational ample class
\(H_1=-\sum h_j E_j\) as in \S\ref{graph:5}. At the endpoint over \(P\),
run the same adjoint over \(V\) with scaling by \(H_2=-Z\).
Here \(Z\) is still the actual pullback from \(P\) on that model.
The second start has an ample upper parameter, since \(K\) is
ample over \(P\) by \S\ref{graph:6} and \(-Z\) pulls back a relatively ample
class from \(P\) over \(V\).

Here are the wall details common to both programs. Write
\(H_*=-\sum h_j E_j\) for the current scaling class, with
\(h_j=z_j\) in the second program. Start with \(K+sH_*\) ample.
If \(K\) is not nef, the largest ratio
\(-K\cdot\gamma/(H_*\cdot\gamma)\) on its negative extremal rays
is attained at \(0<r<s\), by the finite list in \S\ref{graph:6}. The class
\(K+rH_*\) is nef by interpolation. Every nonzero class of its
zero face has strictly negative \(K\)-degree by the ample upper
parameter. For two rational extremal generators in this face let
\(b,b'\) be their vectors of degrees against the surviving primes
\(E_j\). Eliminating \(r\) gives
\[
              (h\cdot b')b=(h\cdot b)b'
\]
by independence of the \(a_j\) and rationality of \(h,b,b'\).
The factors are nonzero, so spanning gives a unique ray. The wall
class descends to an ample real class on its contraction target,
as in \S\ref{pre:exceptional}. Indeed it is interior in the supporting
hyperplane, by local finiteness near the selected negative ray
and the uniform margin away from that ray on an ample slice.
Pullbacks of nearby classes from the target therefore stay nef.
After a flip a small perturbation from the pulled-back wall toward
the new adjoint is ample since the latter is ample over the step
target. For a divisorial step ampleness is open on the target
itself. This supplies the next ample upper parameter strictly
below \(r\). In particular the wall parameters strictly decrease.

\lead{Keeping the prescribed fibre.}

In the first program perform steps whose changing locus meets
the inverse image of \(z\). If the chosen contraction is disjoint
there, remove the closed image of its changing locus in \(V\)
and take a principal neighbourhood of \(z\) inside the remaining
open. Its entire ray disappears on restriction. Otherwise the ray
would still be extremal in the smaller cone, and \S\ref{graph:6} would give a
curve on it, necessarily contracted. Thus there are only finitely
many consecutive discards on this model by the uniform finite list
of \S\ref{graph:6}. The ample upper parameter survives restriction.

If a small step over \(P\) fails above \(z\), all its floor
degrees are nonpositive. Since \(Z\) is still the pullback from
\(P\) and has degree zero, every negative component satisfies
\(z_i=0\). But the entire fibre over \(z\) is in the support
of \(Z\), so a zero-degree component meets the failed fibre.
This contradicts the zero-sign hypothesis. Local models glue
by the relative algebra and another principal shrinking suffices
by properness over \(V\).

For termination in both programs use \S\ref{sec:directed}
as in \S\ref{graph:3}. At the start of each, keep an ample
fractional summand, restoring one by \S\ref{graph:6} at the second start.
Reserve a small fixed multiple of the scaling class inside that
summand by subtraction and semiample perturbation, using the
ample class \(H_1\) and then the generated class \(H_2\).
Choose diluted representatives through the ample upper parameter,
leaving a separate ample summand at every possible limit, including
zero. These auxiliary representatives are used only for termination.
Their changes by common principal divisors and base pullbacks
preserve the step signs and the nef wall calculations.

To spell out termination with the shrinkings here, in the first
program mark the strata contained in the support of \(Z\). They
include the components of that support and are closed under
passage to smaller strata. All these strata and their images in
the step targets are retained in full under every shrinking, being
projective over the unchanged closed fibre of \(P\to V\) at \(z\).
Apply the proof of \S\ref{sec:directed} to these strata, as in
\S\ref{spread:3}. The adjunction diagrams and
strict discrepancy comparisons over their images are unchanged.
After the finite losses of strata, the low-dimensional argument
works over the unchanged images. For larger strata the counts of
new places and of lost divisors use the same fixed base \(P\)
at the start, since the entire projective strata are retained.
The induced wall classes on their small factorializations are
nef over this base, and the big klt representatives at a marked
stratum use only the initial ample summand and a finite prefix,
which can be restricted to one common neighbourhood. Thus the
local finiteness of marked small models and strict discrepancy
increase exclude infinitely many changes meeting the marked strata.
Every performed step meets such a stratum. This proves termination
of the first program over a neighbourhood of the specified point.

\lead{The second program.}

In the second program no shrinking is needed until failure.
Every negative ray has positive degree against the current
transform of \(-Z\), hence negative degree against at least one
component with \(z_j>0\). These components all map to \(z\), so
all steps are over that point. Directed special termination as
above rules out infinitely many steps. By (7) the endpoint
cannot be nef. Thus some small step fails. 

\subsection{The wall and the prescribed orders}\label{graph:8}

At a missing second step every floor degree is nonpositive,
and \(z_i>0\) for some negative component. Remove the images of
zero components near a failed point. Approximate the barycentric
coefficients of \(U\) by positive rationals and let \(\lambda\)
be the new parameter at this ray, computed from its two degrees.
Keep positivity and the signs at the finitely many preceding steps
for the adjoint plus \(\lambda H_2\). These signs were strict because
in the first program the added term has degree zero, and in the
second every earlier parameter was strictly larger.

On the initial resolution represent \(H_2\) by
\[
       L_0=\frac1N\sum_{j=1}^N(\operatorname{div}_M h_j-Z)
\]
for general combinations of generators of \(\mathfrak m_z\).
These residuals are free. Choose the two families of generators
to have minimal orders on the finite list of \(E_i\) and to
meet no generic stratum of the fixed reduced support. They can
be diluted simultaneously by \S\ref{pre:dilution}. More precisely,
choose the ample coefficients before the averages. Use the numerical
upper bound for the parameter in the second program at its start,
or, after the finite prefix, increase both numbers of general
members as necessary. Their classes and the principal expressions
on every model of this prefix are unchanged. The old steps are
still negative and hence preserve dlt for the new representative.
This gives dlt on the failed source for the wall pair including
\(\lambda L_0\), with the same floor.

Write \(S_i\) for the surviving negative components, and set
\(q_i=Q(S_i),\ B_i=B(S_i)\). The wall identity is
\[
        \sum_i (q_i-B_i-td_i-\tau_i-\lambda z_i)
                         S_i\cdot R=0.                           \tag{8}
\]
Make the replacements of \S\ref{graph:1}. Each time (1) and projection to
the preceding ray carry (8) to the new contracted curves.
The last floor \(F\) maps to \(z\), since its centre is in
all the previous negative components. If \(r_i\) are its
monomial orders and \(v=\ord_F\), this gives
\[
       Q(v)-B(v)-t v(I)
         =\sum_i r_i\tau_i+\lambda\sum_i r_i z_i>0.
\]
Indeed each averaged generator has order \(\sum r_i d_i\),
since its residual misses the generic stratum. All members of
\(I\) have at least this order by effectivity. The same
calculation applies to the individual marks and point terms.
The last wall pair is plt, the only remaining floor being \(F\).
Drop the auxiliary terms. All nonexceptional markings now
have the form \(\operatorname{div}f-v(f)F\). Removing them gives
a bare failed chart with \(K+F\sim_{\Q}Q(v)F\) by the fixed
principal expression. Its only new prime is \(F\), so (5)
applies after shrinking. The floor image contains the point
of every new character. It maps to \(z\), so all prescribed
values have been retained. The new character need not extend
the previous one on the whole complement.

\subsection{Cofinality of the successive charts}\label{graph:9}

In an infinite tower put \(C_i=\Gamma(W_i-D_i,\mathcal O)\),
\(A_i=\Gamma(W_i,\mathcal O)\), and \(R_i=(A_i)_{w_i}\).
Use (5) at every step, recording also all ordinary principal
shrinkings at the marked points. The maps of local rings are local.
All \(C_i\) are localizations of \(C_0\) by finite lists, with each
denominator a unit on every sufficiently late chart. For the latter
statement, clear the previous denominators of each new element
being inverted, in chronological order.

At step \(i\) prescribe generators over \(A_0\) of
\(A_0((i+1)D_0)\). These functions belong to \(C_i\) by (5).
One may include any further finite list at each step. Then
\[
    C_0\subseteq\bigcup_i A_i=\bigcup_i C_i,\qquad
    R:=\bigcup_i R_i=(C_0)_{\ker\chi}                              \tag{9}
\]
for a character \(\chi:C_0\to k\) over \(w_0\). In fact the
prescriptions put every element of \(C_0\) in some \(A_i\), since
the pole order along the old prime is finite. The inverses of
the recorded denominators are also present, giving the first
formula. The evaluations at the marked points agree on this
union and define \(\chi\) by restriction. Any element of \(C_0\)
with nonzero evaluation is inverted in the corresponding local ring.
Conversely all denominators in the local rings have nonzero evaluation
after clearing the recorded denominators. This proves (9).

\groupheading{Excluding the sequence}

\section{Discrepancy, discrete valuations and residual valuations}
\label{val:section}

\subsection{Discrepancy and pointwise limits}\label{val:basic}

Let \(K\) be a function field of transcendence degree \(n\) over
an algebraically closed field \(k\) of characteristic \(p>0\).
Use real valuations of \(K\) trivial on \(k\), written additively
with \(v(0)=+\infty\). We allow the trivial valuation. In homogeneous
inequalities in this section we allow a divisorial valuation to be
a positive multiple of the order of a prime divisor. An absolute
discrepancy bound such as \(\epsilon\)-lc always refers to the
unscaled orders of prime divisors.
All the models here are of finite type over \(k\), or obtained by
localization as explained below. We use log resolutions and
principalization in dimensions at most \(n\).

For a subpair \((X,\Delta)\) with real Cartier adjoint and a
valuation with centre on \(X\), take smooth proper birational
models \(\pi:Y\to X\) and reduced simple normal crossings divisors
\(R=\sum R_i\) containing the exceptional and crepant boundary
support. Write \(K_Y+\Delta_Y=\pi^*(K_X+\Delta)\). Define
\begin{equation}\label{val:sup}
 A_{X,\Delta}(v)=
 \sup_{Y,R}\sum_i (1-\operatorname{coeff}_{R_i}\Delta_Y)v(R_i).
\end{equation}
An equation at the centre gives the value of a Cartier divisor.
This convention is linear in real Cartier divisors. We write
\(A_X=A_{X,0}\) for smooth \(X\). The trivial valuation has
discrepancy zero. We record the properties of this definition
used below.

On a smooth \(Y\) the ordinary discrepancy of a divisorial
valuation \(v\) is at least the sum of its values on the components
of a reduced simple normal crossings divisor through its centre.
Indeed divide a regular volume form in adapted parameters by the
product of the branch parameters. Its pullback to a smooth model
displaying the prime has at worst a simple pole there. Each logarithmic
differential is a regular differential plus a multiple of the
logarithmic differential of one uniformizer, and two occurrences
of the latter wedge to zero. This proves the inequality by taking
orders. The argument permits extra transverse regular parameters
in the sum. For a centre contained properly in a smooth stratum one
can choose such an additional parameter of positive value at the
generic point of the centre.

Consequently the expressions in \eqref{val:sup} increase on
dominating resolutions containing the total transformed support.
In fact the coefficient at a prime on the new model is at least the
sum of the old coefficients times the pullback multiplicities,
by the preceding bound with the old reduced support. Evaluating
effective differences on \(v\) proves the assertion. Common
resolutions give cofinality of models with any fixed extra
principalizations or support. This proves agreement with ordinary
discrepancy on divisorial valuations, since one can include the
prime itself and the same bound works on all models. It also gives
\begin{equation}\label{val:change}
 A_{X,\Delta}(v)=A_Y(v)-v(\Delta_Y).
\end{equation}
More generally, adding a principal correction to an adjoint
subtracts its value from discrepancy. An ideal term is treated
on a principalization, with \(v(I)\) the minimum on a generating
list. The formulas also hold between birational charts at a
valuation centred on both when the crepant expressions agree
there. To see this take the graph with a projective compactification
of the second chart over the first, then resolve with both supports.
The lift of the centre lies over the chart by separatedness.
Resolving graph closures of any further models and restricting
over this open computes the same two suprema. This argument also
shows that the smooth parameter bounds just proved are valid for
real valuations, using a local open around the centre.

In particular inequalities of the form \(A_{X,\Delta}\geq0\),
including fixed real weights on finitely many ideals or systems,
can be tested on a resolution principalizing them and then hold
for real valuations. When \((X,\Delta)\) is sub-klt, the discrepancy
of a nontrivial valuation is strictly positive. On a fixed smooth
resolution it dominates a positive multiple of \(A_Y\), since all
crepant coefficients are strictly less than one and
\(A_Y(v)\geq v(R)\). Positivity of \(A_Y\) follows by including a
parameter of positive value at the centre. For two fixed sub-klt
expressions on the same chart each discrepancy therefore dominates
a positive multiple of the other, by bounding the absolute values
of the coefficients on a common model.

Give valuations the topology of pointwise convergence on \(K^*\).
On valuations centred on \(X\), evaluation of any fixed Cartier
divisor on a proper birational model is continuous. For a convergent
net, from every subnet take a further subnet with centres in one
member of a finite affine cover trivializing the divisor. By
nonnegativity on the coordinate ring the limit has centre there,
necessarily the given lift. The same rational equation now computes
all the values. Thus \eqref{val:sup} is lower semicontinuous.
Values on a finite generating set and their minimum are continuous.

If \(X\) is proper over an affine birational base and the valuations
are centred there with uniformly bounded sub-klt discrepancy, they
have pointwise cluster limits. In fact for each nonzero regular
function \(f\) on the base,
\[
                   0\leq v(f)\leq C_f A_{X,\Delta}(v)
\]
by adding a small multiple of its divisor on a log resolution.
Quotients give bounded absolute values for every field element.
The valuation identities and inequalities are closed conditions
inside the product of the corresponding compact intervals.
Nonnegativity on the base gives the centre, and properness gives
its lift. If \(K\) is countable one can use subsequences.
The same argument works for a smooth affine variety with its
ordinary discrepancy. If the valuations are eventually centred
on each of a list of further affine charts, the limit is nonnegative
on each chart ring. A fixed positive lower bound on the value
of the generators of the maximal ideal of a specified point,
and value zero on units there, preserve that centre.

\begin{lemma}[Rational monomial approximation]\label{val:approx}
On a smooth variety \(Y\), a nontrivial centred valuation \(v\)
of finite discrepancy is a pointwise limit of divisorial valuations
\(v_\alpha\) whose centres are generizations of its centre, with
\(A_Y(v_\alpha)\leq A_Y(v)+o(1)\).
\end{lemma}

\begin{proof}
Include a fixed function of positive value in a given finite
list of nonzero functions. Take a smooth model as in
\eqref{val:sup} including all their divisors. At the generic
point of the stratum determined by the components through the
centre of \(v\), use their parameters \(x_i\) and the weights
\(v(x_i)>0\). Every function on the list is a monomial times
a unit at the original centre. Thus its prescribed value is
the corresponding linear combination of the weights. Replace
the weights by close positive rational numbers \(a_i\).
The monomial valuation has discrepancy
\(\sum_i a_i A_Y(\operatorname{ord}_{R_i})\).

For clarity, after clearing denominators one displays the
primitive integral weight vector by stratum blowups. In the
chart of a parameter of least positive weight, the other positive
weights decrease by this weight, with zero weights omitted.
The valuations of weight zero ratios at the new generic stratum
are those of units. The sum of positive integral weights strictly
decreases until there is just one. Reversing these charts gives
the weighted monomial order, since distinct monomials of equal
weight divided by one of them give distinct characters on the
generic torus of the new divisor. Equivalently the transformations
of the full exponent lattice are unimodular. The discrepancy
formula follows at each blowup from the codimension of the
stratum or from preservation of the reduced logarithmic volume
form. The original real combination is at most \(A_Y(v)\)
by \eqref{val:sup}. Taking larger finite lists and smaller
approximation errors gives the assertion.
\end{proof}

\subsection{Finite discrepancy and discreteness}\label{val:discrete}

We use the full field degree \([K:K^p]=p^n\). Indeed a separating
transcendence basis over the perfect field \(k\) gives a \(p\)-basis,
since the finite separable extension is linearly disjoint from
the extension obtained by taking \(p\)-th roots. For any field
basis \(b_i\) over \(K^p\) write
\[
                f=\sum_{i=1}^{p^n} b_i\vartheta_i(f)^p.
\]
The maps are additive and
\(\vartheta_i(z^pf)=z\vartheta_i(f)\).

\begin{lemma}[A bound for the coordinate projections]\label{val:cartier}
If \(v\) is centred on a smooth model \(M\) with \(A_M(v)<\infty\),
there is \(B\) independent of \(f\) such that
\[
             v(\vartheta_i(f))\geq v(f)/p-B
                           \quad(f\in K^*,\ 1\leq i\leq p^n).
\]
\end{lemma}

\begin{proof}
Choose a regular volume frame \(\omega\) on a smooth neighbourhood
of the centre. Each projection is of the form
\(\operatorname{Tr}_{\omega}(c_i\,\cdot)\) for a fixed \(c_i\in K^*\).
Indeed multiplication against a nonzero Frobenius trace gives a
nondegenerate pairing of the two \(p^n\)-dimensional Frobenius
modules over the field. The trace is nonzero by the monomial
formula in \S\ref{cmp:section}. At an unscaled divisorial order
\(w\) centred on this open write \(\omega=h\omega'\) in a
regular volume frame at its prime on a smooth higher model.
Then \(w(h)=A_M(w)-1\), and the multiplier in the latter frame is
\(h^{1-p}c_i\), by \(p^{-1}\)-linearity. A trace in a regular
frame sends an input of order \(k'\) to an output of order at
least \(\lfloor k'/p\rfloor\), by factoring out a \(p\)-th power.
Hence
\[
 p\,w(\vartheta_i(f))\geq w(f)+w(c_i)-(p-1)A_M(w).
\]
This is homogeneous in \(w\). For a nonzero output take a
resolution containing the divisors of \(f,c_i,\vartheta_i(f)\)
and the relative canonical support. Sum the inequalities at the
components through the centre with weights their values at \(v\).
The function values are exact and the discrepancy sum is at most
\(A_M(v)\). This gives the result for the finitely many projections.
\end{proof}

\begin{proposition}\label{val:dvr}
A nontrivial real valuation of \(K\) with discrete value group
and finite log discrepancy on a model where it has a centre is
divisorial up to scale.
\end{proposition}

\begin{proof}
Pass to a smooth model by \eqref{val:change} and let \(V\) be
the valuation ring, a DVR with uniformizer \(t\) and residue
field \(\kappa\). Multiply all the projections of
Lemma~\ref{val:cartier} by one element of sufficiently high value.
They then give an injective \(V\)-linear map
\(F_*V\hookrightarrow V^{p^n}\). Thus \(F_*V\) is finite free
of rank \(p^n\), by passing to the fraction field for the rank.
Reduction modulo \(t\) gives \(F_*(V/t^pV)\), whose filtration
has \(p\) successive quotients \(F_*\kappa\). Consequently
\[
                 p[\kappa:\kappa^p]=p^n .
\]
Any finite collection independent over \(\kappa^p\) remains
independent over the \(p\)-th powers in its finitely generated
subfield over \(k\). Hence \(\operatorname{trdeg}_k\kappa\geq n-1\).
Conversely lifts of algebraically independent residues together
with \(t\) are algebraically independent, by taking the least
power of \(t\) in a polynomial relation. Thus equality holds.

We recall why this realizes the prime. Lift a transcendence basis
of the residue field to \(y_1,\ldots,y_{n-1}\in V\). The field
\(K\) is finite over \(k(t,y_1,\ldots,y_{n-1})\).
The normalization of the polynomial ring in this extension is
finite and contained in \(V\). The centre lies over \((t)\), so
has height one. Its DVR is dominated by \(V\) in the same field
and therefore equals \(V\). Taking the normalized graph of a
projective compactification with the original model displays
this prime over the latter. Indeed the centre of \(V\) on the
graph lies over this generic point by properness and has the
same residue transcendence degree. A further resolution retains
the prime.
\end{proof}

\subsection{Perturbations at a divisorial limit}\label{val:residual}

Let \(W=\operatorname{Spec} A\) be normal affine with
\(k(W)=K\). For a prime divisor \(D\) put
\(C=\Gamma(W-D,\mathcal O)\). We make no finite generation
assumption on \(C\). Let \(M\to W\) be a smooth proper birational
model, \(J\) a smooth prime on \(M\), and \(\Theta\) a fixed real
divisor. For finitely many lists of functions and real coefficients
write
\[
       Q(v)=A_M(v)-v(\Theta),\qquad
       P_j(v)=\sum_l e_{jl}v(f_{jl})\qquad(0\leq j\leq N).
\]

\begin{proposition}[Residual valuation]\label{val:perturb}
Let \(q_J=Q(\operatorname{ord}_J)>0\) and
\(u=\operatorname{ord}_J/q_J\). Suppose
\[
        P_j(u)=1\quad(0\leq j\leq N),\qquad c u(b)=1
\]
for \(c>0,\ b\in C\), and suppose \(u\) is nonnegative on \(C\)
with residue character \(\chi:C\to k\). Let \(v_i\) be divisorial
valuations centred on \(M\) such that
\begin{equation}\label{val:limits}
 L_i=A_M(v_i)-v_i(J)>0,\qquad
 \frac{v_i(J)}{L_i}\longrightarrow+\infty,\qquad
 Q(v_i)\leq P_j(v_i)\quad(0\leq j\leq N).
\end{equation}
Assume for a fixed \(B\geq0\) that for each nonzero \(f\in\ker\chi\)
one has eventually
\begin{equation}\label{val:orders}
             v_i(f)-c u(f)v_i(b)\ \geq\ -B u(f)L_i .
\end{equation}
The first index may depend on \(f\). Then for every sufficiently
small positive rational \(s\) there is a finite-discrepancy
valuation \(w_s\) centred on \(M\), nonnegative on \(C\) with
residue \(\chi\), which is not proportional to \(u\) and satisfies
\[
                     0<Q(w_s)\leq P_j(w_s)\quad(0\leq j\leq N).
\]
\end{proposition}

\begin{proof}
We first extract a valuation on the function field of \(J\).
The centres are eventually on \(J\). Pass to a subsequence
whose centres lie in a single affine open \(M_0\) with \'etale
coordinates \((t,y_1,\ldots,y_{n-1})\) where \(t=0\) cuts out
\(J_0=J\cap M_0\). Use a finite cover on which the components
of \(\Theta\) have equations as well. Consider the two \'etale
maps
\[
 M_0\ \xleftarrow{\ \phi\ }\
    M_0\times_{\mathbb A^{n-1}_y}J_0
           \ \xrightarrow{\ \psi\ }\ J_0\times\mathbb A^1_t .
\]
The first map is a base change of the coordinate map on \(J_0\)
and the second one of that on \(M_0\). The diagonal in the fibre
at \(t=0\) is open and closed by \'etaleness and separatedness.
Retain an open \(M'\) of the integral component containing it
so that this fibre is exactly \(J_0\). Denote the projection
\(M'\to J_0\) by \(\pi\).

Lift \(v_i\) by \(\phi\) to a valuation \(\widetilde v_i\) with
centre the diagonal point above its centre. Indeed the map from
the completed DVR of the prime lifts at this point by formal
\'etaleness, using successive lifts in the complete local ring
on an affine neighbourhood. The generic point maps to the generic
point since \(\phi\) is dominant and quasi-finite. Restricting the
order of the completed DVR to \(k(M')\) gives the desired lift.
The extension is finite, so this valuation is again divisorial.
Here and below in a finite field extension the value group index
and residue degree are finite, by the independence of products of
representatives of distinct value cosets and lifts of independent
residue classes. Thus divisoriality passes in both directions by
the height-one realization in Proposition~\ref{val:dvr}.

Discrepancy is unchanged under such an \'etale lift, with the
same scaling on the restricted valuation. In fact take a smooth
proper model displaying the downstairs prime and base change by
the \'etale map. The upstairs centre lies over the generic point
of the prime. The local ring there is \'etale over its DVR,
hence a DVR with the same uniformizer. The relative canonical
divisor pulls back by \'etaleness. This argument applies to
both maps above for any divisorial valuation centred on their
common source.

Via \(\pi\) put \(\mu_i=L_i^{-1}\widetilde v_i|_{k(J)}\).
These valuations have centre on \(J_0\) and may be trivial. We
claim
\begin{equation}\label{val:res-A}
                         A_{J_0}(\mu_i)\leq1 .
\end{equation}
Take any smooth test model of \(J_0\) in \eqref{val:sup}, form
its product with the \(t\)-line and base change by \(\psi\).
The component dominating \(M'\) is smooth and proper birational
over \(M'\). The pulled-back crossings and \(t=0\) have simple
normal crossings, with the original relative canonical coefficients
on the pulled-back primes and zero relative coefficient on
\(t=0\). The discrepancy sum for \(\widetilde v_i\) is therefore
\(v_i(J)\) plus \(L_i\) times the discrepancy sum for \(\mu_i\).
It is bounded by \(A_M(v_i)\). Taking the supremum gives
\eqref{val:res-A}.

By \S\ref{val:basic}, after passing to a subnet there is a
pointwise limit \(\mu\) centred on \(J_0\) with
\(A_{J_0}(\mu)\leq1\). For \(f\in K^*\) set
\[
             n_f=\operatorname{ord}_J f,\qquad
             f_0=(f t^{-n_f})|_J\in k(J)^* .
\]
For each fixed \(f\) one has eventually the exact formula
\begin{equation}\label{val:lead}
              v_i(f)=n_f v_i(J)+L_i\mu_i(f_0).
\end{equation}
Indeed write \(f t^{-n_f}\) as a quotient of two regular functions
on \(M_0\) nonzero generically on \(J_0\), using the local ring
at its generic point. For either function \(a\) the difference
\(\phi^*a-\pi^*(a|_{J_0})\) is divisible by \(t\).
The value of \(\mu_i(a|_{J_0})\) is bounded independently of \(i\)
by \eqref{val:res-A} and resolution of this fixed divisor.
Thus \(L_i\mu_i(a|_{J_0})<v_i(J)\) eventually. The nonarchimedean
inequality gives equality of the values of the two regular functions,
proving \eqref{val:lead}.

On \(M_0\) write \(\Theta=\theta J+\sum_a\theta_a D_a\) with
local equations \(g_a\) for the other components. Put
\[
 T(\mu)=\sum_a\theta_a\mu(g_a|_{J_0}),\qquad
 P_j^0(\mu)=\sum_l e_{jl}\mu((f_{jl})_0).
\]
In \eqref{val:limits} the coefficients of \(v_i(J)\) on both
sides are \(1-\theta=P_j(\operatorname{ord}_J)\).
Using \eqref{val:lead}, subtract, divide by \(L_i\), and take
the limit to obtain
\begin{equation}\label{val:profiles}
                 1-T(\mu)\leq P_j^0(\mu)\qquad(0\leq j\leq N).
\end{equation}
In particular \(\mu\) is nontrivial. Also \(c u(f)n_b=n_f\).
From \eqref{val:orders} we get for \(n_f>0,\ f\in C\)
\[
              \mu(f_0)\geq u(f)\big(c\mu(b_0)-B\big).
\]
For \(n_f=0\) the leading coefficient is a nonzero constant.
There is consequently one \(B'\geq0\) with
\begin{equation}\label{val:initial}
             \mu(f_0)\geq -B'n_f\qquad(0\ne f\in C).
\end{equation}
The passage to the limit used eventual inequalities separately
for each \(f\).

\medskip\noindent
\textit{Extension in the normal direction.}
Let \(\xi\) be the centre of \(\mu\) on \(J_0\), also denoting
by \(\xi\) the corresponding point of the diagonal. The map
\(\psi\) gives an embedding
\[
      \mathcal O_{M',\xi}\lhook\joinrel\longrightarrow
                            \mathcal O_{J_0,\xi}[[t]] .
\]
The reductions modulo \(t^l\) agree by formal \'etaleness and
the isomorphism at \(t=0\). The kernel into the completion
vanishes by Krull intersection. For \(s>0\) use on this series ring
the valuation
\begin{equation}\label{val:series}
      \sum_{r\geq0} a_r t^r\longmapsto
           \min_{a_r\ne0}\big(r+s\mu(a_r)\big).
\end{equation}
The minimum exists for nonzero series because the coefficients
have nonnegative value. For multiplication take the least exponent
achieving each minimum. At the sum of these exponents the product
of the chosen coefficients is the unique term of minimum weight,
so it cannot cancel. The inequality for addition is immediate.
Extend to fractions and restrict along \(\phi\) to obtain \(w_s\)
on \(K\), centred on \(M_0\). For each fixed \(f\in K^*\), apply
the formula to a numerator and denominator as for
\eqref{val:lead}. For sufficiently small \(s\) their nonzero
constant coefficients have weight below one, so
\begin{equation}\label{val:fixed}
                  w_s(f)=n_f+s\mu(f_0).
\end{equation}
In particular \(w_s(J)=1\). Lift any element of \(k(J)^*\) with
nonzero \(\mu\)-value to a unit at the generic point of \(J\)
on \(M_0\). Its value in \eqref{val:fixed} rules out proportionality
to \(u\) for all sufficiently small \(s\).

We claim that for rational \(s>0\)
\begin{equation}\label{val:series-A}
                    A_M(w_s)\leq 1+sA_{J_0}(\mu).
\end{equation}
Use the rational monomial approximations \(\mu_\alpha\) of
Lemma~\ref{val:approx} on \(J_0\). They are nonnegative on
\(\mathcal O_{J_0,\xi}\). On the product of each approximating
model with the affine line take the rational monomial valuation
with the same weights multiplied by \(s\), and weight one on \(t\).
It is divisorial up to scaling and has discrepancy
\(1+sA_{J_0}(\mu_\alpha)\) over the initial product. On \'etale
base change via \(\psi\), take the corresponding stratum in
\(t=0\), which is identified with the old one. The relative
canonical coefficients and weights are unchanged. Restriction by
\(\phi\) gives the same discrepancy over \(M_0\) by the \'etale
calculation.

These valuations compute \eqref{val:series} with \(\mu_\alpha\)
on the indicated local ring. For finite polynomials the different
powers of \(t\) give distinct terms in the weighted polynomial
ring of initial forms, even when their weights tie. Truncation
modulo \(t^l\) leaves an error of order at least \(l\) since the
centres are generizations of \(\xi\). For each given series,
one nonzero coefficient bounds the minimum on a tail, so a
single finite truncation suffices there. The resulting valuations
converge pointwise on the local ring and then on fractions.
Lower semicontinuity proves \eqref{val:series-A}.

Now \eqref{val:fixed} on the fixed finite lists,
\eqref{val:profiles} and \eqref{val:series-A} give
\[
 \begin{split}
 Q(w_s)&\leq 1-\theta+s\big(A_{J_0}(\mu)-T(\mu)\big)\\
       &\leq 1-\theta+s P_j^0(\mu)=P_j(w_s).
 \end{split}
\]
Also \(A_M(w_s)\geq w_s(J)=1\), so
\(Q(w_s)\geq1-\theta-sT(\mu)>0\) for small \(s\).

\medskip\noindent
\textit{Uniformity over the complement ring.}
The smallness condition in \eqref{val:fixed} depends on \(f\).
To obtain a single \(s\) for nonnegativity on \(C\), consider the
induced embedding \(K\subset k(J)((t))\). The coordinates \(y_j\)
map to constant series equal to their restrictions \(\bar y_j\),
by the defining fibre product. The tuple \((t,y)\) is a \(p\)-basis
of \(K\) and \(\bar y\) is one of \(k(J)\) by \'etaleness over
the perfect ground field. For \(q=p^e\) write
\[
 f=\sum_{0\leq\gamma_j<q}(t,y)^\gamma
                                      \vartheta_{q,\gamma}(f)^q.
\]
There is one \(0\ne d_0\in A\) such that
\begin{equation}\label{val:multiplier}
                   d_0^2\vartheta_{q,\gamma}(C)\subset C
                               \qquad(e\geq1,\ \text{all }\gamma).
\end{equation}
Indeed \(F_*A\) is finite over \(A\), by finite type over the
perfect field. Clear the values of all the first projections
on finitely many generators by \(d_0\). The resulting maps
preserve each localization, since a denominator can first be
made a \(p\)-th power, and therefore they preserve sections
on \(W-D\). If \(d_0^2z\in C\), then \(d_0^p z\in C\), so
\[
 d_0^2\vartheta_{p,\gamma}(z)
                =d_0\vartheta_{p,\gamma}(d_0^p z)\in C .
\]
Iteration selects the base-\(p\) digits of the exponent vector
in order from the least significant, proving \eqref{val:multiplier}.

Write \(0\ne f\in\ker\chi\) as
\(\sum_{r\geq1}a_rt^r\) in \(k(J)[[t]]\). For a nonzero coefficient
take the least power \(q=p^e>r\), so \(q\leq pr\), and write
\(a_r=\sum_\beta\bar y^\beta z_\beta^q\) with individual exponents
below \(q\). Whenever \(z_\beta\ne0\), the function
\(\vartheta_{q,(r,\beta)}(f)\) has \(J\)-order zero and residue
\(z_\beta\). Indeed grouping the Laurent series by exponent modulo
\(q\) and then by residue basis gives a unique such expansion
over \(q\)-th powers in \(k(J)((t))\), so agrees with the expansion
from \(K\). There are no negative exponents in this input and
\(r<q\). Applying \eqref{val:initial} to the projection multiplied
by \(d_0^2\) gives
\[
     \mu(z_\beta)\geq-2B'n_{d_0}-2\mu((d_0)_0)\geq-C_1
\]
for a fixed \(C_1\geq0\). The \(\bar y_j\) are regular at
\(\xi\). Hence \(\mu(a_r)\geq-C_1q\geq-pC_1r\), uniformly in
the function and exponent.

Take \(s>0\) with \(spC_1<1\). Each term has weight at least
\(r(1-spC_1)>0\), tending to infinity with \(r\). The minimum
rule computes \(w_s(f)\) even when the coefficients do not lie
in \(\mathcal O_{J_0,\xi}\). Multiply by a denominator from
\(\mathcal O_{M',\xi}\) making the product regular. The minimum
is multiplicative for series with these weights tending to
infinity by the same least-exponent proof. Dividing gives the
claim. Thus \(w_s(f)>0\) on every nonzero kernel element.
Subtracting \(\chi(f)\) from any \(f\in C\) proves nonnegativity
and the residue assertion simultaneously.
\end{proof}

\begin{remark}[Localization over a smooth base]\label{val:generic}
Let the affine diagram be localized over the generic point of a
smooth integral \(k\)-variety \(U\) with field \(K_0=k(U)\).
Keep \(K\) for the total function field and \(n=\operatorname{trdeg}_k K\).
Use valuations trivial on \(K_0^*\), a horizontal prime \(J\), and
the total discrepancy expressions. The preceding arguments remain
valid if \(C\) denotes the localized complement ring and its
character takes values algebraic over \(K_0\). In this case the
conclusion about residue means equality of the kernel and hence
identification of the image fields over \(K_0\).

Indeed each fixed proper test model and finite set of functions
can be treated on a spread, shrinking separately for each test.
Conversely the horizontal part of a resolved total test has the
same values and coefficients after localization. All components
removed over a proper closed subset of \(U\) have value zero.
The product compactness argument preserves triviality on \(K_0^*\),
and the height-one realization of a discrete valuation gives a
horizontal prime. The proof of Proposition~\ref{val:perturb} uses
\'etale coordinates on the smooth total model over \(k\). The
diagonal centres on \(J_0\) lie over the generic point of \(U\),
so all nonzero base functions are units there. The same is true
for the centre of the limiting residual valuation, by triviality
on \(K_0^*\). Thus \(w_s\) is trivial on \(K_0^*\) as well.
No relative \'etale coordinates are required. The \(p\)-bases
in the argument have sizes \(n\) and \(n-1\). Clear the first
projections on an affine spread and then localize, yielding
\eqref{val:multiplier} with the same multiplier in all degrees.

If \(n_f=0\) and \(f\in C\), the initial coefficient \(f_0\)
is nonzero algebraic over \(K_0\), so \(\mu(f_0)=0\) by its
minimal polynomial. This proves \eqref{val:initial} in this
case too. The uniform calculation gives positivity on nonzero
elements of the kernel. For \(f\) with nonzero residue, let \(P\)
be the monic minimal polynomial of the residue over \(K_0\).
It has nonzero constant term. Then \(P(f)\) vanishes or has
positive value. Either strict sign of \(w_s(f)\) would make the
constant or leading term uniquely of least value at most zero.
Thus \(w_s(f)=0\), which proves the claim including inseparable
residues.
\end{remark}

\section{Point ideals, thresholds and isolation}\label{sec:points}
\subsection{The fixed discrepancy}\label{pt:1}

Work over a countable algebraically closed field of infinite
transcendence degree. Put \(L=2(n-1)\).
Start with the bare chart \((X,S)\to W\) constructed in
\S\ref{graph:3}. Fix its expression for \(K_X+(1-q)S\)
as a rational principal divisor, where
\(K_X+S\sim_{\Q}qS\), \(q>0\). Use \(Q\) for log discrepancy
against this subpair. On the next chart the crepant trace is
again a bare subpair by \S\ref{graph:8}. The comparison on
each chart is that of \S\ref{cmp:section}. Inversion is
proved in \S\ref{pre:inversion}. In the tree of available
charts allow all transitions and all choices of new character
in \S\ref{sec:graphs}, with any permitted marks and finite lists.
In particular the definition of descendant is independent of
the background chosen to compute a supremum.
For a chart \(Y\) (denoting the whole diagram) write \(\mathfrak m_Y\)
for the maximal ideal of its marked point on its affine base.
Orders on this ideal are minima on finite generating sets. On
descendants, old point ideals are contained in new ones. Valuations
centred on the later source have centres on every earlier source by
properness over the earlier affine base. In particular discrepancies
are computed from the same principal expression throughout. The
boundary \((1-q)S\) is allowed to be negative.

\subsection{A single transition with a system}\label{pt:2}

Let \(B(v)=\sum e_i v(f_i)\) for regular nonzero functions on
the starting affine base and nonnegative rational coefficients.
Suppose \(Q-B\) is sub-klt there on the small source. On the current
chart \(X\) let \(I\subseteq\mathfrak m_X\) be a nonzero ideal,
and suppose
\[
                 Q-B-t v(I)>0
\]
on divisorial valuations centred on this source, for \(t>0\)
rational. Here and below strict discrepancy inequalities for
fixed data have a uniform proportional margin on a log resolution.

Make a graph transition with any additional finite prescriptions.
On the new chart \(Y\) put \(v=\operatorname{ord}_{S_Y}\),
\(d=v(I)>0\). Write \(G_I\) for the system of residual shifts of
the order-\(d\) members of a generating vector space of \(I\),
on either normalized floor or comparison model. We always use
the ideal of the system, so on higher models one takes minima of
the orders of its members. The analogous shifts of the individual
marks will be denoted by \(B_G\). We have
\[
   Q(v)>B(v)+td,\qquad
   (S_Y^\nu,\Delta_Y+B_G+tG_I),\quad
   (T_Y,\Lambda_Y+B_G+tG_I)\quad\text{both klt}.                 \tag{1}
\]

Indeed use \S\ref{graph:5}--\S\ref{graph:8}. The floor adjunction
of the surviving wall boundary is klt. Drop the point terms and
the ample correction. Each residual marking is the restriction of
\(\operatorname{div}(f)-v(f)S_Y\). The average of generators has
every member of order \(d\). The graph difference for the
marked adjoint on the normalized floor and its comparison is
the bare effective difference multiplied by
\(Q(v)-B(v)-td>0\), by \eqref{cmp:bare} and \eqref{cmp:graph}.
Thus klt holds on the comparison as well. Passing from the
average to the system decreases orders. The order-\(d\)
residues form a linear space in a common frame, with the
higher-order members giving zero. In particular their differences
as divisors are integral principal, and the simultaneous fractional
bounds hold on both models. Applying \S\ref{budget:5} to the average
after dropping the individual marks gives \(t\le L\).

\subsection{Rounding on a descendant}\label{pt:3}

For fixed \(B\) and a starting chart define
\[
   s_X(B)=\inf_{v(\mathfrak m_X)>0}
             \frac{Q(v)-B(v)}{v(\mathfrak m_X)},\qquad
   c_B=\sup_X s_X(B),                                             \tag{2}
\]
where the infimum is over divisorial valuations centred on the
source and the supremum includes the start and all its descendants.
The individual thresholds are positive, computed on a resolution,
and at most \(L\) by \S\ref{pt:2} with \(I=\mathfrak m_X\). They are
nondecreasing along every chain, by inclusion of ideals and
properness. No attainment of the supremum is assumed.

For this fixed background choose a gap \(0<\rho_B<c_B\) so that
a threshold of the two kinds in (1) greater than \(c_B-\rho_B\)
is at least \(c_B\). This uses ACC with the system allowed to
vary. On a chart with \(s_X(B)>c_B-\rho_B\) use \S\ref{pt:2} with
\(I=\mathfrak m_X\) and \(c_B-\rho_B<t<s_X(B)\).
Then on the successor both pairs in (1) are lc at \(c_B\), and
\[
                     Q(v)\le B(v)+c_B v(I).                     \tag{3}
\]
In fact the following proof of (3) needs only lc of the floor
pair at \(c_B\) and the upper bound \(s_Y(B)\le c_B\).

For inversion with a system, first decrease all the marks
proportionally to make the floor pair klt. Choose a sufficiently
diluted average of order-minimal members making the same
adjunction klt, by principalizing the residual system and using
the moving estimate of \S\ref{pre:dilution}. Apply ordinary inversion and take
limits on a resolution. The residual ideal upstairs on the small
source is computed by subtracting \(d S_Y\) from the principal
divisors of generators. One can use a general basis all of whose
members have minimal order and which spans the original generating
space. Thus its order at \(w\) is \(w(I)-d w(S_Y)\), by linearity
of the system and the valuation inequality. Inversion gives
near the floor
\[
     Q(w)-B(w)-c_B w(I)\ \ge         (Q(v)-B(v)-c_Bd)\,w(S_Y).                               \tag{4}
\]
Here the principal residuals and their average have no floor
component. All valuations testing \(s_Y(B)\) have centre in the
floor. If the parenthesis is strictly positive, the left side is
strictly positive there. A resolution principalizing both point
ideals gives a uniform positive gain for the \textbf{new} ideal.
Indeed near the marked fibre the inequality is nonnegative also
on components of zero new-ideal order, and there are only finitely
many components of positive new-ideal order. Since
\(w(\mathfrak m_Y)\le w(I)\), this gives \(s_Y(B)>c_B\),
a contradiction. This is where control of the complement of the
floor is avoided.

For every finite-discrepancy valuation \(w\) nonnegative on the
new complement ring and centred over the new marked point one has
\[
                       Q(w)\ge B(w)+c_B w(I).                    \tag{5}
\]
When (3) is equality use (4). Here is the strict case with a useful strengthening.
On this last chart, for any nonzero \(f\) in the complement
write \(a_f=\ord_{S_Y}f\) and
\(M_f=\operatorname{div}f-a_f S_Y\), effective even for
\(a_f<0\). Write \(G_f\) for its comparison. Suppose that the sum of
the weighted orders of the marks, counting the system at its minimum,
strictly exceeds \(Q(v)\) and that the weights give an lc pair on
the comparison. They may include any further single complementary
functions. Decrease the weights slightly and approximate by rationals
to retain strictness and make the comparison klt. Use a diluted
average of order-minimal generators to realize klt for a system,
by \S\ref{pre:dilution} on a principalization. Denote all the
resulting weights by \(b_f\), and put
\(\theta=\sum b_f a_f-Q(v)>0\).

Choose \(m\) sufficiently divisible with \(mH\) Cartier on the
comparison. By \eqref{cmp:conductor} the generated sections of
\(\mathcal I\mathcal O_T(mH)\) lift. Take \(N'\) general
sections in a finite generating space and choose lifts \(l_j\).
The rational functions \(l_j\) in the grading by \(S_Y\) have
pole order \(m\) there, with no other poles. Their leading
divisors are \(G_{l_j}\). On a fixed principalization of the
nonzero ideal \(\mathcal I\), its coefficient \(\theta/m\)
is small for \(m\) large. The remaining system is free, so for
\(N'\) large the comparison with boundary
\[
       \Lambda+\sum b_fG_f+
                       \frac{\theta}{mN'}\sum G_{l_j}
\]
is klt by the same dilution estimate. The sum of the weighted
orders now equals \(Q(v)\). Therefore the graph difference is
zero. By inversion, the corresponding effective residuals on the
ambient variety, added to the unit floor, give a plt pair near
that floor. Evaluating at \(w\) cancels the floor coefficient
and gives
\[
     Q(w)\ge\sum b_fw(f)+\frac{\theta}{mN'}\sum w(l_j)
             \ge\sum b_fw(f).
\]
Every lifted function belongs to the complement ring. Replace
the average by the minimum and take limits. This proves (5)
and proves the supporting inequality for every nearby lc row
satisfying the strict order inequality, including an extra
individual shift.

\subsection{The supremum persists and is rational}\label{pt:4}

Fix one transition \(X\to Y\) as in \S\ref{pt:3}, writing the arrow in
chronological order. On the whole subtree starting at \(Y\),
the supremum in (2) is the same \(c_B\). To prove this, let
\(Z\) be any descendant including \(Y\) and let \(a\) be the
supremum on its subtree. All individual thresholds there are
at least \(s_X(B)>c_B-\rho_B\). Make successive transitions
using the current point ideal and a coefficient in that gap
below the current individual threshold. Prescribe generators of
successive pole modules of the complement of \(Z\), as in
\S\ref{graph:9}. On every successor both comparisons are lc
at \(c_B\), hence at \(a\). Apply the proof of (3) at \(a\).
For each new floor order \(v_i\) we obtain
\[
          Q(v_i)-B(v_i)\le a v_i(\mathfrak m_{i-1}).
\]
Normalize the left side to one. There is a cluster valuation
\(u\) with \(Q(u)-B(u)\le1\) by compactness and lower
semicontinuity as in \S\ref{val:basic}.
Indeed \(Q-B\) dominates a positive multiple of \(Q\) on the
fixed start by resolution, and every fixed regular function has
order bounded by a constant times \(Q\) there. A function in
the maximal ideal of any one chart has value at least \(1/a\)
on this limit, since it belongs to the later point ideals.
Cofinality therefore gives a valuation dominating the successive
local rings, nonnegative on their complement rings. Even when
we restart at \(Z\ne Y\), the complement ring of \(Y\) embeds
in that of \(Z\) by localization, and \(I\subseteq\mathfrak m_Z\).
Thus \(u(I)\ge1/a\) and we may apply (5) on \(Y\), obtaining
\[
               1\ge Q(u)-B(u)\ge c_B u(I)\ge c_B/a.
\]
This proves persistence and equality throughout. The construction
works from every further descendant of \(Y\).

In the equality case of (3), \(c_B\) is rational directly. In
the strict case it is the threshold of the system on \(T_Y\)
with background \(B_G\). Otherwise increase its coefficient
slightly in (5), keeping the strict sign, contradicting the
equalities just proved. Resolution gives rationality again.

\subsection{Marking all functions}\label{pt:5}

Begin with \(B_0=0\) and apply \S\ref{pt:3}. Write \(c_j,\rho_j\) for
the supremum and gap for background \(B_j\), and \(I_j\) for
the actual point ideal used in the selected transition of that
stage. Use the first selected successor as the initial chart
for the complement ring \(C\). List all its nonzero functions,
possible by countability. At stage \(j+1\) prescribe the next
function \(f_{j+1}\) by a graph transition, also prescribing
generators of the next pole module for cofinality. These preliminary
transitions need no marking. At the resulting start choose
\(e_{j+1}>0\) rational so small that
\[
 B_{j+1}=B_j+e_{j+1}v(f_{j+1}),\qquad
           e_{j+1}v(f_{j+1})\le\delta_j(Q-B_j)
\]
for valuations centred on that start. This is possible by
resolution. Require \(\sum\delta_j<1/2\), so \(Q-B_j\ge Q/2\)
on all relevant later charts. By persistence and (2),
\[
                      (1-\delta_j)c_j\le c_{j+1}\le c_j.
\]
Choose the loss smaller than
\(2^{-j-2}\min_{h\le j}\rho_h\). At stage \(k\), choose a
descendant and a coefficient \(t<s_X(B_k)\) above all
\(c_j-\rho_j\), \(j\le k\). Apply \S\ref{pt:2} to \(I_k=\mathfrak m_X\).
The construction of the selected successors thus continues
indefinitely. The selected ideals are nested after pullback.
Dropping later marks in (1) and rounding for each earlier
background gives, for the order \(v_k\) of this successor,
\[
 \begin{split}
 &\text{both comparisons lc for }(B_j)_G+c_jG_{I_k},\\
 &Q(v_k)\le B_j(v_k)+c_jv_k(I_k)\qquad (0\le j\le k).           
 \end{split}\tag{6}
\]
Indeed for the second line use (4) and the earlier supremum
bound for the new point ideal. The ideal in \textbf{every} row of
(6) is the current one.

Take a cluster \(u\) of the \(v_k/Q(v_k)\). A function in any
earlier point ideal has normalized value at least \(1/(2c_0)\)
eventually by (6). Consequently \(u\) has the cofinal residue
character \(\chi\) on \(C\), dominates all the local rings and
is nonnegative on every complement. For fixed \(j\le l\) use
(5) at stage \(j\), and (6) with \(I_l\subseteq I_k\) for
\(k\ge l\). Continuity of minima on finite generating sets gives
\[
 1\ge Q(u)\ge B_j(u)+c_j u(I_j)
             \ge B_j(u)+c_j u(I_l)\ge1.                         \tag{7}
\]
It follows that
\[
      Q(u)=1,\qquad u(I_j)=1/c_0,\qquad
      u(f_j)=\frac{c_{j-1}-c_j}{e_j c_0}\quad(j\ge1).
\]
In fact the value of every nonzero element in the character
ideal is at least \(1/c_0\), by eventual membership. All values
on the function field are rational by subtraction.

If any selected last row of (6) is equality in its order
inequality, (4) and (7) make \(u\) an lc valuation on the fixed
ambient resolution with that system principalized. It is
monomial on the coefficient-one complex. To recall the reason,
the log smooth bound forces its centre to be a generic stratum
of the unit components and all positive weights to be on these
components. The weights are rational, so blowing up the stratum
and subtracting the least weight from the others eventually
leaves a single positive weight. At each stage the same bound
forces the new centre to be the generic stratum. Thus \(u\)
is divisorial up to scale.

If the selected last rows are strict, apply
the simultaneous place and denominator statements of \ref{sys:chart} and \ref{sys:main} on each selected ample model.
The rows use the one system \(G_{I_k}\), of assigned value
\(1/c_0\), and the individual functions of values given by (7).
For clarity, generators of the point system may be chosen
simultaneously minimal for \(v_k\) and for \(u\) by general linear
combination. The weight inequalities on the comparison model
are (6), and (5) in its strict form supplies the supporting
inequality needed there, including for a perturbation by a
single additional shift. The triangular weights are independent
of \(k\), with first column \(c_j\) and the individual positive
weights \(e_i\) for \(i\le j\). Omitting functions of value
zero and their diagonal rows is harmless, since their addition
did not change the supremum. More explicitly a regular marked
function of value zero is a unit at the corresponding marked point
by the positive gap, so has order zero on all subsequent selected
floors. Thus dropping it preserves the strict order inequality. The system and individual shifts
satisfy the simultaneous fractional bound by the comparison.
Thus the denominators of all values are bounded. The finite
discrepancy Cartier projection argument in
\ref{val:discrete} applies in any
dimension, with \(n\) elements of a separating basis. It makes
\(u\) divisorial up to scale in this case too.

\subsection{A finite list and a perturbation}\label{pt:6}

Write \(u=\operatorname{ord}_J/Q(\operatorname{ord}_J)\) for a
prime on a smooth model. Take \(N\) sufficiently large that
the first \(N\) functions contain numerators and denominators
of the coordinate generators of an affine neighbourhood of the
generic point of \(J\), including a local equation of \(J\).
Use the affine base of the first selected chart for these
fractions. Choose a basis of generators \(b_i\) of \(I_N\)
all having \(u(b_i)=1/c_0\) by general linear combinations, and
fix \(b=b_1\). Use all the finite profiles
\[
                    P_{ji}(v)=B_j(v)+c_jv(b_i),\quad j\le N.
\]
For a valuation \(w\) dominating the local rings through this
stage and nonnegative on their complement rings,
\[
 Q(w)\ge B_j(w)+c_j w(I_j)\ge B_j(w)+c_j w(I_N).                 \tag{8}
\]
If \(0<Q(w)\le P_{ji}(w)\) for every \(j,i\), taking minima
forces equality in (8). After normalizing, subtraction gives
exactly the values in (7) through \(N\). This isolates \(u\)
as follows. Indeed, these values give
a centre on the chosen affine, with the prescribed positive
order along \(J\). Shrink the affine initially so that the
crepant bare subboundary is supported only on \(J\) there.
The discrepancy equality excludes a second positive regular
parameter at a proper subcentre in \(J\). Thus the valuation
is proportional to the order of \(J\). A valuation with residue
\(\chi\) on \(C\) has all required centres, by localization.

Take a smooth proper model \(M\) displaying \(J\) over the first
selected chart and resolving all the finitely many profiles and
bare subboundary. Write \(L(v)=A_M(v)-v(J)\) in the rest of this
proof. As \(P_{ji}(u)=1\), comparison on the reduced normal
crossings support gives
\[
                  |Q(v)-P_{ji}(v)|\le C_0 L(v)                  \tag{9}
\]
with one fixed constant. Choose \(0<\delta<1/2\) so small that
\((1-\delta)c_N>c_j-\rho_j\) for \(j\le N\). Fix a rational
\(0<\eta<c_N\) with
\(\eta v(b)\le\frac12\delta(Q-B_N)(v)\) on the selected successor
at stage \(N\), possible by resolution. This holds on every
descendant.

Given a finite list \(g_i\ne0\) in \(\ker\chi\), use a descendant
of the original cofinal sequence where all are regular. Forget
all later marks. Choose positive integers \(m,n_i\) with
\(n_i u(g_i)=m/c_0\), and put
\[
                   d(v)=\min\{mv(b), n_i v(g_i)\}.
\]
Take \(F\) the product of \(H\) general linear combinations of
\(b^m,g_i^{n_i}\), and \(e=\eta/(Hm)\). For sufficiently large
\(H\) one has
\[
 u(F)=Hm/c_0,\quad e v(F)\le\delta(Q-B_N)(v)
       \text{ on this descendant},\quad
 e v(F)\le(\eta/m)d(v)+\eta L(v)\text{ on }M.                    \tag{10}
\]
 For the first preserve the common order on \(J\).
For the second principalize the system on the descendant,
use \(d(v)\le mv(b)\) and dilute the free residuals. For the
third divide out the common order on \(J\) and clear the other
poles locally by a fixed equation not divisible by \(J\).
The excess of each member above the minimum is unchanged by
this correction and is at most its corrected regular order.
The corrected system can have base points. Use just the jet
bound and trace calculation of \S\ref{pre:dilution} for one
section at a time, with reduced boundary \(J\). The restrictions
to \(J\) are nonzero for general members by the common order
calculation. The finite dimensional image spaces on \(M\) and
on \(J\) therefore give a bound by a fixed multiple of \(L(v)\)
on each of finitely many trivializing charts.
At any valuation at most \(n\) of the original members have
positive excess above the minimum, by taking general hyperplanes
on the closure of the projective image of the system. This
gives (10) after increasing \(H\) for this list. Only \(\eta\)
must be independent of the list.

\subsection{The contradiction}\label{pt:7}

Use \(B'=B_N+e v(F)\) on the descendant of \S\ref{pt:6}. By persistence
of \(c_N\) and (10) the new supremum satisfies
\[
        c_N\ge c'\ge(1-\delta)c_N>\max_{j\le N}(c_j-\rho_j).
\]
Choose a start near this supremum as in \S\ref{pt:3}, within its own
gap and all these earlier gaps. Make a cofinal sequence of
transitions for this fixed background. The individual thresholds
are nondecreasing, so all coefficients can be taken within the
same gaps on the successive charts. Dropping the additional marks
and rounding as in (6) gives on the new primes \(v\), writing
\(I\) for the immediately preceding point ideal,
\[
  Q(v)\le B_j(v)+c_jv(I)\le P_{ji}(v)\quad(j\le N,\ \text{all }i),
       \qquad Q(v)\le B_N(v)+e v(F)+c'v(I).                     \tag{11}
\]
The order inequalities need not be strict.

Every cluster after normalization by \(Q\) dominates the earlier
local rings and is nonnegative on their complements by cofinality
and the positive uniform gap from (10) and (11). As in (7), the
first group of inequalities with (8) forces discrepancy one
and equality in (8). Thus every cluster is \(u\). With \(I'\)
the point ideal of the start of this last cofinal sequence,
the last inequality gives
\[
      1\le B_N(u)+e u(F)+c'u(I')\le
                     B_N(u)+(\eta+c')/c_0 .
\]
The first group of (11) at \(j=0\) gives \(1\le c_0u(I')\),
and the reverse inequality follows by inclusion of \(I_N\).
Apply (5) on the first successor of this sequence to obtain
\(1\ge B_N(u)+(\eta+c')/c_0\). Thus
\[
                             c'=c_N-\eta .
\]
Use \(v(I)\le v(b)\), (9), (10) and (11) to obtain
\[
 \eta v(b)\le (C_0+\eta)L(v)+(\eta/m)d(v),\qquad
 v(g_i)-c_0 u(g_i)v(b)\ge
       -c_0(1+C_0/\eta)u(g_i)L(v).                              \tag{12}
\]
The constant is uniform in the finite list and the descendant.

Exhaust \(\ker\chi-\{0\}\) by finite lists. For each choose
a sufficiently late prime from its last cofinal sequence so
that \(v(J)>l L(v)>0\) for list number \(l\). Indeed normalized
orders converge to \(u\), so the normalized values of \(L\)
converge to zero by the fixed crepant expression on \(M\).
Only \(\operatorname{ord}_J\) can have \(L=0\) among prime
orders meeting \(J\). It occurs at most once, since every
successor floor maps to the earlier marked point and the earlier
floor dominates a divisor. 

If \(b\) is in a localization of \(C\), multiply it by a
denominator from \(C\) nonzero at \(\chi\). This denominator
is a unit on a fixed later chart of the original sequence.
Choose all the perturbation starts beyond this chart. Its value
under the chosen primes and \(u\) is zero, so this change preserves
(12). Leave the profiles themselves as rational functions.

Now \ref{val:residual} applies to all
the profiles \(P_{ji}\) with this one \(b\), using (11)--(12).
It gives a finite-discrepancy valuation of the same residue
character, nonnegative on \(C\), not proportional to \(u\),
with \(0<Q\le P_{ji}\) for all the profiles. This contradicts
(8) and isolation in \S\ref{pt:6}. The residual argument uses a separating
basis of length \(n-1\) on \(J\) and a uniform Cartier projection
bound in the common function field. It uses no depth hypothesis.
This excludes every initial failure under the zero-sign
assumption over this field.

\section{Removing the open-set hypothesis for the zero sign}\label{sec:spreads}
\subsection{The second induction}\label{spread:1}

\begin{theorem}[The prime-floor flip]\label{spread:main}
Let \(p>\max(5,n)\). Assume \S\ref{res:1} through dimension \(n\)
and the lower program through dimension \(n-1\), including the conclusions listed at
the start of \S\ref{sec:directed}, over every algebraically
closed field of this characteristic. Let \(U\) be smooth integral
of dimension \(b\), and let \(W\) be dominant over \(U\).
A small rank-one contraction \(X\to W\) of a rational plt pair
\((X,S+B)\) on a \(\Q\)-factorial \(n\)-fold with sole prime
floor \(S\), with \(-S\) and \(-(K_X+S+B)\) ample over \(W\),
has its flip after shrinking \(U\). In particular this gives
the unrestricted assertion on taking \(U\) to be a point.
\end{theorem}

We prove the assertion simultaneously for all such diagrams and
all algebraically closed \(k\) by induction on \(r=n-b\).
Put \(K=k(U)\). The nontrivial case requires \(r\ge3\) by
smallness and normality. Local existence of the flip is open
by definition, and the local models glue by their section
algebras. Every irreducible component of the closed failure set
on the generic scheme is zero-dimensional. Otherwise on an affine
open take a regular function transcendental over \(K\) on
that component. Use the new smooth base \(U\times\mathbb A^1\).
The source still has rank one wherever the step is nontrivial,
by extension of divisors by closure. The induction assertion
for \(r-1\) contradicts dominance of this component.

This applies to each intermediate small contraction with a
negative unit prime, by lowering all other unit coefficients
slightly and using numerical descent. If a second component
\(A\) has degree zero, some multiple descends. Near any of
the finitely many failed closed points over \(K\) lying in
its image, the multiple is the divisor of a base function
\(a\). Indeed the descended line is trivial locally and its
canonical section descends by the Stein property. Remove the
other failed points. The flip then exists off \(a=0\) on the
generic scheme. By \S\ref{spread:2} the model spreads after shrinking.
Theorem~\ref{fan:theorem} gives the flip near the chosen point,
a contradiction. Thus a failed chart can avoid the images of
all zero components. The opposite-sign result always applies.
For two negative components we use the implication of
Proposition~\ref{pen:thm}, with no assertion of existence on
the torus. If the torus model exists on the generic scheme,
it spreads, so the endpoint construction works after shrinking.
If it fails, choose a point of failure there and repeat
\S\ref{graph:1}. All these diagrams have the same total dimension
and the same smooth base, after shrinking.
The reductions of \S\ref{sec:graphs} and \S\ref{sec:points}
therefore apply provided that their finite and limiting
arguments are valid under these shrinkings. We now verify this.
\subsection{Conventions on spreads and numerical classes}\label{spread:2}

A chart or a step over \(K\) is the localization of a finite type
diagram over an open of \(U\). The programs are performed on the
total spaces over \(k\). Every finite prefix can be restricted to
one open. We never need all the prefixes on a common open.
Properness, the prescribed contractions, their principal
expressions and relative ampleness persist on restriction.
Horizontal means dominant over \(U\). Localization identifies
horizontal primes and their local DVRs with the primes on the
generic scheme. The codimension of any point of the generic scheme
is its codimension in the total space. In particular the generic
restrictions of smooth log resolutions over \(k\) are regular
with normal crossings. They can fail to be smooth over \(K\).
All discrepancy computations use the total canonical divisors
and their fixed rational expressions. They agree on further
localization, or equivalently by using a rational canonical
frame on the smooth base.

A small ample model over \(K\) spreads after shrinking. Extend the
projective morphism, common birational graph, isomorphism opens,
divisors and defining Cartier multiples by finite equations.
The total spaces are normal after shrinking since their nonnormal
loci miss the localization. The complements of the common
isomorphism opens have codimension at least two after deleting
the images of the vertical components of smaller codimension.
Relative ampleness spreads by a projective embedding of a
multiple. Relative Proj of a finitely generated Cartier Veronese
of the flip algebra on the generic scheme gives such a model
by the small-model criterion in \S\ref{pre:proj}. This avoids inferring
finite generation on an open for an arbitrary graded algebra
from its finite generation at the generic point. When one has
a finite set of sections generating a Cartier weight on a
projective comparison model over the generic affine base,
their generation spreads by coherence and constructibility.
Here and below a constructible image missing the generic point
can be removed by deleting its closure.

In a projective diagram \(Y\to D\to U\) with \(Y\) rationally
factorial, all rational Cartier divisors on the generic scheme
extend up to multiples by closure. The same holds over base
opens. Relative numerical triviality persists over \(K\). To see
this, spread any integral contracted curve and the point of
\(D_K\) under it. After a finite extension if needed one gets
a proper flat family of curves over an integral spread dominating
\(U\), mapped to a section of the corresponding base change of
\(D\). Intersection degrees are constant in such a family and
vanish on closed fibre cycles by total numerical triviality.
One may use a finite extension of \(K\) for closed points,
including inseparable ones. Thus restriction of numerical
divisor spaces is well defined and surjective. Relative rank
one persists whenever the restriction is nontrivial. For the
descent of a rational divisor trivial on a retained rank-one
step, take its closure and use a generic contracted curve to see
that its coefficient along the relative generator downstairs
on the spread is zero. Hence the descent of \S\ref{pre:descent} applies on the
spread.

Negativity for exceptional divisors used on a generic scheme
also has a direct proof. On a projective birational morphism
to a normal quasi-projective target take an effective ample
Cartier divisor \(H\) upstairs avoiding all exceptional primes.
Choose an effective Cartier divisor downstairs containing the
images of the components of \(H\) and all exceptional centres.
A large multiple pulled back minus \(H\) is effective, relatively
anti-ample and has strictly positive coefficients on every
exceptional prime. Call it \(J\). If an exceptional nef real
Cartier divisor \(F\) had a positive coefficient, take
\(c=\max F_E/J_E>0\) on the exceptional primes. Then
\(cJ-F\) is effective and misses a maximizing prime generically.
A contracted curve in this prime meeting its indicated open
has negative \(F\)-degree, a contradiction. Such a curve exists
by cutting a positive-dimensional fibre through a closed point
of the open. This uses no algebraic closure of \(K\).

\subsection{Termination with shrinking}\label{spread:3}

We specify the two finiteness arguments for
\S\ref{graph:3},
\S\ref{graph:7} and the exceptional scaling
programs of \S\ref{pre:exceptional}. Choose every
wall on a current spread. Discard a step with changing locus
missing the generic scheme by deleting the closure of its image
in \(U\). In the program about one prescribed graph point over
\(K\), spread the point to its reduced closure in the affine
graph chart, finite over an open of
\(U\), by clearing the integral equations of its coordinates.
Here one may also discard changes away from the retained fibre
by shrinking the graph chart about this locus as in \S\ref{graph:7}.
The chosen finite subscheme need not be étale. When a step is
retained use the two-component argument of \S\ref{spread:1} in the specified
locus. Local models glue by the relative section algebra.

\textbf{Finiteness on one model.} The cone on restriction injects
into the old cone by extension of Cartier multiples. A discarded
extremal ray disappears. If it remained, it would be extremal on
the restriction and a length curve there would be contracted by
the removed step. For a directed adjoint with a positive ample
fractional summand, subtract a small ample class and use the
floor length bound as in \S\ref{graph:6}. This bounds the degree
against a fixed ample class of representatives of all nonpositive
rays. The same bound works on further opens of this model, using
that fixed ample class and the same subtraction. On the compact
ample slice the resulting bounded curve classes belong to a
finite list by integral degrees against a Cartier basis. This
also applies after restoring the ample summand on a finite prefix
as in \S\ref{graph:3}. Only the floor version of the cone argument is necessary here.
At a nonpositive extremal ray of the marked program some
exceptional degree is negative by spanning and positivity of
the exceptional expression. The same holds in the first
unmarked program on negative rays. In the second unmarked
program the upper scale need only be nef. For a negative
ray, the length bound and the subtraction of the restored
ample summand give the same finiteness on restrictions.

In the exceptional programs without such a summand, the wall
parameter on a non-nef restriction is bounded below by
\(\min_{a_j>0}a_j/h_j\) as in \S\ref{pre:exceptional}, using the
surviving exceptional coefficients \(a_j\) and scaling
coefficients \(-h_j\). Use the fixed initial list for this
minimum. Indeed nefness forces every surviving coefficient
\(a_j-r'h_j\le0\) at a wall \(r'\). With a fixed ample
upper parameter and the floor length bound \(2(n-1)\), this
positive lower bound again bounds the ample degrees of
representatives of possible wall rays. Thus on each model the
successive discards are finite. The independence argument for
a single wall and the next ample upper parameter uses the
same numerical identities, preserved by \S\ref{spread:2}. All length
bounds are used over \(k\).

\textbf{Finiteness of changes of strata.} Use the proof of
\S\ref{sec:directed} following only
strata dominating \(U\). In the point version follow the
strata contained in the inverse image of the retained point
as in \S\ref{graph:7}. On the generic scheme those strata are
retained in full under the additional graph shrinkings, are
projective over the fixed fibre of the blowup, and every
performed step meets one. Losses of strata are finite and
adjunction on each finite diagram is that of \S\ref{sec:directed}. Once smaller
strata have been avoided, the log smooth count of possible
new places applies on a single initial resolution, keeping
only horizontal centres. The coefficients of the differents
still satisfy DCC. Strict discrepancy increase excludes
infinitely many appearances of any one of the finitely many
places. After that the count of lost primes on a normalized
stratum \(V_i\) uses
\[
        \rho(R_K/D_K)-
        \#\{\text{primes exceptional for }R_K\to V_{i,K}\},
\]
where \(R_K\) is a common regular projective birational model
obtained by spreading resolutions, and \(D_K\) is the fixed
relative base, or the fixed retained image in the point case.
This rank is finite by \S\ref{spread:2}, and the difference is nonnegative
and independent of the regular model. On passing between regular
models, pullbacks together with the exceptional classes span by
pushforward, and independence follows by negativity in both
directions. Thus losses without new primes eventually stop.

\textbf{Vertical divisors on the fixed spread.} On the resulting
small tail fix a lower-dimensional rationally factorial model
\(Y\to D\) obtained by small factorialization of one normalized
stratum. Take the big klt representative of the limiting class
on this spread from \S\ref{sec:directed}, using one finite prefix. The
following shrinking is made only for this fixed model. Normalize
\(U\) in the relative algebraic closure \(K'\) of \(K\) in
\(k(Y)\). This field extension is finite, and the resulting
map \(U'\to U\) is finite by excellence. The normal variety
\(Y\) maps to \(U'\) by integrality in its local rings.
After shrinking \(U\) take \(U'\) smooth over \(k\), using
its dense smooth locus and finiteness. The generic fibre of
\(Y\to U'\) is geometrically irreducible since \(K'\) is
algebraically closed in \(k(Y)\), by the
geometric irreducibility criterion~\cite[\href{https://stacks.math.columbia.edu/tag/054Q}{Tag 054Q}]{Stacks}.
Geometric reducedness is unnecessary. Shrink again to have
nonempty geometrically irreducible fibres of constant dimension
\(e=\dim Y-b\), by
\cite[\href{https://stacks.math.columbia.edu/tag/0559}{Tag 0559}]{Stacks}
and constructibility of fibre dimensions. Each excluded closed
subset of \(U'\) has proper closed image in \(U\).

For every vertical prime \(P\subset Y\), the closure \(D'\)
of its image in \(U'\) has dimension at least
\(\dim P-e=b-1\), hence exactly \(b-1\). Since \(U'\)
is smooth, \(D'\) is Cartier. Every prime in its pullback
dominates \(D'\) by the same dimension estimate, and the fibre
over the generic point of \(D'\) is irreducible of dimension
\(e\). Thus the pullback is \(mP\) for one integer \(m>0\).
In particular \(P\) is numerically trivial over \(D\), since
any curve contracted over \(D\) maps to a point of \(U'\)
by finiteness over \(U\). The assertion holds simultaneously
for all vertical primes, including those over divisors removed
by any future shrinking. This is why constant fibre dimension
is needed for bases of dimension greater than one.

\textbf{The small tail.} The finitely many divisors defining the
wall family on \(Y\) correspond on the generic small models
by strict transform. Hence the transforms of the wall classes
converge on the fixed spread to the limiting class just used.
A rational ample perturbation on a generic tail model has
movable transform on \(Y\). Indeed take a Cartier multiple
generated over the generic relative base, twisting by the
restriction of a sufficiently ample divisor from \(D\) to
have a finite generating list. Take the strict transforms of
the system to the fixed generic model. It has no horizontal
fixed prime by smallness. Extend the finitely many rational
sections to the fixed spread with a common divisor of poles,
then remove all vertical fixed components. More explicitly,
for a fixed extended representative take the minimum of the
orders of these sections, including that representative,
at each prime. Only finitely many minima are nonzero and
they are all vertical. Subtract the resulting rational Cartier
divisor. The system is effective with no fixed prime and has
the required numerical class by the preceding paragraph.

For each wall choose the perturbation sufficiently small that
its transform on \(Y\) remains arbitrarily close to the limit.
This is possible by adding a small multiple of a tail ample
divisor and then approximating the finitely many coefficients
while retaining ampleness. For each one of these choices the
strict transforms used on \(Y\) are fixed linear expressions
in the coefficients, up to vertical classes. The cube argument
of \S\ref{dir:finite}, gives one finite list of marked small models on the
fixed spread realizing all nearby movable classes as nef.
Restrict a listed model and the corresponding tail model to
a common open for this comparison. On the generic schemes the
two pullbacks of the corresponding nef transforms agree by
negativity in both directions. One transform is ample, giving
a morphism from the listed model. The morphism is small to
a rationally factorial target, hence an isomorphism. Thus only
finitely many marked models occur over \(K\). Strict discrepancy
improvement on each retained change rules out repetitions as
in \S\ref{sec:directed}. This argument uses only lower total dimensions
through \(n-1\). Strata with zero-dimensional generic scheme
have no changes. The same lower-dimensional finiteness proof
works for all the positive dimensions. This proves the required
special termination with shrinking.

\subsection{Failure, constants and closed points}\label{spread:4}

Assume failure on every smaller open. The complement of the
open flip locus in the step target meets the generic scheme,
by constructibility and gluing of local flips by relative Proj.
It has a closed point there, and a choice outside the images
of unused floors is possible whenever the zero-degree input
supplies the flip along those images. Conversely a generic
flip would spread by \S\ref{spread:2}. Work locally on an affine spread about
such a point. A rational principal expression obtained using
descent can be fixed after a principal shrinking. Use the
uncentred transition of \S\ref{graph:3}, including
the initial dropping of the fractional boundary. A finite list
of generators of a pole module on the generic scheme spreads
and generates after shrinking, by coherence. Section~\ref{spread:3} applies
to the two programs, by the two-component argument of \S\ref{spread:1}. The retained failed chart has
a bare plt floor and a fixed principal adjoint expression.

Write \(C=\Gamma(W_K-D_K,\mathcal O)\) for the complement
of the floor image on a bare chart. By \S\ref{graph:3} this ring
is not finitely generated over \(K\). In fact prescribe any
putative finite generating list in the next uncentred
transition. The localization argument of
\S\ref{graph:4} uses rank one and descent as
in \S\ref{spread:2} at the image of the retained closed point. It expresses
the next complement as \(C[1/s]\) with \(s\) a unit on that
affine chart. All the generators would be regular, which
contradicts the existence of a section with a pole along its
floor image. The descent used here does not require the image
point to be \(K\)-rational.

We first arrange countable algebraically closed constants of
infinite transcendence degree. The uncentred transition can be
made over the initial constants, since it does not use a
character. Its new failed source is obtained by a finite prefix
from a smooth resolution, with open restrictions and possibly
pencil replacements. Under extension
of algebraically closed constants the relative rank remains one
by spreading line bundles and curves as follows.

For a projective morphism \(X\to Z\) of varieties over an
algebraically closed field \(k\), the real numerical divisor
space over \(Z\) is unchanged by extension to any algebraically
closed field \(k'\). Indeed an invertible sheaf after extension
spreads out over a finite type integral \(k\)-scheme \(T\) with
a chosen \(k'\)-point. Compare with its fibre at a closed point
of \(T\). After extension of scalars, \(T_{k'}\) is connected.
On every fixed proper curve of \(X_{k'}\) the degrees on fibres
are constant over this parameter space. This proves surjectivity.
For injectivity in the direction of extending classes, a numerically
trivial class on \(X\) stays so over \(k'\). Spread each contracted
curve and the point it maps to, and take a closed fibre of the
resulting projective flat family of curves after shrinking the
parameter space. Degrees are unchanged, and vanish on the closed
fibre cycle by relative numerical triviality. The original curves
themselves also base change, proving the assertion.

The new source is rationally factorial
after any such extension. Indeed this source was reached by a
finite prefix from a \textbf{smooth} graph resolution, followed by
restriction to an open. The dlt boundaries used for negative
steps stay dlt by extending their resolutions. All the step
morphisms remain projective birational contractions with the
same rank one over their targets, and strict relative ampleness
and anti-ampleness are preserved by base change. At a step use
the extension-field descent assertion for a rationally factorial
source in \S\ref{pre:descent}. For real boundaries one may
take a sufficiently close rational perturbation with the same
strict sign. On a divisorial contraction, a Weil divisor on the
target is rational Cartier by adding a multiple of the exceptional
prime to its transform to attain degree zero, then descending.
On a flip take the transform on the old source of a prime of
the new source, subtract a rational multiple of a fixed rational
negative adjoint to attain degree zero and descend. On the new
source the transformed adjoint is rational Cartier, since it
already was before base change. Thus the prime is rational
Cartier by the codimension-one identification. In choosing the
rational adjoint here one can use the rationally factorial
models over \(k\) to fix it before extension. This proves the
assertion inductively. In particular this argument requires
no geometric rational factoriality of an arbitrary initial
source.

For a pencil replacement the normalized integral graph
commutes with extension, by geometric normality and finiteness
over the graph. There is only one exceptional prime after
retaining the chosen crossing, and it is rational Cartier by
\eqref{cmp:pencil-class}. The pullbacks and this prime span
the Weil classes rationally by pushforward. Thus rational
factoriality persists also in this case.
This avoids any requirement that the original singular source
be geometrically rationally factorial. The new generic base
field under a constant extension \(k\subset k'\) is
\(k'(U_{k'})\). The generic chart is base changed along the
corresponding field extension. Failure persists by faithful
flatness for the homogeneous multiplication maps of the flip
algebra, since section spaces of the relevant multiples commute
with this extension. In detail, bounded generation after
extension would give surjectivity in each degree downstairs
from the same bounded range and then a generic flip by \S\ref{spread:2}.
Enlarge the constants if necessary, then descend the finite
diagram, smooth base, step data, witnesses of the singularity
conditions and the bare chart to a countable algebraically
closed subfield of infinite transcendence degree. Rank one
descends by the invariance of the numerical space. For rational
factoriality take any prime downstairs. Under this extension
of algebraically closed constants it remains prime, and its
divisorial multiples commute with extension since taking double
duals of coherent sheaves commutes with flat field extension.
Invertibility of a multiple descends by faithful flatness. A generic flip there
would extend back to one upstairs. It suffices therefore to
derive the contradiction over the countable field.

For each bare chart descend the affine pair and the base to an
algebraically closed subfield \(k_0\subset k\) of finite
transcendence degree. Write \(K_0=k_0(U_0)\). Over the generic
fields one has \(C=C_0\otimes_{K_0}K\) by flat base change on
the quasi-compact separated complement. The countable algebra
\(C_0\) has a prime \(P\) with no finite type principal
neighbourhood, since otherwise a finite principal cover would
give finite type. Embed \(\kappa(P)\) in an algebraic closure
of \(K\) over \(K_0\). A countable transcendence basis can be
sent to independent constants of \(k\), which remain independent
over \(K_0\) by base change of the integral variety \(U_0\).
Extend the embedding through the algebraic extension. This
defines \(\chi:C\to\overline K\).

Here are the details ensuring that \(\chi\) has no finite type
principal neighbourhood. The fixed field of
\(\operatorname{Aut}(k/k_0)\) in \(K\) is \(K_0\).
Indeed the fixed field in \(k\) is \(k_0\), by extension of
transcendence bases. For an invariant rational function take
an expression as a quotient on an affine open of \(U_0\), using
finite supports in a \(k_0\)-basis of its coordinate ring.
The vector space of pairs of coefficient vectors satisfying
the numerator-denominator identity for this function is
invariant, so is defined over \(k_0\) by uniqueness of reduced
row echelon form. It has a pair over \(k_0\) with nonzero
denominator. This proves the fixed field assertion in every
base dimension.

If \(g=\sum g_i\otimes a_i\) with the \(a_i\) independent over
\(K_0\) satisfies \(\chi(g)\ne0\), some \(g_i\notin P\).
The conjugates of the vector of \(a_i\)'s span the entire
coordinate space over \(K\), by the same row echelon argument
and linear independence. Thus \(g_i\otimes1\) belongs to the
span of finitely many conjugates of \(g\). If \(C_g\) were
of finite type, their principal opens would give, upon
intersection, a finite type cover of the principal open of
\(g_i\otimes1\). Its finite type would descend faithfully
flatly to \((C_0)_{g_i}\), a contradiction.

The character maps the finite type affine chart and every
finite graph list to closed points over \(K\), since their
residue fields are finitely generated and algebraic over
\(K\). Its centre on the affine chart lies on the floor image,
by the principal opens of the complement. Run the point
programs of \S\ref{graph:7} and
\S\ref{pt:2} using \S\ref{spread:3} above. For the
point ideal take the ideal of the closure of the closed point
and principalize on the spread. Resolve at the same time all
fixed markings and systems. All needed positivity conditions
are tested on finitely many horizontal components, and hence
hold after shrinking away the unwanted vertical components.
Diluted general members on each of the fixed resolutions use
finite open conditions over the infinite field \(k\). In the
absence of common zeros generically, discard the image of the
common zeros before applying the length argument. Thus
\S\ref{budget:5} supplies the same bound
\(2(n-1)\) using total dimension.

At each transition the new floor maps to the previous marked
point on the generic scheme. The principal localizations of
complement algebras give the increasing union and cofinal
prescriptions of \S\ref{graph:9} over \(K\). The residue maps
on the successive local rings can now extend the residue field.
Their direct limit is a field algebraic over \(K\). No choice
of compatible embeddings of all the auxiliary characters is
needed. The character in the limiting argument is the residue
map on this union.

\subsection{Thresholds and valuations}\label{spread:5}

The thresholds on the two comparison targets used in \S\ref{pt:3}--\S\ref{pt:5} are thresholds in total dimension \(n-1\) after shrinking.
Resolve and principalize the finitely many systems on a spread.
Discard vertical components and the images of any unwanted
non-lc loci missing the localization. The horizontal valuations
compute the same finite minimum on both schemes. For systems
over \(K\), a finite generating vector space can be spread by
its basis. All minima are unchanged, being computed on the basis.
The simultaneous fractional inequalities can be checked on a
finite union of prime supports, since at each prime they concern
the finite subgroup of fractional coefficients. Thus
\ref{sys:main} applies at the fixed
prime with the bound \(2(n-1)+1\).

For common places use the simultaneous-place calculation in
\ref{sys:chart}
on the localization. The principalizations and the finite
stratum blowups there are obtained on spreads. A nonzero
comparison ideal and free sections in high degree still give
the auxiliary leading terms. General combinations can avoid
the finitely many cancellation conditions over \(K\), even
with the algebraic residue fields in \S\ref{spread:4}. Indeed a finite
collection of proper linear conditions over extension fields
cannot cover the space of coefficient vectors over the infinite
field \(k\). All the places produced by the rational simplex
calculation spread to horizontal primes, with the same
orders and discrepancies. The finitely many lc rows for one
prefix hold simultaneously on a suitable spread. The extraction,
normalized restriction, incidence and denominator argument of
\ref{sys:main} now applies in total dimension \(n-1\).
No bound here depends on the degree of a closed point over
\(K\).

For the valuation arguments of \S\ref{pt:4}--\S\ref{pt:7} use the common
function field over \(k\). The generic prime orders and their
cluster points are trivial on \(K^*\). Every fixed test by
a log smooth model uses a smooth \(k\)-spread localized at
\(K\). Compactness, continuity of divisor evaluation, lower
semicontinuity of discrepancy and its change under a principal
correction use \ref{val:basic} on those spreads.
In particular all comparisons can be tested independently
on finite diagrams. This gives the persistence of the supremum
and the equalities of \S\ref{pt:4}--\S\ref{pt:5}. The enumeration of the
complement is available by countability. A nonzero residue gives
eventual unit order, and elements of the kernel are eventually
in the increasing point ideals. This suffices for the positive
gap and the computed rational values. The equality branch uses
the monomial argument on a regular crossings chart. In the
strict branch the denominator bound gives a discrete group,
and the finite-discrepancy Cartier projections of
\ref{val:discrete} give the
divisorial conclusion with the \textbf{full} separating basis of
size \(n\) over \(k\). The rank of Frobenius on the function
field is \(p^n\), including the base directions. The resulting
prime \(J\) dominates \(U\) by triviality on \(K^*\).

The finite isolation profiles, perturbation and uniform bound
of \S\ref{pt:6}--\S\ref{pt:7} work with these same conventions. Choose
the affine neighbourhood of the generic point of \(J\) over
\(K\). If a profile uses a function in a localized complement,
clear its denominator by a unit on the retained charts as in
\S\ref{sec:points}. We spell out the residue-field change in
\ref{val:residual}.

\par\noindent\textcolor{accent}{\textbullet}\enspace The centres of the approximating primes on a smooth
  \(k\)-spread of the model displaying \(J\) lie over the
  generic point of \(U\). Their diagonal lifts in the étale
  calculation therefore have centres on \(J\) at which all
  nonzero functions of the affine base are units. The residual
  valuations on \(k(J)\) are trivial on \(K^*\) by this unit
  property, which passes to their limit. The centre of that
  limit on \(J\) still dominates \(U\). Use étale coordinates
  over \(k\) there, with one normal parameter and \(n-1\)
  residue coordinates. They need not respect a system of
  relative smooth coordinates over \(K\). The constructed
  valuation \(w_s\) is trivial on \(K^*\), since the local
  ring at its centre contains \(K\).
\par\noindent\textcolor{accent}{\textbullet}\enspace The order-\(p\) projections for the full field basis can be
  cleared on an affine spread before inverting the nonzero
  functions of the base, since Frobenius on that spread is
  finite. The same multiplier works on localizations, clearing
  a denominator by its \(p\)-th power before projecting.
  Iteration with the square of the multiplier works exactly
  as in \ref{val:residual}.
\par\noindent\textcolor{accent}{\textbullet}\enspace In the initial-coefficient bound of \ref{val:residual},
  if \(h\) has nonzero residue in the algebraic character
  field, its leading residue along \(J\) has value zero for
  the limiting residual valuation. For an explicit verification
  require each successive perturbation start to be sufficiently
  late for an increasing finite list of such elements to be
  units at its marked point. Each remains a unit at every
  later centre. The leading-term formula \eqref{val:lead}, with
  \(\operatorname{ord}_J h=0\), gives the assertion on
  exhausting the list. The kernel elements use the uniform
  bound from \S\ref{sec:points} as before. Thus the uniform Cartier
  projection estimate proves \(w_s(f)>0\) for every nonzero
  kernel element.
\par\noindent\textcolor{accent}{\textbullet}\enspace If \(h\) has nonzero residue, let \(P\in K[z]\) be its
  monic minimal polynomial in the residue field, with nonzero
  constant term. Then \(P(h)\) vanishes or has strictly positive
  value. Either strict sign for \(w_s(h)\) would give a unique
  term of least value at most zero. Thus \(w_s(h)=0\).
  This argument also covers inseparable residues. Equality of
  the centres suffices, independently of the chosen embeddings
  into an algebraic closure.

Consequently the residual valuation is nonnegative on the
complement and dominates all the required local rings, with
the finite profile inequalities of \S\ref{pt:7}. Isolation
forces proportionality to the divisorial valuation, contradicting
the residual construction. This proves Theorem~\ref{spread:main}.

\groupheading{From flips to good models}

\section{Modifications, extraction and the cone theorem}\label{sec:steps}

\subsection{Exceptional programs}\label{step:extract}
We now use Theorem~\ref{spread:main}. Every negative extremal
ray with a negative floor component admits the step of
\S\ref{pre:descent}. In the small case lower the other unit
coefficients slightly and approximate with rational coefficients
on the given support preserving the strict sign. The model for
the resulting plt boundary works for the original real boundary
by descent. This gives the following two constructions before
using the full cone theorem in dimension \(n\).

\begin{lemma}\label{step:mod}
Let \(T\) have dimension \(n\), \(\Delta\) a rational boundary
and \(K_T+\Delta\) rational Cartier. Suppose \(T\) is
\(\Q\)-factorial or the pair is lc. There is a projective
birational \(f:Y\to T\) with \(Y\) rationally factorial,
\((Y,\Delta_Y)\) dlt, \(\Delta_Y\) equal to the strict
boundary plus all reduced exceptional divisors, and
\[
    f^*(K_T+\Delta)=K_Y+\Delta_Y+F,\qquad
    F\ge0,\qquad f(\Supp F)\subset\operatorname{Nlc}(T,\Delta).
    \tag{1}
\]
In particular the modification is crepant for lc input.
\end{lemma}
\begin{proof}
Start on a resolution \(W\) as in Proposition~\ref{res:support}.
Write \(E_i\) for the exceptional primes, and
\(A=-\sum g_iE_i\) for the exceptional ample divisor with
\(g_i>0\). The adjoint with the full exceptional floor differs
from the pullback by \(\sum a_i E_i\), where \(a_i\) are
the log discrepancies. On a \(\Q\)-factorial base every nonzero
relative curve class is negative on an exceptional prime, by
expressing an ample divisor as a strictly negative exceptional
combination modulo pullbacks. This applies to every model
reached. For lc input all \(a_i\ge0\), hence any negative ray
is negative on some exceptional component even without
factoriality of the base. Thus the steps are always available.

Use a diluted representative of \(A\) for scaling, taking an
upper parameter with the scaled adjoint ample before choosing
the representative. The transformed exceptional and principal
expressions are unchanged in codimension one at surviving
primes. While any \(a_i>0\) survives, the adjoint cannot be
nef by negativity. The threshold is attained by the length
bound \(2(n-1)\) and fixed Cartier denominators on each model.
Indeed on negative generators the scaling degree is positive,
and for ratios bounded below by a positive number both
degrees are bounded in discrete lattices. The upper parameter
takes care of the nonnegative part by interpolation. At the
threshold the scaled adjoint descends over the step, so gives
the next nef upper bound. Negativity of the exceptional
expression at the nef wall of parameter \(s\) gives
\(a_i-sg_i\le0\) for all surviving primes, hence a fixed
positive lower bound \(\min_{a_i>0} a_i/g_i\). Reserve a
smaller positive multiple of the scaling representative in
the boundary, subtracting it from every parameter. The same
steps are strictly negative for this adjusted adjoint since
their wall parameters were larger. Theorem~\ref{dir:main}
applies. Thus the process reaches a model with no positive
\(a_i\), giving (1). For real lc data the identical crepant
conclusion follows by rational approximation on the rational
face preserving every zero discrepancy on this resolution.
Each surviving exceptional prime has zero discrepancy for the
original pair, and the same generic strata remain dlt by
crepant comparison on a common log resolution, or by taking a
sufficiently small rational polytope in this face. More explicitly
the lc places for the approximants and original pair coincide,
being the monomial places of the common unit strata on the
fixed log resolution. The transformed supports coincide as
well, so the simple crossings open witnessing dlt still works.
\end{proof}

\begin{lemma}[Extraction]\label{step:exact}
Over a klt pair of dimension \(n\) one can extract exactly
any prescribed finite set of exceptional primes of log
discrepancy at most one on a projective \(\Q\)-factorial
model. The empty set gives a small factorialization.
\end{lemma}
\begin{proof}
Display the primes on the resolution. Give the listed primes
their crepant coefficients and all others coefficient one.
The effective exceptional expression now involves only
unlisted primes, with strictly positive coefficients. The
preceding proof applies verbatim. For real data take rational
klt approximations preserving the weak inequalities at the
finitely many prescribed primes by working on the rational
face defined by equalities, and restore the real crepant
boundary at the end. No listed prime can be lost since a
general contracting curve on it would have nonnegative degree
against the effective sum. If just one prime is extracted over
a rationally factorial base its negative is relatively ample,
by pushing an ample divisor to the base and using negativity.
There are only finitely many exceptional primes with log
discrepancy at most one over a klt pair. For the equality case
in the count of \S\ref{sec:directed}, an exceptional place
centred in codimension at least two outside the boundary has
log discrepancy at least two, and an extra transversal parameter
at a proper subcentre inside the boundary contributes at least
one in addition to positive weights. The same finite monomial
count therefore applies to exceptional places. Extracting all
of them gives the crepant terminalization with effective
boundary needed in \S\ref{cmp:section} in the next dimension.
\end{proof}

\subsection{A threshold for one ray}\label{step:ray}
Let \((X,B)\) be an lc pair, \(D=K_X+B\).
We prove that each negative extremal ray on \(\mathcal C=\cc X\)
is spanned by a rational curve in a closed fibre of length
at most \(2n\). Use the notation of \S\ref{sec:convex}.
For an integral curve \(C\) write \(\normc C=[C]\).
All degrees are over the algebraically closed ground field.
For a curve mapping onto another curve the pushforward class
is multiplied by the full degree, including the inseparable part.
The argument below adapts Waldron's negative-prime construction
for klt fourfolds~\cite[Proposition~3.4]{Wal4}. We test the centres
on one resolution in arbitrary dimension.

\begin{proposition}[A negative prime]\label{step:sharp}
Let \((X,B)\) be a \(\Q\)-factorial lc \(n\)-fold with rational boundary.
Let \(R\) be an extremal ray of \(\cc X\) with \(D\cdot R<0\) and
\(S\cdot R<0\) for some prime \(S\). Then a rational curve
\(C\) spans \(R\) with \(0<-D\cdot\normc C\le 2(n-1)\).

\end{proposition}
\begin{proof}
Choose one log resolution of \((X,\Supp(B+S))\). Among its prime
divisors \(P\) with \(m_P=\ord_P S>0\), take the minimum
\[
 \boxed{\displaystyle
 c=\min_{\substack{m_P>0\\c_X(P)\in\mathcal Z_R}}
           \frac{A(P;X,B)}{m_P}.}
 \tag{2}
\]
Here \(c_X(P)\) denotes the closed centre. Only finitely many primes occur
in the pullback of \(S\), and its strict transform qualifies by the first cone observation of \S\ref{sec:convex}.
Thus \(0\le c\le1-\operatorname{coeff}_S B\) and \(\Delta=B+cS\)
is a rational boundary. Let \(P_0\) attain the minimum and \(Z=c_X(P_0)\).

\lead{The sign of the error.}
The non-lc locus of \((X,\Delta)\) is the union of the images of the
primes on this resolution with \(A(P;X,B)-cm_P<0\). Indeed on the
resolution the crepant subboundary has simple normal crossings.
Every such prime has \(m_P>0\) by the original lc hypothesis, and
its ratio is strictly smaller than \(c\). Hence
\[
 \text{no integral subvariety of }\operatorname{Nlc}(X,\Delta)
                  \text{ belongs to }\mathcal Z_R .                \tag{3}
\]
Indeed, any integral subvariety of the non-lc locus is contained
in one of these finitely many images. If it contributed a nonzero
class on \(R\), that image would too, contrary to the minimum in (2).
In particular \(Z\) is generically in the lc locus, where \(P_0\)
has log discrepancy zero. Formula (2) differs from the iteration in
the cited fourfold proof by testing the numerical condition on the
centres, regardless of their dimension.

\lead{Adjunction.}
Apply Lemma~\ref{step:mod} to \((X,\Delta)\). In (1) the divisor \(F\) is absent over
a neighbourhood of the generic point of \(Z\). The valuation of \(P_0\)
therefore still has log discrepancy zero on \((Y,\Delta_Y)\).
Its centre on \(Y\) lies in some component \(E\) of
\(\lfloor\Delta_Y\rfloor\), since the pair is dlt. Thus \(f(E)\)
contains \(Z\), belongs to \(\mathcal Z_R\) and is not contained
in the non-lc locus. What matters is the inclusion \(Z\subseteq f(E)\).
There is no need to prescribe the extraction of \(P_0\).

Write \(\nu:V=E^\nu\to Y\) for the normalization followed by inclusion
and \(g=f\nu\). Then \(E\not\subset\Supp F\), so \(F_V=\nu^*F\)
is an effective rational Cartier divisor. Adjunction gives
\[
       K_V+B_V\ \sim_{\Q}\ g^*(D+cS)-F_V.                          \tag{4}
\]
The lower-dimensional pair on the left is dlt with rational Cartier reduced floor
by normalized adjunction. By the second cone observation of \S\ref{sec:convex} there is an extremal ray \(R_V\)
of \(\cc V\) mapping onto \(R\). We have
\[
                         F_V\cdot R_V\ge0.                        \tag{5}
\]
Otherwise the first cone observation on \(V\) puts a nonzero class of \(R_V\) in the image
of the cone of a component of \(\Supp F_V\). Its further image is nonzero
on \(R\), since \(g_*R_V=R\). The image of that component in \(X\) would
belong to \(\mathcal Z_R\) and lie in \(\operatorname{Nlc}(X,\Delta)\),
contradicting (3).

By (4)--(5) the ray \(R_V\) is adjoint-negative. The lower-dimensional cone
theorem gives a rational curve \(\Gamma\) spanning \(R_V\).
For \(C=g(\Gamma)_{\rm red}\) we obtain
\[
 0<-D\cdot\normc C
 \ \le\ -(D+cS)\cdot\normc C
 \ \le\ \frac{-(K_V+B_V)\cdot\normc\Gamma}{e}
 \ \le\ \frac{2(n-1)}{e}\ \le\ 2(n-1) .
\]
This proves Proposition~\ref{step:sharp}, including the case \(c=0\).
\end{proof}

\begin{corollary}[A negative effective divisor]\label{step:effray}
The bound \(2(n-1)\) holds for any lc \(n\)-fold with rational boundary
and any negative extremal ray negative on an effective real Cartier
divisor \(M\).

\end{corollary}
\begin{proof}
Use the crepant case of Lemma~\ref{step:mod} and lift the ray by the second cone observation of \S\ref{sec:convex}.
The pullback of \(M\) is effective by the rational decomposition in
the first cone observation of \S\ref{sec:convex}. Some prime component has negative degree on the lifted ray,
so Proposition~\ref{step:sharp} applies on the \(\Q\)-factorial dlt model. Push the
curve down using crepancy and the same degree comparison.
\end{proof}

\subsection{The other rays and the full cone}\label{sec:full}
First keep \(B\) rational. Fix a \(D\)-negative \emph{exposed} ray \(R\),
so that some nef class \(N\) cuts out exactly \(R\) in \(\mathcal C\).
Take \(N=0\) if the cone is a single ray. For large \(\lambda>0\),
\(L=\lambda N=D+A\) with \(A\) relatively ample. Indeed \(-D\) is
positive near the ray on a compact slice, and \(N\) is uniformly positive
on the remaining compact set. Use real Cartier representatives.
If \(L\) is relatively big, Kodaira's lemma gives \(L\equiv_U H+M\)
with \(H\) ample and \(M\ge0\) real Cartier. Then \(M\cdot R<0\)
and Corollary~\ref{step:effray} applies.

\lead{A nonbig supporting class.}
Replace the base by the Stein base, a finite change over the image
which leaves the vertical curves unchanged. Let \(G\) be the normal
generic fibre over its function field \(K\), with \(r=\dim G>0\).
Then \(K\) is algebraically closed in \(K(G)\). On the normalization
\(G'\) of the reduced geometric generic fibre the pullbacks satisfy
\[
           L'\sim_{\R} K_{G'}+B'+A',\qquad B'\ge0 .
\]
Indeed the canonical divisor restricts to a canonical divisor on \(G\)
by localization, up to a divisor from the generic base point. On the
regular locus of \(G\) use
Tanaka~\cite[Theorem~1.1]{TanI}
over the perfect closure. The canonical correction is effective.
Extend across codimension two, then pass through the separable extension
to the algebraic closure. The original boundary restricts effectively on
the regular locus and the complement still has codimension at least two
after the field extensions and normalization. This calculation only pulls back the whole adjoint
across the omitted set. The class \(L'\) is nef and nonbig, by restriction
of ample approximations and invariance of vanishing of the top intersection
under reduction and finite normalization. The class \(A'\) is ample.

By Cascini--Tanaka--Xu~\cite[Lemma~5.3]{CTX} there is a rational curve on \(G'\) of \(L'\)-degree zero
and \(A'\)-degree at most \(2r\). Compose a birational parametrization
with the finite map to the geometric fibre. This map of a projective line
is defined over a finite extension of \(K\). Spread it out over an integral
scheme of finite type dominating the Stein base, shrinking so that the
map is defined on the entire relative projective line. Degrees of the
finitely many Cartier divisors expressing \(L,A\) are constant in this
family. At a closed parameter the positive \(A\)-degree keeps the map
nonconstant. Take the integral image over the original closed point of
\(U\). Dividing by the geometric degree gives a rational curve
\(C\) with \(L\cdot\normc C=0\) and
\(0<-D\cdot\normc C=A\cdot\normc C\le2r\le 2n\).
It spans \(R\).
In particular a nonbig support exposing a single negative ray gives
the sharper bound \(2\dim G\).

\subsection{Finiteness, real coefficients and supports}\label{sec:finite}
\lead{From exposed to arbitrary rays.}
For a relatively ample Cartier \(H\), only finitely many normalized
numerical curve classes have \(H\)-degree at most any prescribed bound.
Their degrees against a Cartier basis are integers bounded in absolute
value by fixed multiples of this bound, as in \S\ref{sec:convex}.

Every extreme point of the compact slice \(H=1\) is a limit of exposed
points. For completeness, strictly separate the extreme point from the
compact convex hull of the complement of any relative neighbourhood of
it in the slice. For a separating functional \(v\), positive towards the
point, maximize
\[
                  v(x)+\epsilon\|x\|^2
\]
on the slice using an auxiliary Euclidean norm. For small \(\epsilon>0\)
any maximum lies in the neighbourhood. The differential there exposes
that maximizer since the function is strictly convex with positive
quadratic remainder. If the complement is empty use any \(v\).
Subtracting a multiple of \(H\) and reversing sign gives a nef support
for the corresponding ray.

Near a given \(D\)-negative extreme point the slice has
\(D\)-degree at most \(-\eta<0\). The exposed generators just found have
normalized \(H\)-degree at most \(2n/\eta\), hence give only finitely
many points. Their limit is one of them. This proves the length bound
on every negative ray for rational boundaries.

\lead{Real boundaries.}
Fix a negative ray \(R\). Approximate \(B\) on its finite support by
rational lc boundaries \(B_j\) with \(K_X+B_j\) rational Cartier and
negative on \(R\). Indeed express \(K_X+B\) in a finite span of integral
Cartier divisors. Equality of Weil coefficients, the boundary inequalities
and the log discrepancy inequalities on a single log resolution form a
rational polyhedron in these variables. Its rational points approximate
the given point. On \(R\) take a rational curve of least
normalized \(H\)-degree, possible by integrality and the rational case.
Its normalized class is at most that of every other such generator along
the ray. Hence it satisfies all the length bounds for \(B_j\), including
the bound \(2(n-1)\) in Corollary~\ref{step:effray} whenever applicable. Pass to the limit.

\lead{Conclusion.}
For a relatively ample real \(A\), the \((D+A)\)-negative rays have
generators of \(A\)-degree less than \(2n\). Since \(A-\delta H\) is ample
for small \(\delta>0\), there are only finitely many. Taking \(A=H/j\) for integers \(j>0\)
gives countability. The compact slice is the convex hull of its extreme
points, which gives the asserted sum without an extra closure. A negative
extreme point is isolated among extreme points. Strict separation from
the compact convex hull of the closure of the others gives a support
strictly positive there. Approximate within the rational hyperplane
\(R^\perp\) and multiply by a sufficiently large integer to make the
difference from \(D\) ample. For a one-ray cone take zero. This finishes
the proof.
\hfill\(\square\)

\section{Strict models from an effective numerical representative}\label{eff:main}

\begin{theorem}\label{eff:theorem}
Fix the total dimension \(n\), and work projectively over a
quasi-projective base \(U\) over an algebraically closed field.
Use projective log resolution, the cone and length theorem,
contraction and numerical descent on a negative floor ray,
existence of its flip in the small case, directed special
termination including its restart form, and prescribed klt
extraction, as specified below.
Let \((X,B)\) be a rationally factorial klt pair of dimension
\(n\), with \(B\ge0\) real and big over \(U\). Suppose
\[
                  D=K_X+B\equiv_U M,\qquad M\ge0
\]
for a real divisor \(M\). There is a birational contraction
\(\phi:X\dashrightarrow Y\) over \(U\) to a rationally factorial
klt pair \((Y,B_Y)\), where \(B_Y=\phi_*B\) and
\(K_Y+B_Y\) is nef over \(U\). On a graph with projections
\(p\) to \(X\) and \(q\) to \(Y\) we have
\[
                  p^*D-q^*(K_Y+B_Y)\ge0 ,
\]
strictly at the transforms of all primes of \(X\) contracted
by \(\phi\). This is a strict log terminal model.
\end{theorem}

Here a birational contraction extracts no divisors. All numerical
statements in this section are relative to \(U\) unless a different
base is displayed. The assumption on \(M\) requires an element
of the cone of effective classes itself. We use no linear
equivalence between \(D\) and \(M\).

\subsection{Steps and comparison}

We recall exactly the termination input. For a rationally
factorial dlt pair \((T,\Delta_T)\) write \(D_T=K_T+\Delta_T\).
Suppose \(C_T\ge0\) and
\(\delta C_T\le\Delta_T-\lfloor\Delta_T\rfloor\) for some
\(\delta>0\). Consider a \(D_T\)-negative program with scaling
of \(C_T\), starting with upper parameter \(v>0\). At every
step the scaled adjoint is nef over \(U\) and descends over the
step, and the positive parameters are nonincreasing.
We use eventual avoidance of the floor for the changing loci
if the following starting data are present.
\begin{itemize}
\item There is a birational contraction \(W\dashrightarrow T\)
from a rationally factorial dlt pair \((W,\Gamma_v)\), with
boundary transforming to \(\Delta_T+vC_T\). The pullback of
its adjoint minus that of the transform is effective.
\item A positive effective ample rational summand of the
fractional part of \(\Gamma_v\) transforms into the fractional
part of \(\Delta_T\).
\end{itemize}
This is precisely the restart form of directed special
termination. The case \(W=T\) suffices for the first program
in the proof. Each program to which we apply it has every step
negative on a floor component. After the finitely many
divisorial contractions, each remaining flipping locus meets
the floor, so the asserted avoidance forces termination.
We use extraction of any finite list of exceptional places
of log discrepancy at most one over a rationally factorial klt
pair, with rationally factorial source and no other exceptional
prime.

For a birational contraction \(W\dashrightarrow T\) between
rationally factorial models define the difference for a real
divisor \(L\) by
\[
              \mathcal E_T(L)=p^*L-q^*L_T ,
      \qquad L_T=\phi_*L,
\]
where \(p,q\) are graph projections to \(W,T\), respectively.
The notation \(\phi\) here means the current contraction.
Use compatible canonical divisors throughout. The difference
is exceptional over \(T\). If \(L\equiv_U0\), it is also
numerically trivial over \(T\), hence zero by the negativity
lemma in both directions. Thus \(L_T\equiv_U0\), by lifting
curves over \(U\) and dividing by their degrees. In particular
the difference depends linearly on the numerical class, as
an equality of actual divisors on the graph. If \(L_T\) is nef
and the coefficients of the difference at all contracted primes
of \(W\) are nonnegative, then \(\mathcal E_T(L)\ge0\).
Indeed the pushforward to \(W\) is effective, the difference
is anti-nef over \(W\), and we apply negativity over \(W\).
These uses are the usual negativity lemma for birational
morphisms, in the form of Koll\'ar--Mori~\cite[Lemma~3.39]{KM}.
For clarity, in the graph applications the targets are
rationally factorial. On a smooth common resolution take an
effective exceptional rational divisor \(G\), positive on all
exceptional primes, with \(-G\) relatively ample. Subtract
a general very ample divisor from the pullback of its pushforward
to get such a \(G\). Indeed that divisor meets the general
positive-dimensional fibres of each exceptional prime without
containing the prime. If an anti-nef difference \(E\) with
effective pushforward has a negative coefficient, choose the
least \(c>0\) with \(E+cG\ge0\). On an exceptional prime where
the coefficient is now zero, a general contracted curve has
nonnegative degree for \(E+cG\), contradicting strict negativity
of \(cG\). This proves the comparison for real coefficients
in the stated characteristic.

\begin{lemma}[The scaling threshold]\label{eff:threshold}
Suppose \(D_T+vC_T\) is nef for \(v>0\), the pairs at both
ends of \([0,v]\) are log canonical, the pair at zero is dlt,
and \(D_T\) is not nef. Suppose every \(D_T\)-negative
extremal ray has a negative floor component. The positive
nef threshold is attained on such a ray.
\end{lemma}

\begin{proof}
Use the cone theorem for \(D_T\). The threshold is the
supremum, over its negative extremal rays, of
\(-D_T\cdot r/(C_T\cdot r)\), which belong to \((0,v]\).
On the nonnegative part of the cone use convexity between
zero and \(v\). Take \(r\) to be the primitive integral
numerical vector on each such ray. It exists by the curve
in the cone theorem, working with a basis of the lattice
of numerical Cartier classes. For any fixed log canonical
adjoint on the model, its degree on each \(r\) is at least
\(-2n\). When the degree is negative use the length bound on
that ray and divide by the positive integral multiple of \(r\)
represented by the chosen curve. It suffices here to have the
length bound for klt perturbations, since lowering the full
boundary by a small proportion on a rationally factorial dlt
variety gives klt for either endpoint and for the rational
vertices below.

Restrict to ratios at least half the positive supremum. The
degrees of \(C_T\) are bounded above by the bound on
\(-D_T\), hence both endpoint degrees are bounded above.
Each endpoint is a convex combination with positive weights
of finitely many rational log canonical adjoints with the same
fixed support allowed. Indeed on a resolution the coefficient
conditions are rational linear inequalities, by rational
factoriality. The lower bound just proved for all these
vertices bounds each vertex degree above too. Fixed Cartier
multiples on the current model give a finite list of possible
degrees, proving attainment.
\end{proof}

At such a threshold \(s\), use contraction, numerical descent
and the divisorial or flipping step for the negative floor ray.
The scaled adjoint descends, so the pullbacks from before
and after the step agree at \(s\), and the pair at that
parameter is still log canonical. For every parameter below
\(s\) the step is negative for the corresponding adjoint.
The pullback difference is effective, strictly positive on
the divisor lost in a divisorial step. The transformed pair
below \(s\) is dlt if the old one was dlt. These are the
discrepancy comparisons for the step, obtained by negativity
on its graph. In particular, after any number of steps at
the same parameter the pair at every strictly smaller
parameter is dlt. Only the target dlt pair is needed for
the next step at the same parameter.

\subsection{A log smooth construction}

\begin{proposition}\label{eff:smooth}
Let \(W\) be smooth with simple normal crossings boundary
\(\Delta\), let \(N\ge0\), and suppose
\[
 \begin{split}
    K_W+\Delta&\equiv_U N,\\
    \operatorname{Supp}\lfloor\Delta\rfloor
        &\subseteq\operatorname{Supp}N
         \subseteq\operatorname{Supp}\Delta .
 \end{split}
\]
Assume \(\Delta=\Delta_0+\gamma A\), where \(A\) is a
very ample prime outside both \(\operatorname{Supp}\Delta_0\)
and \(\operatorname{Supp}N\), \(0<\gamma<1/2\), and
\(K_W+\Xi+A/2\) is ample over \(U\) for every boundary
\(\Xi\) supported on \(\operatorname{Supp}\Delta_0\).
There is a strict nef model with transformed pair dlt.
Only primes of \(N\) are contracted from \(W\).
\end{proposition}

\begin{proof}
We adapt Birkar's induction on support
\cite[Proposition~3.4, Step~1]{Bir10}, \cite[Proposition~8.3]{Bir16},
using numerical equivalence here. Induct on the number of components of \(N\) outside the
floor. If that number is zero, use scaling of \(A/2\) from
parameter one for \(K_W+\Delta\). The upper adjoint is ample
and the upper pair is log smooth with the same floor, since
\(\gamma+1/2<1\). The effective sum representing the target
adjoint stays supported on the floor on every model by the
numerical comparison. Every negative ray is negative on a
component of that sum. All its curves are contained there,
excluding a fibre contraction. Apply Lemma~\ref{eff:threshold}
and the floor steps successively. Directed special termination
applies with the identity starting model, using a small
positive rational multiple of \(A\) for the ample summand.
At the nef endpoint the strict comparison follows by adding
the graph differences of the steps. Every prime lost was
in the indicated sum.

Otherwise put \(D=K_W+\Delta\) and write \(N_{\rm fl}\)
for the terms of \(N\) supported on the floor. Define
\[
 \alpha=\min_{\substack{N_i>0\\\Delta_i<1}}
               \frac{1-\Delta_i}{N_i},
 \qquad F=\alpha N_{\rm fl},\qquad C=\alpha N-F,\qquad
 D_u=D+uC\quad(0\le u\le1),
\]
where subscripts \(i\) here denote coefficients at primes.
The pair with boundary \(\Delta+C\) is log smooth and
\(D_1\equiv_U N+C\). At least one new component has entered
the floor. The induction hypothesis applies with the same
\(A,\gamma\). Furthermore
\(\delta C\le\Delta-\lfloor\Delta\rfloor\) for some
\(\delta>0\) because the support of \(N\) was already in
the boundary.

Start at \(v=1\) on the strict nef model just obtained. More
generally start at \(0<v\le1\) with a birational contraction
\(W\dashrightarrow T\) contracting only primes of \(N\), dlt
at \(v\), with nef transformed adjoint and effective graph
difference strictly positive on contracted source primes
at \(v\). Run the program for \(D_{0,T}\) with scaling of
\(C_T\), writing \(D_{u,T}\) for the transform of \(D_u\).
The identity
\begin{equation}\label{eff:relation}
   D_u\equiv_U\frac{1+\alpha u}{1+\alpha s}D_s+
                  \frac{s-u}{1+\alpha s} F
                          \qquad(0\le u<s\le1)
\end{equation}
follows by substituting \(D\equiv_U N\), and holds on every
birational contraction model by numerical comparison. With
\(s\) the current upper nef parameter and \(u=0\), it makes
each negative ray negative on a component of the transformed
floor. All contracted curves are contained in that component.
The threshold lemma and the floor steps therefore give the
program. At every stage the relevant upper pair is log canonical
and all strictly lower pairs are dlt by the comparison following
the lemma. The starting data for directed special termination
are \((W,\Delta+vC)\) and a positive rational multiple of
\(A\) with coefficient below \(\gamma\), since \(A\) is
outside \(N\). Thus the program is finite as a program from
\(T\), ending at a nef model for parameter zero. We next
check the comparison with \(W\) itself.

\paragraph{Following the coefficients.}
On each closed interval of parameters on which a fixed model
\(T'\) has nef transformed adjoint, follow
\[
            p^*D_u-q^*D_{u,T'}=\mathcal E_{T'}(D_u)
\]
on a common graph with \(W\). Each coefficient is affine
linear there. At a threshold, the two graph pullbacks agree,
including through several steps at that parameter. The only
newly contracted source primes have coefficient zero at the
threshold and strictly positive coefficient immediately below.
Indeed on a prime still present just before the loss the old
coefficient is identically zero. Add the effective strict step
differences at a slightly smaller parameter. For all previously
contracted primes strictness persists just below the threshold
if it held at the threshold. Thus from a strict starting model
one can always proceed a positive distance. On the intervals,
checking nonnegativity on the contracted source primes suffices
for nonnegativity on the graph by the comparison above.

Stop at the first lower parameter \(w\), possibly zero, where
a coefficient previously strictly positive becomes zero,
taking the model just before any new step at \(w\). If there
is no such parameter we are done. At this stopping point
the model \(T'\) is dlt at \(w\), since it lies at the lower
end of a positive-length interval. The adjoint is nef and
the graph difference is effective. Simultaneously consider
all contracted primes \(P\) with zero coefficient. The
slope on the interval immediately above \(w\) is
\[
               C_P-\operatorname{ord}_P(C_{T'})>0 ,
\]
where the second term means the coefficient in the pullback
to a graph. As \(C_{T'}\) is effective this gives \(C_P>0\).
Since \(w<1\) and \(C\) was supported in the fractional part
of \(\Delta\), we have
\[
        0<\Delta_P+wC_P<1,\qquad
        a(P,T',\Delta_{T'}+wC_{T'})=1-\Delta_P-wC_P .
\]
Here \(a\) denotes log discrepancy. The equality follows
from zero graph difference at the prime.

The centre of \(P\) cannot contain the generic point of any
log canonical centre of this dlt pair. Near such a generic
point the pair is simple normal crossings with only reduced
boundary, so log discrepancies of places whose centres meet
that open are integral. Lower the floor slightly. The pair
becomes klt and each of the finitely many displayed discrepancies
is still less than one. Rational approximation is available
if needed, since the conditions are strict. Extract precisely
these primes on a rationally factorial model \(T''\to T'\).
Now restore the crepant boundary for \(D_{w,T'}\). Its
coefficients on the extracted primes are exactly the original
coefficients at parameter \(w\). The extraction is an
isomorphism around the generic points of the log canonical
centres. Indeed all extracted primes miss these points and a
projective birational morphism to a rationally factorial target
is an isomorphism off the images of its exceptional divisors.
For the latter assertion subtract a relatively ample Cartier
divisor from the pullback of its pushforward and test degrees
on contracted curves. The restored pair is therefore dlt,
by crepancy and the simple normal crossings open at those
generic points.

The rational map \(W\dashrightarrow T''\) is still a birational
contraction since all the extracted primes are primes on \(W\).
Its transformed adjoint at \(w\) is nef by pullback. Its
difference on a common graph is unchanged and is strict on
every remaining contracted source prime. At zero we are done.
Otherwise these are the required starting data for another
finite program with upper parameter \(w\).

\paragraph{Finiteness of the restarts.}
Fix a very ample Cartier divisor \(H\) on \(W\).
At a parameter \(w\) where a prime \(P\) is restored, every
\(\epsilon>0\) admits an effective real representative
\[
                  L_w\sim_{\mathbb R,U}D_w+\epsilon H
\]
avoiding \(P\). To see this, take a general very ample
Cartier divisor \(J\) on the model \(T'\) just before extraction,
avoiding the generic points of the centres of all contracted
source primes. Its strict transform \(J_W\) equals \(p_*q^*J\).
For sufficiently small \(b>0\), both \(D_{w,T'}+bJ\) and
\(\epsilon H-bJ_W\) are ample over \(U\). Choose effective
representatives in their relative real linear classes
avoiding the centre of \(P\) and \(P\), respectively.
This is possible by rational decomposition, very ample
multiples and twists from the base. Pull the first one to
the graph, add \(\mathcal E_{T'}(D_w)\), push to \(W\)
and add the second representative. All summands are effective
and the coefficient of \(P\) is zero.

At a parameter \(u\) with strictly positive difference at
\(P\) every such representative contains \(P\) once
\(\epsilon>0\) is sufficiently small. Indeed the graph
difference for \(D_u+\epsilon H\) is still positive there
by linearity. The pullback of an effective representative
on \(W\) equals this same difference plus the pullback of
its effective transform, by invariance of graph differences
under relative numerical equivalence. Thus two restorations
of \(P\) separated by strict positivity are impossible.
At the two restoration parameters take avoiding representatives
with the same small \(\epsilon\) and interpolate linearly
at the intermediate strict parameter. A second restoration
would have to be preceded by such strict positivity.
Only components of \(C\) can be restored, so the process is
finite. At zero the transformed pair is dlt and its nef
adjoint has the required strict comparison. All lost primes
belong to \(N\), by induction and the support of \(F\) in
\eqref{eff:relation}.
\end{proof}

\subsection{Recovering the original boundary}

\begin{proof}[Proof of Theorem~\ref{eff:theorem}]
In dimension at most one the assertion is immediate by
degrees, so assume \(n\ge2\). Write
\(B\sim_{\mathbb R,U}H+G\) with \(H\) ample rational Cartier
and \(G\ge0\) real. Such a decomposition follows by subtracting
a sufficiently small ample rational class and writing the
remaining big class as a positive combination of big rational
divisors. Resolve \(B,G,M\) at once by \(w:W\to X\).
Give every exceptional prime a coefficient below one and
strictly above both zero and its crepant coefficient. Together
with the strict boundary this gives a log smooth klt boundary
\(B_W\). Write
\[
       K_W+B_W=w^*D+E,\qquad N_0=w^*M+E .
\]
Here \(E\ge0\) is exceptional and positive on all exceptional
primes.
There is an effective exceptional rational divisor \(F_0\)
with \(-F_0\) ample over \(X\). Indeed subtract a general
very ample divisor from the pullback of its pushforward,
using rational factoriality of \(X\). For small rational
\(\eta>0\), \(w^*H-\eta F_0\) is ample over \(U\).
After a twist from the base choose a general very ample
prime \(A\) in a sufficiently high multiple \(m\) of this
class. Thus
\[
               A/m\sim_{\mathbb Q,U}w^*H-\eta F_0 .
\]
The support of all the other terms is fixed and simple
normal crossings. Smooth Bertini on the quasi-projective
embedding gives joint simple normal crossings, and Bertini
irreducibility gives a prime. We take \(m\) so large that
\(K_W+\Xi+A/2\) is relatively ample for every boundary
\(\Xi\) on that fixed support. This requires only finitely
many conditions, by taking the vertices of the coefficient
cube.

For sufficiently small \(\epsilon>0\) the divisor
\[
      \Gamma=B_W+\epsilon
           \big(w^*G+\eta F_0+A/m-w^*B\big)
\]
is an effective log smooth klt boundary. The exceptional
coefficients were chosen positive, and the coefficients on
strict transforms stay nonnegative by the displayed formula.
The adjustment is real linearly trivial over \(U\).
For small \(t>0\) put
\[
              \Delta=\Gamma+tN_0,\qquad N=(1+t)N_0 .
\]
Then \(K_W+\Delta\equiv_U N\) and \(\Delta\) is still klt.
All components of \(N\) occur in \(\Delta\), while \(A\)
has coefficient \(\epsilon/m<1/2\) and is outside \(N\).
Apply Proposition~\ref{eff:smooth}.

On the resulting model \(Y\) replace the transformed
\(\Delta\) by the transform of \(B_W\). The numerical
comparison shows that both the numerical class of the
adjoint and its actual graph difference are divided by
\(1+t\), since
\(K_W+\Delta\equiv_U(1+t)(K_W+B_W)\).
Write \(p:R\to W,\ q:R\to Y\) on a common graph. We have
\[
    A_R=(wp)^*D-q^*(K_Y+(B_W)_Y)
       =\mathcal E_Y(K_W+B_W)-p^*E .
\]
This divisor is anti-nef over \(X\), and its pushforward
to \(X\) is effective since \(E\) is exceptional. Hence
\(A_R\ge0\) by negativity. A \(w\)-exceptional prime on
\(W\) surviving on \(Y\) would have coefficient in \(A_R\)
equal to the negative of its positive coefficient in \(E\).
Thus all such primes disappear. The map \(X\dashrightarrow Y\)
extracts no divisors and \((B_W)_Y=B_Y\). At contracted
primes of \(X\) the comparison remains strict since \(E\)
is exceptional over \(X\). The discrepancy comparison gives
klt of \((Y,B_Y)\).
\end{proof}

\begin{corollary}\label{eff:good}
After the relative klt base point free theorem in dimension
\(n\) is available, the model of Theorem~\ref{eff:theorem}
is good, also for real coefficients.
\end{corollary}

\begin{proof}
Put \(L=K_Y+B_Y\). The transformed boundary is big, as follows
by transforming the sections of the rational big summands of a
decomposition of \(B\) under a map extracting no divisors.
Write \(B_Y\sim_{\mathbb R,U}A+G\) with \(A\) ample and
\(G\ge0\). For small \(a>0\), \((1-a)B_Y+aG\) is klt, and
subtracting its adjoint from \(L\) gives an ample class.
Approximate this boundary rationally preserving klt and the
ample difference. Write the resulting rational adjoint as
\(L_0\), and \(P=L-L_0\), ample over \(U\). In a neighbourhood
of \(L\) all classes differ from \(L_0+P/2\) by an ample class.
Only finitely many negative rays for \(L_0+P/2\) need to be
tested, by the cone theorem for \(L_0\) with ample error.
On the remaining cone all these classes are nonnegative.
In the rational span of the chosen Cartier divisors defining
\(L\), the finitely many inequalities are rational linear
ones. Impose equality at all active constraints and express
\(L\) as a convex combination of nearby rational nef divisors
in this face. Each differs from \(L_0\) by an ample class,
so is semiample by rational klt base point freeness. The
combination is real semiample as asserted.
\end{proof}

\section{Base point freeness from restriction and the nef reduction}\label{bpf:section}

\begin{theorem}[Relative base point freeness]\label{bpf:main}
Let \(X\) be normal of dimension \(n\), projective over a
quasi-projective base \(U\) over the algebraically closed ground
field. Let \((X,B)\) be klt with effective real boundary, and let
\(L\) be rational Cartier and nef over \(U\). If
\[
                         aL-(K_X+B)
\]
is nef and big over \(U\) for some real \(a>0\), then \(L\)
is semiample over \(U\). If \(f:X\to U\) is a contraction and
\(L\equiv_U0\), there is a rational Cartier divisor \(P\) on \(U\)
with \(L\sim_{\mathbb Q}f^*P\).
\end{theorem}

We use the inductive hypotheses in dimensions below \(n\), including
base point freeness, numerical descent for negative steps, anti-ample
connectedness and local finiteness of marked small models. In
dimension \(n\) we use the cone and length theorem, log resolutions
and principalization, small factorialization and extraction
(Lemma~\ref{step:exact}),
adjunction and universal homeomorphism for dlt floor normalizations,
the negative floor steps, directed special termination and
Theorem~\ref{eff:theorem}. The use of that theorem will be confined
to two programs over bases of positive dimension. All geometric
inputs are used also over uncountable algebraically closed extensions.
The argument does not require a contraction of a general negative
ray in dimension \(n\).

\subsection{Reductions and descent}

Work on affine open sets in the base, using the Stein factorization
to assume the map is a contraction to a normal variety. Semiampleness
is local on the base, since finitely many exponents admit a common
multiple, and is unchanged across finite base maps. Take an
uncountable algebraically closed extension if necessary. Nefness
is preserved, for example by approximating with ample classes,
and bigness by an ample plus effective decomposition. Klt is
preserved by base change of a resolution. Relative generation of
any fixed Cartier multiple descends by flat base change of the
evaluation map. Take a small projective factorialization after
this extension. The pair pulls back crepantly, the nef and big
difference stays nef and big, and generation descends by the
projection formula.

Write \(N=aL-(K_X+B)\sim_{\mathbb R,U} A+E\) with \(A\) ample and
\(E\ge0\). Add \(\epsilon E\) to \(B\) for small positive
\(\epsilon\). The pair stays klt and the difference becomes ample
by \((1-\epsilon)N+\epsilon A\). Increase \(a\) to a positive
integer and absorb it into \(L\). Rational approximation of the
boundary on the fixed support preserves positivity and klt, since
the variety is now \(\mathbb Q\)-factorial. We have reduced to
rational data with
\begin{equation}\label{bpf:margin}
                       A_0=L-(K_X+B)\quad\text{ample over }U .
\end{equation}
Dimension zero is immediate. For a normal curve a nonconstant
contraction is finite, and over a point the positive degree case
is ample. In the degree zero case \eqref{bpf:margin} gives genus
zero and the assertion follows. We take \(n\ge2\).

We use Cascini--Tanaka~\cite{CT}, including the revised proof
in their \S8. For a proper surjection of schemes proper over the base,
relative semiampleness descends along the surjection if its
geometric fibres are connected, or if the target is normal,
by \cite[Lemma~2.11(3),(4)]{CT}. All the schemes here are of finite type
over a field of characteristic \(p\), in particular excellent.
We apply these facts to line bundles after clearing denominators.
For a projective morphism of such schemes over the uncountable
ground field it suffices to check semiampleness on each closed
scheme fibre by \cite[Theorem~1.2]{CT}. A section on the reduction of a
fibre lifts after a Frobenius power, by taking local lifts and
killing their nilpotent differences.

We give the relative argument of Keel~\cite[Proposition~1.6]{Keel}
in the form needed here. Compare \cite[Lemma~2.3]{GNT} and
\cite[Theorem~6.1]{Wit}. Suppose
\(N\sim_{\mathbb Q,U} A+E\) is nef on an integral projective
\(U\)-scheme, \(A\) is ample and \(E\ge0\) rational Cartier.
If \(N\) is semiample on \((\operatorname{Supp} E)_{\rm red}\),
it is semiample. Over an affine base clear denominators and absorb
the base twist in \(A\). For a fixed \(m\ge1\) arrange generation
of \(mN\) on the Cartier scheme \(E\), using Frobenius. For large
\(q=p^e\), the \(q\)-th powers generate \(qmN\) on \(qE\).
They lift by Serre vanishing applied to
\(q(mN-E)\sim q((m-1)N+A)\). Off \(E\) use the ample part.
This proof applies as well on the normal targets obtained by
Stein factorization below.

\subsection{Scaling on the zero face in lower dimension}

We record a detail about the ample fractional part in a dlt pair.
Suppose \(A\) is an effective rational ample summand of the
fractional boundary. A new general small ample summand may be
reserved within the relative linear class, preserving dlt and
the floor. We also use this after a sequence of negative steps
from a rationally factorial source, or after a crepant small
factorialization. In the first case the map is an isomorphism at
the generic points of all surviving lc centres by strict discrepancy
increase. Take a general very ample divisor \(H\) on the new model
and represent \(A-\epsilon H_{\rm old}\) on the old one by an
effective divisor missing these generic points. Its transform plus
\(\epsilon H\) can replace a sufficiently small fraction of the
transform of \(A\). On a log resolution the added divisor has
order zero at the generic lc places, so a small replacement
preserves dlt. In the small pullback case \(b:V'\to V\), the map
is an isomorphism at the generic lc points since those are on the
factorial open. For \(m\) sufficiently divisible and large the
sheaf \(\mathcal O_V(-b_*H)\otimes\mathcal O_V(mA)\) is generated
over an affine base and invertible at these points. A general
section gives on \(V'\) an effective divisor equivalent to
\(mb^*A-H\) missing the indicated points. This gives the same
replacement even when \(b_*H\) fails to be rational Cartier.

When scaling by an ample class we choose its upper parameter
numerically first. We may use the class of the ample summand
itself, keeping half of that summand and replacing the other half
by half an effective representative \(H\). Choose \(H\) so that
adding it through the upper parameter leaves the initial pair
dlt with the same floor. For clarity, apply Tanaka's semiample
perturbation theorem~\cite[Theorem~1]{TanP} to twice the largest
required multiple on a projective log resolution of the graph
of the free system on a compactification. Use the reduced simple
normal crossings support containing the strict and exceptional
boundary and the complement of the open. The ground field is
perfect and infinite. On restriction the new divisor is the
pullback of its pushforward by the principal relation. The reduced
support dominates the crepant subboundary. Averaging with the
original dlt pair shows that the added divisor creates no new
lc places and misses the generic lc centres, as required. The
same argument applies to any fixed positive rational upper
parameter.

\begin{lemma}\label{bpf:face}
Let \((V,\Xi)/U\) be projective rational dlt, of dimension
\(d<n\), with rational Cartier reduced floor \(F\) and an
effective ample summand in the fractional boundary. Suppose
\[
             D=K_V+\Xi\sim_{\mathbb Q,U}M-C,\qquad
             M\ \text{nef},\qquad C\ge0,\qquad
             \operatorname{Supp}C=F ,
\]
with \(M,C\) rational Cartier. If \(M|_F\) is semiample over \(U\),
then \(M\) is semiample over \(U\). The nonempty geometric fibres
of \(F\) over the Stein contraction of \(M\) are connected.
\end{lemma}
\begin{proof}
For semiampleness we can work over an affine base. Lower the
floor slightly, take a small factorialization and restore the
floor crepantly. The pair is dlt since the map is unchanged at
the generic lc centres. The pullbacks of \(F,C\) have support
the transformed floor, so the hypothesis on \(M\) persists.
Restore the ample part by the preceding observation.

Run the \(D\)-program on the face
\(\mathcal F_i=\overline{\mathrm{NE}}(V_i/U)\cap M_i^\perp\)
with scaling by \(H\) as above, so that
\(\beta H\le\{\Xi\}\) for some \(\beta>0\) and
\(\Xi+tH\) is dlt up to an upper parameter \(t_0\) with
\(D+t_0H\) nef. At any model the upper parameter is required
to give nefness only on \(\mathcal F_i\). If \(D_i\) is negative
somewhere on that face, an extremal ray of the face, hence
of the whole cone, is negative. Among such rays maximize
\(-D_i\cdot\ell/(H_i\cdot\ell)\) on the cone theorem generators.
The numerator is bounded by \(2d\), the denominator is positive
by the upper condition, and both lie in fixed lattices on this
model. Thus a positive maximum \(u_i\) exists. On the other rays
interpolate between zero and the upper parameter. The compact
ample slice of the face then gives nefness of
\(D_i+u_iH_i\) on the face. Lowering the floor slightly preserves
the strict negative sign of \(D_i\) on the chosen ray. Use the
lower-dimensional contraction and flip, with numerical descent.
The sign for the original adjoint on the other side of a flip
is positive by relative rank one and linear descent of the
difference after rescaling. Thus these are dlt negative steps.

The class \(M_i\) descends up to multiples over the step and its
pullback \(M_{i+1}\) stays nef. The wall adjoint \(D_i+u_iH_i\)
also descends there. It is lc, since the initial pair at this
parameter is dlt and every earlier step was nonpositive at
\(u_i\) by interpolation with its own wall. Take \(e_i>0\)
with \(e_iM_i\) Cartier. Every negative extremal ray for the wall
has positive \(M_i\)-degree, so the length bound gives
\[
                    D_i+u_iH_i+2de_iM_i\quad\text{nef over }U .
\]
The descended class is nef by lifting curves, and on the next
model its pullback gives the upper condition on the entire new
face. No bound on \(e_i\) independent of \(i\) is used.

By anti-ample connectedness (Lemma~\ref{conn:ample}) the old
floor has connected geometric fibres onto its image in the
step base, since \(D_i\) is anti-ample there. The restriction
of the descended \(M_i\) to that image is semiample by \cite[Lemma~2.11]{CT}.
Pull back to the new floor, whose image is contained in the old
one by the absence of extractions. Thus floor semiampleness
persists. Every flipped curve is \(M_{i+1}\)-trivial and
\(D_{i+1}\)-positive. Its \(C_{i+1}\)-degree is negative,
so the entire flipped locus lies in the new floor.

\smallskip\noindent\emph{Termination on this face.}
Here are the changes to the proof of Section~\ref{sec:directed}.
The parameters are nonincreasing with limit \(u\), and the
initial pair with boundary \(\Xi+uH\) is dlt with ample
fractional part. Comparison on a step graph is equality at
\(u_i\) and effective at zero, hence effective at \(u\).
The loss of strata, discrepancy count and passage to diagrams
small on both sides on normalized surviving strata use only
these comparisons, strictness for \(D_i\), and the fixed
positive multiple of \(H_i\) in the fractional boundary.
In particular they apply in the same induction on the dimensions
of the strata. For a surviving normalized stratum \(Z_i\) the
restriction of \(M_i\) is semiample. Its Stein base \(B_0/U\)
is fixed through these diagrams. On the common normal graph
of any two successive strata the pullbacks agree, so their
relative section rings agree in divisible degrees by normality.
The identifications agree on the common dense open and hence
compose. On the small factorializations of \(Z_i\) used in that
proof, the pullbacks of
\((D_i+u_iH_i)|_{Z_i}\) are nef over this single \(B_0\), since
curves over it are \(M_i\)-trivial. The limiting klt representative
there is constructed by the same restriction of the effective
graph difference and has big boundary over \(U\), hence over
\(B_0\). On the small tail the marked transforms of the nef
classes converge to that limit. Apply local finiteness
(Corollary~\ref{cor:smallgeography}) over \(B_0\). Strict discrepancy improvement
for the restricted \(D_i\) excludes repetition of a marked
model across any change on either side. This proves eventual
avoidance at each stratum dimension, which precludes an infinite
tail of flips since every flipped locus lies in the floor.

At a Mori endpoint \(M_i\) descends over the extremal contraction
and some component of \(C_i\) dominates its target, by positive
degree on the ray. Descent of semiampleness along that surjection
to a normal target applies by \cite[Lemma~2.11]{CT}. Otherwise, writing the final
objects without subscripts, \(D\) is nef on \(M^\perp\). If
\(eM\) is Cartier, \(P=D+cM\) is nef over \(U\) with \(c=2de\)
by the length bound. Restore the ample summand \(A\) and use
the klt boundary obtained by removing it and lowering \(F\)
slightly. The difference of \(P\) from its adjoint is
\(cM+A+\epsilon F\), ample for small \(\epsilon>0\). Lower
base point freeness gives the Stein contraction of \(P\).
Over it \(D\sim_{\mathbb Q}-cM\) modulo pullbacks, so the same
argument gives semiampleness of \(M\) over it.

On the Stein target of this last morphism \(r\) the classes
\(P,M\) descend. The divisor \(C\sim_{\mathbb Q,U}(1+c)M-P\)
is the actual pullback of an effective rational Cartier divisor
there, by the projection formula applied to the canonical
section of a divisible multiple. Denote the descended divisors
by the same letters. Now
\(P+\eta C\sim_{\mathbb Q,U}(1-\eta)P+\eta(1+c)M\) is ample
over \(U\) for small \(\eta>0\), by relative ampleness of \(M\)
over the base of \(P\). The reduced inverse image of the
descended support is the entire floor, so \(M\) is semiample
on that support by connected geometric fibres of \(r\). Apply
the form of Keel's argument above to
\[
                  (1+c)M\sim_{\mathbb Q,U}
                        (P+\eta C)+(1-\eta)C .
\]
Pullback and descent on each common graph recover the conclusion
on the original \(V\).

\smallskip\noindent\emph{Connectedness.}
Work now on the original pair over the Stein target \(T\) of
\(M\), so \(D\sim_{\mathbb Q,T}-C\). If a nonempty geometric
floor fibre is disconnected, the finite part of the Stein
factorization of \(F\to T\) splits into two nonempty groups
over a strict henselization. Descend the idempotent to a
connected affine \'etale neighbourhood. We have two disjoint
closed unions of floor primes whose proper images meet over
a common closed point. The total space stays normal and
connected by flat base change of the contraction. Factorialize
and restore the ample summand as above, preserving the two
groups and the relation with the pullback of \(C\).

Run the ordinary \(D\)-program there with ample scaling as
above. Now all curves over \(T\) are eligible. Since every
flipped locus lies in the floor by \(D_i\sim_{\mathbb Q,T}-C_i\),
directed special termination suffices. The two groups stay
disjoint. An intersection on the new side would have a generic
lc stratum, necessarily on the isomorphism open by strict
discrepancy increase. If a floor prime is contracted, its degree
on the ray is negative while \(C_i\) has positive degree.
Another floor prime has positive degree and meets curves covering
the lost one. It belongs to the same group, and its image contains
the lost image by properness. Thus both groups continue to meet
the designated fibre.

At a nef endpoint \(-C_i\) is nef. Any irreducible component
of that fibre meeting the floor properly would contain a curve
meeting it properly by ample cuts. Connectedness then puts the
entire fibre in the floor, which is impossible. At a Mori
endpoint some floor prime is relatively ample and a disjoint
one has finite fibres over the Mori base. The latter prime has
dimension \(d-1\), forcing relative dimension one with both
primes horizontal. The normal generic curve has the function
field of the Mori base as constants and canonical degree at
least \(-2\) by Riemann--Roch. The restricted canonical divisor
is canonical up to linear equivalence by localization of
dualizing sheaves, and the horizontal primes contribute degree
at least two. This contradicts negative adjoint degree.
\end{proof}

\subsection{Restriction to effective divisors}

\begin{proposition}\label{bpf:restriction}
Assume the reduced setting \eqref{bpf:margin}. Suppose \(J\ge0\)
is rational Cartier with
\[
           J\sim_{\mathbb Q,U}mL-A,\qquad
           m\in\mathbb Q_{\ge0},\qquad A\ \text{nef over }U .
\]
Then \(L|_{(\operatorname{Supp}J)_{\rm red}}\) is semiample over
\(U\). In particular one may take \(m=0\) and \(A=0\).
\end{proposition}
\begin{proof}
The assertion is empty for \(J=0\). Take one log resolution
\(w:W\to X\) of the support of \(B+J\). For the exceptional
primes and strict transforms of components of \(B+J\) put
\[
                a_i=A(E_i;X,B),\qquad
                v_i=\operatorname{ord}_{E_i}(w^*J).
\]
Choose small rational \(0<g_i<a_i\) with
\(G=\sum g_iE_i\) such that \(w^*A_0-G\) is ample over \(U\)
and all the numbers \((a_i-g_i)/v_i\) for \(v_i>0\) are
distinct. Indeed for a general very ample divisor \(H\) on \(W\),
\(w^*w_*H-H\) is effective exceptional and relatively anti-ample
over \(X\) by rational factoriality. Start with a small multiple
and use openness of ampleness to perturb all coefficients.

Visit these numbers in increasing order. At a value \(\lambda\)
choose a diluted general ample representative
\[
          H_\lambda\sim_{\mathbb Q,U}w^*(A_0+\lambda A)-G .
\]
It can be chosen transverse to the fixed support by smooth
Bertini for a sufficiently divisible very ample multiple.
Give each exceptional prime coefficient one, and each strict
transform coefficient \(\min(1,1-a_i+g_i+\lambda v_i)\).
Add \(H_\lambda\) to get a log smooth dlt boundary \(\Omega\).
Put \(b_i=a_i-g_i-\lambda v_i\) and write \(x_+=\max(x,0)\).
Direct comparison with \(w^*(K_X+B)\) gives
\[
\begin{split}
  K_W+\Omega &\sim_{\mathbb Q,U}
                 (1+m\lambda)w^*L+P_W-C_W ,\\
  P_W&=\sum_{\text{exceptional }i}(b_i)_+E_i,\qquad
  C_W=\sum_i(-b_i)_+E_i .
\end{split}
\]
Thus \(C_W\) has as support precisely the primes whose thresholds
have already passed. Let \(\Sigma\) be the reduced union of
their images on \(X\). Inductively \(L|_\Sigma\) is semiample,
with the empty initial case.

Run the \(K_W+\Omega\)-program over \(X\) with ample scaling,
using a portion of \(H_\lambda\). Choose the upper parameter
numerically and dilute \(H_\lambda\) through this parameter
at the outset. At each stage \(h:W_i\to X\), the exceptional
primes are still in the floor, and
\(h^*h_*H-H\) for a general very ample \(H\) is effective
exceptional and anti-ample over \(X\). Every ray over \(X\)
is therefore negative on some floor component. The wall
parameter is attained by the length and lattice argument above
on the whole cone. The negative floor steps give contraction,
descent and the flip when small. Theorem~\ref{dir:main} gives
termination, and the program is birational over \(X\).
Write \(f:Y\to X\) for the nef endpoint. The divisor \(P_Y-C_Y\)
is nef over \(X\) with nonpositive pushforward. Negativity gives
\(P_Y-C_Y\le0\), hence \(P_Y=0\) by disjoint prime supports and
\(-C_Y\) is nef over \(X\).

On the common graph with projections \(p,q\) to \(W,Y\) we have
\[
                 p^*(P_W-C_W)+q^*C_Y\ge0 ,
\]
strictly at every lost source prime. Indeed the principal and
base corrections are the same on the two models. The coefficient
at each prime of \(C_W\) shows that its image lies in
\(f(\operatorname{Supp}C_Y)\). The reverse inclusion follows
since no prime was extracted. As \(-C_Y\) is nef over \(X\),
a fibre component meeting its support is contained in it by
ample cuts, so connected fibres give set-theoretically
\[
                      f^{-1}\Sigma=\operatorname{Supp}C_Y .
\]

There is exactly one prime \(V_W\) with \(b_i=0\). If its centre
is in \(\Sigma\), there is nothing to add. Otherwise the generic
centre avoids \(\Sigma\), so \(q^*C_Y\) has coefficient zero at
the transform of \(V_W\). Its coefficient in the graph difference
is zero. Thus \(V_W\) survives as \(V\) and the floor on \(Y\)
is \(V\cup\operatorname{Supp}C_Y\). Restore a general ample
fractional summand as above. On \(V^\nu\) normalized adjunction
gives a dlt pair whose adjoint is relatively rationally equivalent
to
\[
                    M-C_V,\qquad
       M=(1+m\lambda)f^*L|_{V^\nu},\qquad C_V=C_Y|_{V^\nu}.
\]
The restricted ample part is in the fractional boundary, as it
misses the generic strata. The other unit components restrict
to the reduced floor by simple normal crossings at generic
strata and the principal ideal theorem for Cartier multiples.
This floor is rational Cartier, has support
\(\operatorname{Supp}C_V\), and \(M\) is semiample there by
the assertion on \(\Sigma\). Lemma~\ref{bpf:face} gives
semiampleness on \(V^\nu\) and connected geometric fibres
of that floor onto its image in the Stein base of \(M\).

Here is the gluing step of Corollary~\ref{conn:glue} in precisely this situation. Set
\(Z=(\operatorname{Supp}C_Y)_{\rm red}\).
Use a common divisible multiple of \(f^*L\), generated on \(Z\)
and pulled back from an ample line bundle on the Stein base
of \(V^\nu\). A section on \(Z\) restricts on the reduced
preimage of \(V\cap Z\) to a section descending after a
Frobenius power to its reduced image in the Stein base.
Indeed the finite part of the restricted Stein factorization
is a universal homeomorphism by connected geometric fibres,
so a Frobenius power factors through it. After further powering
the section extends on that base by Serre vanishing. Pull it
back to \(V^\nu\) and descend to \(V\) by the same Frobenius
fact for the universal homeomorphism \(V^\nu\to V\).
Another common power kills the difference on the nilpotents
of \(V\cap Z\), so the two sections glue. These sections
generate on \(Z\) and on fibres meeting \(Z\). Elsewhere take
sections on the Stein base vanishing on the image of the
intersection, using generation of its ideal after an ample
twist, and glue to zero. Quasi-compactness allows a common
multiple. Thus \(f^*L\) is semiample on the full reduced floor.

This floor has connected geometric fibres over its image.
Over \(\Sigma\) it contains the entire fibre. Off \(\Sigma\)
the only possible exceptional prime is \(V\). If there is
none the map is an isomorphism there by rational factoriality
of \(X\). Otherwise \(-V\) is relatively ample there by the
same exceptional divisor construction, so every
positive-dimensional fibre is contained in \(V\) by
connectedness. A zero-dimensional nonempty geometric fibre
already has a single point. Thus \cite[Lemma~2.11]{CT} descends semiampleness to
the new union of centres. After the last threshold this union
contains every component of \(J\), which proves the assertion.
\end{proof}

\begin{corollary}\label{bpf:positive}
Theorem~\ref{bpf:main} holds if the image of \(X\) in the
base has positive dimension, or if \(L\) is big over the base.
\end{corollary}
\begin{proof}
In the big case write \(L\sim_{\mathbb Q,U}A+J\) with \(A\)
ample and \(J\ge0\), and apply Proposition~\ref{bpf:restriction}
and Keel's argument. For positive-dimensional base in the
reduced setting, fix any closed point \(u\in U\). A nonzero
regular function vanishing at \(u\) pulls back to a principal
effective \(J\) containing the fibre. Apply the proposition
with \(m=A=0\). Generation on the reduced fibre gives it on
the scheme fibre after powering. Now \cite[Theorem~1.2]{CT} applies.
\end{proof}

Whenever the original \(L\equiv_U0\) is semiample on a
contraction \(f:X\to U\), write its Stein contraction as
\(X\to T\to U\). The second map is proper with finite fibres,
since any positive-dimensional fibre would contain a curve
of positive degree for the descended polarization, and this
curve lifts after a finite cover. Hence it is finite, and
\(f_*\mathcal O_X=\mathcal O_U\) gives \(T=U\). This proves
the stated rational linear descent, in particular in all the
cases of Corollary~\ref{bpf:positive}.

\begin{lemma}\label{bpf:bigquotient}
In the reduced setting suppose there is a diagram of projective
morphisms over \(U\) with normal varieties
\[
 X\xleftarrow{\ \mu\ }W\xrightarrow{\ g\ }Y,\qquad
 \mu^*L\sim_{\mathbb Q,U}g^*P ,
\]
where \(\mu\) is birational, \(g\) is a contraction, \(Y/U\)
is projective and \(P\) is nef and big rational Cartier over
\(U\). Then \(L\) is semiample over \(U\).
\end{lemma}
\begin{proof}
Write \(P\sim_{\mathbb Q,U}A+E\) with \(A\) effective ample
and \(E\ge0\) rational Cartier. Push \(g^*(A+E)\) to \(J\)
on \(X\). We have \(J\sim_{\mathbb Q,U}L\) and
\(\mu^*J=g^*(A+E)\) as divisors, since the principal and base
corrections on the graph push forward and pull back unchanged.
Apply Proposition~\ref{bpf:restriction} with \(m=1\) and zero
nef error. Pull back to the reduced inverse image of
\(\operatorname{Supp}E\) and descend to that reduced support
by connected geometric fibres of \(g\). Keel's argument gives
semiampleness of \(P\), hence of \(L\) by the projection formula.
\end{proof}

\subsection{The absolute nef reduction}

It remains to work over a point in \eqref{bpf:margin}.
If \(L\equiv0\), then \(-(K_X+B)\) is ample. The rational
curve generators of the negative cone span the space of
curve classes, so the Albanese map is constant. Indeed any
ample line bundle on its target pulls back to degree zero on
these generators as an abelian variety contains no rational
curves. A nonconstant map would give positive degree on some
curve. For a normal projective variety with a rational point
the Albanese variety is dual to
\((\operatorname{Pic}^0_{X/k})_{\rm red}\) by
Cossec--Dolgachev--Liedtke~\cite[Theorem~0.9.17]{CDL}.
The latter group is therefore zero. By
Kleiman~\cite[Theorem~6.3(a),(b)]{Kle}, a numerically trivial line bundle on
a projective variety over the algebraically closed field has
a positive power algebraically equivalent to zero. Such a
power is trivial here, proving the assertion.

For a general nef \(L\), apply the nef reduction theorem
of Cascini--Tanaka--Xu~\cite[Theorem~2.9]{CTX}. We have a normal projective source
over an uncountable algebraically closed field. The theorem
gives a proper map on an open of \(X\) with \(L\) numerically
trivial on a very general fibre. Every \(L\)-trivial curve
through a very general point is contained in its fibre.
Shrink the target to an affine open, take projective closure
and normalize the graph, taking Stein factorization on the
target. Over a dense open this still gives the original open
of \(X\) with the Stein contraction. Indeed the graph over
the proper open was already closed there, and passage to
the finite Stein part contracts the same curves. We denote
the proper open by \(X^\circ\to Y^\circ\).

Shrink it for flatness and pure relative dimension \(h\).
For \(h>0\), intersection of \(L\) with \(h-1\) general ample
cuts on a fibre has degree independent of the point by the
Hilbert polynomial. The degree is zero, so is zero on each
component by nefness, counting generic multiplicities.
Any curve in a component is contained in a proper intersection
of \(h-1\) sufficiently ample cuts there, using high twists of
its ideal generated off the curve and cutting successively.
Thus \(L\equiv_{Y^\circ}0\), also immediate for \(h=0\).
If the target has dimension zero this is the case just proved.
Otherwise \(X^\circ\to Y^\circ\) has ample adjoint margin by
restriction of the graph embedding. The positive base case and
numerical descent give rational linear triviality on the generic
fibre. This uses the total space over the ground field and
requires no assertion about singularities over the generic
residue field.

Flatten the graph over the quotient by a projective modification
by Raynaud--Gruson~\cite[I, Theorem~5.2.2]{RG}, resolve the modified base and normalize
the dominating component of the base change. This gives
\[
                    X\xleftarrow{\ \mu\ }W
                           \xrightarrow{\ g\ }Y
\]
with \(Y\) smooth projective. These modifications are isomorphisms over a possibly
smaller dense open of the base. The generic fibre is unchanged
and \(g\) is a contraction by normality and the field of
constants. All fibres have dimension at most \(h\) by flatness
before restriction to the main component and finiteness of
normalization. In particular every prime maps onto the base
or a prime divisor. Apply \cite[Lemma~2.17]{CT} to the normal integral
excellent schemes \(W,Y\), with \(Y\) factorial and
\(\mu^*L\) nef and rationally trivial on the generic fibre.
We obtain
\[
                      \mu^*L\sim_{\mathbb Q}g^*P
\]
for a rational Cartier \(P\) on \(Y\), nef by lifting curves.

There is no \(P\)-trivial curve through a very general point of
\(Y\). Otherwise some family of such curves covers a dense
open, using countability of Hilbert polynomials and
constructibility on the integral curve loci. Take a very
general point of \(X^\circ\) above that open and a member
through its image. Flatness on the proper open gives a
component over this curve through the point dominating it.
Cut a multisection through the point. Explicitly, in the
closure on the graph use sufficiently ample cuts through
the point, meeting the fibre through it in dimension zero
there. Some curve component through the point dominates
the given curve. Its image in \(X\) is \(L\)-trivial by the
pullback formula, contrary to the nef reduction property.

If \(\dim Y=1\), \(P\) has positive degree. The remaining
task is to show that \(P\) is big when \(\dim Y\ge2\).
This includes the possibility that the reduction is generically
finite. Once bigness is known, Lemma~\ref{bpf:bigquotient}
finishes the proof.

\subsection{Ample estimates at a single fibre}

Write \(d=\dim Y\ge2\) and fix a very ample Cartier divisor \(H\)
on \(Y\). Pick a very general closed \(z\in Y^\circ\) with the
preceding curve property, keeping the flat proper open of the
quotient. Shrink \(Y^\circ\) to an affine neighbourhood of
\(z\) and \(X^\circ\) to its inverse image, trivializing a
multiple of \(P\) there. Changing \(L\) by a rational principal
divisor, arrange \(L|_{X^\circ}=0\). Indeed the graph is
unchanged on this open and \(L\) is rationally equivalent
there to the pullback of \(P\). Let \(F\) be the scheme fibre
and \(\mathcal I\) its ideal in \(X\). It is closed in \(X\)
since it is proper and \(X\) separated. Use the normalized
graph of \(X\dashrightarrow Y\), with projections \(a,b\)
to \(X,Y\). The pullback formula descends to it by the
projection formula. It is unchanged over \(X^\circ\), and
the inverse image of \(Y^\circ\) is exactly this open by
properness. Thus \(\mathcal I\) and the ideal of \(z\) have
the same extended ideal on this graph.

\begin{lemma}\label{bpf:jets}
For rational \(c,\delta>0\) and all sufficiently large integers
\(k\), the class on \(\pi:\operatorname{Bl}_zY\to Y\)
\[
                         \pi^*(kP+\delta H)-cE_z
\]
is nef, where \(E_z\) is the exceptional divisor. For any very
ample Cartier \(A\) on \(X\), any integer \(c>0\), and all
sufficiently large \(k\), the class on
\(q:\widehat X=\operatorname{Bl}_{\mathcal I}X\to X\)
\begin{equation}\label{bpf:jetsX}
                   q^*(A+kL)-cE,\qquad
      \mathcal I\mathcal O_{\widehat X}=\mathcal O_{\widehat X}(-E),
\end{equation}
is ample.
\end{lemma}
\begin{proof}
For any positive-dimensional integral subvariety \(V\) through
\(z\) of dimension \(j\), the number
\(P H^{j-1}\cdot V\) is positive. Cut properly through \(z\)
to obtain a curve there. All contributions are nonnegative
and at least one is positive. Hence
\((kP+\delta H)^j\cdot V\) tends to infinity with \(k\).
For some \(k\) and large divisible \(l\) a nonzero section
on \(V\) of \(l(kP+\delta H)\) vanishes to order greater
than \(lc\) at \(z\). Indeed the leading coefficient of
the Hilbert polynomial of this ample class eventually exceeds
\(c^j\operatorname{mult}_z(V)/j!\), the leading coefficient
of the required jet length by Hilbert--Samuel. On curves
through \(z\) outside the zero divisor, restriction gives
degree at least \(lc\) times the curve multiplicity, by
counting orders on the normalization. Induct on the finitely
many components of that zero divisor through \(z\), taking
maxima of \(k\) since \(P\) is nef. Starting with \(Y\)
proves the required bound on all curves through \(z\).
On the exceptional divisor \(-E_z\) is ample. This proves
the first assertion.

On the normalized graph choose an effective \(a\)-exceptional
rational divisor \(G\) with \(a^*A-G\) ample, by subtracting
a general very ample divisor from the pullback of its pushforward
to \(X\) and scaling the difference down. The support misses
\(X^\circ\). Choose small \(\delta>0\) with
\(a^*A-G-\delta b^*H\) still ample. Check nefness of
\eqref{bpf:jetsX} with \(2c\) in place of \(c\). On \(E\)
the class \(-E\) is nef, as the ideal is generated on the
proper open by functions from the affine base. Off \(E\)
curves disjoint from it cause no problem. For any curve
meeting \(E\) properly take a strict transform on a common
graph also dominating \(\operatorname{Bl}_zY\). For example blow up the common extended ideal on the
normalized graph. Its map to \(\widehat X\) is unchanged
above \(X^\circ\), so this strict transform exists. The pulled
class is the sum of pullbacks of
\[
               a^*A-G-\delta b^*H,\qquad
               \pi^*(kP+\delta H)-2cE_z,\qquad G .
\]
The first two are nef for \(k\) large and the curve is not
contained in the last support since it meets the inverse
image of \(F\). We obtain nefness. Interpolate with the
ample class \(q^*(A+kL)-\epsilon E\) for small positive
\(\epsilon\), proving \eqref{bpf:jetsX}.
\end{proof}
\subsubsection{A place over the fibre}

For the rest of the proof take a higher projective log resolution
\(\mu:W\to X\) of \((X,B)\) dominating the graph of the quotient
and principalizing the ideal of \(F\). Write \(g:W\to Y\) and \(\mathfrak
m_z\mathcal O_W=\mathcal O_W(-Z)\). Choose a small effective rational
divisor \(G_1\) on the exceptional and fibre primes such that
\(\mu^*A_0-G_1\) is ample and
\[
      c_0=\min_{T\subset\operatorname{Supp}Z}
       \frac{A(T;X,B)-\operatorname{ord}_T G_1}{\operatorname{ord}_T Z}
\]
is positive with a unique minimizer \(S\). This uses the same exceptional
divisor construction as above followed by independent small perturbations.
Take small rational \(\delta>0\) such that \(\mu^*A_0-G_1-\delta g^*H\) is
ample. Lemma~\ref{bpf:jets} makes
\[
 \mu^*(A_0+mL)-G_1-c_0 Z
 \sim_{\mathbb Q}
 (\mu^*A_0-G_1-\delta g^*H)+(g^*(mP+\delta H)-c_0 Z)
\]
ample for \(m\gg0\). Choose a diluted general very ample representative
\(J\), transverse to the resolution support. Then
\[
 \Theta=B+\mu_*(G_1+c_0 Z+J),\qquad K_X+\Theta\sim_{\mathbb Q}(m+1)L
\]
defines an lc pair with the single lc place \(S\) over \(F\), by the exact
pullback of the added divisor and the log smooth subboundary upstairs. In
fact
\(G_1+c_0 Z+J\sim_{\mathbb Q}\mu^*(A_0+mL)\), so pushing down
and pulling back returns the same divisor. Outside \(Z\) all
coefficients of the crepant subboundary are below one by the
small choice of \(G_1\) and dilution of \(J\). Along \(Z\)
this follows except at \(S\) by the choice of the minimum.
The fibre has codimension \(d\ge2\) by flatness, so \(S\)
is exceptional.

On \(X^\circ\), slightly decrease \(\Theta\) toward \(B\) to
obtain a klt pair for which \(S\) has log discrepancy at most
one. Extract \(S\) alone on a projective
\(\mathbb Q\)-factorial model \(X_1\to X^\circ\) and restore
\(\Theta\) crepantly, obtaining the plt pair with boundary
\(S+\Lambda\). Put \(L_1=L|_{X^\circ}\) pulled to \(X_1\),
so \(L_1=0\). Then the klt adjoint
\[
              D_1=K_{X_1}+\tfrac12 S+\Lambda
                   \sim_{\mathbb Q}(m+1)L_1-S/2
\]
has big boundary over \(Y^\circ\). Indeed the transform of
\(J\) lies in \(\Lambda\) and is big by birational pushforward.
The map from the resolution to \(X_1\) extracts no prime
since \(S\) is already present on the resolution.
To see the bigness directly, pull \(J\) to a common resolution
and subtract a small pullback of an ample class from \(X_1\)
before pushing an effective representative forward. The class
of \(D_1\) has an effective representative over \(Y^\circ\)
by adding a sufficiently large pullback of a hypersurface
through \(z\), of strictly positive order along \(S\).

Take a strict nef model \(X_2\) over \(Y^\circ\) by
Theorem~\ref{eff:theorem}. The difference of the two adjoints
on a common graph is half the pullback of \(S_2\) minus half
the pullback of \(S\) by the same principal relation.
It is effective, so \(S_2\) survives. Thus \(-S_2\) is nef
over \(Y^\circ\), and its support is the entire reduced fibre
over \(z\) by the same connectedness and curve argument used
in Proposition~\ref{bpf:restriction}. Here \(X_2\to Y^\circ\)
is a contraction by normality and preservation of the function
field. The map \(X_1\dashrightarrow X_2\) is small away from
\(z\), since the graph difference there is zero and contracted
primes have strict inequality.

\subsubsection{Polarization and recovery of the punctured open}

The class \(D_2\sim_{\mathbb Q}-S_2/2\) is semiample over
\(Y^\circ\). Its klt boundary \(B_2\) is big by birational
pushforward. Writing \(B_2\sim_{\mathbb Q,Y^\circ}A_*+E_*\)
with \(A_*\) ample and \(E_*\ge0\), the klt boundary
\((1-t)B_2+tE_*\) for small \(t>0\) gives ample difference
\(tA_*\) from \(D_2\). Apply Corollary~\ref{bpf:positive}.

Let \(X_2\to T\to Y^\circ\) be the resulting Stein contraction and write
\(S_2\) as the actual pullback of \(R\ge0\) on \(T\), using the canonical
section and the projection formula for a divisible multiple. Then \(-R\) is
ample over \(Y^\circ\). The map \(T\to Y^\circ\) is birational and an
isomorphism off \(z\), since \(S_2\) is vertical over that point and
\(X_2\to Y^\circ\) is a contraction. The support of \(R\) is its fibre over
\(z\).

Choose a general very ample divisor \(A\) on \(X\) missing
the generic point of the original centre. Write \(A_1\) for
its pullback to \(X_1\), \(A_2\) for the transform on \(X_2\).
The former is big over \(Y^\circ\), so the latter is also
big over \(Y^\circ\), hence over \(T\). For small rational
\(\eta>0\), \(D_2+\eta A_2\) is a klt adjoint, with big
boundary and big adjoint over \(T\), since \(D_2\) comes
from \(T\). Apply Theorem~\ref{eff:theorem} over \(T\),
then Corollary~\ref{bpf:positive} to the nef transform of that
adjoint, using the same ample difference perturbation as
above. As \(D_2\) is pulled back, this gives the ample model
\(X_3\to T\) of \(A_2\), with relatively ample descended
rational Cartier divisor \(A_3\). The map to the ample model
is birational by relative bigness and Stein factorization.

The marked model over \(Y^\circ-\{z\}\) is \(X^\circ-F\).
Indeed the first map was small there, so the relative section
ring of \(A_2\) is the ring of \(A\) on that open after
clearing denominators. The second strict model preserves
this ring since the graph difference for \(A_2\) is effective
and exceptional over the new model. Taking relative Proj
recovers the original ample polarization. Take \(A_3\) as
the actual pushforward of \(A_2\) using the principal
correction in its descent relation. It restricts to \(A\)
on the common open.

The adjoint \(D_2\) itself was pulled back from \(T\), so the last
operations are crepant for it. The corresponding boundary on \(X_3\) is
effective and klt, by pushing the principal relation forward and comparing
the identical pullbacks of \(D_2\). Write \(S_3\) for the pullback of
\(R\). Its support is the whole reduced fibre and \(-S_3\) is nef over
\(Y^\circ\). For all sufficiently large integers \(b\),
\[
                         A_3-bS_3
\]
is ample over \(Y^\circ\), since \(A_3\) is ample over \(T\) and \(-R\) is ample over \(Y^\circ\).

\subsection{Projectivity after replacing the fibre}

Glue \(X_3\) to \(X-F\) along \(X^\circ-F\), obtaining a
normal proper variety \(X'\). To verify properness, consider
a valuation with generic point in the overlap. A specialization
in \(X_3\) above \(z\) gives a specialization in \(X\) above
\(F\) by properness of \(X^\circ\to Y^\circ\). Conversely
a specialization in \(X\) above \(F\) gives one in \(X_3\)
above \(z\) by properness of \(X_3\to Y^\circ\). Thus the
valuative criterion follows from properness and separatedness
on the original models, using \(X\) when the valuation
specializes outside \(F\). If the generic point is in the
new fibre its properness and closedness give the same
assertion. If it is outside \(X^\circ\) in \(X-F\), its
specialization in \(X\) stays outside \(X^\circ\).

Write \(A'\) for the glued divisor from \(A_3,A\), \(S'\)
for \(S_3\) extended by zero and \(L'\) for \(L\) glued to
zero on \(X_3\). On a common graph of \(X,X'\) the pullbacks
of \(L,L'\) agree. Indeed this is clear on the overlap and
on the graph over \(Y^\circ\) they are both zero. More explicitly, the graph of the birational map over
\(Y^\circ\) is proper over both local models by their properness
over this base. It is therefore closed in the product with
either original global model over the corresponding open,
by separatedness. This accounts for all points over the two
special fibres. The graph elsewhere is unchanged. In particular \(L'\) is nef,
and the pullback formula with \(P\) holds on the normalized
graph of \(X'\dashrightarrow Y\). Pull both classes back to
the normalization of the closure of the common open in the
product of the two graphs. Descend their rational linear
equivalence by the projection formula for the proper
birational map to the normal graph. No projectivity assumption
on the glued variety is needed here.

We claim that for appropriately chosen positive integers
\(b,c\) and all sufficiently large \(k\), the divisor
\[
                       M'=A'+kL'-bS'
\]
is ample. First choose \(b\) so \(A_3-bS_3\) is ample over
\(Y^\circ\). On a fixed common graph over \(Y^\circ\) with
projections \(p_1,p_3\) to \(X_1,X_3\), also principalize
\(\mathcal I\), writing its pullback as \(\mathcal O(-F_*)\).
The difference \(p_1^*A_1-p_3^*A_3\) has support over \(z\).
Both \(p_3^*S_3\) and \(F_*\) have strictly positive coefficients
at every prime over that point. Increase \(b\) once, then
choose \(c\) large enough that
\[
 \begin{split}
                &p_1^*A_1-p_3^*A_3+b p_3^*S_3\ge0,\\
                &cF_*\ge p_1^*A_1-p_3^*A_3+(b+1)p_3^*S_3 .
 \end{split}
\]
For divisible \(l\), the first inequality sends any section
of \(lM'\) on \(X_3\) to a section of \(l(A+kL)\) on
\(X^\circ\) by the same rational function. The second sends
any section on \(X^\circ\) vanishing modulo \(\mathcal I^{cl}\)
to a section of \(lM'\) vanishing on the new fibre.

Take \(k\) large enough for \eqref{bpf:jetsX}, then take
\(l\) sufficiently divisible and large. Global sections on
\(X\) of \(l(A+kL)\) surject onto jets modulo \(\mathcal I^{cl}\).
Indeed \(q_*\mathcal O_{\widehat X}(-clE)=\mathcal I^{cl}\)
for large \(l\) by Proj comparison, its higher images vanish
by relative Serre, and \eqref{bpf:jetsX} gives the required
first cohomology vanishing on the blowup. The sections
vanishing modulo this ideal give the very ample system of
\(l(q^*(A+kL)-cE)\) there.

Since \(Y^\circ\) is affine, take sections of \(lM'\) on
\(X_3\) generating and separating points on the new fibre.
Apply the first inclusion, then lift these sections modulo
\(\mathcal I^{cl}\) to global sections on \(X\). Their
differences from the original local sections vanish on the
new fibre by the second inclusion. Thus the lifted rational
functions give global sections on \(X'\) generating and
separating points there. Sections vanishing to the designated
order separate points off the new fibre and have no base
points there by very ampleness on \(\widehat X\). They also
distinguish such points from the new fibre. This gives a
proper morphism with finite fibres to projective space,
hence finite onto the image. It proves ampleness and
projectivity of \(X'\).

\subsection{A multiplicity bound and the end of the proof}

The klt adjoints glue to
\[
            D'=K_{X'}+B'\sim_{\mathbb Q}(m+1)L'-S'/2 .
\]
Indeed the boundary from \(X_3\) agrees with \(\Theta\) on
the overlap, and the same rational principal correction is
used at every step. On an \(L'\)-trivial curve disjoint from
the new fibre the degree of \(D'\) is zero. If the curve
meets that fibre, take its strict transform on the graph
of \(X'\dashrightarrow Y\). Its image is either \(z\) or
a \(P\)-trivial curve through \(z\). The latter is excluded.
In the former case the curve lies in the new fibre by
properness over \(Y^\circ\), so use nefness of \(-S_3\)
over that open. Thus every \(D'\)-negative extremal ray
has positive \(L'\)-degree. With \(eL'\) Cartier on this
single projective model, the klt length theorem, valid also
without rational factoriality, gives
\[
                 2(m+1+2ne)L'-S'\quad\text{nef}.
\]

For divisible \(a\gg0\) we have
\(\mathcal O_{X_3}(-aS')\subseteq\mathfrak m_z\mathcal O_{X_3}\)
since the supports agree. Lift each integral curve \(C\subset Y\)
through \(z\) by a multisection of the graph of the quotient
on \(X'\) and normalize. All branches over \(z\) lie above
the new fibre by properness over \(Y^\circ\). Let \(r\) be
the generic degree and \(C'\) the cycle pushed to \(X'\).
The displayed nefness gives
\[
          r\,\operatorname{mult}_z C\le
             aS'\cdot C'\le 2ar(m+1+2ne)P\cdot C .
\]
Indeed on the normalization of \(C\) the sum of the orders
of the extended maximal ideal is \(\operatorname{mult}_z C\),
as seen by intersection with a general hyperplane through
\(z\). Pullback along the finite map of normal curves multiplies
the degree by \(r\), including inseparable degree. The
ideal inclusion bounds those orders from above.

Consequently \(\pi^*P-\epsilon E_z\) is nef on
\(\operatorname{Bl}_zY\) for
\(\epsilon=(2a(m+1+2ne))^{-1}>0\). Taking its \(d\)-th
power at the smooth point \(z\) gives \(P^d\ge\epsilon^d>0\).
The nef divisor \(P\) is big. Lemma~\ref{bpf:bigquotient}
now yields semiampleness of \(L\). The initial reductions
and the Stein factor argument after
Corollary~\ref{bpf:positive} give both assertions of
Theorem~\ref{bpf:main}.

\section{General flips and connectedness}\label{sec:connected}
\begin{proposition}\label{step:general}
Let \(f:X\to Z\) be a projective small birational contraction
of relative rank one with \(X\) rationally factorial and
\((X,B)\) klt. Suppose \(-(K_X+B)\) is ample over \(Z\).
Then the flip exists. This implication needs only
Theorem~\ref{eff:theorem} over the birational base.
\end{proposition}
\begin{proof}
Both \(B\) and \(K_X+B\) are big over \(Z\), because the
generic fibre is a point. Explicitly, for a Cartier divisor and
a fixed ample divisor their difference has pushforward of generic
rank one and hence has a section after a base twist. Apply this
to rational summands and add. The adjoint is therefore also
numerically equivalent over \(Z\) to an effective real divisor.
Let \(X\dashrightarrow Y\) be the strict log terminal model
of Theorem~\ref{eff:theorem}. Any prime on \(X\) dominates a
prime on \(Z\) and has a transform on \(Y\), by properness and
the DVR at the generic point of the prime on \(Z\). Every
prime on \(Y\) comes from \(X\) by absence of extraction.
Thus both the map and \(Y\to Z\) are small. Strict transform
identifies the numerical spaces by the argument of
\S\ref{dir:finite}, including for real divisors. The nef transform
of the adjoint is nonzero in this one-dimensional space, hence
ample over \(Z\). This gives the flip. In particular no
general flip was needed to prove the effective-model theorem.
\end{proof}

\subsection{Contraction and descent}\label{step:contraction}
Let \(R\) be a \((K_X+B)\)-negative extremal ray over \(U\)
for a klt pair, or for a dlt pair with \(X\) \(\Q\)-factorial.
Take the nef rational Cartier support \(L\) of the cone theorem
with \(L-(K_X+B)\) ample over \(U\). Put \(B'=B\) in the klt
case. In the dlt case lower the floor slightly to obtain a klt
boundary \(B'\) preserving the ample difference.
Theorem~\ref{bpf:main} makes \(L\) semiample. Its Stein
contraction \(f:X\to Z\) contracts precisely the curves on
\(R\), so \(\rho(X/Z)=1\). Since \(L\) descends to \(Z\),
\(-(K_X+B')\) is ample over \(Z\). For any rational Cartier
divisor \(P\) with \(P\cdot R=0\), apply Theorem~\ref{bpf:main}
over \(Z\) to \(P\equiv_Z0\). This gives
\(P\sim_{\Q}f^*M\) for a rational Cartier divisor \(M\) on \(Z\).
Descent extends by real linearity to real Cartier divisors
annihilating \(R\), since an integral curve spans \(R\).

For the birational steps assume \(X\) is \(\Q\)-factorial in
both the klt and dlt cases. If \(f\) is divisorial, some component
\(E\) of the effective relatively anti-ample divisor of
\S\ref{pre:signs} has negative degree on \(R\). It contains
every contracted curve, hence is the unique exceptional prime.
For any prime \(F\) on \(Z\), its strict transform \(F_X\)
and \(E\) are rational Cartier. Choose \(t\in\Q\) with
\((F_X+tE)\cdot R=0\). Descent and pushforward give
\(F\sim_{\Q}M\) for a rational Cartier \(M\), proving
\(\Q\)-factoriality of \(Z\).

If \(f\) is small, apply Proposition~\ref{step:general} to
\((X,B')\). The two adjoints are positive multiples of one
another modulo pullbacks by descent, so this flip also works
for \((X,B)\). The steps preserve the required singularities by
\S\ref{pre:signs}. On a \(\Q\)-factorial klt model a fibre
type contraction gives the Mori endpoint. The proof of base
point freeness uses the connectedness argument below only in
smaller dimensions.

\subsection{Connectedness for a negative adjoint}
\begin{lemma}\label{conn:ample}
Over the given algebraically closed field let \(v:X\to V\) be a projective contraction of normal
quasi-projective varieties, \(\dim X=n\). Suppose \((X,B)\) is
rational dlt, \(F=\lfloor B\rfloor\) is rational Cartier and
\(-(K_X+B)\) is ample over \(V\). The nonempty geometric fibres of
\(F\to V\) are connected.
\end{lemma}

\begin{proof}
Suppose one such fibre is disconnected. Take the Stein factorisation of \(F\to V\).
The points of a geometric fibre of its finite part correspond to
the connected components of the original geometric fibre. After
strict henselisation an idempotent separates two nonempty groups.
It descends to a connected affine \'etale neighbourhood, where
the floor is a disjoint union of two closed groups of primes whose
images meet. Both meet the fibre over some common closed point
\(v_0\), by properness. The total space after this base change is
normal and connected by \'etaleness and flat base change of the Stein
condition. All pair hypotheses persist.

We arrange rational factoriality \emph{after} this localisation.
Decrease \(F\) slightly to make the pair klt and take a small
projective \(\Q\)-factorialization by Lemma~\ref{step:exact}.
Restore \(B\) crepantly. This gives a dlt pair since the small
map is an isomorphism on the factorial open, in particular at
the generic points of the original lc centres. The floor is the
strict transform, also the pullback since \(F\) is rational Cartier.
The two groups are still disjoint and retain their images.

To recover relative anti-ampleness write \(P=-(K_X+B)\) on the
original space, \(b:X_1\to X\) for the small map and \(A\) for
a general very ample divisor on \(X_1\) missing all generic
lc centres. For sufficiently divisible large \(m\) there is
\(J\ge0\) with \(J\sim mP-b_*A\) avoiding all generic lc centres.
Indeed, twist the coherent divisorial sheaf
\(\mathcal O_X(-b_*A)\) by a high multiple of the ample divisor
on this affine-base problem. It is then generated and is
invertible at those generic points. Thus the transform \(J_1\)
satisfies \(J_1+A\sim mb^*P\). Adding \(tJ_1\), with \(0<t<1/m\)
sufficiently small and rational, preserves dlt and the floor by
a log resolution and gives ample negative adjoint
\((1-mt)b^*P+tA\) up to rational linear equivalence. Continue
with notation \(X,B,F\) for this pair.

Choose a relatively ample Cartier class for scaling.
Fix a numerical upper parameter large enough for nefness of
\(-\epsilon F\) plus that multiple of the class, choosing
\(\epsilon\) small as below. Use a sufficiently diluted
representative \(C\) avoiding
the generic points of all strata and sharing no prime with \(B\).
Choose small positive rational \(\epsilon,\beta\) numerically before dilution
so that
\(B+\beta C\) is dlt with the same floor and
\[
                -(K_X+B)-\epsilon F-\beta C
\]
is ample. There is an effective rational representative \(J'\) of
this class for which \(\Lambda=B+\beta C+J'\) is dlt with floor
\(F\). Use the semiample perturbation argument of
\S\ref{pre:dilution}. Compactify the graph of the map given by
a free multiple of the class and resolve with the support of
\(B+C\) and the exceptional primes. On the smooth projective model
apply Tanaka~\cite[Theorem~1]{TanP} to twice the pulled-back class and the reduced total
support. Restrict back and divide the added divisor by two.
It equals the pullback of its pushforward \(J'\) by the principal
relation. The reduced total support dominates the crepant
subboundary upstairs. Convexity therefore gives log canonicity,
and every lc place was one for the original pair. The added
divisor avoids the generic points of the lc centres since it
has zero order along their lc places. This gives dlt.

Run the \(K_X+\Lambda\) program over \(V\) with scaling of \(C\)
from the chosen rational upper parameter. For
the termination hypothesis one can choose \(J'\) after the
dilution so that even the upper boundary is dlt with the same
floor, applying \S\ref{pre:dilution} to the class for \(J'\)
with the upper multiple of \(C\) already added. At every step,
\[
 D_i=K_{X_i}+\Lambda_i\sim_{\Q,V}-\epsilon F_i,\qquad
 \beta C_i\le\Lambda_i-F_i .
\]
The positive threshold is attained by the cone length bound and
fixed Cartier denominators on each model, interpolating on the
\(D_i\)-nonnegative part. For any chosen ray lower the floor
slightly, preserving strict negativity and the ample difference
of a rational support. Use \S\ref{step:contraction} to
contract and, when needed, flip. Numerical descent makes the scaled
adjoint rationally linearly trivial over the step. Strict negativity
preserves the dlt condition for \((X_i,\Lambda_i)\) by discrepancy
comparison. Lowering coefficients to \(B_i\) preserves dlt and
the same floor \(F_i\). Divisorial steps drop the Picard number.
In a flip every flipped curve has negative degree against
\(F_{i+1}\), hence lies in its support. An infinite tail contradicts
directed special termination in Theorem~\ref{dir:main}, which makes both
changing loci disjoint from the floor. We reach a nef or Mori
endpoint.

The two groups of floor components remain disjoint and both continue
to meet the fibre over \(v_0\). An intersection on the new side would
have a generic lc centre there, which by strict discrepancy increase
lies in the isomorphism locus and already belonged to both groups.
Images of surviving primes are unchanged by properness. If a floor
prime is contracted, it has negative degree on the chosen ray but
the whole floor has positive degree. A surviving floor prime therefore
meets the contracting curves covering that prime and belongs to the
same group. Its image contains the lost image by properness.

At a nef endpoint \(-F_i\) is nef. An irreducible component of the
fibre over \(v_0\) meeting the floor properly contains a curve meeting
it properly, by ample cuts. Thus connectedness puts the entire fibre
in the floor, a contradiction. At a Mori endpoint \(r:X_i\to T\)
some floor prime is \(r\)-ample because the floor has positive degree
on the ray. A disjoint prime in the opposite group contains no
contracted curve, so is finite onto its image. Thus \(\dim T=n-1\)
and that prime dominates \(T\), as does the ample one. The normal
generic curve over \(k(T)\) has this field of constants. Its canonical
degree is at least \(-2\) by Riemann--Roch, and the two horizontal
floor primes contribute degree at least two. Localisation of the
dualising sheaf identifies the restricted canonical class up to
linear equivalence. This contradicts strict negativity on the
generic fibre.
\end{proof}

\begin{corollary}\label{conn:glue}
Let \((Y,\Gamma)\) be a rational \(\Q\)-factorial dlt \((n+1)\)-fold
projective over a quasi-projective base \(U\) over the same field.
If \(L\) is nef rational Cartier with \(L-(K_Y+\Gamma)\) ample
over \(U\), then \(L\) is semiample over \(U\) on every reduced union
of floor components.
\end{corollary}

\begin{proof}
Lower the omitted unit coefficients slightly. For a remaining prime
\(D\), let \(D^\nu\) be its normalization. By
the normalization and adjunction assertions of
Hacon--Witaszek~\cite[Lemmas~2.1--2.2]{HW4} this is a universal homeomorphism and the adjunction
pair \((D^\nu,B_D)\) is dlt. The other unit components restrict
to the reduced floor of \(B_D\), by simple normal crossings at the
generic strata and the support calculation of \S\ref{sec:basics}.
In particular that floor is rational Cartier. Lowering it slightly,
apply base point freeness in smaller dimension to the pullback of \(L\). This gives
semiampleness on \(D^\nu\) and then on \(D\) by Frobenius.

For gluing we can work locally over an affine base. Under the Stein
contraction on \(D^\nu\) the negative adjunction divisor is ample,
so Lemma~\ref{conn:ample} gives connected geometric fibres on the
reduced inverse image of the intersection with the remaining union.
On
that intersection a section from the remaining union, pulled to the
normalization of the component, descends after a Frobenius power to
the reduced image in the Stein base by connectedness and finite
Stein factorisation. After further powering it extends by Serre
vanishing there. The pulled-back section descends to the component
after a further common power by the universal homeomorphism.
Equality on the reduced intersection implies equality after another
power on the scheme-theoretic intersection. These sections cover the
remaining union and the fibres meeting it. Off its image take sections
vanishing on that image and glue to zero, using generation of a high
twist of the image ideal. Induction on the number of components
completes the proof.
\end{proof}

\subsection{Birational connectedness with a crepant subboundary}

\begin{lemma}\label{conn:bir}
Let \(X\) be a \(\Q\)-factorial klt \(n\)-fold over the given field. Let \(B\ge0\)
be a real divisor and let \(h:W\to X\) be a log resolution. Write
\[
       K_W+B_W=h^*(K_X+B),\qquad
       S=\bigcup_{\operatorname{coeff}_E B_W\ge1} E .
\]
The nonempty geometric fibres of \(S\to X\) are connected.
No upper bound on the coefficients of \(B\) or lower bound on
the exceptional coefficients of \(B_W\) is needed.
\end{lemma}

\begin{proof}
Work locally on the base. We may take the resolution projective.
Indeed a higher projective resolution has the same indicated union
as image, since the complement of \(S\) is sub-klt and all strict
transforms of its components persist. Use Chow's lemma followed by
resolution if needed. We can also assume the coefficients selecting
\(S\) are strictly greater than one and the data rational. Replace
\(B\) by \((1+\epsilon)B\) for small \(\epsilon>0\). At every
prime of coefficient one the order of \(h^*B\) is the positive
log discrepancy for \((X,0)\), so this makes the coefficient
strictly greater than one. There are only finitely many coefficients
to check on \(W\). Approximate on the original support by rational
coefficients, preserving these strict tests by \(\Q\)-factoriality.
Continue to use the letters \(B,B_W\).

Form a boundary \(\Lambda\) on \(W\) by giving every exceptional
prime coefficient one and truncating the strict transform of \(B\)
at one. Thus \(S\) is a union of some of the primes of its floor.
The positive and negative parts of \(\Lambda-B_W\) give
\[
                  K_W+\Lambda\sim_{\Q,X}P-N ,
\]
where \(P\) is effective exceptional, positive at every exceptional
prime outside \(S\), and \(N\) is effective with support exactly
\(S\). In particular \(P\) and \(N\) have no common component.
Choose an effective exceptional divisor \(G\) with \(-G\) relatively
ample. For instance subtract a general very ample divisor from
the pullback of its pushforward. Here the base is \(\Q\)-factorial.
Choose a sufficiently diluted effective ample rational representative
\(C\sim_{\Q,X}-G\) missing the generic points of all strata.
Add a small positive multiple of \(C\) to \(\Lambda\), preserving
dlt and its floor. Replacing \(P-N\) by \(P-N-\beta G\) for this
multiple \(\beta\), and taking positive and negative parts again,
preserves all the stated support properties. Retain the notation
\(\Lambda,P,N\) after this change.

Run the \(K_W+\Lambda\) program over \(X\) with scaling of \(C\).
Choose its dilution through a numerical upper parameter fixed
before choosing the representative, keeping the upper pair dlt.
The steps and termination use exactly the full exceptional floor
argument of \S\ref{pre:descent}. Indeed on every current model all
exceptional primes are in the floor. Every nonzero relative ray
is negative on one of them by the same ample divisor construction
as for \(-G\). The chosen ray therefore gives a birational floor
step. Positive thresholds are attained by the cone length bound
and fixed Cartier denominators on each model. Descent over the
step gives the scaling relation, and \(\beta C\) stays in the
fractional boundary. Any infinite flip tail contradicts
Theorem~\ref{dir:main}. The endpoint is nef since the base is birational.

On each model mark by \(S_i\) precisely the surviving primes of
\(S\), taken with their reduced structure. Their union is the
support of \(N_i\). At the nef end the divisor \(P_i-N_i\) has
nonpositive pushforward to \(X\), so negativity gives
\(P_i-N_i\le0\), hence \(P_i=0\). Thus \(-N_i\) is nef over \(X\).
A positive-dimensional component of a geometric fibre meeting
\(S_i\) properly would contain a curve meeting it properly, by
hyperplane sections. The full geometric fibres are connected by
normality of the birational base and Stein factorisation. Hence
every fibre meeting \(S_i\) is contained in \(S_i\), proving
connectedness there.

We descend this assertion backwards through a step over \(Z_i\).
The two marked unions have the same image in \(Z_i\). This follows
for surviving primes by properness and their common generic point.
If a marked prime is contracted divisorially, a contracted curve
through its general point has nonnegative \(P_i\)-degree and
positive \(N_i\)-degree by adjoint negativity. The contracted
prime itself has negative degree, so another marked prime meets
the curve. Properness shows that the image of a surviving marked
prime contains the lost image. For the map of the old model to
\(Z_i\), lower the coefficients of the unmarked floor components
slightly. This retains relative anti-ampleness of the adjoint
and gives a dlt pair with floor exactly \(S_i\).
Lemma~\ref{conn:ample} gives connected geometric fibres of this
old marked union over its image. On each geometric fibre over
\(X\) the image is connected by the assertion on the new side.
The old side is therefore connected as well, by properness.
Induction proves the claim on \(W\).
\end{proof}

\section{Nonvanishing for a big klt boundary}\label{nv:main}
We pass from adjoints numerically equivalent to an effective
real divisor to arbitrary pseudo-effective adjoints. The former
condition means membership in the effective cone itself. Its
closure is the pseudo-effective cone. Nefness is a separate
condition.

\begin{theorem}\label{nv:theorem}
Fix the total dimension \(n\). Work over an algebraically closed
field of positive characteristic. Assume the following inputs
in the dimension under consideration, also over algebraically
closed extensions.
\begin{enumerate}
\item Projective log resolution and principalization through
dimension \(n\), small factorializations of klt varieties,
and extraction of a specified klt place of log discrepancy at
most one on a rationally factorial klt pair.
\item The relative cone and length theorem for klt pairs on
rationally factorial models, with length bound \(2n\).
\item For a rationally factorial klt pair with big effective
real boundary whose adjoint is numerically equivalent over the
base to an effective real divisor, a strict good model exists.
This applies over any quasi-projective base, including a
shrunk base.
\item For a rationally factorial klt variety \(X'\), an effective
real divisor \(\Psi'\) on it and a projective log resolution
\(h:R\to X'\), write \(K_R+\Psi_R=h^*(K_{X'}+\Psi')\).
The union of primes in \(\Psi_R\) of coefficient at least one
has connected nonempty geometric fibres over its image.
\end{enumerate}
Let \((X,B)\) be a rationally factorial klt pair of dimension
\(n\), projective over a quasi-projective variety \(U\), with
\(B\ge0\) real and big over \(U\). If \(D=K_X+B\) is
pseudo-effective over \(U\), then
\[
                       D\sim_{{\mathbb R},U}D^+\quad\text{for some }D^+\ge0 .
\]
In particular \((X,B)\) admits a strict good model over \(U\).
\end{theorem}

A strict good model is a birational contraction to a rationally
factorial klt model with semiample transformed adjoint, with
effective old minus new pullback on the graph and strict positivity
of that difference along every prime of the source contracted
by the map. A contraction is a projective surjection onto a
normal variety with direct image of the structure sheaf equal to
the structure sheaf. A real semiample divisor is a positive real
combination of semiample rational divisors up to relative real
linear equivalence. Its map is their joint Stein contraction.
It pulls back an ample real class there, since positive combinations
of the hyperplane classes on the product are ample and the Stein
base is finite over the image.

We recall two conventions. Work over the image in \(U\). Relative
bigness for a dominant projective map may be tested on the generic
fibre. For the direction used here, subtract a small relatively
ample class and spread an effective representative from the generic
fibre. This works also for real classes, by decomposing a big
class into a positive combination of big rational classes on a
fixed finite list of divisors. Finitely many negative vertical
coefficients are covered by pullbacks of hypersurfaces on the
quasi-projective base. The same argument with no ample subtraction
extends linear effectivity. If the image is proper in the original
base, use restrictions of hypersurfaces on that base, chosen to
contain the indicated proper closed subsets and to avoid the
generic image. We can take an affine open of the image throughout
the proof of effectivity.

A big effective boundary can be replaced in its relative real
linear class to reserve a small prescribed effective divisor
and a small ample summand while preserving klt. Indeed write
one Kodaira decomposition after subtracting the prescribed
small classes, and take the convex combination of the old
boundary with this decomposition with sufficiently small
positive coefficient. Check the fixed effective terms on a
log resolution. A birational contraction preserves bigness
of the transformed boundary, since a big rational representative
has its sections on the new model by testing at surviving
primes, and one can argue by positive combinations.

\subsection{Moving positive parts}\label{nv:move}
For now the ground field is uncountable. Models and choices
indexed by a sequence can be defined over one countable
algebraically closed subfield. A point generic over that
subfield will be called very general. Enlarge the subfield
by countably many coefficients whenever further fixed choices
are needed, before choosing the relevant points. The passage
from the original ground field is justified in the proof of
Theorem~\ref{nv:theorem}.
Let \(f:X\to Z\) be a projective contraction over \(U\), with \(Z\)
projective over \(U\) and \(X\) rationally factorial of dimension \(n\). Suppose
\((X,B)\) is klt with big real boundary and
\[
D=K_X+B\sim_{{\mathbb R},U} f^*M,\quad
  M\text{ real Cartier, pseudo-effective on }Z_{k(U)}.
\]
Choose a general very ample divisor \(A\) on \(Z\) and write \(H=f^*A\).
Using a small proportion of a Kodaira decomposition, we may and do
take \(B\ge 3\eta H\) for some \(\eta>0\), keeping bigness after
this term is removed. We use \(D\) also for the representative
\(f^*M\), making the same principal and base corrections to its
transforms in all comparisons. Take a decreasing sequence of small
positive rational \(t\) tending to zero, small enough that
\((X,B+tH)\) remains klt. Take strict good models
\[
 X\dashrightarrow X_t\xrightarrow{f_t}Z_t,\qquad
P_t=D_t+tH_t\sim_{{\mathbb R},U} f_t^*L_t
\]
for \(D+tH\). Here \(D_t,H_t\) are transforms, \(L_t\) is ample over
\(U\), and we choose compatible representatives, up to real principal
divisors and divisors from \(U\). Work over the image in \(U\) and take very general points on the
flat loci for all these morphisms to the image.
The effective case of Theorem~\ref{nv:theorem}, item 3, applies
since \(M+tA\) is big over the generic point. Write \(B_t\) for
the transform of \(B\).

On a common resolution use the same letters for pullbacks. Then
\[
 \begin{gathered}
 f^*(M+tA)=P_t+E_t,\quad E_t\ge0,\quad E_t\text{ exceptional over }X_t,\\
 H_s\ge H_t\ge H,\qquad
 P_s+(t-s)H_t\le P_t\le P_s+(t-s)H_s,\qquad
 D_t\ge D_s \quad(0<s<t).
 \tag{NV.1}\label{nv:eq:move}
 \end{gathered}
\]
Indeed if a nef divisor on a graph is bounded above by the old
pullback of \(D+tH\), its difference from \(P_t\) is nef over
\(X_t\) with nonpositive pushforward. Negativity gives the same
upper bound with \(P_t\) in place of the old pullback. Apply
this to \(P_s+(t-s)H\) to obtain \(E_s\ge E_t\).
By strictness, every prime contracted at \(t\) is contracted at \(s\).
The map \(X_t\dashrightarrow X_s\) is a birational contraction.
The difference \(P_t-P_s-(t-s)H_t\) pushes to an effective
divisor on \(X_t\) and is anti-nef over \(X_t\).
The reverse comparison uses \(X_s\), on which the pushforward
of \(E_t\) is zero. These two inequalities imply \(H_s\ge H_t\)
and \(D_t\ge D_s\). Also \(H_t\ge H\) by negativity over
\(X_t\), since \(H\) is nef. In particular
\(D-D_t=E_t+t(H_t-H)\ge E_t\) on graphs.

The correspondences \(Z\dashrightarrow Z_t\) are birational.
To check this, work on a common graph of the total spaces.
An ample part of a Kodaira decomposition of \(M+tA\) pulls back
to a nef divisor dominated by \(P_t\), taking a common principal
correction if needed. On the generic \(P_t\)-fibre the effective
difference and the nef pullback both have zero degree against
an ample power, so the morphism to \(Z\) is constant up to a
finite field extension there. Conversely the equality with \(E_t\)
gives the same assertion for the map to \(Z_t\) on the generic
\(f\)-fibre. Both maps of the common normal graph are Stein, so
both fields are relatively algebraically closed in \(k(X)\).
The two inclusions of fields therefore hold even for inseparable
maps.
One may use pullback representatives in the first equality of
\eqref{nv:eq:move}. Indeed over the generic point of the common base the
total adjoint is zero with these representatives, as the
effective error and the semiample part restrict to numerically
zero classes and the effective error is vertical. A real
principal correction restricting to zero as a divisor decomposes
into rational relations on this fibre. The corresponding
functions are constant there and descend by the Stein condition.
More precisely on a common resolution of the bases, with maps
\(a:V\to Z,\ b:V\to Z_t\), one has
\[
                a^*(M+tA)=b^*L_t+F_t,\quad F_t\ge0.
 \tag{NV.2}\label{nv:eq:basetrace}
\]
This follows by pullback to a dominating resolution of the total
spaces, where the difference is \(E_t\). The difference vanishes
over the common isomorphism open after shrinking. Hence over a
very general point we can compare all base classes on a single
germ. In particular every curve through such a point admits a strict
transform at every stage. Denote its degree against \(L_t\) by
\(h_t(C)\), for \(C\) vertical over \(U\).

\begin{lemma}[A covering family]\label{nv:lem:moving}
If \(M\) is not big over \(U\), there is an algebraic family of
vertical integral curves covering \(Z\) such that on a very general
member \(C\) one has \(h_t(C)\to0\).
\end{lemma}

\begin{proof}
Assume otherwise. Through a very general closed \(z\in Z\) all
vertical curves have positive limiting degree. Indeed use the
countably many relative Hilbert families and stratify for the degree
on each of the countably many graphs. A failure at a very general
point is witnessed on a family dominating \(Z\), by taking the
locus of the parameter over a countable field of definition. In
particular we can use points generic over such a field throughout.
Write \(z_t\) for the corresponding smooth point on \(Z_t\).

\paragraph{An estimate with a small error.}
We claim that
\[
              \inf_{C\ni z}\frac{h_t(C)}{t\,\mathrm{mult}_z C}
                         \longrightarrow +\infty .
 \tag{NV.3}\label{nv:eq:grow}
\]
The ratios \(h_t(C)/t\) increase weakly as \(t\) decreases.
In fact choose a very general \(x\in X\) over \(z\) avoiding
the supports of countably many effective approximants to all the
pseudo-effective \(D_s\), and on the common isomorphism loci.
For each fixed \(s\) these approximants are obtained by pushing
forward effective representatives of \(D+\delta H\) for
\(\delta\downarrow0\), since \(M+\delta A\) is big over \(U\).
For each \(C\ni z\), flatness near \(z\) gives a component of its
inverse image through \(x\) dominating \(C\). Take a multisection
through \(x\) by ample cuts. On this curve the degree of every
\(D_s\) is nonnegative, and \eqref{nv:eq:move} gives the assertion by
\(P_t\le P_s+(t-s)H_s\). Here and below inequalities of pullbacks
on a graph are tested on curves meeting the common open away
from their effective differences.

For any integral vertical \(V\ni z\) of dimension \(d>0\), on a
common graph use \(P_t\ge P_s+(t-s)H\) on the bases by \eqref{nv:eq:basetrace}, now denoting the
base pullbacks by the same letters. Comparing nef intersections
one factor at a time on the strict transform gives
\[
             L_t^d\cdot V_t\ \ge\
             (t-s)^{d-1}P_s\cdot A^{d-1}\cdot V .
\]
The last mixed degree is bounded below by a positive constant.
Indeed take a general complete intersection curve in \(V\) through
\(z\), retaining a component through \(z\). On the graph any
residual components arising in the pullback of these cuts contribute
nonnegatively. For clarity one can take the cuts very ample through
\(z\) simultaneously proper off \(z\) on the countable list of
graphs. They have no base locus there, and the graphs are unchanged
at \(z\). The asserted bound now follows from the positive limit
on the chosen curve. Taking \(s<t/2\) shows that
\((L_t/t)^d\cdot V_t\to\infty\). For any prescribed \(b>0\)
choose such a \(t\) with volume greater than
\(b^d\mathrm{mult}_z V\). Approximate \(L_t/t\) from below by
an ample rational divisor on \(V_t\), preserving this strict
volume inequality. Counting jets at the point gives, for every
sufficiently divisible \(l\), a nonzero section of the \(l\)-th
multiple of that rational divisor with order greater than
\(lb\) at \(z\). Indeed the leading coefficient of the dimension
of sections is the ample top intersection divided by \(d!\),
whereas the number of conditions has leading coefficient
\(b^d\mathrm{mult}_z V/d!\) by Hilbert--Samuel. A curve through
\(z\) whose transform is not in this zero set has ratio at
least \(b\) by counting vanishing orders on its branches.
The same bound persists at later indices by monotonicity.
Transport the zero set through the common germ at \(z\) and
repeat on the closures of its components through \(z\). Starting
with the components of the reduced fibre over the image of \(z\)
gives a finite recursion, by dimension and finite branching.
This proves \eqref{nv:eq:grow}.

\paragraph{A single valuation.}
Choose \(t\) once and for all with the infimum in \eqref{nv:eq:grow} greater than
\(6n/\eta\). On \(X_t\) take the klt boundary \(B_t-\eta H_t\),
which contains \(2\eta H_t\) with big remainder. The divisor
\(H_t\) misses the chosen fibre. Indeed its components are
strict transforms of old vertical primes and their images
avoid the very general point on the common base. Write
\(B_t-\eta H_t\sim_{{\mathbb R},U}\Delta+A_0\) with
\(\Delta\ge2\eta H_t\) klt and \(A_0\) ample, by taking a
small part of the big remainder. Take a projective log resolution
\(q:W\to X_t\) principalizing the ideal of the fibre, with
\(\mathfrak m_{z_t}\mathcal O_W=\mathcal O_W(-F)\), and include
the valuation obtained by blowing up a smooth closed point of
\(X_t\) on the fibre. Such a point exists by genericity and
dominance of the regular open. For a curve use the point itself.
Put \(K_W+\Delta_W=q^*(K_{X_t}+\Delta)\).
We can choose an arbitrarily small effective correction \(C\)
on the exceptional and fibre primes with
\(q^*A_0-C\) ample and \(\Delta_W+C\) sub-klt. Indeed the
negative of an effective exceptional divisor can be taken
relatively ample by subtracting a general very ample divisor
from the pullback of its pushforward, using rational factoriality
of \(X_t\). After a small multiple of this correction, ampleness
is open under further sufficiently small independent positive
changes of the coefficients of the fibre primes. Choose them to
make the minimum
\[
 c=\min_{F_i\subset\operatorname{Supp} F}
       \frac{1-\operatorname{coeff}_{F_i}(\Delta_W+C)}
            {\operatorname{coeff}_{F_i}F}
\]
unique, attained at a prime \(S\). Then \(0<c\le n\) by the
chosen point valuation, whose log discrepancy for \((X_t,0)\)
is \(n\). By \eqref{nv:eq:grow} the class
\[
                     (\eta/t)q^*P_t-cF
\]
is nef over \(U\). Indeed \(W\) maps to the blowup of \(z_t\)
and \(F\) is the pullback of its exceptional divisor. Curves
in this divisor have nonnegative degree for its negative and
other curves give the multiplicity test by taking strict
transforms. Add this nef class to \(q^*A_0-C\) and represent
the ample sum by a positive real combination of diluted general
very ample divisors on the smooth resolution, transverse to the
fixed support. Add this representative to
\(\Delta_W+C+cF\). Pushing the resulting subboundary down gives
a boundary \(\Theta_t\ge2\eta H_t\) with big remainder, exactly
one lc place \(S\), and
\[
                 K_{X_t}+\Theta_t\sim_{{\mathbb R},U}mD_t,\qquad m=1+\eta/t .
\]
Indeed the additional class was \((\eta/t)P_t\). The term
\(-\eta H_t\) cancels its \(H_t\) part. On \(W\) the resulting
adjoint is the actual pullback of its pushforward, since it
differs from a pullback by real principal and base divisors.
The crepant subboundary upstairs is log smooth with only the
stated unit coefficient. Its positive part pushes to a big
boundary even after removing \(2\eta H_t\), by the ample
representative and effectivity of the other nonexceptional terms.

For \(s<t\) transform this boundary to \(X_s\). This is a
birational contraction by \eqref{nv:eq:move}. The discrepancy comparison is
\(m(D_t-D_s)\ge0\). It is zero over the common base germ, by
\eqref{nv:eq:basetrace} and the absence of \(H_t,H_s\) there. Thus the same place
is uniquely lc. Extract it alone on \(Y_s\to X_s\), or take
the identity for a prime already present. For an exceptional
place decrease the boundary slightly first. Its discrepancy
becomes positive and at most one, because \(X_s\) is klt and
its old discrepancy is zero. One may then approximate rationally
if required. Restore the full boundary crepantly, writing \(S\)
for the prime on \(Y_s\). The pair is plt. Subtract
\(\eta H_s+S/2\) from the crepant boundary, using pullback for
\(H_s\), which misses the centre of \(S\). The resulting
effective pair is klt. Its boundary is big over \(Z_s\).
In fact the big remainder persists by pushforward to \(X_s\).
For the extraction itself, write this remainder as an effective
divisor \(R\) on \(X_s\). Then a small positive multiple of
the big pullback of \(R\) is dominated by its strict transform
plus \(S/2\). The adjoint of the resulting pair is
\[
               mP_s-(\eta+ms)H_s-S/2.
 \tag{NV.4}\label{nv:eq:tilt}
\]
It has an effective representative over \(Z_s\). Indeed \(H_s\)
is vertical over \(Z_s\) by \eqref{nv:eq:basetrace} and the common open, and a pullback
of a sufficiently large hypersurface on \(Z_s\) containing the
images dominates both negative terms.

Take the strict good model of \eqref{nv:eq:tilt} over \(Z_s\), denoted
\(g_s:Y'_s\to Z_s\). Keep \(H'_s,S'_s\) for transforms and
\(P_s=g_s^*L_s\). Near \(z_s\) the graph comparison says that
the new pullback of \(S'_s\) dominates the old pullback of \(S\).
In particular \(S'_s\) survives and \(-S'_s\) is semiample there.
Indeed the real semiample expression for the adjoint gives one
for \(-S'_s\) over the local base. The equations expressing this
rational divisor in the finitely many free, principal and base
divisors are rational. A rational solution retaining the strict
positive weights gives a generated Cartier multiple. The reduced
fibre equals \(S'_s\) by connectedness. Indeed
any further component meeting it properly would contain a curve
meeting it properly. No \(H'_s\) meets this fibre.

\paragraph{A uniform order along the fibre.}
There is a single positive integer \(e\) such that for every
curve \(C'\) meeting the fibre and mapping onto \(C\subset Z_s\)
with degree \(l\),
\[
               l\,\mathrm{mult}_{z_s}C\ \le\ e S'_s\cdot C'.
 \tag{NV.5}\label{nv:eq:order}
\]
To see the uniformity, work over the common local base ring at
\(z\). The semiample contraction of \(-S'_s\) there is the Proj
of the algebra of valuation ideals
\(\{a\in\mathcal O_{Z,z}:\operatorname{ord}_S(a)\ge j\}\),
\(j\ge0\), up to Veronese. This follows from the Stein condition
and normality on \(Y'_s\). The ideals use the single restriction
of \(S\) to \(k(Z)\). Thus all contractions have the same target
and the same descended rational divisor \(T\) pulling back to
\(S'_s\), by the graded tautological bundle with its rational
trivialisation. Explicitly a sufficiently divisible positive degree
gives the invertible ideal of that valuation degree on the Proj.
Its pullback is the corresponding negative multiple of \(S'_s\).
Checking on common multiples identifies the descended divisors.
The support of \(T\) is the reduced special fibre on this one
target by surjectivity. Hence for fixed divisible \(e\) sufficiently
large, \(\mathcal O(-eT)\) is contained in the extended maximal
ideal. Pull back and count orders on the normalized branches to
obtain \eqref{nv:eq:order}.

\paragraph{Uniform positivity.}
Let \(J_s\) be the transformed adjoint \eqref{nv:eq:tilt}. For a curve lifting to a common graph and meeting that
fibre, one has
\[
                      P_t\cdot C'\le (P_s+(t-s)H'_s)\cdot C'.
 \tag{NV.6}\label{nv:eq:compare}
\]
On the left take the degree on a lift divided by its generic
degree. The difference is effective by negativity over \(Y'_s\).
It pushes to an effective divisor there by \eqref{nv:eq:move} on primes surviving
from \(X_s\), and equality holds at \(S'_s\) by the common germ.
It vanishes over the germ, so the lift is not contained in it.

We use the cone theorem with a slightly different adjoint to avoid
any control of rays away from the fibre. The effective divisor
\(H'_s\) can be added back with coefficient \(\eta+ms\) for small
\(s\) if the resulting pair is klt. To verify this, observe that
on the graph over \(Z_s\) the pullback of
\((\eta+ms)H'_s+S'_s/2\) dominates that of
\((\eta+ms)H_s+S/2\), by the comparison for \eqref{nv:eq:tilt}.

On \(X_t\), \(\Theta_t+msH_t\) still has only \(S\) as lc
place for all sufficiently small \(s\), since the addition misses
the fibre. The comparison to \(X_s\) is effective by
\(D_t+sH_t\ge P_s\) in \eqref{nv:eq:move}. After crepant extraction and transfer
to \(Y'_s\), the full adjoint \(mP_s\) is still crepant, since it
is pulled back from \(Z_s\). Thus subtracting \(S'_s/2\) leaves
a klt pair with adjoint \(J_s^0=mP_s-S'_s/2\). Here the equality
of graph pullbacks of the full adjoint uses the same principal
correction on both models.

Suppose \(J_s^0+kP_s\) is not nef for \(k>0\). A negative extremal
ray for it exists by the cone theorem for \(J_s^0\). Its curves
meet \(S'_s\) properly by relative nefness. Hence this ray is also

negative for \(J_s\). Choose a generating curve \(C'\) of length
at most \(2n\) for the latter pair. Write \(p'=P_s\cdot C'\),
\(a=H'_s\cdot C'\), \(b=S'_s\cdot C'\). Then
\[
     (m+k)p'<b/2,\qquad b/2+(\eta+ms)a-mp'\le 2n .
\]
We have \(a\ge0\) since \(H'_s\) misses the fibre. Hence
\(kp'<2n\) and \(a\le2n/\eta\). The image curve through
\(z_s\) corresponds to one through \(z_t\), with the same
multiplicity. Its lift has degree at least one over that
curve. By \eqref{nv:eq:grow} and \eqref{nv:eq:compare},
\[
                 6nt/\eta < P_t\cdot C'
                    \le 2n/k+2nt/\eta .
\]
This fails for fixed \(k>\eta/t\). Consequently
\(2(m+k)P_s-S'_s\) is nef for all sufficiently small \(s\).
Inequality \eqref{nv:eq:order} now gives a uniform positive lower bound
\(1/(2e(m+k))\) on the Seshadri constants of \(L_s\) at \(z_s\)
on the fibres over \(U\). Indeed lift each curve through
\(z_s\) by a multisection of its inverse image and divide
by the generic degree in \eqref{nv:eq:order}.

Take the top power of the corresponding nef difference on the
blowup of a reduced fibre component through \(z_s\) over \(U\).
If \(d=\dim Z-\dim U>0\), its \(L_s\)-degree in dimension
\(d\) is at least \((2e(m+k))^{-d}\) times its multiplicity
at \(z_s\), by the exceptional intersection formula for
the blowup of a point. The very general point lies on the
flat locus with pure fibre dimension \(d\) for all \(s\).
Nilpotent generic multiplicities and other components only
increase the total degree, which equals the degree on the
generic fibre by flatness. Thus the ample volumes on the
generic fibres have a uniform positive lower bound. The
zero-dimensional case was already big. By \eqref{nv:eq:basetrace} and birational
invariance these volumes are bounded above by those of
\(M+sA\) on the original generic fibre. For real coefficients
this comparison follows by continuity from the rational
one, approximating both the ample divisor and the effective
difference on a common regular model. We use Cutkosky~\cite[Theorem~2.4]{Cut} for volume
continuity over arbitrary fields. Positive volume forces
bigness here. Indeed, for small rational \(\delta>0\),
\(M-\delta A\) still has positive volume. Approximate
it from above by a rational class with positive volume so
close that the difference from \(M\) is ample. A positive
volume rational class has an effective multiple. We obtain
bigness of \(M\), a contradiction.
\end{proof}

\subsection{A quotient for curves of vanishing degree}\label{nv:sec:null}
For the complex case compare Lehmann's construction of the
pseudo-effective reduction map~\cite[\S\S3--4]{LehR}. We construct
a quotient simultaneously for a sequence of polarizations on
different models. In this subsection take the
reduced structure on geometric generic fibres. Work in an
algebraically closed universal domain over a countable
algebraically closed field of definition \(k\). When a fixed
tuple is called generic this means generic over the indicated
field of definition. The auxiliary incidence varieties in the
proof may exceed the dimension \(n\). They need only
flattening, normalization and resolution of surfaces.

\begin{proposition}\label{nv:prop:null}
Let \(Z\to U\) be a projective map of varieties, and let
\(\phi_i:Z\dashrightarrow Z_i\) be a sequence of rational maps
over \(U\) to projective \(U\)-schemes with relatively ample
real Cartier divisors \(P_i\). Suppose there is a covering family
of integral vertical curves \(C\) on \(Z\) such that on the geometric
generic member
\[
                    \deg_C \phi_i^*P_i\longrightarrow 0 .
\]
Here the degree is taken on the normalization using the extended
map. Then there is a dominant rational map \(Z\dashrightarrow V\)
over \(U\), with \(V\) normal projective over \(U\) and
\(\dim V<\dim Z\), with the following property. On any projective
birational model \(Z'\to Z\) mapping to \(V\), let \(F\) be its
geometric generic fibre over \(V\). On the normalization of \(F\),
the pushforwards of the pullbacks of \(P_i\) from the graphs of
the induced maps have degree tending to zero against the
\((\dim F-1)\)-st power of any fixed ample divisor. The
field \(k(V)\) may be taken relatively algebraically closed
in \(k(Z)\), so \(F\) is irreducible. The quotient contracts
the geometric generic members of every such family defined
over \(k\). With this choice a vertical integral curve through
a point generic on \(Z\) over \(k\), with degrees tending to
zero, is contracted wherever the quotient is defined.
\end{proposition}

\begin{proof}
Replace \(U\) by the image of \(Z\). Use all integral parameter
spaces \(B\) in the relative Hilbert scheme, closed up over \(U\),
with geometrically integral general curve \(C_b\), dominant
evaluation and degrees tending to zero on the geometric generic
curve. This includes the locus over \(k\) of the Hilbert point
of any curve in the last assertion. Indeed that curve is a
base extension of the geometric generic member of its locus
and the evaluation dominates \(Z\) because the curve contains
a generic point of \(Z\). All members used to define chains
will have parameter generic over \(k\) in their own family.

\smallskip\noindent
\emph{Measuring the degree.}
For an integral projective variety \(T\) over an algebraically closed
extension with a rational map to a fibre of \(Z/U\) meeting the
domains of all \(\phi_i\) generically, call \(T\) null if the
degrees in the conclusion tend to zero, using the induced maps
on its normalization. Points are null. Equivalently one can test
on a general complete intersection curve on the normalization in a
fixed very ample embedding, since the indeterminacies have codimension
at least two. General choices for countably many maps can always
be made over a further extension.

If \(T\) is null, the degree tends to zero on every fixed projective
curve mapping into its normalization whose generic point is in the
domains of the induced maps. Indeed decompose each \(P_i\) on the
target fibre into a positive real combination of very ample divisors.
For one such summand write the rational map in homogeneous
coordinates and choose a general first coordinate. Its zero divisor
on the normalization, closed up from the domain of definition, has
degree \(d\) equal to the corresponding graph degree. There is a
hypersurface of degree at most \(d\) containing this divisor with its
multiplicities and missing the generic point of the test curve.
For each prime use a general linear projection to projective space
of dimension \(\dim T\), pull back the equation of its image and
take the product with multiplicities. Multiplying the coordinate
ratios by this equation clears their poles by normality. Thus the
degree on the test curve is at most \(d\) times its fixed embedding
degree, also when the restricted system has base points. Summing
proves the assertion. In particular nullity ascends and descends
under dominant rational maps with compatible induced maps. For
ascent use a general curve upstairs, and for descent lift a general
curve downstairs by a multisection of the graph meeting the common
open. This also shows independence of the embedding and birational
model. The test is unchanged by algebraically closed field extension.

\smallskip\noindent
\emph{The quotient.}
Let \(L\subset k(Z)\) consist of functions constant on the geometric
generic member of each such family, so \(k(U)\subset L\). This field is
relatively algebraically closed in \(k(Z)\), by geometric integrality
of each member at the generic point. Take a normal projective
model \(V/U\) of \(L\).
Join two generic points of \(Z\) over \(k\) when together with a
parameter \(b\) from any one of the families they form a generic triple
\((y,y',b)\), with \(y,y'\in C_b\). Say two points are connected
if joined by a finite chain of these edges. All functions in \(L\)
have the same values at connected points.

Fix a generic \(x\), put \(K=\overline{k(x)}\), and choose a
connected endpoint \(y\) maximizing \(d=\operatorname{trdeg}_K K(y)\).
This maximum is at least one. Write \(W\) for the locus of \(y\)
over \(K\), that is, the irreducible closed subvariety with generic
point \(y\) over \(K\). We claim that \(W\) is the geometric generic
fibre of the quotient, closed up in \(Z_{u(x)}\) after extension
to \(K\).

Indeed every automorphism of the universal domain over \(k(y)\)
fixes \(W\) setwise. Write \(x'\) for the image of \(x\) and take
\(w\) generic on \(W\) over \(\overline{k(x,x')}\). It is connected
to \(x\) by conjugacy and hence to \(x'\). Its locus over
\(\overline{k(x')}\) contains \(W\) and has dimension at most
\(d\), so is \(W\). Since \(y\in W\) also has transcendence
degree \(d\) over \(k(x')\), this gives the assertion.
Consequently the coordinates of the Hilbert point of \(W\), in
an affine chart over the base, belong to the purely inseparable
closure of \(k(y)\).

For any one of the families and a generic incidence \((y,b)\)
take \(w\) generic on \(C_b\)
over \(\overline{K(y,b)}\). The locus of \(w\) over \(K\) contains
\(C_b\), hence contains \(y\), and has dimension at most \(d\).
Thus this locus is again \(W\). An automorphism over \(K\) taking
\(y\) to \(w\) fixes \(W\). After taking suitable characteristic
powers, the Hilbert coordinates are therefore rational functions
with the same values at the generic pair \((y,w)\) of the curve.
They belong to \(L\) evaluated at \(y\). Thus \(W\) is defined
over the algebraic closure of this copy of \(L\) and contains its
generic point on \(Z\). As \(L\) is relatively algebraically closed,
the geometric generic fibre is irreducible. The claim follows,
since \(W\) lies in that fibre on the domain of the quotient.

\smallskip\noindent
\emph{Propagation along an edge.}
It remains to prove that the locus over \(K\) of each endpoint in
a chain from \(x\) is null. Start with the point \(x\). For an edge
\((y,y',b)\) suppose the locus of \(y\) is null. Let \(B_0\) be
the locus of \(b\) over \(K\), \(Y\to B_0\) the incidence family,
and \(Q\subset Y\) the locus of \((y,b)\). The incidence family
is flat with geometrically integral generic fibre. The variety
\(Q\) is null by dominance over the locus of \(y\). If \(Q=Y\)
or \(\dim B_0=0\), we already have nullity of \(Y\), in the second
case by the hypothesis on the curve. Otherwise \(Q\to B_0\)
is generically finite.

We arrange that indeterminacies on a surface cut out below miss
the multisection. Before passing to \(K\), take the loci over \(k\)
of \((x,b)\) and \((x,y,b)\) and the corresponding total incidence
family. The second locus maps dominantly to \(Z\) by evaluation
at \(y\). Apply Raynaud--Gruson~\cite[I, Theorem~5.2.2]{RG}, also
\cite[\href{https://stacks.math.columbia.edu/tag/0815}{Tag 0815}]{Stacks}.
Here the morphism is projective of finite presentation
over the noetherian \(Z\), flat on a dense open by generic
flatness. Blowing up the base makes the strict transform flat.
After normalizing the modified base, the base change is still
flat and is the strict transform, since its generic fibre
is integral and flatness gives schematic density above the
dense open. Write \(\widetilde Z\to Z\) for this projective
normal modification. Take the strict transform of the total incidence
family as well, using evaluation. The rational maps
\(\widetilde Z\dashrightarrow Z_i\) are defined outside sets of
codimension at least two, by properness over \(U\). Their inverse
images of the indeterminacy sets on the flat family have
codimension at least two. This persists on each component after
taking the geometric generic fibre in the \(x\)-coordinate, by
the dimension formula. In particular on the resulting strict
transforms \(Q'\subset Y'\) of \(Q\subset Y\) the bad sets on
\(Q'\) have codimension at least two. These are indeed the strict
transforms on the chosen components since their generic evaluation
points are generic over \(k\) on \(Z\).

Take a general complete intersection curve \(J\) on the normalization
of the \emph{original} \(Y\), and write \(I\) for its image in
\(B_0\). The curve \(I\) misses the images of all the bad sets
on \(Q'\). These images have codimension at least two in \(B_0\)
and the original incidence map is flat of relative dimension one.
The generic point of \(I\) is general over the fields of definition
of the data. Resolve the unique component of \(Y'\times_{B_0} I\)
dominating \(I\) to a smooth projective surface \(R\) over the
normalization of \(I\). It contains the strict transform of \(J\)
and a multisection \(N\) from \(Q'\) (take a lift if necessary).
The general fibre is birational to the corresponding member of
the original family. The induced maps to \(Z_i\) are regular
along \(N\), since they factor there through \(\widetilde Z\).

On \(R\), push forward from the graphs the nef pullbacks of
\(P_i\), obtaining nef classes \(L_i\). This uses that pullbacks
of effective curves on a smooth surface are effective. For a
general fibre \(G\) we have \(L_i\cdot G\to0\) by hypothesis.
Also \(L_i\cdot N\to0\) by nullity of \(Q'\) and regularity
along \(N\). The generic point of the multisection lies in the
open where it lifts to the normalization of \(Q'\).
The Hodge index theorem now gives \(L_i\to0\). Indeed a nonzero
nef limit after normalization by an ample degree would be
orthogonal to \(G\), hence proportional to \(G\), and also
orthogonal to \(N\), which meets \(G\) positively. By the curve
test on \(R\) the degrees on the transform of \(J\) tend to
zero. This proves nullity of \(Y\).

Finally lift the locus of \((y',b)\) in \(Y\) by a finite cover to
the normalization of \(Y\). The maps obtained by
evaluation are defined generically there, since \(y'\) is generic
on \(Z\) over \(k\). The curve test and descent give nullity
of the locus of \(y'\). This completes the induction. Applying
birational invariance to \(W\) proves the assertion for \(F\).
\end{proof}

\subsection{Descent of the moving class}
\label{nv:sec:descent}

For numerical pullback over the complex numbers compare
\cite[Theorem~5.3]{LehN}. The possibility of a horizontal fixed
part is illustrated by \cite[Example~5.10]{LehR}. We prove the
descent required here with its exceptional correction.

We work on the generic fibre over \(U\), with field \(K=k(U)\).
Replace \(U\) by the image when necessary. All models and maps may
be spread over a dense open of \(U\), and we use projective regular
models obtained by restricting smooth models over the original
perfect field. In particular no smoothness of the generic fibres
over \(K\) is required.
We keep the exceptional correction explicit.

\begin{lemma}\label{nv:lem:descent}
Let \(W_0\to V_0\) be a projective contraction of regular projective
models over \(K\), with positive relative dimension \(r\).
There is a diagram
\[
\begin{array}{ccc}
 W&\xrightarrow{\pi}&W_0\\
 {\scriptstyle f}\downarrow&&\downarrow\\
 V&\longrightarrow&V_0
\end{array}
\]
with regular projective models, horizontal maps birational and
\(f\) a contraction, with the following property.
Suppose \(P\) on \(W\) is in the closed movable cone and numerically
trivial on the generic fibre of \(f\). Fix a very ample divisor \(H\)
on \(W\), write \(F\) for that generic fibre, and put
\[
              d=H^r\cdot F,\qquad B=d^{-1}f_*(P\cdot H^r).
\]
Here the pushforward defines a real divisor class on the regular
base. Then \(B\) is in the closed movable cone and
\begin{equation}\label{nv:eq:descent}
        P\equiv f^*B-E,\qquad E\ge0,
        \qquad \operatorname{codim}_V f(\operatorname{Supp}E)\ge2.
\end{equation}
Every component of \(E\) is \(\pi\)-exceptional.
In particular for \(D_W=P+N\) with \(N\ge0\), we have
\(D_W\equiv f^*B+N-E\) with nonnegative correction at every
prime visible on \(W_0\). The same holds at all primes of a normal
model dominated by \(W_0\).
\end{lemma}

\begin{proof}
Apply Raynaud--Gruson as above to the projective morphism
\(W_0\to V_0\), flat over a dense open, then resolve the base
to get \(V\). The main transform is flat over
\(V\), as flatness survives further base change and the generic
fibre is integral. Normalize it to obtain an equidimensional normal
model \(T\to V\). Resolve \(T\) by \(b:W\to T\), isomorphically
over the open where the base modification is an isomorphism.
Take an effective divisor \(G\), positive on all
\(b\)-exceptional primes, with \(-G\) ample over \(T\).
Indeed take a general very ample divisor \(J\) on \(W\) and a
Cartier hypersurface \(I\) of high degree on \(T\) containing
\(b_*J\) and the images of all exceptional primes. Then
\(G=b^*I-J\) works, and we allow its nonexceptional components. The map \(f\) is a contraction by the
generic field of constants and normality of \(V\).
Each \(\pi\)-exceptional prime is vertical over \(V\).
Each prime mapping into codimension at least two in \(V\) is
\(b\)-exceptional by equidimensionality, and hence
\(\pi\)-exceptional. In particular every vertical prime visible
on \(W_0\) maps onto a divisor on the new base. If \(V\) is a
point the result holds with \(B=E=0\), so assume \(\dim V>0\).

\paragraph{Testing on curves.}
We recall the numerical Hodge index test used here. For a
projective integral variety of dimension \(n\ge2\) and a very
ample class \(A\), the form \((D_1,D_2)\mapsto D_1D_2A^{n-2}\)
on real numerical Cartier classes has signature \((1,\rho-1)\).
Indeed the surface inequality follows by resolution and the surface
Hodge index theorem. Cut down to a surface for the higher dimensional
inequality. To check definiteness on the perpendicular of \(A\),
if equality holds, cut to an integral surface through any prescribed
integral curve by sufficiently high multiples of \(A\) containing
that curve. Off the curve these systems give immersions for
high multiples, by generation of a twist of its ideal and
multiplication by very ample sections. Apply Bertini
irreducibility there, in the form of \cite[\href{https://stacks.math.columbia.edu/tag/0G4F}{Tag 0G4F}]{Stacks}. The image has dimension at least two, the system
has no base points on the indicated open, and two general
members meet properly there. No component of a successive cut
can be supported on the curve, since it has codimension at
least two at each step. The equality case on a resolution
of the resulting surface gives degree zero on a lift of the
curve, since the pullback of \(A\) has positive square.
Over a field which is not algebraically closed one performs
the test after extending to an algebraic closure and taking a
reduced component. All geometric components are conjugate, with
equal generic multiplicities, so both vanishing intersections
persist on each component and the degree test descends.

Take the cycle of a general complete intersection of very ample
divisors on \(W_0\). Use \(C_0\) for an integral curve component
of its support, and \(C\) for its transform. Apply the argument
to every component and sum with the cycle multiplicities. One
may take the cuts geometrically on a reduced component after
base change to verify proper intersection and nonconstancy
of the map to the base, since for general cuts the curve
sections there are irreducible.
We can arrange that \(C_0\) misses the images of the exceptional
locus and that \(R=f(C)\) is a curve. For the latter assertion,
the moving pullback of a general very ample divisor on \(V\)
has a nonzero effective trace on \(W_0\) and meets \(C_0\)
positively. We can also arrange that \(R\) misses any prescribed
countable union of closed subsets of codimension at least two in
\(V\). Indeed their inverse images on \(T\) have codimension at
least two by equidimensionality, and the images on \(W_0\) still
have codimension at least two. These choices are possible over
the uncountable field \(K\), or after passing to independent
generic parameters. We can require in addition that the generic
point of \(R\) avoids countably many fixed proper closed sets.

In this way \(f\) is flat over a neighbourhood of \(R\), since it
is flat over the codimension-one points of the regular \(V\)
by torsion freeness over a discrete valuation ring, and the
nonflat locus has closed image. The generic fibre over \(R\)
is geometrically irreducible, allowing nilpotents, by the Stein
condition, relative algebraic closure of \(K(V)\) in \(K(W)\)
and spreading geometric irreducibility for morphisms of finite
presentation~\cite[\href{https://stacks.math.columbia.edu/tag/0559}{Tag 0559}]{Stacks}.
Thus the inverse image of \(R\)
has a unique reduced component \(Q\), of dimension \(r+1\),
and its flat pullback cycle is \(l[Q]\) for some \(l>0\).
The restriction of \(P\) to \(Q\) is in the closed movable cone.
To see this choose countably many movable rational classes
approaching \(P\), and systems in their multiples with base
sets of codimension at least two. For each such set the locus
where its fibre has dimension at least \(r\) has codimension
at least two in \(V\), and its generic fibre has dimension at
most \(r-2\). Avoid the former loci on \(R\) and take the generic
point of \(R\) in the latter open sets. Thus each base set has
dimension at most \(r-1\) on \(Q\), as required.

Let \(J\) be the pullback to \(Q\) of a positive degree Cartier
divisor on \(R\). We have
\[
 J^2 H^{r-1}=0,\qquad P J H^{r-1}=0,\qquad
                       P^2 H^{r-1}\ge0
                      \quad\text{on }Q.
\]
The middle equality follows by constancy of the fibre intersection
on the flat locus. The inequality follows by intersecting two
general elements of each moving system. Since \(J\) is nonzero
numerically, the Hodge index test shows that \(P|_Q\) is numerically
proportional to \(J\). To identify the proportion, projection
gives
\[
        d B\cdot R=l P H^r\cdot Q,\qquad
        l (f|_Q)_*(H^r\cdot Q)=d[R].
\]
In the first identity it suffices to work on the open where
\(f\) is flat around \(R\) and use the flat pullback of \([R]\).
For possibly imperfect \(K\), these projection formulas also follow
by spreading the cycles over an open of \(U\), using the smooth
total spaces over \(k\) and restricting the intersection identities
back to the generic fibre. Consequently
\(P|_Q\equiv (f^*B)|_Q\), giving equality on \(C\).

The same pushforward formula defines a continuous map on numerical
classes. Indeed test the output on general complete intersection
curves on \(V\) by flat pullback, as above. Such tests determine
the numerical class by Hodge index and varying one very ample
factor, or by degree on a curve. It sends moving classes to
classes in the closed movable cone. For a moving integral system
intersect a member with \(r\) general members of \(|H|\) and
push to \(V\). These are linearly equivalent effective divisors.
For any specified prime on \(V\) choose the member not containing
any component above its generic point and the cuts missing the
remaining intersection over that point. Thus no prime is fixed.
Approximation proves the assertion about \(B\).

\paragraph{Exceptional terms.}
Testing on the curves \(C_0\) with varying very ample factors now
gives \(\pi_*(P-f^*B)\equiv0\) on \(W_0\), by the same Hodge
index test. Subtract the pullback of this numerically trivial
divisor. This gives
\[
              P\equiv f^*B+R_0
\]
where \(R_0\) is a real combination of \(\pi\)-exceptional
primes, all vertical. We remove first the terms mapping onto
prime divisors of \(V\).

At the generic point of such a divisor \(D\subset V\), write
\(f^*D=\sum n_i T_i\) for all the components there. Use the
intersection matrix \(M_{ij}\) obtained by taking the degree of
\(T_j|_{T_i}\) against \(H^{r-1}\) on the generic fibre of
\(T_i\to D\). It is symmetric by intersection on the regular
total space, has nonnegative off-diagonal entries, and annihilates
\((n_i)\). Its graph is connected by connectedness of the fibre,
since any two meeting components intersect in pure codimension
two on the total space. Thus its kernel is the line spanned by
\((n_i)\), as follows by taking a maximum of the ratios to
\(n_i\). Write \(r_i\) for the coefficients of \(R_0\) there.
Each entry of \(M(r_i)\) is nonnegative. Indeed the pullback
from \(V\) contributes zero and a moving divisor restricts
effectively to each \(T_i\) after choosing a member avoiding it.
These degree tests on the generic fibre over \(D\) depend only
on numerical classes on \(W\), by further intersecting with
pullbacks of \(\dim D\) very ample divisors on \(V\).
Pairing with the positive vector \((n_i)\) shows that all entries
are zero. Hence \(r_i=\lambda_D n_i\) for a real number
\(\lambda_D\).

Put \(D_0=\sum\lambda_D D\) over the finitely many images.
Then \(R_1=R_0-f^*D_0\) is supported over codimension at least two
in \(V\). Pushing \(P\equiv f^*(B+D_0)+R_1\) intersected with
\(H^r\) down to \(V\) shows \(D_0\equiv0\), by the very
definition of \(B\). We are left with \(P\equiv f^*B+R_1\).

Finally \(R_1\) is \(b\)-exceptional. If any coefficient is
positive, let \(a>0\) be the largest ratio of its coefficients
to those of \(G\), and take a component realizing the maximum.
On a general curve in this component contracted by \(b\), the
divisor \(aG\) has negative degree and \(aG-R_1\) has nonnegative
degree, since it is effective and omits the component. Such curves
cover the component and are obtained by cutting its general fibres.
This contradicts nonnegative degree of the movable class \(P\)
on these curves, as \(f\) factors through \(b\). One may take
the curves avoiding containment in the countably many base sets
of the approximants. Thus \(E=-R_1\ge0\), proving
\eqref{nv:eq:descent}.
\end{proof}

\subsection{Comparing moving systems on the quotient}\label{nv:sec:grob}

All varieties in this subsection are projective over an affine base \(U\).
This includes the case of a projective variety over a function field,
with \(U\) replaced by its generic point.
Write \(\mathfrak b(L)\) for the base ideal of the complete system
of a Cartier divisor \(L\). The following estimate is uniform over
all divisorial valuations. It uses neither a separable multisection
nor a trace splitting.

\begin{lemma}\label{nv:lem:grob}
Let \(f:W\to V\) be a surjection of normal varieties. Fix very
ample Cartier divisors \(A_W,A_V\) on the two spaces. There exist
an effective Cartier divisor \(G\in|cA_V|\), for some integer \(c>0\),
and an integer \(d_0\) such that for every Cartier divisor \(L\) on
\(V\) and every \(d\ge d_0\),
\[
  \mathcal O_W(-df^*G)\,\mathfrak b(f^*L+dA_W)
       \ \subseteq\  \mathfrak b(L+dG)\mathcal O_W .
\]
\end{lemma}

\begin{proof}
Use sections of \(A_W\) giving a closed immersion
\(W\hookrightarrow\mathbb P^n_V\). For \(d\ge d_0\) the
degree-\(d\) monomials generate \(f_*\mathcal O_W(dA_W)\) as a
sheaf by relative Serre vanishing applied to the ideal of this
immersion. Over \(k(V)\) take a finite monic homogeneous
Gr\"obner basis of the homogeneous ideal of the generic fibre, for
lexicographic order. Choose positive integral weights on the
variables making the leading monomial of each basis polynomial
strictly heavier than every other monomial of that polynomial.
For example use descending powers of an integer larger than every
degree in this finite list. If the list is empty take all weights
one. Write \(a\) for the largest weight.

Reduce a degree-\(d\) monomial to standard monomials by repeatedly
substituting for a divisible leading monomial. At each substitution
the weight decreases along every resulting branch. Each coefficient
in the expansion is therefore a sum of products of at most \(ad\)
coefficients from this fixed basis. Choose \(G\) as above to dominate
\(a\) times the polar divisor of every coefficient. Thus the poles
in all expansions are bounded by \(dG\), independently of the number
of monomials.

Let \(\sigma\) be a section of \(f^*L+dA_W\). Over the generic
point write \(\sigma=\sum_j f^*b_j\,u_j\) in the standard monomials
\(u_j\) of degree \(d\). At every height-one point of \(V\), after
trivializing \(L\), the section has an expansion in all monomials
with regular coefficients by the sheaf surjection. Uniqueness of
the standard expansion gives the preceding pole bound for \(b_j\).
By normality each \(b_j\) is a section of \(L+dG\). Thus multiplying
\(\sigma\) by the canonical section of \(df^*G\) gives a sum of
the pullbacks of these sections times the \(u_j\). This is the
claimed ideal inclusion.
\end{proof}

\begin{proposition}\label{nv:prop:grob}
In the lemma suppose \(W\) is regular. Let \(P_s\) be semiample
real divisors on birational models of \(W\), indexed by a sequence
\(s\downarrow0\), and write \(T_s\) for their traces on \(W\),
obtained by pushing forward from common graphs. Suppose that
\[
 T_s\equiv_U f^*B-E+J_s,\qquad
 E\ge0,\qquad [J_s]\longrightarrow0\quad\text{in }N^1(W/U),
\]
where \(B\) is real Cartier on \(V\).
For every small rational \(t>0\) take a rational Cartier
approximation \(B_t\) to \(B\) with error \(o(t)\) in a fixed
finite-dimensional space of divisors, and choose \(s=s(t)\)
sufficiently small. On a normalized blowup of a base ideal on
\(V\), write
\[
            B_t+tG=Q_t+F_t
\]
for the free and fixed parts of a sufficiently divisible complete
multiple, divided by that multiple. Here and below we suppress
pullbacks. One can choose the multiple so that on every common
higher model
\begin{align}
 f^*F_t &\le E+(T_s-P_s)+t f^*G ,\label{nv:eq:grobfix}\\
 f^*Q_t+tA_W &\ \ge P_s+R_{s,t},\qquad
 R_{s,t}=f^*B_t+tA_W-T_s-E .\label{nv:eq:grobmove}
\end{align}
The real divisor \(R_{s,t}\) on \(W\) is ample over \(U\).
\end{proposition}

\begin{proof}
Choose \(s\) so small that \(R_{s,t}\) is ample, by openness and
the two error bounds. On a projective normal graph
\(\rho:W_s\to W\) carrying \(P_s\), the difference
\(\rho^*T_s-P_s\) is effective by negativity, since it is
exceptional and anti-nef over \(W\). Write
\[
  \rho^*(f^*B_t+tA_W)
     = P_s+\rho^*R_{s,t}
       +\big(\rho^*E+\rho^*T_s-P_s\big).
\]
The first two terms together are semiample and the parenthesis is
effective. Thus for a sufficiently divisible \(l\), on every
higher model the order of the base ideal of
\(l(f^*B_t+tA_W)\) is bounded by \(l\) times the parenthesis.
For precision, express the semiample sum up to real linear
equivalence as a positive combination of free Cartier divisors.
Include the finitely many principal divisors in this expression.
The displayed equality with the rational left side and the
nonnegativity conditions on the free coefficients and the
effective remainder form a rational linear system. If the graph
is not factorial, vary the remainder in the real span of finitely
many Cartier divisors expressing it, imposing nonnegativity on
their finite union of supports. Write the given solution as a
convex combination of finitely many rational solutions. Take a
common multiple making the corresponding free sums free and
the remainders integral Cartier. The base ideal order is bounded
by each remainder after multiplication, hence by their convex
combination. Sections on the graph descend by normality of \(W\).

Apply Lemma~\ref{nv:lem:grob} with \(L=lB_t\) and \(d=lt\),
increasing the multiple if necessary. On a graph principalizing
the base ideal of \(l(B_t+tG)\), its order divided by \(l\) is
exactly \(F_t\). The ideal inclusion gives
\eqref{nv:eq:grobfix} simultaneously on all higher models. Subtracting
it from \(f^*(B_t+tG)\) gives \eqref{nv:eq:grobmove}.
\end{proof}

\paragraph{Use with the limiting fixed part.}
If \(T_s=D_W+sH_W-N_s\) on \(W\), with \(N_s\) increasing to
\(N_\infty\) on a fixed finite support and
\(D_W-N_\infty\equiv_U f^*B-E\), take
\(J_s=sH_W+N_\infty-N_s\). On the graph the full error
\(\mathcal E_s=D_W+sH_W-P_s\) satisfies
\(T_s-P_s=\mathcal E_s-N_s\). In particular
\[
       f^*F_t+N_\infty
       \le E+\mathcal E_s+(N_\infty-N_s)+t f^*G .
\]
In particular for any effective \(J_t\sim_{{\mathbb Q}}Q_t\) on the
base-ideal model, including a diluted general member, put
\[
       \mathcal L_t=f^*(J_t+F_t)+N_\infty-E .
\]
Here \(J_t+F_t\) is the pullback of a representative of
\(B_t+tG\) on \(V\), since principal divisors descend. Thus on
\(W\) and then on every higher model one has
\begin{align*}
 \mathcal L_t &\equiv_U D_W+f^*(B_t-B+tG),\\
 \mathcal L_t &\le f^*J_t+\mathcal E_s+(N_\infty-N_s)+t f^*G .
\end{align*}
If \(0\le N_s\uparrow N_\infty\), for prescribed \(m=m(t)>0\) we may
choose \(s\) still smaller before constructing the systems so that
\(m(N_\infty-N_s)\le N_s\). As \(\mathcal E_s\ge N_s\) on
every graph, this gives
\[
       m\mathcal L_t\le m f^*J_t+(m+1)\mathcal E_s +mt f^*G .
\]
The same bound holds with any larger full error in place of
\(\mathcal E_s\), keeping \(J_t\) fixed.
All terms involving fixed divisors of \(W\) in this comparison
are their actual pullbacks, including at valuations exceptional
over \(W\).

For a vertical curve \(C\) through a very general point of \(V\),
choose a curve \(C'\) on \(W\) over \(C\) through a very general
point above it, of degree \(r\) over \(C\). A multisection through
the given point on a component dominating \(C\) suffices, over
the flat locus and then by closure. For countably many choices
of \(t\) and \(s(t)\) the general points can be chosen in the
isomorphism opens and off the supports of all differences in
\eqref{nv:eq:grobmove}. On strict transforms we obtain
\[
            r\,Q_t\cdot C + t A_W\cdot C'
                   \ \ge\ P_{s(t)}\cdot C' .
\]
Consequently a positive lower limit on the right gives a positive
lower limit for the moving degrees on the base.

\subsection{Separating fibres and dropping the base dimension}\label{nv:sec:nonvan}
\begin{proof}[Proof of Theorem~\ref{nv:theorem}]
It suffices by item 3 and the initial observation on spreading
to obtain real linear effectivity on the generic fibre over
\(U\). We can extend the ground field to an uncountable
algebraically closed field and take a small factorialization
there. Klt is preserved by extension of this perfect field,
as is seen on a log resolution, and the small pullback is
crepant. Numerical equivalence is preserved by base extension
by spreading curves and specializing in flat families, hence
so is pseudo-effectivity. Restriction of relative numerical
classes to the generic fibre is also well-defined by spreading
curves and constancy of degrees, and sends effective classes
to effective classes. Bigness persists by a Kodaira decomposition.
Effectivity on the generic fibre after extension descends.
First push down along the small map. The extended generic
fibre is obtained from the original generic fibre by a field
extension. A real linear equivalence to an effective divisor
involves only finitely many primes and principal divisors.
Express this solution of the linear equations with nonnegative
coefficients on the effective part as a convex combination
of rational solutions, varying the coefficients of the original
Cartier divisors too. For each such solution, a multiple of
the corresponding original rational Cartier divisor has a
nonzero section by flat base change for a field extension and
faithful flatness. Combining these representatives proves
descent.

We prove effectivity by induction on the dimension of the base
\(Z\) in the setting of \S\ref{nv:move}, starting with \(Z=X\).
Use \(D=K_X+B\sim_{{\mathbb R},U} f^*M\) with \(M\) pseudo-effective
on the generic fibre over \(U\). The case \(M\) big is
immediate, including relative dimension zero. Reserve in \(B\),
in addition to
the multiple of \(H=f^*A\), a positive coefficient of a very ample
prime \(I\) on \(X\) by the same Kodaira perturbation. Take the
models \(X_s\) of \eqref{nv:eq:move}. The divisors \(P_s\) will be used on the
total spaces as well as via their ample bases.

\paragraph{Choice of quotient.}
Call a covering family of integral curves over \(U\) on \(X\)
null if the degrees of \(P_s\) on its geometric generic member
tend to zero. These degrees have a limit by \eqref{nv:eq:move}.
They are nonnegative and weakly decreasing as \(s\) decreases,
since a general curve is not contained in any of the supports of
the effective differences or the pullback of \(H\).
Fix a countable algebraically closed field of definition of
the data and the countably many systems, and apply
Proposition~\ref{nv:prop:null} to the maps \(X\dashrightarrow Z_s\)
with polarizations \(L_s\), taking all null families defined
over this field. The empty list gives the identity quotient.
By the Hilbert point argument every curve through a point
generic over this field with limit zero is contracted.

Write \(X\dashrightarrow V\) for this quotient. Its dimension is
strictly less than \(\dim Z\) when \(M\) is not big. To see this
take an \(x\) generic over the chosen countable field with image
\(z\in Z\). Any curve through \(x\) in its \(f\)-fibre has all
degrees zero, since the maps to \(Z_s\) factor rationally
through \(Z\) and are defined on the common base germ. If the
image of the reduced geometric generic \(f\)-fibre in \(V\)
had positive dimension, very ample cuts on that fibre through a
generic point would supply a curve through \(x\) with nonconstant
image, a contradiction. Thus the quotient factors rationally
through \(Z\), by relative algebraic closure of \(k(Z)\) in
\(k(X)\). By Lemma~\ref{nv:lem:moving}, a geometric generic
member \(C\) of a null family on \(Z\) passes through a
point \(z\) as above. We can take this family defined over
the countable field, by the Hilbert locus argument, and take
\(x\) generic above \(z\). Lift \(C\) by a multisection through
\(x\) using flatness there. Its degrees are the base degrees
multiplied by its fixed degree over \(C\), so it is contracted.
If the dimensions were equal then \(k(V)=k(Z)\), by relative
algebraic closure of \(k(V)\) in \(k(X)\). Such a multisection
through the generic open could not be contracted. The Stein
condition for a resolved quotient persists after extension of
the field of definition by flat base change.

\paragraph{Limiting traces.}
On a smooth projective birational model \(\pi:W\to X\) resolving
the quotient write \(g:W\to V\) and
\[
 T_s=\operatorname{tr}_W P_s
      =\pi^*(D+sH)-N_s,\qquad
 0\le N_s\uparrow N,\qquad P=\pi^*D-N .
\]
The notation for pullbacks uses the choice of representatives
in \eqref{nv:eq:move}. Here \(N_s\) is the trace of \(E_s\) in \eqref{nv:eq:move}. The supports
are in a fixed finite list. In addition to the exceptional primes
of \(W\to X\), only the primes contracted on \(X_s\) can occur.
Those lists are nested by \eqref{nv:eq:move} and bounded by the relative Picard
number of \(X\). Indeed on a common resolution the exceptional
primes of either birational morphism are independent modulo
pullbacks by negativity. Along with those pullbacks they span
the numerical divisor space by rational factoriality. Since
no source divisor is extracted, the number lost is the drop of
the relative Picard number. For the following calculations over
the generic point of \(U\) discard vertical components. The
remaining coefficients are bounded by intersection with a
fixed ample power since \(T_s\) is movable. Here and below a
trace belongs to the closed movable cone because the pushdown
of a free system to a regular model has no fixed prime.
All comparisons below may
accordingly be made after shrinking \(U\), omitting the images of
the finite list of vertical primes. On each higher smooth model
the same statements hold over the generic point. These limiting
movable classes push forward compatibly. Their restrictions to the
general fibre over \(V\) are numerically trivial. Indeed the
complete intersection degrees tend to zero by
Proposition~\ref{nv:prop:null}. The indeterminacy sets have
codimension at least two on the generic fibre as well,
since any component dominating the base retains its codimension
there. On passing to the geometric generic fibre and its
normalization, the same codimension bound follows by the
dimension formula and finiteness of normalization. Thus the
trace degrees can be computed on the common regular open by
general complete intersection curves, with the geometric
generic multiplicity included in the original intersection.
A pseudo-effective class of zero ample degree is numerically
trivial. Indeed all the intersections against positive mixed
ample products are nonnegative. Vary one factor of the ample
power in both directions to see that the class is orthogonal
to every class for the Hodge form of \S\ref{nv:sec:descent}.
For fibre dimension one use the degree itself.

Apply the numerical descent argument of \S\ref{nv:sec:descent},
replacing \(W,V\) as there. We obtain, on the new \(W\),
\[
                P\equiv_U g^*T-E,\qquad E\ge0
 \tag{NV.7}\label{nv:eq:desc}
\]
with \(E\) exceptional over \(X\), and \(T\) a real Cartier
divisor on the smooth base \(V\). We take a regular modification
of the quotient first and use the Stein property after resolving
the rational map there. The numerical assertion on the generic
fibre over \(U\) spreads after shrinking \(U\), as explained
at the end of this section. Take the trace anew on the model
provided by Lemma~\ref{nv:lem:descent}. The divisor \(N\)
can have horizontal components over \(V\), so it will remain
in the comparison of fixed parts.

\paragraph{Free systems separating points on \(V\).}
If \(V\) is generically finite over \(U\), then \(P\equiv-E\)
on the generic fibre of \(W\to U\). Movability forces \(E=0\)
there. Thus \(\pi^*D\equiv N\) on that fibre. Push down this
numerical equivalence using rational factoriality and negativity.
By numerical spreading at the end of this section, item 3 of
Theorem~\ref{nv:theorem} applies after shrinking \(U\).
Semiampleness gives real linear effectivity over an affine
base and the reduction at the start finishes this case.
Otherwise apply
Proposition~\ref{nv:prop:grob} with \(g\) in place of \(f\)
and \(T\) in place of the base divisor denoted there by \(B\).
Increase \(G\) by a very ample divisor \(A_V\), and add
\(tA_V\) to the free part, keeping the old fixed part. Denote
the resulting parts by \(Q_t,F_t\), with \(G\) now including
this increase. The bounds of that proposition still hold.
We may take \(A_V\) very ample and effective. Then \(Q_t\)
dominates \(tA_V\) in the nef order, and its contraction
is a birational morphism to a model mapping to \(V\).
The maps are isomorphisms at the very general points under
consideration.

For every vertical curve \(C\) through a very general \(v\in V\)
the \(Q_t\)-degrees have positive lower limit. Indeed lift it to a
curve through a very general point on \(W\) using the flat locus.
The corresponding curve on \(X\) is not contracted by the quotient.
Its limiting degree is positive by the choice of quotient.
Now use \eqref{nv:eq:grobmove}. For every integral vertical
\(R\ni v\) of dimension \(d>0\) we have
\[
              t^{-d}Q_t^d\cdot R_t\ \longrightarrow\ \infty ,
\]
where \(R_t\) is the strict transform on the free model.
This follows by bounding the product below by
\(t^{d-1}Q_t\cdot A_V^{d-1}\cdot R_t\) before division,
and taking general cuts through \(v\) as in \eqref{nv:eq:grow}.

For any prescribed small \(\epsilon>0\) we can therefore choose
finitely many positive rational \(m_j,t_j\), with
\(\sum m_jt_j<\epsilon\), so the semiample divisor
\[
                         Q=\sum_j m_jQ_{t_j}
\]
has Seshadri constant greater than \(8n\) at \(v\) over \(U\).
For each successive irreducible subvariety in the jet induction
of \eqref{nv:eq:grow} allocate a positive rational cost \(c_j\) with
\(\sum_{j\ge1}c_j<\epsilon\), and put \(m_j=c_j/t_j\).
Choose \(t_j\) small enough for the volume inequality on that
subvariety. The resulting bound holds off a proper closed subset
through the point. The other summands are nef on a common model,
so all earlier lower bounds persist. The recursion is finite
by dimension and finite branching. This argument needs no
monotonicity of \(Q_t/t\). Take the joint Stein model of the free
parts, with ample descended \(Q\). The same choices work at
every point very general over the countable field of the original
data and systems. Indeed these choices come from countable lists,
and the degree bound on the selected model holds at conjugate
generic points. They need not be independent of one another.

\paragraph{Uniform comparison with the adjoint.}
Use the notation of \S\ref{nv:sec:grob} for the systems. Put
\(m=\sum m_j\) and
\[
 R=\sum_j m_j(T_{t_j}-T+t_jG),\qquad
 L_0=N-E,\qquad
 \mathcal L=m L_0+g^*\Big(J+\sum_j m_j F_{t_j}\Big)
\]
where \(T_{t_j}\) here denotes the rational approximation of the
base divisor \(T\) and \(J\sim_{{\mathbb Q}}Q\) is effective. The parentheses
descend to \(V\) as a real divisor, hence \(\mathcal L\) is a
divisor on \(W\). We have
\[
 \mathcal L\equiv_U m\pi^*D+g^*R,\qquad
 \mathcal L\le g^*J+m E_s+\epsilon G_0
 \tag{NV.8}\label{nv:eq:uniform}
\]
on every dominating graph for all sufficiently late \(s\).
Here \(G_0\) is a fixed effective divisor on \(W\), independent
of the choices of points and members. Indeed in
\eqref{nv:eq:grobfix} choose the original comparison index for
each \(t\) so late that \(N-N_{s(t)}\) is bounded by \(t\)
times the sum of the fixed primes. Use \(E_s\ge E_{s(t)}\)
for later indices. The sum of \(g^*G\) and those primes suffices
for \(G_0\). This is an inequality of actual pullbacks, including
at divisors exceptional over \(W\). The norm of \(R\) in a fixed
finite-dimensional divisor space is \(O(\epsilon)\).

Choose \(a>0\) with \(aI\le B\). We can add \(J_0\ge0\) on \(W\)
such that
\[
 \begin{gathered}
   \mathcal L+J_0\sim_{{\mathbb R},U}m\pi^*D+a\pi^*I,\\
   (W,B_W-a\pi^*I+J_0+\epsilon G_0)\ \text{is sub-klt},
 \end{gathered}
 \tag{NV.9}\label{nv:eq:cost}
\]
where \(K_W+B_W=\pi^*(K_X+B)\). For this, use
\(\pi^*I\sim_{{\mathbb Q},U} A_0+G_1\) with \(A_0\) ample, \(G_1\ge0\).
Take \(a\) small for the fixed \(aG_1\), then \(\epsilon\)
small for \(\epsilon G_0\) and the ample margin.
After including \(aG_1\), the remaining required class is
numerically \(aA_0-g^*R\) by \eqref{nv:eq:uniform}. This is ample. Choose an
effective representative in the actual real linear class
by the perturbation argument in the next paragraph, applied
to the fixed sub-klt subboundary with \(aG_1\) already added.
In particular one fixes \(a\) and the allowed upper bound
for \(\epsilon\) before choosing the finite sum \(Q\), since
\(G_0,G_1\) and the approximation constants are independent
of that choice. Choose \(J_0\) independently of the points,
since changing \(J\) changes the expression only by a rational
principal divisor.

Here is the perturbation argument used twice. Suppose on a
normal quasi-projective variety of dimension at most \(n\)
a crepant subboundary is sub-klt and we wish to add an effective
representative of a positive combination of free rational
divisors, keeping the pair sub-klt. Compactify the graphs of
the morphisms given by finite generating systems of free
multiples and take a projective log resolution with the specified
supports. This extends their pullbacks as semiample classes.
Dominate the crepant subboundary on the open by a rational
effective simple normal crossings boundary on the resolution,
with all coefficients below one. Apply Tanaka~\cite[Theorem~1]{TanP} to this projective
klt pair, using its rational version when the added class is
rational. The ground field is perfect, hence \(F\)-finite,
and infinite. The resolution is log smooth. Restrict back
and push down. The added divisor on the resolution is the
actual pullback of the new representative, because the starting
class came from downstairs and the correcting principal
divisors are in the same function field. Thus sub-klt holds
downstairs as well. Over the affine base, ample real classes
are positive combinations of free rational classes.

\paragraph{Two fibres.}
For two distinct very general points \(v,w\) on \(V\), identify
them with their lifts to the joint ample model \(V_Q\), which
maps birationally to \(V\). Take \(J\sim_{{\mathbb Q}}Q\) effective with
multiplicity at least \(n+1\) at both points so that, off
these two fibres, the pair of \eqref{nv:eq:cost} stays sub-klt after adding
\(g^*J\) on a graph. Here is the construction. Blow up the
two smooth points by \(\sigma:\widetilde V_Q\to V_Q\),
writing \(E_v,E_w\) for the inverse image divisors. This
notation also covers the identity on a smooth curve. Then
\[
                 \sigma^*Q-(n+1)(E_v+E_w)
\]
is ample over \(U\). Indeed average the two individual nef
bounds to obtain a nef bound of \(4n\) at both points.
Interpolate with the ample class obtained by subtracting a
sufficiently small positive multiple of the exceptional sum
from \(\sigma^*Q\). Pull the displayed class back to a smooth
graph dominating \(W\) and \(\widetilde V_Q\). Its map to
\(\widetilde V_Q\) is Stein by the quotient field property.
Apply the preceding perturbation argument to the crepant
subboundary of \eqref{nv:eq:cost} and this rational semiample class. The
effective representative is the pullback of a representative
on \(\widetilde V_Q\) by the projection formula on a free
multiple and the Stein condition. Restore the two exceptional
terms, obtaining the pullback of \(J\) on \(V_Q\) since
the sum is rationally linearly equivalent to \(\sigma^*Q\).
All possible new non-klt centres lie over the two prescribed
points. The points need only be individually very general.

On \(X\) use the effective divisor
\[
              \Psi=B-aI+\pi_*(\mathcal L+J_0).
\]
The only negative summand in \(\mathcal L\) is exceptional over
\(X\). Its adjoint is equivalent to \((m+1)D\).
On \(W\) the added divisor is exactly the pullback of its
pushforward by \eqref{nv:eq:cost}. For all sufficiently late \(s\) its transform
\(\Psi_s\) on \(X_s\) has crepant subboundary on a common graph
bounded above by the crepant transform of the pair of \eqref{nv:eq:cost}
plus \(g^*J\). Indeed the discrepancy improvement is
\((m+1)(D-D_s)\ge(m+1)E_s\) by \eqref{nv:eq:move}, which absorbs the error
in \eqref{nv:eq:uniform}. The index from which this holds is independent of the
two very general points. Thus the non-klt locus upstairs lies
over \(\{v,w\}\). It dominates both corresponding fibres in the
sense that its image on \(X_s\) contains the closures of their
general points. At a generic point of each fibre meeting the
birational isomorphism open, the ideal of the base point has
positive order along the exceptional divisor of the blowup of
the reduced fibre at its smooth generic point, or along the
fibre itself in codimension one. Indeed take the generic point
on the dense common isomorphism open of \(W,X,X_s\), at
which the rational base map is defined. Every fixed error
support misses the generic point there, and the orders of the
other added effective terms are nonnegative. The multiplicity
\(n+1\) is strictly greater than the log discrepancy for zero
boundary, given by the codimension of the reduced fibre there.
This uses neither separability nor reducedness of the fibre
as a scheme. Include both indicated divisorial places on a
projective log resolution of \((X_s,\Psi_s)\) dominating the
graphs, to apply item 4 of Theorem~\ref{nv:theorem}.

Consequently the two fibre closures in \(X_s\) are disjoint.
Otherwise over a common point the non-klt union on that resolution
meets both disjoint inverse images, contradicting connectedness.
This proves that \(X_s\dashrightarrow V\) is almost holomorphic.
Indeed on its normalized graph remove the image in \(V\) of the
exceptional locus over \(X_s\). If that image were dense, a
general point on a dominating exceptional component would lie on
a positive-dimensional fibre over \(X_s\), with positive-dimensional
image in \(V\) by finiteness over the graph. Two general points
of such an image can be chosen individually generic on \(V\)
by the fibre product of that component with itself over its
image on \(X_s\). Their corresponding general fibres on the
graph are irreducible after reduction and meet the isomorphism
open densely, by relative algebraic closure of the quotient field.
Thus their closures on \(X_s\) meet, a contradiction. The
remaining open is a proper quotient on an open of \(X_s\).

\paragraph{Dropping the dimension of the base.}
Take one such late \(s\), also past the last change of the finite
list of contracted primes. On \(X_s\), all later \(P_r\) have
trace \(D_s+rH_s\) because the intervening maps are small. The
restriction of \(D_s\) to the generic fibre of the proper quotient
is numerically trivial. Indeed the degree against an ample power
is the limit of the corresponding degrees for \(P_r\), hence zero
by Proposition~\ref{nv:prop:null}, using general ample
cuts on that generic fibre. They miss the codimension-two images
of exceptional sets over \(X_s\) on a graph dominating \(X\)
and \(X_s\), and the countably many indeterminacy sets.
Thus their strict transforms compute the trace degrees by the
curve test of \S\ref{nv:sec:null}. The traces are
movable, so the preceding numerical test applies.

Resolve \(X_s\dashrightarrow V\) by \(p:Y\to X_s\) with
\(h:Y\to V\). Give \(Y\) a klt boundary \(\Lambda\) with
\[
                  K_Y+\Lambda=p^*D_s+F
\]
where \(F\) is effective exceptional and for \(D_s\) we return to
the adjoint \(K_{X_s}+B_s\) by undoing the common principal and
base correction in \eqref{nv:eq:move}. In fact take the strict
transform of \(B_s\) and assign to all exceptional primes
positive coefficients sufficiently close to one, above their
crepant coefficients. Use a log resolution also resolving the
map. Then \(\Lambda\) dominates a small positive multiple of
\(p^*B_s\), since only finitely many exceptional primes occur.
Thus it is big over \(U\) and in particular over \(V\).

Over a dense open of \(V\) the adjoint is numerically equivalent
to \(F\). Use the numerical spreading test below, on the proper
open of the quotient. The effective case gives real linear
effectivity there. Extend over \(V\) by adding pullbacks covering
the remaining negative vertical components. Apply the effective
case over all of \(V\) to get a strict good model \(Y'\) and its
semiample contraction over \(V\),
\[
          Y'\longrightarrow Z'\longrightarrow V,\qquad
          K_{Y'}+\Lambda'\sim_{{\mathbb R},U} (Y'\to Z')^*M' .
\]
The base \(Z'\to V\) is birational. Over the proper open, on
a common graph, the new nef adjoint is numerically the pullback
of the old \(F\) minus the effective graph difference over \(V\).
This difference of divisors is nef over \(X_s\) there, with
nonpositive pushforward, hence nonpositive by negativity. On
the generic fibre the new adjoint is therefore both nef and
numerically anti-effective, hence trivial. The assertion follows
by Stein factorisation and the field of constants.

We check pseudo-effectivity of \(M'\) on the generic fibre
over \(U\). The new adjoint is pseudo-effective there by
pullback and pushforward from the original one. Indeed the
pushforward to a rationally factorial birational target
preserves numerical equivalence. Subtracting the pullback
of the pushforward of a numerically trivial divisor gives
an exceptional relatively numerically trivial divisor, which
is zero by negativity applied in both directions. To pass
to the base, resolve \(Z'\) and take a dominating resolution
of the source. The new adjoint pulls back to the pullback
of the transformed \(M'\). Intersect approximating effective
classes with general ample cuts of the relative dimension
over the resolved base, and push down. These give effective
classes tending to a positive multiple of the pullback of
\(M'\), by the continuity of the pushforward operation
on numerical classes proved in \S\ref{nv:sec:descent}. This
continuity uses only flatness off codimension at least two,
so applies to this morphism of regular models. Thus \(M'+tA'\)
is big on the generic fibre for every ample \(A'\) and every
\(t>0\), by birational invariance of bigness. The new boundary
is still big over \(U\) by pushforward of sections.
Since \(\dim Z'=\dim V<\dim Z\), induction gives real linear
effectivity. Pull back, add the effective difference and push
to \(X_s\), eliminating \(F\). Finally \(D-D_s\ge0\) on the
graph gives the desired effectivity on \(X\).
\end{proof}

\paragraph{Numerical spreading used above.}
For a projective map of normal varieties, shrink to the flat
locus over an integral base. For a real Cartier class numerically
zero on the generic fibre, the two intersection numbers against
\(A^{d-1}\) and, for \(d\ge2\), the square against \(A^{d-2}\)
remain zero by constancy of the intersection polynomial, with
\(d\) the fibre dimension and \(A\) relatively very ample.
In the applications with geometrically irreducible generic
fibre, shrink so the geometric fibres are irreducible, which
allows nilpotents. Divide out their generic multiplicity and use
the Hodge test of \S\ref{nv:sec:descent}. For several geometric
generic components, pass to a generically finite cover over
which their reductions are geometrically integral and spread
these components, shrinking until they cover every fibre.
The test works on each, and numerical triviality descends by
lifting curves. For dimension zero there is nothing to check.
Thus all the finite numerical equivalences needed on a fixed
model spread. In using Proposition~\ref{nv:prop:grob} one only
needs to spread \eqref{nv:eq:desc} and shrink away from the fixed vertical
primes of the trace. The remaining errors tend to zero in the
span of a fixed finite list of divisors, so the same ample
margin works on this one open.

\section{Closing the dimension induction}\label{sec:close}
\subsection{The order of the implications}
\begin{proof}[Proof of the main theorem]
In dimension zero the structural map is finite. Start the
induction in dimension one. A normal curve is smooth over \(k\)
and every proper birational morphism of normal curves is an
isomorphism. Over a positive-dimensional image a projective
curve has finite structural map, so generation is local on
the base and the relative curve cone is zero. Over a point
an adjoint of negative degree forces genus zero and gives
length at most two. A nef rational divisor of positive degree
is ample, and one of degree zero with ample adjoint difference
is rationally trivial because the curve has genus zero.
A pseudo-effective adjoint with big boundary has positive degree
or has degree zero in genus zero. The same degree argument
proves connectedness of the unit boundary under anti-ampleness.
The effective and nonvanishing conclusions in the two cases,
and the statements for scaling, follow at once. Birational
connectedness is immediate and there are no exceptional places
to prescribe.

Suppose the assertions through dimension \(n-1\) are available.
Apply \S\ref{sec:directed} in dimension \(n\), using only
the lower good models to control the strata. The fixed-prime
degree bound, the coefficient argument and the system
theorem are applied only in dimensions through \(n-1\).
The comparisons of \S\ref{cmp:section} use the lower program
over birational bases. The two components of opposite degrees
are treated in \S\ref{sec:fans}--\S\ref{sec:jets}. These
suffice for inversion in \S\ref{pre:inversion}. The pencil
argument and the second induction of Theorem~\ref{spread:main}
give the prime-floor flip. In dimension two the small birational
case is empty and no part of the point construction is required.

The floor steps now give extraction in Lemma~\ref{step:exact},
the cone theorem in \S\S\ref{step:ray}--\ref{sec:finite}
and strict models in Theorem~\ref{eff:theorem} when the adjoint
is numerically equivalent to an effective divisor. Proposition~\ref{step:general}
gives the general small flip. Base point freeness in
Theorem~\ref{bpf:main} uses only the preceding steps and lower-dimensional
inputs. This supplies all contractions, hence the two
connectedness lemmas \ref{conn:ample} and \ref{conn:bir}.
In particular Theorem~\ref{nv:theorem} applies since
Corollary~\ref{eff:good} supplies the effective good models.
Theorem~\ref{thm:bridge} now gives the two big cases
in dimension \(n\), including on nonfactorial sources.
We finish the induction by proving termination with ample scaling
and the Mori fibre space assertion.

\subsection{Termination with ample scaling}\label{new:scaling}
Let \((X,B)\) be rationally factorial klt,
\(D=K_X+B\). Suppose that \(D\) is not pseudo-effective
or that one of \(D,B\) is big. Take an ample scaling divisor \(H\) and an initial parameter \(s>0\)
such that \(D+sH\) is nef. One may represent its scaling class by
a diluted effective sum preserving klt through \(s\).
At each non-nef model \(X_i\), write \(s_i\) for the preceding upper
parameter. The next wall is
\[
 \lambda_i=\sup_{D_i\cdot R<0}
           \frac{-D_i\cdot R}{H_i\cdot R}\in(0,s_i].
\]
Nefness at \(s_i\) makes every denominator positive. On the rest
of the cone use interpolation with the upper class. For attainment
use the lattice argument of Lemma~\ref{eff:threshold}. In detail, on primitive
integral vectors approaching this supremum the numerators are bounded
by \(2n\). The denominators are bounded above since the ratios
stay away from zero. Represent \(D_i\) and \(D_i+\epsilon H_i\) by
convex combinations of rational vertex adjoints with positive weights.
Every vertex degree is at least \(-2n\). The upper bounds on the
two averages thus bound each entry above. The denominators are fixed
on this model, giving only finitely many ratios near the supremum.
The class at the attained wall descends across the step, giving the
next upper class.

For any wall reached on \(X_i\), the preceding steps are
nonpositive for \(D+\lambda_i H\), since the parameters decrease.
On a common resolution \(a:W\to X\), \(b:W\to X_i\) we have
\[
 a^*(D+\lambda_i H)=b^*(D_i+\lambda_i H_i)+E_i,\qquad E_i\ge0 .
\]
The right side is pseudo-effective over \(U\) since its first
term is nef. Pseudo-effectivity descends under birational pullback.
Indeed if the pullback of a real Cartier divisor \(P\) is
pseudo-effective, then for every ample \(A\) over \(U\) and
\(\epsilon>0\) the pullback of \(P+\epsilon A\) is big over \(U\).
By birational invariance of bigness the same holds downstairs,
and one lets \(\epsilon\) tend to zero. In particular, if \(D\)
is not pseudo-effective, closedness of the pseudo-effective cone gives
\[
 \lambda_i\ \ge\ \tau:=\inf\{t\ge0\mid D+tH
        \text{ is pseudo-effective over }U\}>0 .
\]

On an infinite sequence pass to a small tail, since divisorial
steps decrease the relative Picard number. Identify numerical divisor
spaces by strict transform and put \(\lambda=\lim\lambda_i\).
If \(\lambda>0\), \(D+\lambda H\) is a klt adjoint with big boundary
even when \(B\) is not big.
All previous steps were nonpositive for it, so the graph inequalities
transport that representative to the first tail model. If \(\lambda=0\),
the preceding bound shows that \(D\) is pseudo-effective.
Use \(B\) itself if big. For \(D\) big choose \(M\ge0\) big with
\(M\sim_{\mathbb R,U}D\) and add \(tM\) for small \(t>0\). The
perturbed adjoint represents \((1+t)D\) on every model, so the same
steps remain negative. The limiting class, rescaled if necessary,
again has a klt representative with big boundary.

The proof of local finiteness in \S\ref{dir:finite} with the dimension bound increased by one applies now that nonvanishing
has been proved. The nef wall classes converge to this class,
where in the perturbed case we use the nef classes
\((1+t)(D_i+\lambda_i H_i)\) throughout the small tail. Two
marked models would repeat, contradicting strict improvement of a
discrepancy in the intervening sequence. Thus the program terminates.

\paragraph{The Mori fibre space.}
If \(D\) is not pseudo-effective, a nef endpoint is impossible
by the same graph comparison at parameter zero. The final step
of \S\ref{step:contraction} is therefore a fibre type contraction
\(g:Y\to Z\) over \(U\), with \((Y,B_Y)\) \(\Q\)-factorial klt and
\[
 \dim Z<\dim Y,\qquad \rho(Y/Z)=1,\qquad
 -(K_Y+B_Y)\ \text{ample over }Z .
\]
For a klt source that is not \(\Q\)-factorial, first take the
small projective \(\Q\)-factorialization \(h:X'\to X\) of
Lemma~\ref{step:exact}. Smallness gives \(K_{X'}+B'=h^*D\),
which remains non-pseudo-effective by the pullback test above.
Apply the program on \(X'\) with an ample scaling divisor there.

\paragraph{The nef endpoint.}
Conversely, pseudo-effectivity persists under the birational steps
by pushforward on \(\Q\)-factorial models. It excludes a Mori fibre
space, since effective classes have nonnegative degree on the
covering ray of a fibre type contraction. In the two big cases the semiampleness
argument of Theorem~\ref{thm:bridge} applies directly, adding the
small multiple of \(M\) in the big adjoint case if necessary.
All the new steps have now been obtained in dimension \(n\)
over each algebraically closed field under consideration.
The restriction \(p>n-1\) in the incidence construction of
\S\ref{sys:chapter} and the standing bound of
Theorem~\ref{spread:main} hold at each step since \(n\le N\).
The constants chosen at the fixed prime in \S\ref{bir:chapter}
do not impose a later enlargement of that prime. This completes
the induction through dimension \(N\).
\end{proof}

\clearpage\renewcommand{\partnamehere}{Bibliography}
\clearpage
\hypertarget{bibliography}{}\bookmark[dest=bibliography,level=0]{Bibliography}
\begingroup
\renewcommand{\refname}{Bibliography}

\endgroup
\end{document}